\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}

\newtheorem{remark}[theorem]{Remark}

\hypersetup{pdftitle={Unitarizability at odd norm and modular data of near-group centers},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Unitarizability at odd norm and\\ modular data of near-group centers\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.1, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
We prove that every pseudo-unitary complex fusion category whose
Frobenius--Perron dimension has odd norm is unitarizable. This answers
Question~8.13 of Galindo, Rowell and Ruan in odd norm. We prove
integrality of signed rotation traces by sewing cyclic covers of
the sphere. Simultaneous rotation of several independent strings
then determines the weight of a primitive idempotent from all its
moments at two. We also prove Grossman and Izumi's Conjecture~3.7
for positive near-group categories of odd order. We reconstruct
both metric groups of the modular factor of the center and classify
the adjoint rules in the case of two simple dimensions. For the cyclic
Haagerup--Izumi rules we realize every pointed associator and determine
which of the twisted data of Evans and Gannon come from subfactors
of Izumi type.

\section{Unitarizability and modular data}\label{sec:intro}

A fusion category over $\C$ is \emph{pseudo-unitary} if its global
dimension equals its Frobenius--Perron dimension. It then has a
unique spherical structure with positive simple dimensions
\cite[Proposition~8.23]{ENO}. It is \emph{unitarizable} if it is
tensor equivalent to a unitary fusion category. The question is
whether the numerical equality supplies compatible positive
Hermitian forms on all morphism spaces. Galindo, Rowell and Ruan
\cite[Question~8.13]{GRR} ask the equivalent question of relative
compactness of braid images. We use the norm of an algebraic number
in the field it generates, taken down to $\Q$.

\begin{theorem}\label{thm:odd-norm}
Let $\cC$ be a complex fusion category. Suppose that
$\FPdim(\cC)$ has odd norm. Then $\cC$ is unitarizable if and only
if it is pseudo-unitary. If $\cC$ is also braided and pseudo-unitary,
the braid images of every object are relatively compact in every degree.
\end{theorem}

The restriction is on one algebraic integer, the sum of the squares
of the simple Frobenius--Perron dimensions. No restriction is imposed
on the number of distinct dimensions or on their field degrees.
For instance, one may take a Deligne product of categories of
odd Frobenius--Schur exponent. The odd norm condition is preserved
on passing to a common field and multiplying. By the Cauchy theorem
for spherical fusion categories \cite[Theorem~3.9]{BNRW}, in the
pseudo-unitary case this is precisely the condition that the
Frobenius--Schur exponent be odd.

\subsection{Simultaneous rotation}

Sun \cite{Sun} proved finiteness of braid images for braided fusion
categories of integral Frobenius--Perron dimension prime to four.
We use his Hodge grading and dyadic rotations. Our problem occurs
already when the global dimension is quadratic irrational. In an
integral category the coefficient of a simple object in the regular
element counts copies of that object. There is no such interpretation
for a coefficient such as $(1+\sqrt5)/2$. Even after replacing
multiplicities by weights, taking a large power at a prime over two
applies Frobenius to the coefficients. A rotation of order $2^j$
therefore sees the $j$th conjugate of the dimension idempotent.
Different rotations can see different conjugates.

We first sew covers with three or four branch values. This requires
positive genus even though the rotation traces in the theorem are
taken on a sphere. The sewing produces two products on the same
space, one for dimensions and one for alternating dimensions. A
family of unitary multiplication operators in the first product
acts by permutations up to phases. Reduction modulo two preserves
these permutations in the second product. This proves that the
signed trace of a primitive rotation is independent of its generator,
and hence is a rational integer.

The second step uses one cyclic group acting diagonally on $h$
independent words. The denominator in the averaging operator stays
equal to the order of the group, while a trace becomes its $h$th
power. In the limit the identities have the form
\[
 P(w_*)+\sum_{j\ge1}2^{j-1}P(w_j)=0
\]
for every polynomial $P$. Here $w_*$ is the unknown weight and the
$w_j$ range over a finite set. If a value different from $w_*$
occurs, a polynomial can select exactly its occurrences. The earliest
one has smaller valuation at two than all the others together.
It follows that every $w_j$ equals $w_*$. In particular, the
two-point rotation determines the weight. This is the argument in
Sections~\ref{sec:rotation}--\ref{sec:moment}.

We also obtain results in the next case,
$\FPdim(\cC)=2h$ with $h$ an algebraic integer of odd norm.
If the Frobenius--Schur exponent is divisible by four, we again
obtain unitarizability. In the center the unit column of a local
modular transformation has an expansion in a cyclotomic basis.
The sum of the squares of its integral coefficients, after doubling
the column, is four. A nonreal local twist forces at least two of
these squares to occur away from the constant term. We use the
remaining terms to find an invertible object of order two
(Theorem~\ref{thm:four-involution}). The positive modular case in
dimension $2h$ admits an explicit factorization, and so does the
case of a transparent fermion. These results and the closure under
finite group extensions are in Sections~\ref{sec:unitary-extensions}
and~\ref{sec:super}. For exponent twice an odd number, we obtain a
four-element block of twists $1,1,1,-1$. In this case we can still
prove unitarizability when only one simple in the center has a twist
of even order (Corollary~\ref{cor:single-negative}).

\subsection{Near-group centers}

Let $A$ be a finite abelian group of odd order $n$. A near-group category
of type $(A,n)$ has simple objects $a\in A$ and one more object $x$,
with
\[
 ax=xa=x,\qquad x^2=\sum_{a\in A}a+n x .
\]
Here and below products denote tensor products and sums denote direct
sums. In the Drinfeld center the $n$ invertible objects have a
nondegenerate monodromy pairing. Splitting them off leaves a modular
category in which two sets of labels behave quite differently.
The first set is already parametrized by the nonzero elements of $A$
up to sign. For the second set even the group supplying the parameters
has to be constructed. For instance, if $n=5$, its predicted order
is nine. Having four labels up to sign does not distinguish a cyclic
group from a two-dimensional vector space over $\mathbb F_3$.
The products of the labels do distinguish them.

Evans and Gannon \cite[Conjecture~2]{EG14} predicted a second quadratic
form. Grossman and Izumi \cite[Conjecture~3.7]{GI} formulated the
prediction using two metric groups with involutions. A metric group is
a finite abelian group with a quadratic form taking values in the unit
circle whose polarization is nondegenerate. We use the same notation for
a quadratic form on a pointed modular category and its twist function.
The polarization of $q$ is $\beta_q(a,b)=q(a+b)/(q(a)q(b))$.

\begin{theorem}\label{thm:GI}
Let $\mathcal N$ be a pseudo-unitary near-group category of type $(A,n)$,
where $n=|A|$ is odd. Write $q(a)$ for the twist of the central lift of
$a$ and $\kappa(a,b)=\beta_q(a,b/2)$. There is a metric group $(L,u)$
of order $n+4$ such that the modular data of $Z(\mathcal N)$ are the
data of Grossman and Izumi \cite[Definition~3.1]{GI} for
\[
 \begin{array}{c|c|c}
 \text{group}&\text{quadratic form}&\text{involution}\\ \hline
 A\times A& (a,b)\mapsto\kappa(a,b)&(a,b)\mapsto(b,a)\\
 A\times L& (a,z)\mapsto q(a)u(z)&(a,z)\mapsto(a,-z).
 \end{array}
\]
The normalized Gauss sums of $q$ and $u$ have product $-1$.
\end{theorem}

We prove this in Section~\ref{sec:odd-neargroup-data}, including the
translation between the two published conventions for the final block.
All unitary examples satisfy the positivity hypothesis. For the
remaining Galois conjugates one transports the matrices as algebraic
numbers, including their normalization.

Gannon, Schopieray and Yadav \cite[Theorem~5.1 and Corollary~6.6]{GSY}
settled the corresponding Haagerup--Izumi center problem and obtained
the near-group formula for a family with $A=C_N\times C_N$ by
equivariantization. Garoufalidis, Radchenko and Wheeler
\cite[Theorems~1.8--1.9]{GRW} compute the modular data for a
family constructed from matrices in $\operatorname{SL}_2(\Z)$.
Theorem~\ref{thm:GI} applies to arbitrary realizations, with no
matrix presentation assumed. Schopieray, Wang and Yu \cite[\S4]{SWY}
determined much of the general near-group center. Chen
\cite[Proposition~4.4]{Chen} obtained the remaining dimension
multiplicities in the odd case. The question here is how to recover
the group law and the twists simultaneously. We adapt the use of
two-valued groups in \cite[\S5]{GSY}. A rank condition allows us
to recover both groups without knowing either one in advance.

\subsection{The sum of the self-dual objects}

In a positive spherical modular category of odd twist order let $g$ be
the number of invertible simples and let $N_i$ be multiplication by
the class of a simple object $i$. Define
\[
 R=\operatorname{rank}\left(\sum_{i=i^*,\ i\ne\one}N_i\right).
\]
There is a distinguished simple $B$, obtained from the unit by the
Galois automorphism inverse to squaring roots of unity. Its square is
the sum of the self-dual simples, including the unit. Thus $R$ counts
the formal codegrees moved by this automorphism. When $R>0$ the
smallest possible rank is $2g$. At equality the pointed subcategory
splits off. Its centralizer has Fibonacci fusion rules or has dimensions
\[
 1,\quad b,\quad b+1,\quad b-1,\qquad
 b+b^{-1}=s+2
\]
for an odd positive integer $s$. In the second case with $s>1$,
removing the common summands of the products within each family
leaves exactly two labels with multiplicity, subject to a convention
at zero. We prove that these are the sum and difference in groups
of orders $s$ and $s+4$. Balancing recovers the quadratic forms.
Theorems~\ref{thm:minimal} and~\ref{thm:metric-pair} give the precise
statements. In Section~\ref{sec:cubic} we also classify the fusion
rings of the centralizers for $2g<R<4g$. In the entire interval
$0<R<6g$ the only possibilities are $2g,3g,5g$
(Corollary~\ref{cor:below-six}). A related argument classifies the
modular data when the Galois action has two orbits of coprime
sizes (Theorem~\ref{thm:coprime-orbits}). We lift that list to
ribbon equivalence in Theorem~\ref{thm:coprime-ribbon}. For the
type D family even one fusion matrix determines the category
up to Galois conjugacy. Neither a braiding nor a pivotal structure
is required in Theorem~\ref{thm:type-d-fusion}.

\subsection{Two simple dimensions}

We write $\cC_{\rm ad}$ for
the fusion subcategory generated by $XX^*$ for simple $X$.

\begin{theorem}\label{thm:two}
Let $\cC$ be a fusion category with simple Frobenius--Perron
dimensions $\{1,d\}$, where $d>1$. Suppose that the norm of
$\FPdim(\cC)$ is odd. Then $\cC$ is unitarizable if and only if
it is pseudo-unitary. At least one Galois conjugate is unitarizable.

Suppose further that $d$ is irrational. Write $G$ for the group of
invertible simples of $\cC$. The invertibles of $\cC_{\rm ad}$ form
an abelian normal subgroup $A$ of $G$. There are a subgroup $H\le A$
and a self-dual simple $\rho$ such that the noninvertible simples of
$\cC_{\rm ad}$ are $X_{\bar g}=g\rho$, indexed by $A/H$, and
\begin{equation}\label{eq:intro-structure}
 \rho g=g^{-1}\rho\quad(g\in A),\qquad
 \rho^2=\sum_{h\in H}h+|H|\sum_{v\in A/H}X_v .
\end{equation}
Every component of the universal grading by $G/A$ contains an
invertible object. The adjoint subcategory is recovered from a
near-group category of type $(E,|E|)$ with an isotropic subgroup
$L\le E$, where
\[
 |E|=|A|^2/|H|,\qquad |L|=[A:H],\qquad
 A\simeq E/L,\qquad H\simeq L^\perp/L .
\]
\end{theorem}

The two endpoints of \eqref{eq:intro-structure} are the near-group
rules $H=A$ and the Haagerup--Izumi rules $H=\{1\}$. In between, the
stabilizer changes both the multiplicity and the number of simples.
For example, a cyclic group of order nine with stabilizer of order
three gives three noninvertibles, each with multiplicity three,
and a near-group cover of order twenty-seven. Constructions of this
kind appear in \cite[Proposition~5.3]{SWY}.

The full group $G$ can be nonabelian. For example, take the product
of the unitary Fibonacci category with $\operatorname{Vec}_P^\omega$
for any nonabelian group $P$ of odd order. The dimension norm is
$5|P|^2$ and the adjoint subcategory is the Fibonacci factor.
This also explains why the self-duality assertion is made inside
the adjoint subcategory.

Starting from the dimension hypothesis, even closure of the support
in $\rho^2$ needs proof. The elements inverted by an involution of an
odd group need not form a subgroup. First, a positive operator coming
from the Drinfeld center identifies the support with exactly this
set of elements. If it fails to be a subgroup, we construct an
irreducible representation of the fusion ring forcing a second
quadratic field inside $\Q(d)$. The resulting square would lie
strictly between consecutive odd squares. This reduces the problem to
the adjoint subcategory. The center of that subcategory has a
restriction matrix whose fixed rows force its invertible group to
be abelian. Its nonpointed modular factor then has $R=2$.
The argument leading to Theorem~\ref{thm:GI} applies once again.

Theorem~\ref{thm:lift} describes the equivalence relation on the
marked pairs. We prove Theorem~\ref{thm:two} in Section~\ref{sec:two}.
For the adjoint categories, Theorem~\ref{thm:single-indicator}
recovers the entire modular data of the center from the indicators
of one noninvertible simple.

\subsection{Cyclic realizations}

For $A=C_t$ and $H=\{1\}$, the associator on the invertible objects
defines a class in $H^3(C_t,\C^\times)$. Fixing a generator makes it
meaningful to prescribe the class itself. Starting with the near-group
construction of Radchenko and Wheeler \cite{RW}, we choose isotropic
subgroups that realize every class. More precisely, for odd $t\ge3$
put $\mu=t^2+4$ and write $\sigma_0(m)$ for the number of positive
divisors of $m$. We obtain at least
\[
 \frac{\sigma_0(t^2)\sigma_0(\mu)}2
\]
distinct modular data of unitary Haagerup--Izumi centers and hence
at least this many Morita classes. The count of modular data is exact
when $\mu$ is square-free. For example the counts at $t=9$ and $t=15$
are ten and nine respectively. Theorems~\ref{thm:lift-all}
and~\ref{thm:lift-count} separate the existence and counting arguments.

Evans and Gannon \cite[Question~5 and Conjecture~1]{EG11} ask which
of their twisted data occur as subfactor doubles. The answer requires
a correction when $\mu$ has a squared prime factor. Among the
prime divisors of $\mu$ let $P$ be those at which the chosen Galois
parameter is a nonsquare. The condition is that the sum of their
multiplicities in $\mu$ be even. For $t=39$ the two primes $5,61$
occur in $\mu$ with multiplicities two and one, respectively.
Selecting both preserves the parity of the number of primes but
reverses the sign of $\sqrt{\mu}$. Theorem~\ref{thm:eg-subfactor}
proves necessity and sufficiency and gives the extra condition for
Izumi type. Theorem~\ref{thm:unique-Q} shows that for odd-order
Haagerup--Izumi categories of $Q$-system type, Morita equivalence
already implies tensor equivalence. Even with an arbitrary pointed
associator, every odd-order Haagerup--Izumi category has
Brauer--Picard group of odd order
(Corollary~\ref{cor:lift-odd-brpic}).

\subsection{Relation to the first version}

The first version treated pseudo-unitary Haagerup--Izumi categories
and a rank-twelve datum. For the former conclusion one can combine
the center description of \cite{GSY} with the unitarity argument in
\cite{Chen}. This also covers the positive conjugates checked computationally by Mattioni \cite{Mat}. For the latter, Grossman and Izumi
\cite[Remark~3.10]{GI} had already ruled out the relevant quadratic
form by the third indicator. We correct the priority claim of the
first version. The coefficientwise rotation argument of that
version is the starting point of the proof of
Theorem~\ref{thm:odd-norm}. The new steps are the comparison of
primitive powers on cyclic covers and the use of all diagonal
tensor powers of the rotation.

\clearpage
\begingroup
\setcounter{tocdepth}{1}
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{\addvspace{3bp}\@dottedtocline{1}{0pt}{1.85em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{The sum of the self-dual simples}\label{sec:odd-FB}

We recall the case $n=2$ of Palcoux's coprime indicator formula
\cite[Lemma~3.4, (3.1)]{Palcoux7}. We include a direct derivation from
generalized indicators to emphasize positivity on the whole fusion ring.
We use the unnormalized modular matrix $S$, with $S_{\one j}=d_j$.
For a based ring, we equip its complexification with the Hermitian
inner product for which the distinguished basis is orthonormal.

\begin{proposition}\label{prop:odd-indicator}
Let $\cC$ be a complex spherical fusion category with odd
Frobenius--Schur exponent $N$. Write
$D_0=\dim(\cC)$ and $F:Z(\cC)\to\cC$ for the forgetful functor.
Let $\delta$ act on $\Q(\zeta_N)$ by $\delta(\zeta_N^2)=\zeta_N$,
and let $B=\widehat\delta\one$ in $Z(\cC)$. Then
\begin{equation}\label{eq:odd-FB}
 \theta_B=1,\qquad d_B=\frac{D_0}{\delta(D_0)},\qquad
 F(B)=\sum_{\substack{X\in\Irr(\cC)\\ X\simeq X^*}}X.
\end{equation}
Every self-dual simple has second indicator $+1$.
Left multiplication by $F(B)$ is positive definite on the complexified
Grothendieck ring. On an irreducible representation $E$ with formal
codegree $f_E$ it acts by $f_E/\delta(f_E)$.
\end{proposition}

\begin{proof}
Use $\delta$ also for an extension to the algebraic closure.
The label $B$ is characterized by $S_{Bj}/d_B=\delta(d_j)$.
The codegree of the dimension character of $Z(\cC)$ is $D_0^2$,
so $D_0^2/d_B^2=\delta(D_0)^2$. Set
$\epsilon=d_B\delta(D_0)/D_0\in\{1,-1\}$.
For a simple $V$ put $n_j(V)=[F(j):V]$. Its ordinary second
indicator is $0$ for $V\not\simeq V^*$ and $\pm1$ otherwise.
Apply $\delta$ to the indicator formula and use the generalized
indicator formula of Ng and Schauenburg
\cite[Corollary~5.6, (5.4)]{NSG} a second time to obtain
\[
\begin{aligned}
 \nu_2(V)
  &=\delta\left(\frac{1}{D_0}
       \sum_j\theta_j^2d_j n_j(V)\right)\\
  &=\frac{\epsilon}{D_0}\sum_j\theta_j S_{Bj}n_j(V)
   =\epsilon\,\nu^{B}_{1,1}(V)
   =\epsilon\,\theta_B^{-1}[F(B):V].
\end{aligned}
\]
The last step is \cite[Proposition~2.8(iii)]{NSG}, since
$\nu^{B}_{1,0}(V)=\dim\Hom_{\cC}(F(B),V)$.
Taking $V=\one$ gives $[F(B):\one]=1$ and $\theta_B=\epsilon$.
The twist has odd order, so $\epsilon=1$. This gives the dimension
formula and all the remaining multiplicities.

By Ostrik's correspondence \cite[\S2.3, Theorem~2.13]{OstrikRank},
the action of $K_0(Z(\cC))$ on $E$ through $F$ has character
$S_{-,A_E}/d_{A_E}$ with $d_{A_E}=D_0/f_E$. Thus $F(B)$
acts by
\[
 \frac{S_{B,A_E}}{d_{A_E}}
 =d_B\,\frac{\delta(d_{A_E})}{d_{A_E}}
 =\frac{f_E}{\delta(f_E)}>0,
\]
where we use total positivity of formal codegrees
\cite[Remark~2.12]{OstrikRank}. The operator is self-adjoint by
reciprocity and \eqref{eq:odd-FB}, proving the assertion.
\end{proof}

\section{Dyadic rotations and signed fusion}\label{sec:rotation}

For the next three sections let $\cM$ be a positive spherical
modular category of odd twist order $N$. We will apply these
sections to the canonical center. Let $A$ be the integral fusion ring of $\cM$ and $I$ its simple basis. Let $\tau$ extract the coefficient of the unit, so $\tau(ac^*)=\delta_{a,c}$. All products in this section are ordinary fusion products. The commuting multiplication matrices satisfy $L_a^{\mathsf T}=L_{a^*}$. Their simultaneous diagonalization gives characters $\chi$, with $\chi(a^*)=\overline{\chi(a)}$. Write
\begin{equation}\label{eq:idem}
 f_\chi=\sum_{a\in I}|\chi(a)|^2,\qquad
 e_\chi=\frac{1}{f_\chi}\sum_{a\in I}\chi(a^*)a,\qquad
 \tau(x)=\sum_\chi\frac{\chi(x)}{f_\chi}.
\end{equation}
Indeed, by reciprocity $x e_\chi=\chi(x)e_\chi$ and $\chi(e_\chi)=1$. The $e_\chi$ are the primitive idempotents and $\tau(e_\chi)=1/f_\chi$. The same formulas apply to any commutative integral multiplication table with this unit pairing and transpose rule, even when its entries have signs.

The Hodge structures are those of Godfard \cite{GodH,GodS}, with the normalization and integrality theorem of Sun \cite[\S\S2--3]{Sun}. We use the two sewing computations of \cite[Lemma 5.1]{Sun}. We include their application to fixed strings of labels, since the multiplicities in the regular element of $\cM$ will be algebraic integers.

\subsection{The two multiplication tables}

Write $V(c;a_1,\ldots,a_n)=\Hom(c,a_1\cdots a_n)$ for a genus-zero block, with the configuration of the marks understood. The polarizable complex variations of Hodge structure on these blocks are compatible with permutations and sewing. Use weight zero and write $j$ for type $(j,-j)$. We use the same letter for a simple object and its label. The two-point lines have degree zero. Under the normalization of \cite[Lemma 2.1]{Sun} the perfect pairing of a block with its reflected, reversed dual block pairs equal degrees. In particular moving a label across the output by duality does not shift degrees. Theorem 3.3 of \cite{Sun} gives integral three-point degrees for a positive spherical braided fusion category. This use of positivity concerns the dimensions of simples. It does not require the given category to have a unitary structure.

Put $U^c_{ab}=V(c;a,b)$ and define, for $\eps=+1,-1$,
\[
 m_{ab}^c(\eps)=\sum_j\eps^j\dim(U^c_{ab})^j,\qquad
 a\star_\eps b=\sum_c m_{ab}^c(\eps)c.
\]
Sewing and constancy of the Hodge numbers make these products associative. The sum of the degrees at the vertices of a tree gives the degree of the corresponding tensor summand. In particular all degrees are integral. Permutation, duality and the reflected pairing give commutativity, the unit pairing $\tau(a\star_\eps b)=\delta_{a,b^*}$ and the transpose rule $(L_a^\eps)^{\mathsf T}=L_{a^*}^\eps$. Thus \eqref{eq:idem} holds for both tables. Moreover
\begin{equation}\label{eq:bounds}
 L_a^+\equiv L_a^-\pmod 2,\qquad |L_a^-|\leq L_a^+
 \quad\text{entrywise}.
\end{equation}
We suppress $\star_+$ for ordinary multiplication. The signed table is used to compute dimensions with signs at the identity rotation. At a free orbit of even length, the relevant tensor multiplicities will instead be the ordinary ones.

We recall the last step of the parity criterion \cite[Lemmas 2.2, 3.1 and 3.4]{Sun}. Suppose $|m_{ab}^c(-1)|=m_{ab}^c(1)$ for every triple. Every nonzero three-point space then has a single parity. In the tree for $V(\one;a,b,b^*,a^*)$ pairing the first two and last two labels, reflected spaces have the same parity. All degrees on the four-point block are therefore even. The same is true throughout the variation. By transversality the grading is parallel, since a change of degree in its connection would have size one. In the tree first pairing $b,b^*$ the coevaluation of $ab$ has degree zero. Under recoupling it becomes the identity of $ab$. On each nonzero degree-$j$ summand of $U^c_{ab}$ the identity pairs that summand with its reflected partner, with total degree $2j$. Thus $j=0$. Sewing puts every block in degree zero, and the polarization gives an invariant definite form on each pure braid representation.

\subsection{A positive pairing from two circles}

For $m=2^r$, $r\geq1$, put $m$ equal labels $a$ at the $m$th roots of unity. Use radial frames, a unit at zero and output $c$ at infinity. Let $T_{m,c}(a)$ rotate the free marks and their frames by $2\pi/m$ with the pole frames stationary. The balancing equation gives $T_{m,c}(a)^m=\theta_c\,\mathrm{id}$, since the turning of the individual frames cancels their twist factors in the full braid. Here $\theta_c$ is the twist of $c$. The rotation preserves the Hodge grading at this configuration. For odd $q$ set
\[
 b_{c,a}^{\eps}=\Tr_\eps(T_{m,c}(a)^q),\qquad
 \nu^\eps(a)=b_{\one,a}^\eps,\qquad
 \Tr_\eps(T)=\sum_j\eps^j\Tr(T|_{V^j}).
\]
When the order and exponent vary we write
$\nu^\eps_{m,q}$ for $\nu^\eps$. We extend $\nu^\eps$ by linearity in the simple basis. Both functionals take values in $\Z[\zeta_m]$ and send $\one$ to one.

\begin{lemma}\label{lem:orbits}
Let $W=(a_1,\ldots,a_l)$ be a string of simple labels, and write $W^m$ for its $m$ repetitions. On the vacuum block of $W^m$ take the rotation by $lq$ steps with the preceding framing convention. Its $\eps$-trace is
\begin{equation}\label{eq:string}
 \nu^\eps(a_1\cdots a_l).
\end{equation}
For two labels we have
\begin{equation}\label{eq:gram}
 \nu^\eps(ab^*)=\sum_c b^\eps_{c,a}\,\overline{b^\eps_{c,b}} .
\end{equation}
\end{lemma}
\begin{proof}
These are the free-orbit sewing identities of Sun \cite[Lemma 5.1]{Sun}, with the label of each orbit fixed in the first identity. We describe the degeneration explicitly. The $l$ orbits have representatives $z_i\in\C^\times$ with distinct $z_i^m$. This configuration space is connected. The rotation acts by a finite-order symmetry of the vacuum block preserving the grading, so the multiplicity of each root of unity in each degree is constant along it. The sewing limit computes the same traces by the extension of the variations at the boundary, after the finite base change eliminating the local monodromy \cite[\S5]{Sun}.

Bring the $z_i$ together near $1$ in the prescribed order. At the $j$th cluster the coordinate $(\zeta_m^{-j}z-1)/u$ at scale $u$ is carried unchanged to the corresponding coordinate at the next cluster under one step of the $m$-fold symmetry. There is no internal rotation on the bubbles. Only an intermediate label $c$ constant around the orbit contributes. On the $m$ identical tail factors the cyclic permutation, a single cycle since $q$ is odd, contributes
\[
 \sum_j\eps^{mj}\dim V(c;a_1,\ldots,a_l)^j
   =\dim V(c;a_1,\ldots,a_l).
\]
For $l=1$ the identity is the definition of the rotation trace. For $l>1$, only constant strings of homogeneous basis vectors contribute to the trace of the tail permutation. These are ordinary vector spaces with no sign in the permutation. The remaining central component contributes $\nu^\eps(c)$. This proves \eqref{eq:string}.

For the two orbits $a,b^*$, separate the radii instead. The two node coordinates $u/z,z$ have stationary product $u$. Inverting the outer coordinate reverses the angular motion. In channel $c$ the two operators are $T_{m,c}(a)^q$ and $T_{m,c^*}(b^*)^{-q}$, with the node frame turns cancelling. The latter is the inverse transpose of $T_{m,c}(b)^q$ under the reflected pairing, which matches equal degrees. Its weighted trace is the complex conjugate because the eigenvalues have finite order. Summing over channels and using the collision calculation gives \eqref{eq:gram}.
\end{proof}

The two identities use even orbit length, integral Hodge degrees and the geometric sewing axioms. Although Section 5 of \cite{Sun} treats integral categories of odd reduced dimension, neither computation uses that arithmetic hypothesis.

\section{Cyclic covers and the arithmetic of signed rotation traces}
\label{sec:cyclic-cover}

Let $\cM$ be a positive spherical modular category with odd twist
order $N$. In this section we take its modular functor to be
anomaly-free, as is the case for the canonical center of a
pseudo-unitary category. Write $A=K_0(\cM)$ and let $\tau$ be
its unit coefficient. We use the Hodge grading of
Section~\ref{sec:rotation}.

\begin{theorem}\label{thm:integral-rotation}
For $m=2^k>1$, every signed vacuum trace $\nu^-_{m,q}(a)$
is a rational integer independent of the odd integer $q$.
In particular the element
\[
 z_m=\sum_a \nu^-_{m,1}(a)a^*
\]
is in $A$, is positive definite under multiplication, and satisfies
$z_m\equiv B_m^2\pmod{2A}$. Here $B_m$ is the Galois image of
the unit for the inverse of $\zeta_N\mapsto\zeta_N^m$.
\end{theorem}

\subsection{The product for a cyclic cover}

Write $C=\Z/m\Z$ and denote its generator by $g$. For each $i\in C$
let $V_i$ have orthonormal basis $(i,a)$ indexed by the simple
labels of $\cM$. We describe two commutative associative products
on $\bigoplus_i V_i$, distinguished by a sign $\eps=+1,-1$.

On a sphere take distinct marked points with local monodromies
$i_1,\dots,i_r\in C$ summing to zero. Use the degree-$m$ principal
$C$-cover of their complement with these monodromies, compactified
at the punctures, allowing a disconnected cover. Label the points
over mark $j$ by a common $a_j$. For $i=i_j$ set
\[
 d=\gcd(i,m),\quad e=m/d,\quad q=(i/d)^{-1}\pmod e
\]
and take $q=0$ if $e=1$. There are $d$ points above the mark
and $g^d$ acts on each tangent line by $\exp(2\pi i q/e)$.
Use stationary frames, with the angular lift chosen so the net turn
of the derivative around this $d$-cycle is $q/e$ turns. The $m$th
power of the resulting operator has local factor $\theta_{a_j}^{-dq}$.
Multiply the operator by $\theta_{a_j}^{q/e}$ at this orbit, where
division in the exponent means multiplication by the inverse of $e$
modulo $N$. The corrected operator has $m$th power one. Changing
$q$ by $e$ changes the frame correction by $\theta_{a_j}^{-1}$,
which is compensated by the change in the normalizing factor. In
particular this prescription is intrinsic. Equivalently, if $T$ is
any framed lift of the deck operator, $T^m$ is a scalar in $\mu_N$
because the only discrepancies after $m$ steps are frame rotations.
There is exactly one operator in $\mu_N T$ whose $m$th power
is one, since $\gcd(m,N)=1$. This proves compatibility with
taking powers and inversion. A seam with opposed
monodromies $i,-i$ and dual labels has mutually inverse factors.

Let $F^\eps((i_j,a_j)_j)$ be the $\eps$-trace of this operator, zero
for nonzero total monodromy. We give details of the sewing identities,
since a three-branch cover can have positive genus.
We use only anomaly-free Reshetikhin--Turaev modular functors.
For $\cM=Z(\cC)$ with its canonical positive spherical structure
the two Gauss sums are both $\dim\cC$. Taking this value as rank
makes the Maslov correction one
\cite[Theorem~10.3 and \S11.1]{TV}. Thus actions of permutations
and framed diffeomorphisms compose without projective scalars.

Godfard's Corollary~3.21 \cite{GodH} extends the normalized
genus-zero grading uniquely to the modular functor in all genera.
His Definitions~2.30 and~3.15 and Propositions~2.28--2.29 give
compatibility with separating and nonseparating sewing, propagation
of the vacuum and permutations. By a pants decomposition all
degrees are integral by \cite[Theorem~3.3]{Sun} and all two-point
factors have degree zero. This uses constancy of Hodge numbers,
not flatness of the individual graded bundles.

For clarity we verify that reflection followed by label duality pairs
equal degrees also at positive genus. The topological duality of
Andersen and Petersen \cite[Definition~11.0.2 and Theorem~11.2.1]{AP}
gives a flat perfect bilinear pairing between blocks on a surface and
on its orientation reverse with dual labels. It is natural for framed
diffeomorphisms and multiplicative on disjoint unions. Under sewing,
the summand at a given node label pairs only with the summand at the
dual label, by a nonzero scalar times the pairing before sewing.
The scalar is immaterial for the grading. The same compatibility for
a vacuum insertion follows by sewing a disc. Pull back the variation
at the dual labels by the antiholomorphic map to the conjugate curve,
then take the complex linear dual. Antiholomorphic pullback interchanges
the two Hodge indices and duality negates both. Their composite preserves
the degree at weight zero. Transport by the pairing therefore gives a
second compatible Hodge structure on the original modular functor.

By uniqueness up to label shifts \cite[Theorem~3.19]{GodH} it differs
by shifts $s(a)$, with $s(a^*)=-s(a)$ since both two-point lines have
degree zero. For a trivalent space $\Hom(c,ab)$ its graded dimensions
in the second structure equal those of the reflected trivalent space in
the first. These agree with the original graded dimensions by
\cite[Lemma~2.1]{Sun}. A finite nonempty multiset of degrees is invariant
under no nonzero translation, so $s(c)=s(a)+s(b)$ whenever $c$ occurs
in $ab$. A constituent of each tensor power of $a$ then has shift the
corresponding multiple of $s(a)$. Finiteness forces $s(a)=0$.
This proves the assertion about the actual pairings without any choice
of their gluing scalars.

The corrected operator preserves degrees, because the deck
transformation is holomorphic and frame changes are scalar.
Its eigenvalue multiplicities on each degree are locally constant,
so its trace is independent of the configuration. To separate two
sets of marks, degenerate the base sphere at a node with monodromies
$i,-i$. At the $d$ nodes of the cover the local smoothing models are
$xy=u$, lying over $XY=u^e$ by $X=x^e,Y=y^e$. The deck
transformation permutes the nodes, and on one circuit acts by
$(x,y)\mapsto(\zeta_e^q x,\zeta_e^{-q}y)$. Thus it fixes the base
of this smoothing. Take the same $N$th root of $u$ at every node. The local
root-stack description in \cite[Remarks~2.23 and~2.27, Theorem~2.34]{GodH}
allows these simultaneous lifts, permuted with no added phase.
The graded ranks of the eigenspaces are unchanged at the boundary. Sewing there, a summand contributes to the trace only
when all $d$ node labels agree on one side, with their duals on
the other. The deck transformation preserves each side of the base node,
so the branches are never exchanged. The two-point lines are in degree
zero and their permutation is the ordinary one. Opposite angular
lifts at the node give inverse frame corrections and inverse
normalizations. Equivalently, on each surviving summand the global
lift and the product of the component lifts can differ only by frame
rotations and seam Dehn twists. These act by a scalar in $\mu_N$.
Both corrected operators have $m$th power one, so the scalar lies
also in $\mu_m$ and is one. Consequently the original $F^\eps$ is the sum over
one label of the products of the two $F^\eps$ on the components.
This also proves the claim in cases of unstable spheres by insertion
of extra unramified unit orbits.

In particular the two-point value on $(i,a),(-i,b)$ is
$\delta_{a,b^*}$ by the cylinder with opposite frame corrections.
Set
\[
 (i,a)\cdot_\eps(j,b)=
 \sum_c F^\eps((i,a),(j,b),(-i-j,c^*))\, (i+j,c).
\]
The four-point identity proves associativity, and symmetry gives
commutativity. The unit is $(0,\one)$. Reflection and the mirror
pairing give
$\overline{F^\eps((i_j,a_j)_j)}=F^\eps((-i_j,a_j^*)_j)$,
since eigenvalues have finite order. Extend $(i,a)^*=(-i,a^*)$ conjugate-linearly.
Thus multiplication by $(i,a)$
has adjoint multiplication by $(-i,a^*)$. Every entry is an algebraic
integer in $\Z[\zeta_m]$, and the two products agree modulo two
because they differ by twice a trace on a sum of eigenspaces.

If all monodromies are even, the connected components of the cover
are cycled in even number. The trace on such a cyclic tensor product
receives contributions only from equal homogeneous degrees on each
component, so the sign disappears. The symmetry here is the ordinary
interchange of vector spaces with no graded sign. In particular $V_0$ in both
products is the ordinary complexified fusion ring $A_{\C}$.
In contrast, $\star_{-}$ in Section~\ref{sec:rotation} uses the
alternating dimensions of the original three-point spaces.

\subsection{Unitary identifications of the sectors}

Write $x_i=(i,\one)$ and
$\lambda_i^\eps(a)=\langle (0,a)\cdot_\eps x_i,x_i\rangle$,
using the inner product linear in the first variable.
The defining cover consists of $d$ spheres with two poles, and on
return to one sphere the $e$ free marks are rotated by $q$ steps.
Thus for odd $i$ this is $\nu^\eps_{m,q}(a)$.
The ordinary vacuum rotation with radial frames is the pivotal
cyclic operator. Moving the first ribbon to the last position
contributes the braid of the cyclic permutation and one twist
$\theta_a$ from the frames, as in the operator identity preceding
\cite[Corollary~4.1]{BJT} with the output equal to the unit.
The inverse convention replaces the rotation by its inverse, which
has the same ordinary trace in the coprime case below. For the ordinary
product at every $i$ we have
\[
 \lambda_i^+(a)=\tau(B_e^2a).
\]
Indeed the usual coprime indicator argument of
Proposition~\ref{prop:odd-indicator} works for every $e$ prime to
$N$. Its Galois image in $Z(\cM)$ is $(B_e,B_e)$ under the two
modular factors. The twist is one and its forgotten image is
$B_e^2$. The usual trace lies in $\Q(\zeta_N)$ by the center formula and in
$\Q(\zeta_e)$ by the order of the rotation. It is therefore a
rational algebraic integer and unchanged by any primitive power. At $e=1$ take $B_1=\one$.
For even $i$, $\lambda_i^-=\lambda_i^+$ as well.

Writing $\delta_e$ for inverse $e$-power on roots of order $N$,
one has
\[
 \chi(B_e)^2=f_\chi/\delta_e(f_\chi).
\]
This follows by the same character calculation as for $e=2$.
Taking the product over all labels shows
$\det(L_{B_e})^2=1$, so $B_e^{-1}$ belongs to $A$.
In the ordinary product put $u_i=B_e^{-1}\cdot_+ x_i$.
For even $i$ this definition is the same in the signed product.
Since $x_i\cdot_+x_i^*=B_e^2$ by the unit pairing, we obtain
$u_i\cdot_+ u_i^*=1$, and the corresponding signed equality for
even $i$. In these cases multiplication by $u_i$ is a unitary map
of every sector onto the translated sector.

A unitary matrix over $\Z[\zeta_m]$ is monomial with roots of unity
as its nonzero entries. Indeed every field conjugate is unitary and
the average of the squared absolute values of a nonzero entry is at
least one by the norm inequality, with equality only for a root of
unity. Moreover two such matrices congruent modulo two have the
same support. For even $i$ this applies to the two matrices of $u_i$.
It applies also to both matrices of each invertible simple label $v\in A$.

Take odd $j$ and even $i$. The ordinary product
$u_i u_j u_{i+j}^*$ is a unitary element of $V_0$ with algebraic
integer coefficients and hence a root of unity times an invertible
label $v$. Since both $j$ and $i+j$ have $e=m$, this gives
$u_i\cdot_+ x_j=\xi\,v\cdot_+ x_{i+j}$ for a root of unity $\xi$.
Consequently $u_i\cdot_- x_j=\eta\,v\cdot_- x_{i+j}$ for another
root of unity $\eta$, by the identical support. Both multipliers
are unitary and commute with $A$. Thus
$\lambda_j^-=\lambda_{i+j}^-$. The odd $j$ exhaust the primitive
powers, so the signed trace is a rational algebraic integer.
The reduction modulo two follows from the two products, and
positivity follows by the Gram identity and the invertible reduction
of multiplication by $B_m^2$. This proves
Theorem~\ref{thm:integral-rotation}.

\section{Tensor powers of the invariant projection}\label{sec:moment}

The arithmetic argument in this section needs only the rational
integrality of the signed rotation traces, their independence of
the primitive power, and the genus-zero sewing identity
\eqref{eq:string}. We explain how to obtain the vacuum weight of
a signed character without estimating the irrational formal
codegrees. The essential choice is to rotate several independent words
\emph{simultaneously}.

Let $N$ be the odd twist order, $d_a$ the positive dimension of $a$,
$D=\sum_a d_a^2$, and $\sigma$ the automorphism of
$K=\Q(\zeta_N)$ squaring $\zeta_N$. All $d_a$ are algebraic
integers in $K$, by the $N$th indicator formula. Choose a prime above
two, write $\mathcal O$ for the completed ring of integers, and
suppose $D$ is a unit there. We use the same simple basis for the
ordinary and signed multiplication tables, with products denoted by
juxtaposition and $\star$ respectively. Define
\[
 p=\sum_a p_a a,\qquad p_a=d_a/D,\qquad
 p^{[m]}=\sum_a p_a^m a .
\]
By reciprocity $p$ is the primitive idempotent of the dimension
character in the ordinary table. The brackets denote coefficientwise
powers. For $j\ge1$ put
\[
 w_j=\nu^-_{2^j,1}(\sigma^j p).
\]
The automorphism acts on coefficients and the functional is extended
linearly. We claim that the set of these values is finite.

Indeed $\nu^-_{2^j,1}$ is positive on the ordinary fusion algebra by
\eqref{eq:gram} and takes the unit to one. Hence it is a convex
combination of the characters of the ordinary table. On $a$ its
absolute value is at most $d_a$ by the spectral radius bound.
Theorem~\ref{thm:integral-rotation} makes each value an integer.
There are only finitely many such functionals and only finitely many
conjugates of $p$. Moreover $w_j\in\mathcal O$ for all $j$.

\begin{lemma}\label{lem:invariant-moments}
For every $k\ge1$, $n=2^k$ and every positive integer $h$,
\begin{equation}\label{eq:congruent-moments}
 \tau(p^{\star n})^h+
 \sum_{j=1}^k 2^{j-1}
 \left\{\nu^-_{2^j,1}\bigl((p^{[2^j]})^{2^{k-j}}\bigr)\right\}^{h}
 \ \in\ 2^k\mathcal O .
\end{equation}
The power inside the braces is an ordinary fusion power.
\end{lemma}
\begin{proof}
Take the direct sum of vacuum blocks over all ordered words of
length $n$ in the simple labels, at the vertices of a regular polygon
with radial frames. Denote the one-step rotation by $R$. It has
$R^n=1$ and preserves the grading. Let $W$ act on the summand indexed
by $a_1,\ldots,a_n$ by the scalar $\prod_{i=1}^n p_{a_i}$.
Thus $R$ commutes with $W$. On the $h$th tensor power use the sum
grading, $W^{\otimes h}$ and the diagonal action $R^{\otimes h}$.
This is ordinary tensor product of graded complex vector spaces.

The signed trace of $W^{\otimes h}$ on the invariants belongs to
$\mathcal O$. In fact each orbit of $h$-tuples of words under
simultaneous rotation has a constant weight in $\mathcal O$.
Multiply this weight by the difference of the dimensions of the even
and odd invariant spaces on the orbit, and sum. The projection onto
the invariants therefore gives
\[
 \sum_{v=0}^{n-1}\bigl(\operatorname{Tr}_{-}(W R^v)\bigr)^h
 \in n\mathcal O.
\]
This use of integral weights takes place in a number field, so the
trace can be computed over $\C$ before completing.

At the identity the trace is $\tau(p^{\star n})$ by sewing.
An element of order $m=2^j$ fixes just the words consisting of $m$
repetitions of a word of length $n/m$. Each letter in the shorter
word contributes the $m$th power of its coefficient to the weight.
The signed trace on its block is the rotation functional of the
ordinary product of its letters by \eqref{eq:string}. By
Theorem~\ref{thm:integral-rotation} it is independent of the
primitive power. Summing over the shorter words and counting the
$2^{j-1}$ elements of that order gives \eqref{eq:congruent-moments}.
\end{proof}

\begin{theorem}\label{thm:moment}
Let $\cM$ be a positive spherical modular category of odd twist
order with anomaly-free modular functor. Then its signed table has a character of formal
codegree $D$. In particular $\cM$ is unitarizable.
\end{theorem}
\begin{proof}
In the signed table $p^{\star 2^k}$ tends at the chosen prime to a
primitive idempotent $e^-$. To see this, extend the completion to
contain the eigenvalues of signed multiplication by $p$. Its matrix
is congruent modulo two to the ordinary rank-one projection
$(d_a d_b/D)_{a,b}$. Its characteristic polynomial reduces to
$X^{|I|-1}(X-1)$. One eigenvalue reduces to one, with multiplicity
one, and the others reduce to zero. Their $2^k$th powers tend to
one and zero respectively. For a unit $v$ congruent to one modulo
the maximal ideal, this follows from
\[
 \operatorname{val}(v^2-1)\ \ge\
 \operatorname{val}(v-1)+\min(\operatorname{val}(v-1),\operatorname{val}(2)).
\]
The characteristic-zero multiplication matrices are simultaneously
diagonalizable, and iterating multiplication on the unit gives the
claimed limit. Put $w_*=\tau(e^-)$.

For fixed $j$ the other powers in \eqref{eq:congruent-moments} tend
to $\sigma^j p$ in the ordinary table. Indeed
$p^{[2^j]}\equiv\sigma^j p$ modulo the maximal ideal by Frobenius.
Its ordinary character values are integral locally, congruent to
one on the character of $\sigma^j p$ and zero on every other
character. The same power argument applies. All terms in braces
are integral locally. Hence after any fixed cutoff the remaining
tail is uniformly divisible by the corresponding power of two.
Passing to the limit gives
\begin{equation}\label{eq:all-moments}
 w_*^h+\sum_{j\ge1}2^{j-1}w_j^h=0
 \quad\text{for every } h\ge1 .
\end{equation}
The same identity holds for the constant polynomial one because
$1+\sum_{j\ge1}2^{j-1}=0$ in the completion.

Interpolate on the finite set $\{w_*,w_1,w_2,\ldots\}$.
If a value $v\ne w_*$ occurred, apply \eqref{eq:all-moments} by
linearity to a polynomial equal to one at $v$ and zero at all
other values. Its coefficients are fixed before summing. We get
\[
 \sum_{\{j:w_j=v\}} 2^{j-1}=0 .
\]
The term of smallest index has strictly smaller valuation than the
entire remaining sum. This contradiction gives $w_j=w_*$ for every
$j$.

The order two rotation suffices to evaluate their common value.
Each vacuum two-point line has degree zero. Therefore
$\nu^-_{2,1}=\nu^+_{2,1}=\tau(B_2^2\,\cdot\,)$.
The idempotent $\sigma p$ has codegree $\sigma(D)$, so $B_2^2$
acts on it by $\sigma(D)/D$ by Lemma~\ref{lem:odd-square}. Hence
\[
 w_* = w_1 = \frac{\sigma(D)}{D}\tau(\sigma p)=\frac1D .
\]
The signed primitive idempotent is defined over a number field.
The identity for its vacuum coefficient thus holds also at the
original complex embedding. The corresponding signed character
$\psi$ satisfies $\sum_a|\psi(a)|^2=D$. By
\eqref{eq:bounds}, $|\psi(a)|\le d_a$ for every $a$, so all these
inequalities are equalities. The triangle inequality applied to
$\psi(a)\psi(b)$ gives
\[
 d_a d_b\le\sum_c |m_{ab}^c(-1)|d_c
          \le\sum_c m_{ab}^c(1)d_c=d_a d_b.
\]
Equality throughout forces a single parity in every nonzero
three-point block. By the parity criterion of Section~\ref{sec:rotation} each pure braid
action on a vacuum block has an invariant definite form. For
$X=\bigoplus_{a\in I}a$ the pure braid group preserves each
ordered-label summand of $\Hom(\one,X^n)$. The orthogonal direct sum
of these forms gives a relatively compact image for every $n$.
Since $X$ generates $\cM$, \cite[Corollary~8.10(iii)]{GRR}
gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-norm}]
Suppose that $\cC$ is pseudo-unitary and take its positive
spherical structure. Put $\cM=Z(\cC)$. Its spherical dimension is
$D=\FPdim(\cC)^2$, and its simple dimensions are positive, since
they are computed after forgetting the half-braiding
\cite[Theorem~7.16.6 and Proposition~9.3.4]{EGNO}.
The norm hypothesis makes $D$ a unit at every prime above two.
The order $N$ of the twist of $\cM$ is its Frobenius--Schur
exponent \cite[Theorem~7.7]{NS}. By the Cauchy theorem
\cite[Theorem~3.9]{BNRW}, $N$ is odd. The choice of rank
$\FPdim(\cC)$ makes the modular functor anomaly-free, as in
Section~\ref{sec:cyclic-cover}. Theorem~\ref{thm:moment} applies.

The tensor functor $Z(\cC)\to\cC$ is dominant. Indeed the image of
the induction of a simple $X$ is the sum of $aXa^*$ over the simple
labels $a$ and contains $X$ at $a=\one$. Unitarizability therefore
descends by \cite[Lemma~3.6]{Chen}, or by the proof of
\cite[Corollary~8.9]{GRR}. Conversely a unitary category is
pseudo-unitary. If a braiding is present, its transport to the
unitary model is unitary by \cite[Theorem~3.2]{Galindo}. Each
braid image then lies in the compact unitary group of a
finite-dimensional endomorphism algebra.
\end{proof}

\section{Finite group extensions and Tannakian reduction}
\label{sec:unitary-extensions}

The restriction at two can be tested after removing finite group
extensions. We first record the unitarity results needed to make
this reduction. All module categories in this argument are finite
semisimple.

\begin{corollary}\label{cor:unitary-extensions}
Every category obtained from pseudo-unitary complex fusion categories
of odd norm by finitely many of the following operations is
unitarizable. The operations are finite Deligne products, finite group
extensions, equivariantizations by finite groups, categorical Morita
equivalences, passage to fusion subcategories and dominant tensor images.
\end{corollary}
\begin{proof}
The starting categories are unitarizable by
Theorem~\ref{thm:odd-norm}. We check the hypotheses of the extension
theorem of Galindo, Hong and Rowell, which is stated for
\emph{completely unitary} categories
\cite[Definition~5.13 and Theorem~5.17]{GHR}.

In fact every unitarizable fusion category $\mathcal A$ is completely
unitary in that sense. Its unitary model is unique up to unitary
monoidal equivalence by \cite[Theorem~1]{Reu}. Over this model every
module category admits a unitary model, unique up to unitary module
equivalence, by \cite[Corollary~4.14]{GYZ}. Every module equivalence
between unitary module categories is isomorphic to a unitary module
equivalence by \cite[Theorem~8]{Reu}. If two such unitary choices are
isomorphic, the unitary part of a module natural isomorphism is itself
a module natural isomorphism \cite[Remark~10]{Reu}. This gives the
last uniqueness condition in the definition.

Deligne products and reversal of the tensor product preserve
unitarizability. Thus both $\mathcal A$ and
$\mathcal A\boxtimes\mathcal A^{\rm rev}$ are completely unitary.
By \cite[Theorem~5.17]{GHR}, any faithfully graded extension with
neutral component $\mathcal A$ is unitarizable. For Morita
equivalence, give the indecomposable module category a unitary
model as above and apply \cite[Theorem~5.3]{GHR} to its category
of module endofunctors. Equivariantization follows since
$\mathcal A^G$ is categorically Morita equivalent to the crossed
product $\mathcal A\rtimes G$, a $G$-extension of $\mathcal A$
\cite[Example~7.12.25]{EGNO}. Finally, a full fusion subcategory
inherits the unitary structure, and dominant tensor images are
unitarizable by \cite[Lemma~3.6]{Chen}.
\end{proof}

\begin{corollary}\label{cor:tannakian-descent}
Let $\cC$ be a complex fusion category and let
$\mathcal E=\operatorname{Rep}(G)\subset Z(\cC)$ be Tannakian.
There exists a fusion category $\mathcal D$ with
\[
 Z(\mathcal D)\simeq(\mathcal E')_G,\qquad
 \FPdim(\mathcal D)=\frac{\FPdim(\cC)}{|G|},
\]
where $(\mathcal E')_G$ is the de-equivariantization of the centralizer
of $\mathcal E$ in $Z(\cC)$. Then $\cC$ is unitarizable if and only
if $\mathcal D$ is. If $\cC$ is pseudo-unitary, so is $\mathcal D$.
In particular, a pseudo-unitary $\cC$ is unitarizable whenever
$\FPdim(\cC)/|G|$ has odd norm.
\end{corollary}
\begin{proof}
Let $A$ be the regular algebra of $\mathcal E$. It is connected
\'etale in $Z(\cC)$, and the braided category of local $A$-modules
is $(\mathcal E')_G$ \cite[Examples~3.3(i) and~3.14]{DMNO}.
It has the Witt class of $Z(\cC)$, hence is braided equivalent
to a center $Z(\mathcal D)$ by
\cite[Proposition~5.4 and Corollary~5.9]{DMNO}.
By \cite[Theorem~1.3]{ENOext}, $\cC$ is categorically Morita
equivalent to a faithful $G$-extension of $\mathcal D$.
The dimension formula follows from
\cite[Theorem~3.5.2 and Corollary~7.16.7]{EGNO}.
Morita equivalence preserves both global and Frobenius--Perron
dimensions \cite[Proposition~9.3.9 and Corollary~7.16.7]{EGNO}.
Thus if $\cC$ is pseudo-unitary, the extension is pseudo-unitary
and its positive spherical structure restricts to $\mathcal D$.
Unitarizability passes in both directions by the closure properties
proved in Corollary~\ref{cor:unitary-extensions}, using the inclusion
of the neutral component for descent. The last assertion follows
from Theorem~\ref{thm:odd-norm}.
\end{proof}

Each nontrivial reduction divides the Frobenius--Perron dimension
by at least two. Since this dimension is at least one, iteration
terminates. Thus any pseudo-unitary counterexample to
\cite[Question~8.13]{GRR} would give a pseudo-unitary fusion category
of even norm that fails unitarizability and whose center contains
no nontrivial Tannakian subcategory.

\subsection{Braided categories of odd twist order}

The twist order of a degenerate braided category can be odd even
when the norm of its dimension is even. For instance, the positive
twist of $\operatorname{Rep}(G)$ is trivial for every finite group
$G$. The reduction below removes the contribution of the symmetric
center before applying Theorem~\ref{thm:odd-norm}.

\begin{corollary}\label{cor:braided-odd-twist}
Every positive spherical braided fusion category whose twist has
odd order is unitarizable.
\end{corollary}
\begin{proof}
Let $\mathcal E$ be the M\"uger center of $\cC$. On $\mathcal E$ the
twist is monoidal, so on a simple object and its dual the two twist
scalars are inverse to each other. The ribbon axiom makes them equal.
Odd order now gives $\theta|_{\mathcal E}=1$. Since the spherical
structure is positive, $\mathcal E$ is Tannakian by
\cite[Definition~2.47]{DGNO}. Write $\mathcal E=\operatorname{Rep}(G)$
and $A=\operatorname{Fun}(G)$. De-equivariantization gives a
nondegenerate braided fusion category $\mathcal B=\cC_A$ and a
faithful dominant braided tensor functor
$F\colon\cC\to\mathcal B$, $X\mapsto X\otimes A$
\cite[Propositions~4.22 and~4.26, Corollary~4.31]{DGNO}.

The twist on the underlying object of every $A$-module $M$ is
$A$-linear, since $\theta_{M\otimes A}=\theta_M\otimes\mathrm{id}_A$.
Balancing descends through the quotient defining $\otimes_A$.
This twist agrees on free modules with $F(\theta_X)$, so the duality
axiom holds on free modules and hence on their direct summands.
Thus $F$ is ribbon and the twist order of $\mathcal B$ is odd.
Its spherical structure is positive. Indeed,
\[
 \dim_{\mathcal B} F(X)=\dim_{\cC}X
   =\FPdim(X)=\FPdim F(X).
\]
For each simple $Y$ of $\mathcal B$ the dimension character satisfies
$|\dim_{\mathcal B}Y|\leq\FPdim(Y)$ by the spectral radius bound.
Equality in the displayed sum over constituents forces
$\dim_{\mathcal B}Y=\FPdim(Y)$ on every summand of $F(X)$, and
dominance gives all simples.

The modular category $\mathcal B$ has dimension of odd norm by
\cite[Theorem~7.7]{NS} and \cite[Theorem~3.9]{BNRW}.
Theorem~\ref{thm:odd-norm} and \cite[Theorem~3.2]{Galindo} give it
a unitary model with unitary braiding. Take $X$ to be the direct
sum of all simples of $\cC$. For every $n$ the injection
\[
 \Hom_{\cC}(\one,X^n)\longrightarrow
 \Hom_{\mathcal B}(\one,F(X)^n)
\]
intertwines the braid group actions. Pulling back the invariant
positive form gives relative compactness on the source. The result
follows from \cite[Corollary~8.10(iii)]{GRR}.
\end{proof}

\section{Primary twists and invertible objects}
\subsection{Splitting a transparent fermion}\label{sec:super}

Let $\cC$ be a ribbon fusion category over $\C$. By a transparent
fermion we mean a central invertible object $f$ of order two with
$c_{f,f}=-\mathrm{id}$. We use the ribbon structure with $d_f=1$,
or equivalently $\theta_f=-1$, where $d_X=\dim X$. This convention
holds for the positive spherical structure of a pseudo-unitary
braided category. For a root of unity $\theta$ let $\theta_{(2)}$
denote its factor of order a power of two in the unique decomposition
into factors of coprime dyadic and odd orders.

\begin{theorem}\label{thm:super-split}
Suppose $\cC$ contains a transparent fermion $f$ with $d_f=1$.
If $h=\dim(\cC)/2$ has odd algebraic norm, then
$\eta_X=(\theta_X)_{(2)}$ is a sign on each simple object, and
\[
  N_{XY}^Z>0\quad\Longrightarrow\quad \eta_Z=\eta_X\eta_Y .
\]
The simples of odd twist order form the simple basis of a fusion
subcategory $\mathcal D$. Multiplication induces a ribbon equivalence
\[
  \mathcal D\boxtimes\operatorname{sVec}\simeq\cC,\qquad
  \dim(\mathcal D)=h,
\]
where the odd line maps to $f$. The full fusion subcategory
complementary to $\langle f\rangle$ is unique. If $\cC$ is slightly
degenerate, $\mathcal D$ is modular. If $\cC$ is pseudo-unitary with
its positive structure, it is unitarizable.
\end{theorem}

In the integral slightly degenerate case, Azzouz, Burciu, Dong and
Palcoux proved that $2d_X^2$ divides $\dim(\cC)$ for every simple $X$
\cite[Lemma~2.1]{ABDP}. They constructed a cyclic grading detecting
$f$ when all simple dimensions
are odd. Their divisibility shows that an odd integer $h$ satisfies
this condition. The cyclic grading then has order dividing $2h$,
so projection to its quotient of order two still detects $f$.
Here the simple dimensions can be irrational. For example, take
the Fibonacci category tensored with $\operatorname{sVec}$. Then
$h=(5+\sqrt5)/2$ has norm five. The twists determine the grading.

The number $h$ is an algebraic integer. Indeed the simples of $\cC$
come in pairs $X,fX$ of equal dimensions and opposite twists.
We first treat the centralizer of a fermion inside a modular
category. In that setting the two quotients of the fusion ring by
$f=1$ and $f=-1$ have identical multiplication modulo two. This
provides the local information at precisely the prime where
conjugating the twist by the modular $S$-matrix may introduce
denominators.

\begin{lemma}\label{lem:fermion-parity}
Let $\mathcal B$ be a modular category containing a fermion $f$
with $d_f=1$, and put $\mathcal E=\langle f\rangle'$ in $\mathcal B$.
If $H=\dim(\mathcal B)/4$ is an algebraic integer of odd norm, the
dyadic parts of the twists on $\mathcal E$ define a tensor
automorphism of the identity with values in $\{1,-1\}$, taking $f$
to $-1$.
\end{lemma}

\begin{proof}
Write $S$ for the unnormalized modular matrix, $T$ for the diagonal
twist matrix and $U=S/\sqrt{4H}$. Use positive square roots of
positive real numbers. The monodromy with $f$ gives a sign $\eps_Y$
which is positive exactly on $\mathcal E$. Thus
\[
 S_{Y,fX}=\eps_Y S_{YX},\qquad
 \theta_{fY}=-\eps_Y\theta_Y .
\]
Let $I$ consist of one simple from each $f$-orbit in $\mathcal E$,
including $\one$. Let $J$ consist of representatives of the other
orbits in $\mathcal B$. Put $e_X=|\operatorname{Stab}_{\langle f\rangle} X|$,
which equals one on $I$ and can equal two on $J$.

The rings
$A_\pm=K_0(\mathcal E)/(f\mp\one)$ are free over $\Z$ with basis $I$. Over $\C$ each
is a product of $|I|$ copies of $\C$, since the regular fusion
matrices are commuting normal matrices. The characters of
$K_0(\mathcal B)$ restrict to all characters of $K_0(\mathcal E)$.
Indeed a primitive idempotent of the latter algebra over $\C$
has nonzero image in some factor of the former. The characters
$\chi_X(Y)=S_{YX}/d_X$ restrict through $A_+$ for $X\in I$ and
through $A_-$ for $X\in J$, and $X,fX$ have equal restrictions.
For $X,W$ both in $I$ or both in $J$, modular orthogonality gives
\[
  2\sum_{Y\in I}\overline{S_{YX}}S_{YW}
  =\sum_{Y\in\Irr(\mathcal B)}\frac{1+\eps_Y}{2}
       \overline{S_{YX}}S_{YW}
  =2H(\delta_{XW}+\delta_{fX,W}).
\]
Thus the representative columns give distinct characters on
each side and $|I|=|J|$. The two unitary matrices are
\[
 U_+=\left(\frac{S_{YX}}{\sqrt H}\right)_{Y,X\in I},
 \qquad
 U_-=\left(\frac{S_{YW}}{\sqrt{He_W}}\right)_{Y\in I,W\in J}.
\]
They remain unitary at every embedding. Indeed the dimensions are
totally real by the involution on the commutative fusion ring.
The balancing formula expresses $S$ in terms of these dimensions,
fusion coefficients and roots of unity. Complex conjugation thus
commutes with embeddings on the entries of $S$, and the square roots
in the denominators remain real since $4H=\sum_X d_X^2$.

We check integrality at every prime over two. The formal codegrees
of the two tables are the algebraic integers
\[
  q_X=\sum_{Y\in I}|\chi_X(Y)|^2=He_X/d_X^2,\qquad X\in I\cup J .
\]
For $X\in I$ both $q_X$ and $d_X^2$ are units there because their
product is $H$. The determinant of the regular trace pairing
\[
  \bigl(\Tr(L_Y^\pm L_{Z^*}^\pm)\bigr)_{Y,Z\in I}
\]
is $\prod_{X\in I}q_X$ on the plus side and $\prod_{W\in J}q_W$
on the minus side. Here $L_Y^\pm$ denotes multiplication by $Y$
in $A_\pm$. Indeed the trace matrix is the character matrix times
its adjoint, with orthogonal character columns. These rational
integer determinants agree modulo two since the products and
involutions of the two tables agree there. Hence every $q_W$ on
the minus side is a unit as well. Each entry of $U_\pm$ is a
character value times $d_X/\sqrt{He_X}$, whose square is $1/q_X$.
This proves the desired integrality.

Let $N=\operatorname{ord}(T)$ and choose $b$ congruent to one modulo
the dyadic part of $N$ and zero modulo its odd part. Put
$\eta_Y=\theta_Y^b$, $P=\operatorname{diag}(\eta_Y)_{Y\in I}$ and
$V=U_+^* P U_-$. The preceding argument gives integrality of $V$
over two. At every odd prime $p$ the matrix $U^{-1}T^b U$ is
integral by \cite[Theorem~2.1]{Palcoux8}, since the $p$-part of
$N$ divides $b$. The displayed conjugation agrees with $UT^bU^{-1}$
because $U^2$ is charge conjugation. For $X\in I$, $W\in J$ one has
\[
   V_{XW}=\frac{2}{\sqrt{e_W}}(U^{-1}T^bU)_{XW}.
\]
In the sum on the right, the terms in $\mathcal E$ occur in equal
pairs, while the other pairs cancel. At a fixed point outside
$\mathcal E$ the factor $S_{YW}$ vanishes. This proves integrality
at every odd prime, including the columns with $e_W=2$.

All conjugates of $V$ are unitary. A nonzero algebraic integer has
mean squared absolute value at least one over all embeddings of a
common number field, by the arithmetic--geometric mean inequality
and the norm. Applying this to a row of $V$ shows that exactly one
entry is nonzero. Thus $V$ is monomial.

The columns of $U_\pm$ simultaneously diagonalize their respective
regular algebras, by character orthogonality and duality. Since
$P U_-=U_+V$, conjugation by $P$ identifies the two regular
algebras. A multiplication operator is determined by its column at
$\one$, and $P$ fixes this vector. Consequently
\[
 P L_X^-P^{-1}=\eta_X L_X^+,\qquad
 \eta_Z(N_{XY}^Z-N_{XY}^{fZ})
      =\eta_X\eta_Y(N_{XY}^Z+N_{XY}^{fZ})
      \quad(X,Y,Z\in I).
\]
Taking absolute values shows that at most one of $Z,fZ$ can occur.
Since $\eta_{fZ}=-\eta_Z$ in $\mathcal E$, the identity gives the
tensor rule for all simples of $\mathcal E$. Finally $\eta_{X^*}=\eta_X$
by the ribbon axiom, so the copy of $\one$ in $XX^*$ gives
$\eta_X^2=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:super-split}]
Take $\mathcal B=Z(\cC)$ with its induced ribbon structure. It is
modular of dimension $\dim(\cC)^2$ by
\cite[Theorem~1.2]{MugCenter}. The canonical braided embedding
$X\mapsto (X,c_{X,-})$ preserves the pivotal structure and hence
the twist. Its image lies in the centralizer of $f$. Apply
Lemma~\ref{lem:fermion-parity} with $H=h^2$ and restrict to
$\cC$. This choice of ambient category works without constructing
a minimal modular extension of $\cC$.

The positive sign picks exactly one simple in each pair $X,fX$.
The tensor rule makes these simples the basis of $\mathcal D$.
The multiplication functor is ribbon since $f$ is transparent, and
it is an equivalence since it induces a bijection of simple objects.
If the M\"uger center of $\cC$ is $\langle f\rangle$, this gives
trivial M\"uger center for $\mathcal D$. In general, every complementary
fusion subcategory $\mathcal F$ has dimension $h$. Its center
$Z(\mathcal F)$ has dimension $h^2$, so its twist order is odd by
\cite[Theorem~7.7]{NS} and \cite[Theorem~3.9]{BNRW}. The ribbon
embedding $\mathcal F\hookrightarrow Z(\mathcal F)$ shows that
$\mathcal F$ has odd twist order too. It must therefore select
precisely the representatives in $\mathcal D$. In the positive case Theorem~\ref{thm:odd-norm}
applies to $\mathcal D$, and $\operatorname{sVec}$ is unitary.
\end{proof}

\begin{remark}
Even norm permits nonsplit examples. In the positive category
$\operatorname{PSU}(2)_6$ the four simple objects are
$\one,X,fX,f$ and
\[
 X^2=(fX)^2=\one+X+fX,\qquad d_X=1+\sqrt2
\]
by \cite[p.~8]{SuperRank}. Here $h=4+2\sqrt2$ has norm
eight. Any complement would contain one of $X,fX$, and tensor
squaring forces both. The sign convention on the fermion also
matters for the description using odd twists. For example, with
the other ribbon structure on $\operatorname{sVec}$ the odd line
has dimension $-1$ and trivial twist.
\end{remark}

\begin{corollary}\label{cor:four-fermion}
Suppose a positive spherical modular category $\mathcal B$ contains
a fermion $f$ and $\dim(\mathcal B)=4H$ with $H$ an algebraic
integer of odd norm. Then
\[
 \mathcal B\simeq\mathcal D\boxtimes\mathcal P,
 \qquad \dim(\mathcal D)=H,\qquad \dim(\mathcal P)=4,
\]
where both factors are modular, $f\in\mathcal P$, and
$\mathcal P$ is pointed or Ising. In particular $\mathcal B$ is
unitarizable.
\end{corollary}

\begin{proof}
By the centralizer and double centralizer formulas
\cite[Theorem~3.2]{Mug}, the centralizer $\mathcal E$ of
$\langle f\rangle$ has dimension $2H$ and M\"uger center
$\langle f\rangle$. Theorem~\ref{thm:super-split} splits off the
modular subcategory $\mathcal D$ of dimension $H$. Apply
\cite[Theorem~4.2]{Mug} to $\mathcal D\subset\mathcal B$.
The remaining factor $\mathcal P=\mathcal D'$ contains $\one,f$.
The remaining squared dimensions sum to two, so either both
remaining simples are invertible or there is one further simple
$X$ with $d_X=\sqrt{2}$. In the latter case $X^*=X=fX$ and
$X^2=\one+f$. The centralizer $\mathcal E$ is unitarizable by
Theorem~\ref{thm:super-split}. The monodromy sign with $f$ makes
$\mathcal B$ a faithful $\Z/2$-extension of $\mathcal E$, so
Corollary~\ref{cor:unitary-extensions} applies.
\end{proof}

\begin{corollary}\label{cor:negative-fermion}
Let $\cC$ be a ribbon fusion category with a transparent fermion
$f$ of categorical dimension $-1$. If $h=\dim(\cC)/2$ has odd
norm, there is a unique full fusion subcategory $\mathcal D$
complementary to $\langle f\rangle$ and multiplication gives a
ribbon equivalence
\[
 \mathcal D\boxtimes\langle f\rangle\simeq\cC .
\]
Here $\langle f\rangle$ is $\operatorname{sVec}$ with its odd
line of dimension $-1$. The twist of $\cC$ has odd order.
\end{corollary}

\begin{proof}
Work in $\mathcal B=Z(\cC)$ with normalized modular matrix
$s=S/(2h)$. Write $\eps_X$ for the monodromy sign with $f$.
Since $d_f=-1$, we have $\theta_f=1$ and
\[
 S_{Y,fX}=-\eps_Y S_{YX},\qquad
 \theta_{fX}=\eps_X\theta_X.
\]
All $f$-orbits have size two, since $d_{fX}=-d_X\ne0$.
Choose one representative per orbit, including $\one$.
Write $E$ and $J$ for the representatives of monodromy $+1$
and $-1$ respectively. Let $E^\pm,J^\pm$ be the coordinate
spaces spanned by the corresponding vectors
\[
 p_X^\pm=(e_X\pm e_{fX})/\sqrt2 .
\]
The two identities for $S$ obtained by symmetry show that $s$
preserves $E^-$ and $J^+$ and interchanges $E^+$ with $J^-$.
Its nonzero entries in these bases are $S_{YX}/h$, integral at
every prime over two. The same holds for its inverse by unitarity.

Let $r$ be the diagonal matrix of dyadic parts of twists. It
interchanges $J^+$ and $J^-$ and preserves both spaces over $E$.
Thus $Q=s^{-1}rs$ interchanges $E^+$ and $J^+$. It is integral
in the paired bases over two. It is also integral at every odd
prime by \cite[Theorem~2.1]{Palcoux8}, since the change of basis
is integral there with integral inverse. As in the proof of
Lemma~\ref{lem:fermion-parity}, all conjugates are unitary, so
the restriction of $Q$ to $E^+\oplus J^+$ is monomial.

By Verlinde diagonalization $Q$ is a multiplication operator.
On $E^+\oplus J^+$ the fusion action is the regular action on
$K_0(\mathcal B)/(f-\one)$, identifying the class of $X$ with
$p_X^+$. In this quotient $Q$ sends the unit to $\xi Y$ for a
root of unity $\xi$ and some $Y\in J$. Hence multiplication by
$Y$ is a unitary monomial matrix. All the quotient structure
constants are nonnegative integers. Therefore $YY^*$, whose
ordinary decomposition contains $\one$, can have no other
summand even before passing to the quotient. Thus $Y$ is invertible.

The monodromy with $Y$ on simples of $\cC$ now gives a tensor
grading by a finite cyclic group of scalars $G$, taking $f$ to
$-1$. Indeed the hexagon gives multiplicativity on each constituent,
and we take $G$ to be the image. Write
$D_g=\sum_{X\in g}d_X^2$. For $X$ of degree $a$, reciprocity gives
\[
 d_X D_g
 =\sum_{Z\in ag} d_Z\sum_{W\in g}N_{XW}^Z d_W
 =\sum_{Z\in ag}d_Z\,d_{X^*}d_Z=d_XD_{ag}.
\]
Thus $2h=|G|D_1$. Since $h$ is a unit over two, $|G|/2$ is odd.
Raising the grading scalars to this power gives a tensor sign
$\pi$ with $\pi_f=-1$.

Replace the twist by $\pi\theta$. This is again a ribbon twist,
with dimensions $\pi_Xd_X$ and unchanged global dimension. The
fermion now has dimension one, so Theorem~\ref{thm:super-split}
gives a unique complementary fusion subcategory $\mathcal D$.
The same multiplication equivalence preserves the original twist
when each factor is given its original ribbon structure. Finally
$\pi$ is trivial on $\mathcal D$, since a nontrivial sign grading
would make $h$ divisible by two by the preceding dimension argument.
Hence the original twists on $\mathcal D$ have odd order, and
$\theta_f=1$ proves the last assertion.
\end{proof}

\subsection{A semion factor in dimension twice an integer of odd norm}

\begin{theorem}\label{thm:semion-half-odd}
Let $\cM$ be a modular category with
$D=\dim(\cM)=2h$, where $h$ is an algebraic integer of odd norm.
Then $\cM$ splits as the Deligne product of a nondegenerate
pointed category of rank two with twists $1,\pm i$ and a modular
category of dimension $h$. If its spherical dimensions are positive,
$\cM$ is unitarizable.
\end{theorem}
\begin{proof}
Let $s=S/\sqrt D$ be the normalized modular matrix. Use a linear
congruence lift with generators $s,t$, the latter a scalar root of
unity times the twist matrix \cite[Theorem~II]{DLN}. In the Chinese remainder decomposition
of the level write
\[
 s=s_2s_{2'},\qquad t=t_2t_{2'},
\]
where the subscripts indicate the $2$-primary factor and its
complement. We use the local integrality theorem
\cite[\S2.1 and Theorem~2.3]{LocalBrauer}. The two factors commute
with one another, $s_2$ is symmetric, and each conjugate of $s_2$
is unitary. The matrix $t_2$ is diagonal, being a power of $t$.

At every place above two the inverse of $s_{2'}$ is integral.
All entries of the unnormalized $S$ are algebraic integers, since
each is a simple dimension times a fusion character value. Thus
$\sqrt 2\,s_2=\sqrt 2\,s\,s_{2'}^{-1}$ is integral at two.
At each odd prime the matrix $s_2$ is already integral by the
same theorem. Hence $\sqrt 2\,s_2$ has algebraic integer entries.
Each row has squared norm two in every embedding. A nonzero
algebraic integer has mean squared modulus at least one over the
embeddings, by the norm inequality. There are at most two nonzero
entries in any row, and when there are two both have modulus one
in $\sqrt 2\,s_2$.

Two rows with intersecting support have identical two-element
supports, by orthogonality. Partition the row indices into classes
by their supports. For a class $K$ with support $J$, unitarity
gives $s_2\C^J=\C^K$, where the superscripts indicate coordinate
subspaces. As $t_2$ is diagonal, $s_2t_2s_2^{-1}$ preserves
$\C^K$. The elementary identity in the local modular group
\[
 s_2^{-1}=t_2(s_2t_2s_2^{-1})t_2
\]
shows that $s_2^{-1}$ also preserves $\C^K$. Thus $K=J$, so the
blocks have size one or two in the original labeling.

If the vacuum block were a singleton, its entry in $s_2$ would
be a root of unity by finite order. Then $s=s_2s_{2'}$ would make
$s_{\one,\one}=1/\sqrt D$ integral at two, a contradiction.
Write $J=\{\one,y\}$ for the vacuum block.
On this block $t_2$ has distinct diagonal entries, since otherwise
the same relation would make $s_2$ scalar there.

The matrix $s_{2'}$ commutes with $t_2$. In any column $j$ of
$s_{2'}$ at most one of the two entries in rows $\one,y$ can be
nonzero. At least one is nonzero since $s_{\one j}\ne0$. Both
columns of the local block have entries of equal modulus, hence
\[
 \left|\frac{s_{yj}}{s_{\one j}}\right|=1\qquad\text{for every }j.
\]
The regular fusion matrix of $y$ is normal and all its eigenvalues
have modulus one. It is thus unitary, so multiplication by $yy^*$
is the identity and $y$ is invertible.
Charge conjugation $s^2$ commutes with $s_2$ and fixes the unit,
so it fixes $y$ as well. Finally $s_{2'}$ is diagonal when
restricted to the two rows and columns in $J$. The two columns
of the resulting submatrix $s_{J,J}$ are orthogonal. Symmetry
and $d_y=\pm1$ therefore give $s_{y,y}=-s_{\one,\one}$.
Balancing for $y^2=\one$ gives $\theta_y^2=-1$.
The pointed subcategory generated by $y$ is nondegenerate of
dimension two. The modular decomposition theorem
\cite[Theorem~4.2]{Mug} splits off this pointed category.
Its centralizer has dimension $h$. Under the positivity hypothesis
the centralizer is unitarizable by
Theorem~\ref{thm:odd-norm}. The pointed factor is unitarizable
by choosing a unitary representative of its associator.
\end{proof}

\subsection{The support of the local modular matrix}

\begin{lemma}\label{lem:local-s-block}
Let $s=s_2s_{2'}$ and $t=t_2t_{2'}$ be the local factors of a
linear congruence representation of a modular category, in the
simple basis. Fix a place over two. If $(s_2)_{ij}\ne0$, then the
fusion characters $\chi_i,\chi_j$ have the same reduction at this
place.
\end{lemma}

\begin{proof}
This implication is part of \cite[Corollary~2.2]{Palcoux8}. We give
a proof using the local integrality theorem. Let $P$ be the
coordinate projector onto one class of characters with common
reduction. Then $s P s^{-1}$ is integral at the chosen place.
Indeed over the completed splitting valuation ring the reduced
fusion algebra is Artinian. Its primitive idempotents correspond to
its residue characters and lift to idempotents in the complete
order. Evaluating the lift at each ordinary character gives zero or
one according to its residue character. The regular action of the
lift gives the indicated projector by Verlinde diagonalization.

The same argument is needed simultaneously at every place over two.
For the chosen class put
\[
  Q=s_2 P s_2^{-1}=s_{2'}^{-1}(s P s^{-1})s_{2'}.
\]
At the chosen place $Q$ is integral by the second expression, and
at every odd place it is integral by the first. Its entries belong
to a cyclotomic field of $2$-power conductor, in which the prime
two is totally ramified. Thus integrality at the chosen place gives
integrality at all dyadic places. Every conjugate of $Q$ is an
orthogonal projection. Its diagonal entries are algebraic integers
all of whose conjugates lie in $[0,1]$. By the norm these entries
are zero or one, so $Q$ is diagonal. It commutes with both $t_2$
and $s_2t_2s_2^{-1}$, hence with
$s_2^{-1}=t_2(s_2t_2s_2^{-1})t_2$. This gives $P=Q$ and the claim.
\end{proof}

\begin{corollary}\label{cor:local-vacuum}
Suppose $\dim(\mathcal B)=4H$ with $H$ an algebraic integer of
odd norm, and choose the normalization $2s=S/\sqrt H$ with $S$
unnormalized. Put $x_i=2(s_2)_{i\one}$. Every $x_i$ is integral,
$x_{\one}$ is a unit over two, and for every $i$ in the support
of $x$ one has
\[
    (2s_2)_{i,*}\equiv d_i(2s_2)_{\one,*}\pmod{\mathfrak p}
\]
at every place $\mathfrak p$ over two.
\end{corollary}
\begin{proof}
The matrix $2s_2=2s\,s_{2'}^{-1}$ is integral at two, and it is
integral at odd places by local integrality. Since
$2s_{\one,\one}=1/\sqrt H$ is a unit at each dyadic place and
$s_{2'}$ is integral there, the vacuum row of $2s_2$ contains a
unit. By symmetry the same holds for $x$. For any $i$ in its
support the preceding lemma gives
$S_{i,*}\equiv d_i S_{\one,*}$ by reducing the character values.
Dividing by $\sqrt H$ and multiplying on the right by
$s_{2'}^{-1}$ gives the displayed congruence. In the vacuum
column it gives $x_i\equiv d_i x_{\one}$, proving the unit claim.
\end{proof}

\subsection{An involution from the primary part of the twist}

For a center, the presence of a fourth root in the twist group
forces an invertible object of order two at the next possible
valuation. We use the regular representation of the fusion algebra.
The key point is that its unit column splits into very few integral
vectors when expanded in a basis of the local cyclotomic field.

\begin{theorem}\label{thm:four-involution}
Let $\mathcal B$ be a positive spherical modular category with
both Gauss sums equal to $\sqrt{\dim\mathcal B}$. Suppose that
$\dim\mathcal B=4H$ with $H$ an algebraic integer of odd norm.
If the order of the twist matrix is divisible by four, then
$\mathcal B$ has an invertible object of order two.
\end{theorem}

\begin{proof}
Write $s$ for the normalized modular matrix, $t$ for the twist
matrix and $r=t_2$ for the primary factor at two. With the chosen
normalization the congruence representation is linear with level
the order of $t$ \cite[Theorem~II]{DLN}. Write $2^k$ for the order of $r$,
$\zeta=\exp(2\pi i/2^k)$ and $Q=srs^{-1}$. It is the regular
multiplication operator with eigenvalue $r_j$ on the character
$\chi_j$, by the Verlinde formula. The two dual conventions for the character
labels agree here because $r_{j^*}=r_j$. In particular $2Q$ is multiplication
by the vector $y=2Q\one$, with $\one$ viewed as the unit basis vector.

For each cyclotomic automorphism $\sigma_l$ raising roots to the
$l$th power, Galois symmetry gives
\begin{equation}\label{eq:local-power}
 \sigma_l(Q)=Q^{l^{-1}} .
\end{equation}
Indeed $\sigma_l(s)$ permutes the columns of $s$ with signs, and
$r_{\widehat\sigma_l j}=r_j^{l^2}$. Conjugating $r^l$ by that signed
permutation gives $r^{l^{-1}}$. Here we use the linear modular
representation, so the vacuum entry of $t$ is one and there is no
common twist factor. Thus the entries of $Q$ belong to $\Q(\zeta)$.
The local relation $s_2^{-1}=r Q r$ and
Corollary~\ref{cor:local-vacuum} show that $2Q$ is integral, and
in particular $y_{\one}\ne0$.

Use the integral basis of the dyadic cyclotomic ring to write
\[
 y=\sum_{j=0}^{2^{k-1}-1}\zeta^j y_j,\qquad y_j\in K_0(\mathcal B).
\]
Here subscripts on the vectors $y_j$ denote coefficients in the
cyclotomic expansion, as distinguished from a simple coordinate
such as $y_{\one}$. All $y_j$ are fixed by label duality, since
charge conjugation commutes with $Q$. Averaging squared norms over
the embeddings and using orthogonality of the displayed powers gives
\begin{equation}\label{eq:four-budget}
 \sum_j\|y_j\|^2=4.
\end{equation}
Since $r_{\one}=1$, the dimension character takes the value two
on every $\sigma_l(y)$ by \eqref{eq:local-power}. Hence
$d(y_0)=2$ and $d(y_j)=0$ for $j>0$. Moreover the spectrum of
multiplication by $y_0$ lies in $\{0,2,-2\}$. Indeed the average
of the values $2r_i^{l^{-1}}$ is $2r_i$ for $r_i=\pm1$ and zero
otherwise.

At least one $y_j$ with $j>0$ is nonzero. Otherwise $Q$ would be
real symmetric, which is impossible since $r$ has a nonreal entry.
Any such vector has squared norm at least two because its dimension
vanishes. Thus the squared norm of $y_0$ is one or two.

If it is one, $y_0$ is a self-dual simple $a$ of dimension two.
The spectral constraint gives $a^3=4a$, so $\|a^2\|^2=4$.
Removing the unit from $a^2$ leaves three distinct simples, each of
multiplicity one. Their dimensions sum to three, so all three are
invertible. Together with the unit they form the stabilizer of $a$
under left multiplication, of order four.

If $\|y_0\|^2=2$, then there is just one more vector, also of
squared norm two. Since $y_{\one}\ne0$, one of the two contains
the unit with coefficient $1$ or $-1$. If that vector has dimension
zero it is, up to sign, $\one-b$ for a simple of dimension one.
If it is $y_0$, the possibility $y_0=b-\one$ is excluded as follows.
The operator $L_{y_0}^2+2L_{y_0}$ is positive semidefinite and
nonzero, since its dimension eigenvalue is eight. Its vacuum
coefficient would be $2-2=0$, which would make the operator annihilate
the unit. A multiplication operator annihilating the unit is zero. Hence $y_0=\one+b$ with $d_b=1$. In both cases
$b$ is self-dual by the duality invariance of the vector and has
order two.
\end{proof}

\begin{corollary}\label{cor:twice-odd-fusion}
Let $\cC$ be a pseudo-unitary fusion category of Frobenius--Perron
dimension $2h$, where $h$ is an algebraic integer of odd norm.
If its Frobenius--Schur exponent is divisible by four, then $\cC$
is unitarizable.
\end{corollary}
\begin{proof}
The twist of $\mathcal B=Z(\cC)$ has order the Frobenius--Schur
exponent of $\cC$ \cite[Theorem~5.5]{NS}. Apply
Theorem~\ref{thm:four-involution} with $H=h^2$.
Let $a$ be the resulting invertible object. If $\theta_a=1$,
the generated subcategory is Tannakian of dimension two, and
Corollary~\ref{cor:tannakian-descent} applies. If $\theta_a=-1$,
Corollary~\ref{cor:four-fermion} applies to $\mathcal B$. Otherwise
$\theta_a=\pm i$ by balancing. Split off the nondegenerate semion
subcategory generated by $a$ and apply
Theorem~\ref{thm:semion-half-odd} to its centralizer, which has
dimension $2h^2$. In the latter two cases unitarizability descends
from $\mathcal B$ along the dominant forgetful functor.
\end{proof}

\subsection{The vacuum block for exponent twice an odd number}

\begin{proposition}\label{prop:real-primary}
Let $\cC$ be pseudo-unitary of Frobenius--Perron dimension $2h$
with $h$ an algebraic integer of odd norm. Assume the
Frobenius--Schur exponent is twice an odd integer. Put
$\mathcal B=Z(\cC)$, and let $d_X$ be its positive simple dimensions.
The vacuum block of $s_2$ has four labels $\one,u,v,w$, of twists
$1,1,1,-1$ respectively. For signs $a,b,c$ with at least one of
$a,b$ positive,
\[
 c d_w=a d_u+b d_v-1,\qquad
 \frac{d_w}{d_ud_v}\ \text{is an algebraic integer}.
\]
In fact $d_ud_v$ divides $d_j$ in the ring of algebraic integers
for every label $j$ whose twist has even order.

If $d_w/(d_ud_v)$ is rational, then $\mathcal B$ contains a
Tannakian subcategory of dimension two and $\cC$ is unitarizable.
In particular this holds when $\cC$ is weakly integral.
\end{proposition}
\begin{proof}
Use the canonical linear representation with $s$ normalized and
$t$ the twist. Put $r=t_2$. The level at two is two, so the local
matrix $s_2$ has order dividing two. It is symmetric and rational
by local Galois symmetry. By Corollary~\ref{cor:local-vacuum}
the matrix $L=2s_2$ is integral and $L_{\one,\one}$ is odd.
Since each row has squared norm four, the vacuum row has four
nonzero entries, each a sign. Every row indexed by its support
contains a sign in the vacuum column, and is proportional to the
vacuum row after reduction at two. The proportionality scalar is
one since both entries in the vacuum column are signs. Thus the
four rows have identical support and form a block of $L$.

Write $e_X$ for a simple basis vector and $F$ for forgetting the
half-braiding. The local relation gives
\[
 K=2srs^{-1}=r L r .
\]
The operator $K$ is multiplication by $K e_{\one}$. For each
irreducible representation $E$ of $K_0(\cC)$ the action of the
center through $F$ is the character of a twist-one induction
label $A_E$ by \cite[Theorem~2.13]{OstrikRank}. The eigenvalue
of $K$ there is two. Semisimplicity gives
$F(K e_{\one})=2\one$. Every simple occurring over the unit has
twist one. This also follows from the decomposition of the
induction of the unit into the $A_E$.

The local modular relation $s_2 r s_2=r s_2 r$ gives
$\sum_j r_j=2L_{\one,\one}$, where the sum runs over the four
labels in the block. If $L_{\one,\one}=-1$, only the vacuum has
$r_j=1$, so $F(K e_{\one})$ would have unit coefficient $-1$.
Hence $L_{\one,\one}=1$ and there is a unique label $w$ with
$r_w=-1$ in the block. The odd part $t_{2'}$ commutes with $s_2$,
so it is trivial on the block. Denote the remaining two labels
by $u,v$. Write the vacuum column of $L$ as $(1,a,b,c)^{\mathsf T}$.
Taking the unit coefficient of $F(K e_{\one})$ gives
\[
 a[F(u):\one]+b[F(v):\one]=1.
\]
At least one of $a,b$ is positive. Charge conjugation $s^2$
preserves the block since it commutes with $s_2$ and fixes
$\one$. It fixes the unique negative-twist label $w$. Interchanging
$u,v$ would make the last displayed sum even, since $F$ preserves
duality. Thus all four labels are self-dual.
Taking dimensions
gives $c d_w=a d_u+b d_v-1$.

The entries of the last column of $L$ on the first three rows
are $c,-ac,-bc$. Indeed the $(\one,u)$ and $(\one,v)$ entries
of $LrL=2rLr$ give the last two signs using $L^2=4I$.
Because $s_{2'}$ commutes with $r$, the product $s=s_2s_{2'}$
satisfies, whenever $r_j=-1$,
\[
 s_{uj}=-a s_{\one j},\qquad s_{vj}=-b s_{\one j}.
\]
By symmetry $-a d_j/d_u$ and $-b d_j/d_v$ are ordinary character
values and hence algebraic integers. Taking $j=w$ in these
divisibilities and using the dimension identity proves that
$d_u,d_v$ generate the unit ideal. Their product therefore divides
each such $d_j$.

If both $d_u,d_v>1$, then
\[
 0<d_w=|a d_u+b d_v-1|
       \leq d_u+d_v-1<d_ud_v .
\]
In that case $d_w/(d_ud_v)$ is irrational. Thus rationality
forces one of $u,v$ to be invertible. Its self-duality and
twist one give a Tannakian subcategory of dimension two, so
Corollary~\ref{cor:tannakian-descent} applies.

For integral $\cC$, all dimensions in $\mathcal B$ are integral
by the forgetful functor. A strictly weakly integral $\cC$ has
a nontrivial faithful elementary abelian two-group grading
\cite[Proposition~3.5.7]{EGNO}. A nontrivial sign character of
this grading equips the unit with a half-braiding of order two
and twist one. This again gives the required Tannakian subcategory.
\end{proof}

\begin{corollary}\label{cor:single-negative}
In the setting of Proposition~\ref{prop:real-primary}, suppose that
$w$ is the only simple whose twist has even order. Equivalently,
suppose $d_w=h$. Then $\mathcal B$ contains a Tannakian subcategory
of dimension two and $\cC$ is unitarizable.

The same conclusion holds if the Galois permutations fix $w$,
$h/d_w$ is rational, and either $c=1$ or $K_0(\cC)$ is commutative.
\end{corollary}
\begin{proof}
The vacuum diagonal entry of $srs^{-1}$ is $1/2$, so
\[
 \sum_{j:r_j=-1}d_j^2=h^2 .
\]
This gives the equivalence in the first assertion. If $w$ is the only
such simple, the local factor $s_{2'}$ preserves its line because
it commutes with $r$. Since $t_{2'}$ acts trivially there, the
modular relation forces $s_{2'}e_w=e_w$. Comparing the vacuum
coordinates of $s e_w$ and $s_2e_w$ gives $c=1$. The Galois
permutations preserve $r$, so they fix $w$. Thus the hypotheses of
the second assertion hold.

Now assume those hypotheses. Write
$\sigma(s_{ij})=\epsilon_\sigma(i)s_{\widehat\sigma i,j}
=\epsilon_\sigma(j)s_{i,\widehat\sigma j}$. The signed permutation
matrix commutes with $s_2$, since the diagonal group element
attached to $\sigma$ is trivial modulo two
\cite[Theorem~II(iii),(iv)]{DLN}. It preserves the block
of $w$ and permutes $\one,u,v$. Since $s_{\one w}=d_w/(2h)$ is
rational and nonzero, $\epsilon_\sigma(w)=1$.

Let $m_i=[F(i):\one]$. The vector $m$ consists of rational integers
and satisfies $s m=m$ by \cite[(2.3)]{Palcoux7} applied to the unit. Hence
$\sigma(s)m=m$ as well, giving
$m_i=\epsilon_\sigma(i)m_{\widehat\sigma i}$. Every label in the
orbit of $\one$ therefore has multiplicity one, with positive
permutation sign at the vacuum. An orbit of size three would give
$a+b=1$, which is impossible for signs.

If the orbit has size two, say $\{\one,u\}$, choose $\sigma$
sending $\one$ to $u$. We get
\[
 s_{\one w}=\sigma(s_{\one w})=s_{uw}=-a s_{\one w}.
\]
Thus $a=-1$, $b=1$ and $m_v=2$. The last equality already rules
out the commutative case since the induction multiplicities are the
degrees of the irreducible representations of $K_0(\cC)$
\cite[Theorem~2.13]{OstrikRank}. We may therefore assume $c=1$.
The remaining label $v$ is fixed by every
Galois permutation, so the character value
$\chi_v(w)=-d_w/d_v$ is rational. It is an algebraic integer,
whereas $d_w=d_v-d_u-1$ gives $0<d_w/d_v<1$, a contradiction.

The orbit is therefore a singleton. The dimension character is
fixed, so all simple dimensions of $\mathcal B$ are integers.
Proposition~\ref{prop:real-primary} finishes the proof.
\end{proof}

\begin{corollary}\label{cor:real-obstructions}
Keep the assumptions of Proposition~\ref{prop:real-primary}, and
suppose $\mathcal B$ has no Tannakian subcategory of dimension two.
Put $d=[\Q(h):\Q]$. The number of simples of twist $-1$ is at least
$d/\gcd(2,d)$. Moreover the algebraic integer
\[
 k=\frac{c d_w}{ab d_ud_v}
\]
satisfies $0<|k|<1$, $k\equiv1\pmod4$, and has a conjugate of
absolute value greater than three.
\end{corollary}

\begin{proof}
The vacuum orbit has size $d$. Indeed, $\sigma(s_{\one,\one})$
is positive because $2h$ is a sum of squares of totally real
numbers, including one. Hence $\epsilon_\sigma(\one)=1$ and
$d_{\widehat\sigma\one}=h/\sigma(h)$. If $\sigma(h)=h$ this
is a self-dual invertible simple of twist one. Self-duality follows
since the Galois permutation commutes with charge conjugation.
The assumption forces $\widehat\sigma\one=\one$, and the converse
is immediate.

The stabilizer of the vacuum block is exactly the stabilizer of
$w$, since the block contains only one label of twist $-1$.
Its orbit on the vacuum has size at most two by the multiplicity
argument in Corollary~\ref{cor:single-negative}. Here the signed
permutation preserves the block, and that multiplicity argument
uses only $m_i=\epsilon_\sigma(i)m_{\widehat\sigma i}$.
Orbit--stabilizer shows that the orbit of $w$ has size $d$ or
$d/2$. All its twists are $-1$.

Write $A=a d_u$, $B=b d_v$ and $W=c d_w=A+B-1$. The absence of
an involution of twist one implies $d_u,d_v>1$, so $0<|k|<1$ as
in Proposition~\ref{prop:real-primary}. At any place over two,
$d_w$ is a unit by Corollary~\ref{cor:local-vacuum}. The residue
character identity $\chi_u(w)\equiv d_w$ and the exact formula
$\chi_u(w)=-d_w/A$ give $A\equiv1$ in the residue field.
The same holds for $B$. The cyclotomic field of conductor twice an
odd number is unramified at two, so $2$ divides both $A-1$ and
$B-1$. Also $B\mid A-1$ and $A\mid B-1$ by the divisibilities
of Proposition~\ref{prop:real-primary}. Consequently
\[
 \frac{1-k}{4}
   =\frac{A-1}{2B}\frac{B-1}{2A}
\]
is a nonzero algebraic integer of absolute value less than one half.
Its norm forces a conjugate of absolute value greater than one,
which gives the last assertion.
\end{proof}

\subsection{Reduction to simple and slightly degenerate categories}
\label{sec:minimal-unitarity}

For property F in weakly integral braided categories,
\cite[\S\S4--5]{PC90458} gives centralizer and gauging reductions
and the same two alternatives for minimal failures. We use
unitarizability under finite group extensions to obtain the reduction
at a single complex embedding, allowing irrational dimensions.

\begin{proposition}\label{prop:minimal-unitarity}
If some pseudo-unitary complex fusion category fails to be
unitarizable, there is a braided example $\mathcal B$ of even norm
with $\mathcal B_{\rm ad}=\mathcal B$ and one of the following
properties.
\begin{enumerate}
\item $\mathcal B$ is nondegenerate, its only invertible simple is
the unit, and it has no proper nontrivial fusion subcategory.
\item The M\"uger center of $\mathcal B$ is $\operatorname{sVec}$
and is its only proper nontrivial fusion subcategory. The two
transparent simples are all the invertible simples.
\end{enumerate}
If the initial example is weakly integral, $\mathcal B$ may be taken
integral with a simple object of even dimension. In that case its
dimension is divisible by four in the first case and by eight in
the second.
\end{proposition}
\begin{proof}
Passing to the Drinfeld center gives a braided example, by the
dominant forgetful functor and \cite[Lemma~3.6]{Chen}.
This preserves pseudo-unitarity and weak integrality whenever
present. Choose a braided example $\mathcal B$ of least
Frobenius--Perron dimension, restricting to the weakly integral
class if required. Such a minimum exists. A bound on the dimension
bounds the rank and each fusion coefficient, since
$N_{XY}^Z d_Z\leq d_Xd_Y$ for simple objects of positive dimensions
$d_X,d_Y,d_Z\geq1$. Hence only finitely many dimension values occur
below any fixed bound.

The norm is even by Theorem~\ref{thm:odd-norm}. Every proper fusion
subcategory is unitarizable by minimality. Indeed, the positive
spherical structure restricts, and in the weakly integral case each
$d_X^2$ is integral by \cite[Proposition~3.5.7]{EGNO}. The universal
grading has neutral component $\mathcal B_{\rm ad}$
\cite[Corollary~3.6.6 and \S4.14]{EGNO}. Thus
Corollary~\ref{cor:unitary-extensions} gives
$\mathcal B_{\rm ad}=\mathcal B$.

Suppose $\mathcal B$ has a nontrivial Tannakian subcategory
$\mathcal E=\operatorname{Rep}(G)$. Its de-equivariantization
$\mathcal B_G$ is braided $G$-crossed with neutral component
$\mathcal H=(\mathcal E')_G$, where centralizers are taken in
$\mathcal B$ \cite[Theorem~4.44 and Proposition~4.56(i)]{DGNO}.
The braided fusion category $\mathcal H$ is pseudo-unitary since
de-equivariantization divides both dimensions of $\mathcal E'$ by
$|G|$. It also preserves weak integrality
\cite[Proposition~4.26 and Corollary~4.27]{DGNO}.
As $\FPdim(\mathcal H)<\FPdim(\mathcal B)$, minimality applies.
Restricting the grading to its support makes $\mathcal B_G$ a
faithful extension of $\mathcal H$. Equivariantization recovers
$\mathcal B$, contradicting Corollary~\ref{cor:unitary-extensions}.

Consequently every symmetric fusion subcategory is equivalent
to $\operatorname{Vec}$ or $\operatorname{sVec}$ by Deligne's
theorem \cite[Theorem~2.1]{ENOext}. In particular this applies
to $\mathcal B'$. Since $\mathcal B_{\rm ad}=\mathcal B$,
\cite[Corollary~3.27 and Proposition~3.29]{DGNO} give
$\mathcal B_{\rm pt}=\mathcal B'$. The center of any fusion
subcategory $\mathcal D$ is symmetric and therefore pointed.
Hence $\mathcal D\cap\mathcal D'=\mathcal D\cap\mathcal B'$.

If $\mathcal D$ is proper and not contained in $\mathcal B'$,
its centralizer $\mathcal D'$ is also proper. The dimension
formulas \cite[Theorem~8.21.5 and Lemma~8.21.6]{EGNO} give
\[
 \FPdim(\mathcal D\vee\mathcal D')
 =\frac{\FPdim(\mathcal B)\,\FPdim(\mathcal D\cap\mathcal B')}
        {\FPdim(\mathcal D\cap\mathcal D')}
 =\FPdim(\mathcal B).
\]
Thus the tensor product functor
$\mathcal D\boxtimes\mathcal D'\to\mathcal B$ is dominant.
Both factors are unitarizable by minimality, a contradiction.
This proves the two alternatives.

In the weakly integral case the dimension grading is trivial
because the adjoint subcategory is the whole category. Thus all
simple dimensions are integral \cite[Proposition~3.5.7]{EGNO}.
Property F would imply unitarizability by
\cite[Corollary~8.8]{GRR}. Sun's Theorems~1.1 and~7.4 and
Corollary~7.3 \cite{Sun} now give the claimed divisibility and
the existence of an even simple dimension.
\end{proof}

\section{Odd generalized near-group fusion rules}\label{sec:odd-indicator}

Let $\cC$ be a complex fusion category whose invertible objects form a
group $G$ of odd order $n$ and act transitively by left multiplication
on the nonempty set of noninvertible simples. A stabilizer $H$ is
normal, and the noninvertible simples are indexed by $K=G/H$
\cite[Proposition~3.3]{DongSun}. Write $a=|H|$, $t=|K|$.
As $t$ is odd there is a self-dual noninvertible simple $\rho$.
Write $X_x=g\rho$ for $x=\bar g\in K$. The right action is transitive
by duality and has the same stabilizer at $\rho$. Hence
$\rho g=X_{\tau(\bar g)}$ for an automorphism $\tau$ of $K$.
Duality gives $X_x^*=X_{\tau(x)^{-1}}$, so $\tau^2=1$.
Put
\[
 \rho^2=\sum_{h\in H}h+\sum_{x\in K} k_x X_x,\qquad
 k=\sum_{x\in K}k_x,\qquad
 S_0=\{x\in K:\tau(x)=x^{-1}\}.
\]
We assume that $k$ is odd. Izumi's theorem for a free orbit and
constant odd multiplicity forces inversion on the group
\cite[Theorem~2.2]{Izumi3}. The following argument allows a stabilizer
and determines the support even when the multiplicities vary.
For an ordinary near-group, the odd-multiplicity conclusion was
obtained by Blasco \cite[Theorem~6.7]{Blasco} and by Schopieray,
Wang and Yu \cite[Corollary~3.10(4)]{SWY}.

\begin{lemma}\label{lem:positive-model}
Under the preceding hypotheses some Galois conjugate of $\cC$ is
pseudo-unitary.
\end{lemma}
\begin{proof}
This is a case of Thornton's theorem
\cite[Theorem~IV.3.6]{Thornton}. We give a short norm argument to
keep track of the signs of the spherical lifts. Write
$d=\FPdim(\rho)$, so $d^2=a+kd$. In the sphericalization take the
positive lift of every simple
\cite[Remark~3.1 and Proposition~5.14]{ENO}. The positive lifts
of invertibles have dimension one and act transitively on those
of noninvertibles. Write $x$ for the common dimension of the latter.
The positive lift of $\rho$ is self-dual, and an invertible lift fixes
it precisely when it is positive and lies above $H$. Thus
\[
 x^2=a+rx,\qquad |r|\le k,\qquad r\equiv k\pmod 2 ,
\]
where $r$ is the difference of the two total multiplicities of the
noninvertible lifts in the square. By \cite[Proposition~8.22]{ENO},
$\alpha=(a+x^2)/(a+d^2)$ is an algebraic integer. Indeed the two
dimensions of the sphericalization are $2t(a+x^2)$ and $2t(a+d^2)$.

Both $r^2+4a$ and $k^2+4a$ are $5$ modulo $8$. There is a common
automorphism $\sigma$ reversing the signs of the two square roots,
whether their quadratic fields coincide or are distinct. Hence
\[
 0<\alpha\sigma(\alpha)=\frac{r^2+4a}{k^2+4a}\le1 .
\]
This rational algebraic integer equals one. Thus $r=\pm k$ and the
global dimension $t(a+x^2)$ of $\cC$ is $\FPdim(\cC)$ or its
quadratic conjugate. Applying the corresponding automorphism to the
structure constants gives the claim.
\end{proof}

\begin{proposition}\label{prop:odd-support-pattern}
The noninvertible multiplicities satisfy
\[
 k_x=\begin{cases}a&x\in S_0,\\0&x\notin S_0.\end{cases}
\]
In particular, if every noninvertible simple occurs in $\rho^2$,
then every such simple is self-dual, $K$ is abelian, $\tau$ is inversion
and all the multiplicities equal $a$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:positive-model}, after Galois
conjugation we may work with a pseudo-unitary realization. For
$d=\dim(\rho)$ we have $d^2=a+kd$ and $D_0=t(a+d^2)$. The
discriminant $k^2+4a$ is $5$ modulo $8$, so $d$ is irrational.
Its conjugate is $-a/d$, and the field norm of $D_0$ equals
$t^2a(k^2+4a)$, an odd integer. Hence the exponent is odd by the
Cauchy theorem \cite[Theorem~3.9]{BNRW}.

By Proposition~\ref{prop:odd-indicator}, $T=F(B)$ is
$\one+\sum_{s\in S_0}X_s$, of dimension $1+|S_0|d>1$.
Consequently $\delta$ exchanges the two roots of $z^2-kz-a$, and
\[
 1+|S_0|d=\frac{D_0}{\delta(D_0)}
 =\frac{a+d^2}{a+a^2/d^2}
 =\frac{d^2}{a}=1+\frac{k}{a}d.
\]
Thus $k=a|S_0|$.

Let $P=\{g\in G:[T\rho:g]=1\}$. The invertible part of
$X_s\rho$ consists of the elements above $s$, each once, so
$|P|=a|S_0|=k$. For $g,h\in G$, $[Tg:h]=[g=h]$.
Test positivity of multiplication by $T$ on
$v=\rho-\sum_{g\in P}g$. Reciprocity gives
\[
 0<\langle Tv,v\rangle
  =[T\rho:\rho]-|P|
  =1+\sum_{s\in S_0} k_{s^{-1}}-k.
\]
As $S_0$ is closed under inversion and the $k_x$ are nonnegative
integers, all the multiplicity is supported on $S_0$.
Finally, $\rho^2$ commutes with every $g\in G$, so its noninvertible
multiplicities are constant on each orbit under
$x\mapsto u x\tau(u)^{-1}$, $u\in K$.
The orbit of the identity is precisely $S_0$. Indeed, an element
$s\in S_0$ has a square root $u$ in the odd-order cyclic group it
generates, and $u\tau(u)^{-1}=u^2=s$.
Hence each nonzero multiplicity is $k/|S_0|=a$.
For full support $\tau$ is inversion, which is an automorphism only
for abelian $K$.
\end{proof}

\subsection{The support is a subgroup}\label{subsec:support}
There is a group-theoretic obstacle to using
Proposition~\ref{prop:odd-support-pattern} on its own.  For an
involution of an odd group the elements inverted by it need not be
closed under products. For example, on the group of upper unitriangular
three-by-three matrices over $\mathbb F_3$, conjugation by
$\operatorname{diag}(1,-1,1)$ inverts the two simple root groups and
fixes their nontrivial commutator. We show that this phenomenon is
incompatible with the field of dimensions.

\begin{lemma}\label{lem:odd-witness}
Let $P$ be a nonabelian finite group of odd order generated by the
set $S$ of elements inverted by an automorphism $\tau$ with
$\tau^2=1$. Write $r=|S|$. There is an irreducible complex
representation $\pi$ of $P$ of degree $e>1$, with $e\mid r$ and
$e^2\leq r$, and an operator $U$ satisfying
\[
 U^2=1,\qquad U\pi(x)U^{-1}=\pi(\tau x),\qquad
 \operatorname{Tr} U=1.
\]
\end{lemma}
\begin{proof}
For every $\tau$-equivariant quotient, its inverted set is the image
of $S$, with all fibres of the same size. Indeed this set is the orbit
of the identity for twisted conjugation, by the square-root argument
above. Thus we may inflate from a nonabelian $\tau$-equivariant
quotient $Q$ of smallest order. The group $Q$ is solvable by the
odd order theorem \cite{FT}. Hence $V=Q'$ is a minimal nontrivial
normal subgroup of $Q\rtimes\langle\tau\rangle$ contained in $Q$,
and is elementary abelian. On $A=Q/V$ the action of $\tau$ is
inversion.

First suppose $V$ is central. Commutators of the inverted generators
are fixed by $\tau$, so $\tau$ fixes $V$ pointwise. Fix a nontrivial
character of $V$. The sum of the squares of the degrees of irreducibles
over it is $|A|$, by decomposition of the induced character. Since the
sum is odd, at least one such irreducible $\pi$ is $\tau$-stable.
Its degree $e$ exceeds one. Scale an intertwiner $U$ to square to the
identity. Put $Z_\pi=\{x\in Q:\pi(x)\text{ is scalar}\}$. If
$x\notin Z_\pi$, conjugation by some $\pi(y)$ multiplies $\pi(x)$
by a nontrivial scalar, so $\operatorname{Tr}\pi(x)=0$. The
matrices $\pi(x)$, one per coset of $Z_\pi$, consequently form an
orthogonal basis of $\operatorname{End}(\pi)$, using a unitary
realization and irreducibility. Thus $e^2=[Q:Z_\pi]$ divides $|A|$,
which divides $r$. Conjugation by $U$ permutes these basis lines
by inversion on $Q/Z_\pi$. Only the identity line is fixed.
It follows that $(\operatorname{Tr}U)^2=1$, and we choose the sign
of $U$.

Now suppose $V$ is noncentral. Write $p$ for its characteristic.
Write $D$ for the nontrivial image of $A$ on $V$ and $e=|D|$.
For $1\ne x\in D$ the fixed space of $x$ is stable under both $A$
and $\tau$, since $\tau x\tau^{-1}=x^{-1}$. Thus $x$ has no nonzero
fixed vector. Consequently $x-x^{-1}$ is invertible and anticommutes
with $\tau$. The two eigenspaces of $\tau$ on $V$ have the same
dimension $m$, say. The $e$ transformations $x\tau$ for $x\in D$
are conjugate to $\tau$ by taking square roots in $D$. Their fixed
spaces have pairwise zero intersection, because a common fixed
vector is fixed by a quotient of the two elements of $D$. Hence
\[
 e(p^m-1)\leq p^{2m}-1,\qquad e\leq p^m
\]
by oddness of $e$.

Lift a nonidentity element of $D$ to an inverted element $u$ of
$Q$. The centralizer $L=C_Q(u)$ is a $\tau$-stable complement to
$V$. Indeed $1-u$ is invertible on $V$, so each coset of $V$ has
exactly one element commuting with $u$. In particular $L\simeq A$
and $\tau$ acts on $L$ by inversion. Choose a nontrivial $\tau$-fixed
character of $V$, possible since $m>0$. Its stabilizer in $L$ is the
kernel of the action on $V$, since every nonidentity element of $D$
acts without nonzero fixed vectors. Extend the character
trivially over this kernel and induce to $Q$. The induced
representation is irreducible, as its $e$ distinct weight lines are
permuted transitively by $L$. The action of $\tau$ by inversion of
the coset basis gives $U$ of trace one. The size of the inverted set
in $Q$ is $[Q:Q^\tau]=|A|p^m$, divisible by $e$ and at least $e^2$.
\end{proof}

\begin{proposition}\label{prop:inverted-subgroup}
With the hypotheses of Proposition~\ref{prop:odd-support-pattern},
$S_0$ is an abelian normal subgroup of $K$ and
$K=S_0\rtimes K^\tau$. The adjoint subcategory is generated by $\rho$.
Its invertible group is the preimage of $S_0$ in $G$ and all its
noninvertible simples are self-dual.
\end{proposition}
\begin{proof}
Put $P=\langle S_0\rangle$ and $r=|S_0|$. Its elements inverted by
$\tau$ are exactly $S_0$. Twisted conjugation
preserves $S_0$, so $P$ is normal, since
$uxu^{-1}=(ux\tau(u)^{-1})(u\tau(u)^{-1})^{-1}$ for $x\in S_0$.
The category generated by $\rho$ has invertibles precisely over
$P$ and noninvertibles $X_x$ for $x\in P$. Indeed, $\rho^2$
contains $\rho$, every $h\in H$, and every $X_s$ for $s\in S_0$.
The products $X_s\rho$ supply all lifts of the generators, and the
resulting set of simples is closed under products and duality.
The products $X_xX_x^*$ in the ambient category are conjugates of
$\rho^2$ by invertibles, and lie in this subcategory by normality.
This identifies it with the adjoint subcategory.

Work in a pseudo-unitary conjugate. If $P$ were nonabelian, take
$\pi,U,e$ from Lemma~\ref{lem:odd-witness} and put $c=r/e$.
Twisted conjugation and Schur's lemma give
\[
   \sum_{s\in S_0}\pi(s)U
   =\frac{r}{|P|}\sum_{u\in P}\pi(u)U\pi(u)^{-1}
   =c I .
\]
The representation $\pi$ extends from the invertibles, via the
quotient onto $P$, to the fusion ring of the adjoint subcategory by
$\rho\mapsto zU$ for either root of $z^2=a+ac z$. This follows
from the displayed average, the action relation and
Proposition~\ref{prop:odd-support-pattern}. It remains irreducible.
The element $\one+\sum_{s\in S_0}X_s$ acts on it by $1+cz$.

Every simple dimension of the adjoint subcategory, and hence of its
center by forgetting, lies in $\Q(d)$, where $d^2=a+ar d$.
The adjoint subcategory has odd exponent, either by restriction or by
the same norm computation with $|P|$ in place of $t$.
Proposition~\ref{prop:odd-indicator} shows that $1+cz$ lies in
$\Q(d)$, since every formal codegree is the global dimension divided
by a central simple dimension. Both $a^2c^2+4a$ and $a^2r^2+4a$
are $5$ modulo $8$. Their quadratic fields must coincide. It follows
that $(ac^2+4)(ar^2+4)$ is a square in $\Z$.

This contradicts a short gap between squares. For $L=acr+2e$,
\[
  (ac^2+4)(ar^2+4)-L^2=4(ac^2+4-e^2).
\]
Since $c\geq e\geq3$ and $a\geq1$, the right side is strictly
between $0$ and $4L+4$. The product is odd and $L$ is odd, so it
lies strictly between successive odd squares. Thus $P$ is abelian.
On its generators $\tau$ acts by inversion, whence $P=S_0$.
Finally, each $x\in K$ can be written $u y$ with $u\in S_0$ and
$y\in K^\tau$, by taking $u^2=x\tau(x)^{-1}$. The intersection
of the two subgroups is trivial since their orders are odd.
\end{proof}

\section{The least nonzero rank of the self-dual sum}\label{sec:minimal}

Let $\cM$ be modular and write $0$ for its tensor unit as a label.
Use the unnormalized matrix $S$ with $S_{0i}=c_i$, where $c_i$ denotes
spherical dimension. Our convention for the twists is
\[
  \theta_i\theta_j S_{ij}=\sum_k N_{ij}^k\,c_k\theta_k .
\]
Put $D=\sum_i c_i^2$, $\chi_j(i)=S_{ij}/c_j$ and
$f_j=D/c_j^2$. We count formal codegrees with their multiplicities.
Let $G$ be the group of invertibles, $g=|G|$, and let $N_i$ be the
matrix of multiplication by $i$ in the simple basis. Consider the
integer matrix
\begin{equation}\label{eq:selfdual-sum}
  L=\sum_{\substack{i=i^*\\ i\ne0}}N_i,\qquad
  R=\operatorname{rank}L .
\end{equation}
The rank of $L$ can be computed from the fusion rules alone. Its
smallest positive value will determine both the dimensions and the
shape of the modular data.

Throughout this section the order $N$ of the twist matrix is odd.
Equivalently the absolute norm of $D$ is odd, by
\cite[Theorems 7.5 and 7.7]{NS} and the Cauchy theorem
\cite[Theorem 3.9]{BNRW}. The $N$th indicator of $i$ is $c_i$
and is the trace of an operator of order dividing $N$. Thus all
$c_i$ lie in $\Q(\zeta_N)$. Balancing puts $S$ in this field as well. Let
$\delta$ be the automorphism inverse to $\zeta_N\mapsto\zeta_N^2$.
Write $\chi_{\widehat\sigma j}=\sigma\chi_j$ for the action of a
field automorphism on the characters.

\begin{lemma}\label{lem:odd-square}
For $B=\widehat\delta 0$ one has
\[
 B^2=\sum_{i=i^*} i,\qquad
 \chi_j(B)^2=\frac{f_j}{\delta(f_j)},\qquad
 \operatorname{rank}L=\#\{j:\delta(f_j)\ne f_j\}.
\]
\end{lemma}
\begin{proof}
The square identity appears in the conformal field theory setting
in \cite[Corollary 6 and the paragraph following it]{CG}.
Apply Proposition~\ref{prop:odd-indicator} to $\cC=\cM$.
Under the canonical equivalence
$\cM\boxtimes\cM^{\rm rev}\simeq Z(\cM)$
\cite[Proposition 8.20.12]{EGNO}, the Galois image of the unit
is $(B,B)$. Indeed the second factor has conjugate character
table and $\delta(c_i)$ is real. Here we use that the commuting
normal multiplication matrices satisfy $N_i^\dagger=N_{i^*}$,
so a real character has a self-dual label, and that cyclotomic
conjugation commutes with $\delta$. In particular $B=B^*$.
Forgetting $(B,B)$ gives $B^2$. The action formula of the same
proposition gives the second identity, and diagonalizing
$L=N_B^2-I$ gives the third.
\end{proof}

There is no invertible object $a$ of order two. Its monodromy
$\chi_i(a)/c_a$ with any simple $i$ would square to one and also
be an $N$th root of unity,
so the object would be transparent. It follows that $g$ is odd and
$c_a=1$ for $a\in G$. If a column $j$ of $S$ is nowhere zero,
then its $G$-orbit is free. Indeed $aj=j$ gives
$\chi_i(a)S_{ij}=S_{ij}$ for all $i$ and hence $a=\one$.
Every Galois conjugate of the unit label has this property.

\begin{theorem}\label{thm:minimal}
Suppose the spherical dimensions of $\cM$ are positive. If $D$ is
irrational, then
\[
   2g\ \le\ \operatorname{rank}L\ \le\
   \#\{j:f_j\notin\Q\}.
\]
Equality with $2g$ in either count implies equality in both.
In this case the pointed subcategory is modular. Its centralizer
$\mathcal A$ has trivial group of invertibles, and
$\cM\simeq \cM_{\rm pt}\boxtimes\mathcal A$.
Either $\mathcal A$ has the Fibonacci fusion rules or there is a
positive odd integer $s$ with
\[
 b=\frac{s+2+\sqrt{s(s+4)}}2,\qquad
 \dim(\mathcal A)=s(s+4)b .
\]
In the latter case all simple objects of $\mathcal A$ are
self-dual, with the following table.
\[
\begin{array}{c|cccc}
 \text{dimension}&1& b& b+1&b-1\\ \hline
 \text{multiplicity}&1&1&(s-1)/2&(s+3)/2\\
 \text{formal codegree}&s(s+4)b&s(s+4)/b&s&s+4
\end{array}
\]
In both cases $\cM$ is unitarizable. If $D$ is rational, both
counts vanish.
\end{theorem}

\begin{proof}[Proof of the structural assertions]
Write $d_i=c_i=\FPdim(i)$. If $\delta(D)=D$, then $B$ has
dimension one and is self-dual, whence $B=\one$.
Lemma~\ref{lem:odd-square} now leaves the unit as the only self-dual
simple. Since each Galois conjugate of $0$ is self-dual, they all
coincide with $0$, so all $d_i$ are rational. This treats the
rational case and shows that $\delta$ moves $D$ whenever it is
irrational.

All conjugates of $D$ are then moved, by commutativity of the Galois
group. Each occurs on a free $G$-orbit. Consequently
\begin{equation}\label{eq:orbit-bound}
   \operatorname{rank}L\ \ge\ g[\Q(D):\Q].
\end{equation}
If the rank is $2g$, the degree is two and the moved columns are
precisely $G$ and $GB$.

\smallskip
\noindent\textit{The pointed subcategory.}
Suppose $a\in G$ centralizes the pointed subcategory.
Then $\chi_j(a)=1$ for $j\in G$. Also $\chi_B(a)=\delta(d_a)=1$,
so $\chi_{jB}(a)=\chi_j(a)\chi_B(a)=1$ on $GB$ by symmetry
and multiplicativity of $\chi_a$. Since $B^2-\one$ vanishes on
every other character, $a(B^2-\one)=B^2-\one$. The coefficient at
$B$ is one. Thus $aB$ is self-dual, so $a^2B=B$. Freeness and
oddness give $a=\one$. The splitting follows from
\cite[Theorem 4.2]{Mug}. The pointed factor contributes $g$ copies
of the codegree $g$. Hence in $\mathcal A$ there are exactly two
moved codegrees, at $0$ and $B$, where we identify $B$ with its
component in $\mathcal A$. Indeed the pointed factor has no
nonidentity self-dual label.

\smallskip
\noindent\textit{The two columns.}
For the rest of the proof write $D$ for $\dim(\mathcal A)$ and
$b=d_B>1$. Any automorphism fixing $D$ fixes $0$, since there
is a unique simple of dimension one. Thus all dimensions belong to
$\Q(D)$, and all codegrees other than $D$ and $D'=D/b^2$ are
rational. The prime denotes the nonidentity conjugation of this
quadratic field. If the rank of $\mathcal A$ is two,
Lemma~\ref{lem:odd-square} gives $B^2=\one+B$.

Otherwise each $i\ne 0,B$ satisfies
$d_i'=\epsilon_i d_i/b$ for a sign $\epsilon_i$. Conjugating
again gives $bb'=1$. Set $t=b+b^{-1}\in\Z$.
The two exceptional columns give the identity
\begin{equation}\label{eq:rank-two}
 L_{ij}=\frac{b^2-1}{D}(d_i d_j-d_i'd_j').
\end{equation}
Indeed their orthogonal projections have entries $d_i d_j/D$ and
$d_i'd_j'/D'$, and the corresponding eigenvalues are
$b^2-1$ and $b^{-2}-1$. Since $L_{B0}=1$,
\[
  D=(b^2-1)(b-b^{-1})=b(t^2-4).
\]
The norm of $D$ is odd. Thus $t$ is odd, $t\ge3$, and $s=t-2$
has the asserted parity. For $i\ne0,B$ the same column gives
\[
   L_{i0}=\frac{d_i-d_i'}{b-b^{-1}}
         =\frac{d_i}{b+\epsilon_i}>0 .
\]
Lemma~\ref{lem:odd-square} makes this entry one, proving
self-duality and $d_i=b+\epsilon_i$.
Taking dimensions in $B^2=\sum_i i$ and comparing with
$b^2=tb-1$ gives the two multiplicities. The codegrees follow from
$(b\pm1)^2=(t\pm2)b$. We prove unitarizability below by finding
a generator with multiplicity-free multiplication.
\end{proof}

\section{Reconstruction of the two metric groups}\label{sec:odd-data}

The formal codegrees restrict the multiplication table much more
than a list of dimensions suggests. In the setting of
Theorem~\ref{thm:minimal} we can recover two finite groups and
their quadratic forms without assuming that the category is a
Drinfeld center. Gannon, Schopieray and Yadav
\cite[\S5, especially (5.3) and Lemmas 5.2--5.4]{GSY} recover
the unknown block of an odd Haagerup--Izumi center by means of
a two-valued group. We use this idea for both blocks. The
rank-two identity first separates the blocks, and a trace
calculation gives the requisite two-valued operations.

Assume $\mathcal A$ is in the tabulated case and keep the notation
$t=s+2$. Write $I_e$ for the set of labels of dimension
$d_e=b+e$, with $e=\pm1$. Put $\ell_e=|I_e|=(t-2e-1)/2$.
For nonunit labels set $\alpha_B=0$ and $\alpha_i=e$ on $I_e$.
Let $W=\sum_{i\ne 0}i$, so $B^2=\one+W$.

\begin{lemma}\label{lem:two-blocks}
One has $Bi=W+\alpha_i i$ for $i\ne0,B$.
Write $N_{ijk}=N_{ij}^k$. If $i\in I_+$ and $k\in I_-$, then
$ik=W$.
\end{lemma}
\begin{proof}
For $i,j\ne0$, \eqref{eq:rank-two} implies
\[
  \langle Bi,Bj\rangle
   =\delta_{ij}+t+\alpha_i+\alpha_j
\]
in the orthonormal simple basis. For $i\ne0,B$ it follows that
$\|Bi-B^2\|^2=2$. The unit entry of this difference is $-1$ and
the $B$ entry is zero. Thus $Bi=W+\eta k$ with $k\ne0,B$ and
$\eta=\pm1$. Comparing squared norms gives $\eta=\alpha_i$.

The dimension of $i^2$ is $(t+2\alpha_i)b$. The unit occurs
once, so the coefficient of $1$ in the basis $1,b$ gives
$\sum_{j\ne0,B}\alpha_j N_{iij}=-1$. The sum of its nonunit
multiplicities is $t+2\alpha_i$, which is odd. Reducing the first
equality modulo two shows that $N_{iiB}$ is even. Now
$N_{iiB}=N_{iBi}=1+\alpha_i\delta_{ik}$ forces $k=i$.

For $i\in I_+$ and $k\in I_-$, compare the $(i,k)$ entries of
$N_BN_j$ and $N_jN_B$, for any $j\ne0$. The total nonunit
multiplicity of $jk$ is $t+\alpha_j+\alpha_k$, by dimensions.
Therefore
\[
 t+\alpha_j+\alpha_k+\alpha_i N_{ijk}
   = t+\alpha_i+\alpha_j+\alpha_k N_{ijk}.
\]
This gives $N_{ijk}=1$. The rest follows from the formula for $Bi$
and the symmetry of $N_{ijk}$.
\end{proof}

\begin{proposition}\label{prop:two-valued}
For each $e=\pm1$ there is an abelian group $H_e$ of order
$t-2e$ and an identification $I_e=(H_e\setminus\{0\})/\{\pm1\}$
such that for $[x],[y],[z]$ in $I_e$,
\begin{equation}\label{eq:triple}
  N_{[x][y][z]}=1+e\,
  \#\{[z]\text{ in the multiset }([x+y],[x-y])\}.
\end{equation}
In particular every product with a member of $I_-$ is
multiplicity-free.
\end{proposition}
\begin{proof}
Fix a nonempty $I_e$ and write $\ell=\ell_e$. For indices in
that block define the symmetric integer array
$A_{ijk}=e(N_{ijk}-1)$. The sum of nonunit multiplicities of
$ij$ is $t+2e$. Subtract $1+e\delta_{ij}$ for $B$ and one for
each of the $\ell+2e$ labels in the opposite block. This gives
\begin{equation}\label{eq:sum-A}
 \sum_k A_{ijk}=2-\delta_{ij}.
\end{equation}
For $j\in I_e$ we have $\chi_j(B)=e$ by symmetry of $S$ and
$d_j'=e d_j/b$. Hence $\chi_j(W)=0$ and
$\chi_j(i)=0$ for $i\in I_{-e}$, by Lemma~\ref{lem:two-blocks}.

Define functions $p_i$ on $I_e\sqcup\{*\}$ by
$p_i(j)=e\chi_j(i)$ and $p_i(*)=2$. For $j\in I_e$,
\[
 \sum_i p_i(j)=-1,\qquad
 \sum_i p_i(j)p_i(k)=(2\ell+1)\delta_{jk}-2
 \quad(k\in I_e).
\]
The second identity follows by column orthogonality after removing
$0,B$. The square matrix $(p_i(j))_{i,j\in I_e}$ is symmetric and
invertible by its Gram matrix. For any linear combination of the
$p_i$, the sum over $I_e$ is minus half the value at $*$. Since
the constant one violates this relation, $1,p_i$ are linearly
independent. Evaluation of the fusion product at $j$, together
with \eqref{eq:sum-A} at $*$, gives
\begin{equation}\label{eq:p-law}
 p_i p_j=2\delta_{ij}+\sum_k A_{ijk}p_k.
\end{equation}

We show that each $A_{ijk}$ is zero or one. First
$\sum_i p_i^2=2\ell+\sum_k p_k$ by evaluation at every point.
Thus $\sum_i A_{iik}=1$ by independence. Comparing the coefficient
of $p_j$ in $(p_i^2)p_j=p_i(p_i p_j)$ now gives
\[
 2+\sum_k A_{iik}A_{jjk}
   =2\delta_{ij}+\sum_k A_{ijk}^2.
\]
Summing over $j$ and using \eqref{eq:sum-A} yields
\[
 \sum_{j,k} A_{ijk}^2=2\ell-1=\sum_{j,k} A_{ijk}.
\]
For any integer $a$, $a^2-a$ is nonnegative and vanishes exactly
at $0,1$. This proves the claim for all entries at once.

Set $p_*=2\cdot1$. Equation~\eqref{eq:p-law} expresses each product
as a sum of two basis functions from $\{p_*,p_i\}$. Reading off
the unordered pair makes $I_e\sqcup\{*\}$ a commutative two-valued
group. Independence gives associativity with multiplicities,
$*$ acts as the doubled identity, and a product contains $*$
precisely when the inputs coincide. Each nonidentity square has
just one occurrence of $*$. The group is therefore involutive
and has no nonidentity strong involution. As in
\cite[Lemma 5.3]{GSY}, the classification
\cite[Theorem 1.10]{BVG} now gives the quotient of a finite abelian
group $H_e$ by inversion. Indeed the unipotent and special cases
and every nontrivial Boolean factor have a nonidentity strong
involution. The same exclusion makes $|H_e|$ odd, hence
$|H_e|=2\ell+1=t-2e$. The quotient product is the pair in
\eqref{eq:triple}. For an empty block take the trivial group.
The last assertion follows from Lemma~\ref{lem:two-blocks},
the product with the unit, and the values $0,1$ of $A_{ijk}$.
\end{proof}

\begin{theorem}\label{thm:metric-pair}
For $t\ge5$ the twists on $H_e$ define nondegenerate quadratic
forms $q_e$ whose normalized Gauss sums satisfy
\[
 \frac{1}{\sqrt{t-2}}\sum_{x\in H_+}q_+(x)
  =-\frac{1}{\sqrt{t+2}}\sum_{x\in H_-}q_-(x).
\]
One has $\theta_B=1$, $\theta_{[x]}=q_e(x)$, $S_{BB}=1$ and
$S_{B,[x]}=e d_e$ on $I_e$. The mixed block $S_{I_+,I_-}$ is
zero. Within $I_e$,
\[
 S_{[x],[y]}=e d_e\bigl(\beta_e(x,y)+\beta_e(x,y)^{-1}\bigr),
 \qquad \beta_e(x,y)=\frac{q_e(x+y)}{q_e(x)q_e(y)} .
\]
For $t=3$ the category $\mathcal A$ is a product of two modular
categories with Fibonacci fusion rules. Each factor has nontrivial
twist $\exp(\pm 4\pi i/5)$, with the signs chosen independently.
\end{theorem}
\begin{proof}
The displayed entries involving $B$ and the vanishing of the
mixed block were computed above. Put $u=\theta_B$. Balancing on
$B^2$ gives $\sum_i d_i\theta_i=u^2$. Balancing on $Bi$ for
$i\in I_e$ therefore gives
\[
   (u-1)(u+1-e d_e\theta_i)=0 .
\]
For $t\ge5$, $I_+$ is nonempty and $d_+>2$, so $u=1$.

Set $q_e(0)=1$ and $q_e(x)=\theta_{[x]}$ for $x\ne0$.
Fix one block and suppress $e$ on the form. Using
\eqref{eq:triple} in the balancing equation gives
\begin{equation}\label{eq:quadratic-recovery}
    q(x+y)+q(x-y)=q(x)q(y)\,p_{[x]}([y])\qquad(x,y\ne0).
\end{equation}
Indeed the term $\sum_{k\ne 0}d_k\theta_k$ vanishes. For
$[x]=[y]$ the unit and the correction at $B$ together contribute
$1+eb=e d_e$, accounting for the zero argument of $q$.

Here the odd twist order gives a short form of the
parallelogram argument of \cite[proof of Theorem 5.1]{GSY}.
The rightmost factor in \eqref{eq:quadratic-recovery} is real by
self-duality. The left side is nonzero since its two summands
have odd order. Dividing the equality by its complex conjugate
gives
\[
  q(x+y)q(x-y)=q(x)^2q(y)^2 .
\]
This also holds when one argument is zero by evenness.
For fixed $y$, the function $h(x)=q(x+y)/(q(x)q(y))$ therefore
satisfies $h(x+z)h(x-z)=h(x)^2$ and $h(0)=1$. Taking $z=x$
gives $h(2x)=h(x)^2$. Since doubling is bijective, taking
$x=(a+b)/2$ and $z=(a-b)/2$ gives $h(a+b)=h(a)h(b)$.
Thus $\beta_e$ is a symmetric bicharacter, and evenness gives
$q(nx)=q(x)^{n^2}$ by the parallelogram identity.
Equation~\eqref{eq:quadratic-recovery} now gives the asserted
$S$-block. A nonzero radical element $y$ would make every
$p_{[x]}([y])=2$, contradicting their sum $-1$.
Finally $\sum_i d_i\theta_i=1$ reads
\[
  d_+\sum_{x\in H_+} q_+(x)+
  d_-\sum_{x\in H_-} q_-(x)=0.
\]
The normalization follows from $d_e\sqrt{t-2e}=\sqrt{D}$, with
$D=\dim(\mathcal A)$.

For $t=3$, write $X,Y$ for the two labels of dimension
$\varphi=(1+\sqrt5)/2$. Lemma~\ref{lem:two-blocks} gives
$[XY:B]=1$, so $XY=B$ by dimensions. Reciprocity and
dimensions now give $X^2=\one+X$ and $Y^2=\one+Y$.
The subcategory generated by $X$ is modular. Degeneracy would
make it symmetric by rank two, contradicting integrality of
Frobenius--Perron dimensions in a symmetric fusion category
\cite[Corollary 9.9.11]{EGNO}. M\"uger's decomposition
\cite[Theorem 4.2]{Mug} gives the other rank-two factor generated
by $Y$. In either factor $S_{XX}=-1$ for its nontrivial label $X$,
so balancing gives $\theta_X^2+\varphi\theta_X+1=0$.
The twist of $B$ is the product of the two twists, and hence
depends on their relative orientation.
\end{proof}

\subsection{Unitarity from a simple generator}

\begin{lemma}\label{lem:mf-generator}
Let $\mathcal A$ be a positive spherical braided fusion category
generated by a simple object $X$. If $X\otimes Y$ is
multiplicity-free for every simple $Y$, then $\mathcal A$ is
unitarizable.
\end{lemma}
\begin{proof}
We use the local argument of Sun \cite[Lemmas 3.1 and 3.4]{Sun}
and Chen \cite[Corollary 3.5]{Chen}. We give the argument for one
pair of labels to make explicit that it requires no near-group
hypothesis. Work in the positive spherical Drinfeld center of
$\mathcal A$, using the fully faithful braided embedding by the
given braiding. The blocks with labels in $\mathcal A$ and their
braid actions agree with those computed in $\mathcal A$.

Godfard's results \cite[Theorem 1.1]{GodS},
\cite[Theorem 3.19]{GodH} give compatible polarizable variations
of Hodge structure on these blocks. Take weight zero, with degree
$p$ denoting type $(p,-p)$. In the mirror normalization of
\cite[Lemma 2.1 and Theorem 3.3]{Sun}, two-point lines have
degree zero, the reflected pairing matches equal degrees and
three-point degrees are integers. Sewing adds degrees.

Fix a simple $Y$. At the boundary of the four-point block
$(X,Y,Y^*,X^*)$ pairing $X$ with $Y$, each nonzero channel is
a line $\Hom(Z,X\otimes Y)$ tensored with its reflected partner.
If the line has degree $p$, that channel has degree $2p$.
All degrees are even throughout the variation by constancy of
Hodge numbers. Griffiths transversality allows the connection
to change degree only by one, so the grading is parallel.
At the other boundary the two nested cups have degree zero.
Recoupling along the real interval carries them to
$\operatorname{id}_{X\otimes Y}$ under the identification with
$\End(X\otimes Y)$ \cite[Lemma 3.1]{Sun}.
The identity has nonzero projection in every nonzero channel.
Hence $2p=0$ in each of them.

Successively multiplying by $X$ now gives a sewing tree for
$\Hom(\one,X^{\otimes n})$ in which every vertex has degree zero.
The whole variation is therefore of type $(0,0)$. A flat
polarization is definite on this single type. The pure braid
image is relatively compact for every $n$, so
\cite[Corollary 8.10(iii)]{GRR} gives the assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:minimal}]
For $t\ge5$, take any $X\in I_-$. Its square contains the unit
and every $Y\in I_+$, and $XY=W$. Thus $X$ generates
$\mathcal A$, and Proposition~\ref{prop:two-valued} gives
multiplicity-free multiplication. Apply Lemma~\ref{lem:mf-generator}.
For a rank-two factor its nontrivial label satisfies the same
criterion, so this also handles the product at $t=3$.
The pointed factor is unitarizable since the class of a finite
group associator has a circle-valued representative. Taking the
product proves the result.
\end{proof}

\subsection{The spherical case without positivity}\label{sec:nonpositive}

\begin{corollary}\label{cor:galois-core}
Keep the odd twist order and suppose either
$\operatorname{rank}L=2g$ or exactly $2g$ formal codegrees are
irrational. Without assuming positivity, the pointed factor
still splits off. Its centralizer has a positive spherical Galois
conjugate as in Theorem~\ref{thm:minimal} unless it is a product
of two modular categories with Fibonacci
fusion rules, one of nontrivial dimension $\varphi$ and the other
of nontrivial dimension $-1/\varphi$.
\end{corollary}
\begin{proof}
Now write $d_i=\FPdim(i)$, $E=\sum_i d_i^2$ and let $P$ be the
column with $\chi_P(i)=d_i$. Then
$f_P=\sum_i|\chi_P(i)|^2=E$. Every Galois conjugate of $P$ is
self-dual, with a nowhere zero column. If $\delta(E)=E$, then
$\chi_P(B)^2=1$ by Lemma~\ref{lem:odd-square}.
Thus $B$ is invertible and therefore the unit. The only
self-dual label is then $0$, forcing $P=0$ and all dimensions
rational as before. Under either hypothesis $\delta(E)\ne E$.
The orbit argument gives
$\operatorname{rank}L\ge g[\Q(E):\Q]\ge 2g$ and both inequalities
must be equalities. In the pointed splitting argument, replace
$G,GB$ by $GP,G\widehat\delta P$. Indeed $\chi_P(a)=1$ for
every invertible $a$. The rest of that argument is unchanged.

Pass to the centralizer, retaining the letters $D,E,P,B$ for
it. The two moved columns are now $P,\widehat\delta P$.
Their codegrees are distinct. Every column of codegree $E$ is
moved, so $P$ is the unique such column. Every automorphism
fixing $E$ fixes $P$, whence $d_i\in\Q(E)$ for all $i$.

Put $b=d_B>1$, and let the prime denote the nonidentity
automorphism of $\Q(E)$. Since $b^2=E/E'$, we have
$p=bb'=\pm1$. The two real character vectors
$\mathbf d=(d_i)_i$ and $\mathbf d'=(d_i')_i$ span the image
of $L$. Their orthogonal projections are
$\mathbf d\mathbf d^{\mathsf T}/E$ and
$\mathbf d'(\mathbf d')^{\mathsf T}/E'$, with eigenvalues of $L$
equal to $b^2-1$ and $b^{-2}-1$, respectively.
Thus the entry $L_{B0}=1$ and the spectral decomposition give
\[
  E=(b^2-1)(b-b'),\qquad
  L_{ij}=\frac{d_i d_j-d_i'd_j'}{b-b'} .
\]
If $i$ is not self-dual then $L_{i0}=0$, so $d_i=d_i'$ and
$L_{ii}=0$. Hence $\|Bi\|^2=1$, say $Bi=j$ is simple.
But $L_{j0}=d_i$ forces $i$ invertible, a contradiction.

Set $t=b+b'$. Since $B^2$ is the sum of all labels,
$\operatorname{rank}(\mathcal A)=\|B^2\|^2=1+t$.
For $i\ne0$, $L_{i0}=1$ makes $d_i-b$ a rational algebraic integer.
Write $d_i=b+\alpha_i$ with $\alpha_i\in\Z$.
For $i\ne0,B$ the same difference-of-columns
calculation as in Lemma~\ref{lem:two-blocks} yields
$Bi=W+\alpha_i k$ for some $k\ne0,B$ with $\alpha_i=\pm1$.
Moreover $d_k=b+\alpha_i$ by taking dimensions.
Comparison in $b^2=tb-p=1+\sum_{i\ne0}d_i$ gives
$\sum_{i\ne0,B}\alpha_i=-1-p$. In particular $t$ is odd.
The signed sum $\sum_{j\ne0,B}\alpha_jN_{iij}$ is now $-p$, so
the parity proof in Lemma~\ref{lem:two-blocks} still forces $k=i$.

If $0$ is in the moved pair, then either $P=0$ or
$\widehat\delta0=P$, so transport of the structure constants by a field
automorphism of $\C$ extending the appropriate automorphism of
$\Q(\zeta_N)$ gives the claimed positive conjugate.
Otherwise $\chi_0(B)=\pm1$ and $\chi_0(W)=0$. Applying
$\chi_0$ to $Bi=W+\alpha_i i$ forces all signs $\alpha_i$ to
equal $\chi_0(B)$, since spherical dimensions are nonzero.
The pair $P,\widehat\delta P$ excludes rank two in this case.
Thus $t-1=|1+p|>0$, giving $p=1$ and $t=3$. The rank-four
argument in Theorem~\ref{thm:metric-pair} still gives a product
of two Fibonacci fusion rings and the corresponding modular
splitting. Their nontrivial spherical dimensions are roots of
$z^2=1+z$ with product $c_B=-1$, as asserted. Since the product
is fixed by every field automorphism, no single conjugation can
make both dimensions positive.
\end{proof}

\section{The center of the adjoint subcategory}\label{sec:odd-branch}

We now work inside the adjoint subcategory of
Proposition~\ref{prop:inverted-subgroup}, denoting it by $\cC$.
All group parameters in this section refer to $\cC$. Thus $G$ is
its group of invertibles, $H$ is the stabilizer of $\rho$, and
$K=G/H$ is the abelian group previously denoted by $S_0$. Put
\[
 n=|G|,\qquad a=|H|,\qquad t=|K|,\qquad s=nt=at^2 .
\]
Write $K$ additively, $\bar g=gH$ and $X_{\bar g}=g\rho$.
By Proposition~\ref{prop:odd-support-pattern} the common multiplicity
is $m=a$, so the fusion rules are
\begin{equation}\label{eq:odd-rules}
 gX_u=X_{\bar g+u},\qquad X_u g=X_{u-\bar g},\qquad
 X_uX_v=\sum_{\bar g=u-v}g+a\sum_{w\in K}X_w .
\end{equation}
All $X_u$ are self-dual. Conversely, under the hypotheses of
Proposition~\ref{prop:odd-support-pattern}, if all noninvertible
simples are self-dual, then $\rho$ generates the whole category.
Thus this case is included.

Use a pseudo-unitary realization as before. Set $\cM=Z(\cC)$,
$d=\dim(\rho)$ and $b=d^2/a$. Then
\[
 d^2=a+atd,\qquad b=1+td,\qquad
 D=\dim(\cM)=n^2(1+b)^2=n^2(s+4)b .
\]
Here $d$ is irrational, its conjugate is $-a/d$, and $b$ has
conjugate $b^{-1}$. In particular $D$ has odd norm.

\subsection{Invertible summands of self-dual objects}

Let $F:\cM\to\cC$ forget the half-braiding and $I$ be its right
adjoint. Write
\begin{equation}\label{eq:odd-support}
 F(Y)=\sum_{g\in G}x_g(Y)g+y_Y\sum_{u\in K}X_u,\qquad
 v_Y=\sum_g x_g(Y),\qquad d_Y=v_Y+td y_Y
\end{equation}
for $Y\in\Irr(\cM)$. Commuting $F(Y)$ with $G$ makes the
noninvertible multiplicities invariant under translation by
$2K=K$. Commuting with $\rho$ gives
\begin{equation}\label{eq:odd-balance}
 \sum_{\bar g=u}x_g(Y)=\sum_{\bar g=-u}x_g(Y).
\end{equation}
By adjunction and $FI(g)=\bigoplus_{L\in\Irr(\cC)}LgL^*$
\cite[Proposition~5.4]{ENO},
\begin{equation}\label{eq:odd-ind}
 \sum_Y x_g(Y)x_h(Y)
 = |C_G(g)|[h\in\operatorname{Cl}_G(g)]+t[\bar h=-\bar g].
\end{equation}
The first term counts conjugations by invertibles. Each $X_u g X_u$
contributes every element of the coset $-\bar g$ once.

Let $N$ be the Frobenius--Schur exponent of $\cC$, equivalently the
order of the twist in $\cM$. It is odd as above. Let $\delta$ be
the inverse of $\zeta_N\mapsto\zeta_N^2$ on $\Q(\zeta_N)$. For
$B=\widehat\delta\one$ in $\cM$, Proposition~\ref{prop:odd-indicator}
and Lemma~\ref{lem:odd-square} give
\[
 F(B)=\one+\sum_{u\in K}X_u,\qquad
 B^2=\sum_{Y\simeq Y^*}Y .
\]

\begin{lemma}\label{lem:odd-fibers}
For each $g\in G$ some self-dual simple $Y$ has $x_g(Y)=1$.
For $g\ne\one$ there are exactly $t$ such labels. Moreover
\begin{equation}\label{eq:odd-selfdual-count}
 \sum_{Y\simeq Y^*} v_Y=1+nt .
\end{equation}
\end{lemma}
\begin{proof}
The invertible part of $F(B)^2$ is $\one+t\sum_{g\in G}g$.
Hence $\sum_{Y\simeq Y^*}x_g(Y)=[g=\one]+t$, which sums to
\eqref{eq:odd-selfdual-count}. For $g=\one$ take $Y=\one$.
This covers $n=1$. For $g\ne\one$, the elements $g$ and $g^{-1}$ are in
distinct conjugacy classes, since conjugation has odd order. By \eqref{eq:odd-ind},
\[
 t=\sum_{Y\simeq Y^*}x_g(Y)\leq
 \sum_{Y\simeq Y^*}x_g(Y)^2\leq
 \sum_Y x_g(Y)x_{g^{-1}}(Y)=t,
\]
since $x_{g^{-1}}(Y)=x_g(Y)$ on self-dual labels. Equality forces
each of these multiplicities to be zero or one.
\end{proof}

We will also use the eigenvalue of $B$ at $Y$. Since
$d_B=b=\dim(\cC)/\delta(\dim(\cC))>1$, the automorphism $\delta$
exchanges the two roots for $d$. Symmetry of $S$ gives
\begin{equation}\label{eq:branch-lambda}
 \lambda_Y=\chi_Y(B)=\frac{b\,\delta(d_Y)}{d_Y}
   =\frac{v_Y+td(v_Y-y_Y)}{v_Y+td y_Y}.
\end{equation}
This is an algebraic integer of norm one in $\Q(d)$.

\subsection{An involution on the double of the pointed subcategory}

Let $\mathcal P=\cC_{\rm pt}\simeq\operatorname{Vec}_G^\omega$ and
$\mathcal D=Z(\mathcal P)$. For $i\in\Irr(\mathcal D)$ let
$q_i=\dim(i)$ and let $W_{gi}$ count the copies of $g$ in its
underlying object. The support of $i$ is one conjugacy class, since
the half-braiding with $G$ preserves the part over each class.
In particular $q_i$ is a positive integer. Write $\partial i\in K$
for the common coset of the elements of this class.

Restricting the half-braiding gives a functor
$J:\cM\to Z_{\mathcal P}(\cC)$ to the relative center. Put
$R_{iY}=\dim\Hom(J(Y),i)$, counting only summands in $\mathcal D$.
The relative half-braiding preserves the invertible and noninvertible
parts separately. Thus
\begin{equation}\label{eq:restr}
 x_g(Y)=\sum_i W_{gi}R_{iY},\qquad R^{\mathsf t}q=v ,
\end{equation}
where $q=(q_i)_i$, $v=(v_Y)_Y$, and $y=(y_Y)_Y$.

\begin{proposition}\label{prop:branching}
There is an involution $\iota$ of $\Irr(\mathcal D)$, also written
$\iota$ for its permutation matrix, satisfying
\begin{equation}\label{eq:odd-gram}
 RR^{\mathsf t}=\operatorname{Id}+\iota,\qquad Rv=2q,\qquad Ry=q .
\end{equation}
It fixes the unit, preserves dimensions, duals, fusion coefficients
and both modular matrices, and satisfies $\partial(\iota i)=-\partial i$.
We have
\begin{equation}\label{eq:wtw}
 \sum_i W_{gi}W_{h,\iota i}=t[\bar h=-\bar g].
\end{equation}
The nonzero columns of $R$ are as follows, with $e_i$ the $i$th
basis vector.
\begin{enumerate}
\item Each pair $i\ne\iota i$ gives one column $e_i+e_{\iota i}$.
Its label $Y$ has $v_Y=2q_i$ and $y_Y=q_i$.
\item Each fixed label $i$ gives two columns $e_i$. Their labels
$Y,Y'$ have $v_Y=v_{Y'}=q_i$ and $y_Y+y_{Y'}=q_i$.
\end{enumerate}
All other columns have $v_Y=0$.
\end{proposition}

\begin{proof}
Let $U$ be the right adjoint of $J$. The correspondence of
\cite[Theorem~4.10 and its proof]{DMNO}, in the form of
\cite[Proposition~2.1 and its proof]{SWY}, identifies
$Z_{\mathcal P}(\cC)$ with $\cM_A$ for the connected \'etale algebra
$A=U(\one)\subset I(\one)$. It identifies $J$ with the free module
functor, $U$ with the forgetful functor, and $\mathcal D$ with the
braided category of local $A$-modules. Thus
$R_{iY}=\dim\Hom(Y,U(i))$ and
\[
 \dim(A)=\frac{\dim(\cC)}{\dim(\mathcal P)}=1+b=2+td .
\]
The twist on $A$ is trivial since $A\subset I(\one)$
\cite[\S2.1 and Proposition~2.2]{SWY}. The inherited dimensions
$\dim_{\cM}(U(i))/\dim(A)$ are positive \cite[Theorem~1.18]{KO},
so the inherited ribbon structure corresponds to the canonical
one on $\mathcal D$. Hence
\[
 \sum_Y R_{iY}(v_Y+td y_Y)=(2+td)q_i .
\]
Independence of $1,d$ over $\Q$ gives $Rv=2q$ and $Ry=q$.

Every row of $R$ is nonzero, so $\iota=RR^{\mathsf t}-\operatorname{Id}$
is a symmetric nonnegative integral matrix. By \eqref{eq:restr},
$\iota q=q$. Consequently every row contains a positive integer
and $(\iota^2)_{ii}=\sum_j\iota_{ij}^2\geq1$. Since $\iota^2q=q$
with $q$ strictly positive, $\iota^2=\operatorname{Id}$ and each row
has exactly one entry equal to one, all others zero.

For the unnormalized $S$ and the twist matrix $T$, the branching
formula \cite[Theorem~4.1]{KO}\cite[Theorem~3.2, equation (12)]{SWY}
gives
\[
 S_{\cM}R^{\mathsf t}=(1+b)R^{\mathsf t}S_{\mathcal D},
 \qquad T_{\cM}R^{\mathsf t}=R^{\mathsf t}T_{\mathcal D}.
\]
The normalizing factors $n(1+b)$ and $n$ cancel the scalar in the
first identity. Transposing and using symmetry shows that $\iota$
commutes with both modular matrices of $\mathcal D$. Since
$S_{\mathcal D}e_{\one}=q$ and $\iota q=q$, it fixes the unit.
The Verlinde formula gives preservation of fusion coefficients and duals.

A moved row has squared norm one and inner product one with its partner.
A fixed row has squared norm two and is orthogonal to all other rows.
This gives the stated columns by \eqref{eq:restr} and $Ry=q$.
By \eqref{eq:odd-balance}, paired rows lie over opposite cosets
and fixed rows lie over zero, since $|K|$ is odd.

Finally the left side of \eqref{eq:odd-ind} is the $(g,h)$ entry
of $W(\operatorname{Id}+\iota)W^{\mathsf t}$ by \eqref{eq:restr}.
The induction formula for $\mathcal P$ itself gives
$(WW^{\mathsf t})_{gh}=|C_G(g)|[h\in\operatorname{Cl}_G(g)]$.
Subtraction gives \eqref{eq:wtw}.
\end{proof}

\subsection{Fixed labels and centralizers of conjugacy classes}
\label{sec:fixed-relative}

The simples of $\mathcal D$ supported at $\one$ form
$\operatorname{Rep}(G)$. By \eqref{eq:wtw} with $g=\one$, the union
of the supports of their $\iota$-images is exactly $H$. These images
centralize each other. Indeed, $\iota$ preserves dimensions and $S$,
so the trace of each double braiding equals the dimension of its source.
By balancing, the double braiding acts on each simple isotypic
component by a root of unity. Positivity of the dimensions forces all
these scalars to be one. In the center of a pointed category, braiding
homogeneous degrees $g,h$ sends them to $h,h^{-1}gh$ in our
half-braiding convention. The first degree after two braidings is
therefore $h^{-1}gh$, which must equal $g$. Hence $H$ is abelian.

Each fixed row lies over $H$. The following bounds control both the
size of its conjugacy class and the dimension of its fibers.

\begin{lemma}\label{lem:clifford-bound}
Every simple $i$ of $\mathcal D$ supported in $H$ satisfies
$q_i\leq t$ and $q_i^2\leq n$.
\end{lemma}
\begin{proof}
Fix $h$ in the support of $i$ and put $C_h=C_G(h)$, $c=[G:C_h]$
and $z=W_{hi}$, so $q_i=cz$. The half-braiding transports the fibers
along conjugation. On the $h$-fiber it gives a projective
representation of $C_h$, irreducible since a proper nonzero invariant
subspace would transport to a proper nonzero subobject. Its multiplier
depends only on $h$ and the pointed associator. By
Lemma~\ref{lem:odd-fibers} some $Y$ has $x_h(Y)=1$, so
\eqref{eq:restr} supplies a one-dimensional fiber over $h$.
Dividing by this projective character gives an ordinary irreducible
representation $V$ of $C_h$ of dimension $z$.

As $H$ is abelian and contained in $C_h$, the restriction of $V$ to
$H$ contains a linear character. By reciprocity $V$ occurs in its
induction, so $z\leq[C_h:H]=t/c$.

Let $U$ be the subgroup generated by the conjugacy class of $h$.
The conjugation action on $H$ factors through the abelian group
$K$. Thus every element of $C_h$ fixes all conjugates of $h$,
giving $U\subseteq Z(C_h)$. The character $\psi$ of $V$ has absolute
value $z$ on $U$. Orthogonality gives
\[
 cz^2\leq |U|z^2\leq\sum_{x\in C_h}|\psi(x)|^2=|C_h|=n/c .
\]
Hence $q_i^2\leq n$.
\end{proof}

\begin{proposition}\label{prop:fixed-rows}
Every $\iota$-fixed label has dimension one. Forgetting the
half-braiding identifies the group of invertibles of $\cM$ with
$H$, and $H\subseteq Z(G)$.
\end{proposition}
\begin{proof}
For a column $Y$ over a fixed row $i$ put $v=v_Y=q_i$ and $y=y_Y$.
By \eqref{eq:branch-lambda}, $\lambda=\chi_Y(B)$ is an algebraic
integer of norm one. Using $(b-1)^2=sb$ gives
\begin{equation}\label{eq:odd-block-trace}
 w=\lambda+\lambda^{-1}-2
 =\frac{s(v-2y)^2}{v^2+s y(v-y)}\in\Z .
\end{equation}
In particular $s\mid wv^2$. If $0<y<v$, then $y(v-y)\ge v-1$ and
\[
 0\le w\le \frac{(v-2)^2}{v-1}<v .
\]
Lemma~\ref{lem:clifford-bound} gives $wv^2<v^3\leq tn=s$.
Thus $w=0$ and $v=2y$. But $n^2/v^2$ is a rational formal
codegree of $\mathcal D$, hence an integer, so $v$ is odd.
It follows that the two columns over $i$, whose $y$-values sum to
$v$, have $y$-values $0$ and $v$.

Every simple $Y$ with $y_Y=0$ lies over a single fixed row by
Proposition~\ref{prop:branching}. Thus $F(Y)$ is supported on
one conjugacy class. If this class is $\{\one\}$, then $Y=\one$.
Indeed, the half-braiding of a sum of units with $\rho$ is an invertible
matrix $A$ on the multiplicity space. Naturality for
$\rho\hookrightarrow\rho^2$ and the half-braiding axiom give $A=A^2$,
hence $A=\operatorname{Id}$. Since $\rho$ generates $\cC$, the
half-braiding is trivial, and simplicity gives the claim.

Now $F(YY^*)$ is a sum of invertibles, so every simple summand
of $YY^*$ has vanishing noninvertible multiplicity. Only the unit can
contribute to its identity component. Consequently
\[
 \sum_{g\in G}x_g(Y)^2=[F(YY^*):\one]=[YY^*:\one]=1 .
\]
Thus $F(Y)$ is one central group element, $Y$ is invertible and
$q_i=1$. The argument over $\one$ also gives injectivity on invertibles.

Finally put $g=h\in H$ in \eqref{eq:wtw}. Its right side is odd,
whereas each two-cycle of $\iota$ contributes an even integer.
Thus some fixed row lies over $h$, and its invertible column lifts
$h$. Conversely all invertible columns lie over fixed rows in $H$.
\end{proof}

\subsection{The center and the group of invertibles}
\label{sec:odd-dimensions}

There are exactly $a$ fixed rows, each giving simples of $\cM$ of
dimensions $1$ and $b$. A two-cycle with row dimension $q$ gives one
simple of dimension $(1+b)q$, and a zero column has dimension
$td\,y_Y$ with $y_Y>0$. Since $D=n^2(s+4)b$, the last two types
have formal codegrees $n^2/q^2$ and $a(s+4)/y_Y^2$, respectively.
Thus $D$ and $D/b^2$ are the only irrational codegrees, each with
multiplicity $a$. This is exactly the number of invertibles, so
Theorem~\ref{thm:minimal} splits off the pointed subcategory.

Tensoring by the invertibles now acts freely on the simples of
$\cM$. Each orbit contains at most one self-dual label, since the
group has odd order, and $v_Y$ is constant along the orbit. Summing
\eqref{eq:odd-ind} over $g,h$ gives $\sum_Y v_Y^2=2n^2$.
The labels with $v_Y=1$ are the invertibles and their translates of
$B$, of which only $\one$ and $B$ are self-dual. All other positive
$v_Y$ are even. Thus \eqref{eq:odd-selfdual-count} gives
\[
 2n^2=\sum_Y v_Y^2
 \ \geq\ a\sum_{Y\simeq Y^*}v_Y^2
 \ \geq\ a\bigl(2+2(nt-1)\bigr)=2n^2 .
\]
Equality forces every orbit with positive $v_Y$ to meet a self-dual
label and every $v_Y>1$ to equal two. Hence every two-cycle has
$2q=2$. All simples of $Z(\mathcal P)$ have dimension one. Their
supports cover $G$ by induction and are singleton conjugacy classes.
This proves that $G$ is abelian for every choice of pointed associator.

Finally Theorem~\ref{thm:minimal} gives a unitary model for $\cM$.
The forgetful functor $F$ is dominant, since $FI(X)$ contains $X$
for every simple $X$. Thus $\cC$ is unitarizable by
\cite[Lemma~3.6]{Chen}.

\section{Recovery from a near-group category}\label{sec:lift}

We now recover the tensor category, including the choice of the subgroup
used for de-equivariantization. For $H=\{1\}$ this construction is the
passage from Haagerup--Izumi categories to near-group categories of
Izumi \cite[Theorem~12.9]{Izu} and Gannon, Schopieray and Yadav
\cite[Theorem~6.3]{GSY}. Izumi also determined
the multiplicity-one decomposition and the de-equivariantized fusion
rules in the unitary setting
\cite[Lemma~12.2, Theorem~12.5 and Corollary~12.7]{Izu}. For a cyclic
group of invertibles, Schopieray, Wang and Yu give a fusion-categorical
argument \cite[Proposition~5.3]{SWY}. For a noncyclic group the unique
noninvertible object might a priori split with multiplicity, since a
stabilizer can have a nontrivial projective representation. We rule
out this multiplicity using the transpose on the endomorphism algebra
of a self-dual object. The action on the quotient is then recovered from its
inner tensor autoequivalences.

Let $\mathcal N$ be a near-group category with abelian group $E$ of odd
order $s$ and unique noninvertible simple $R$ satisfying
\[
 R^2=\sum_{z\in E}z+sR.
\]
By \cite[Corollaries~3.12 and~3.15]{SWY}, forgetting the half-braiding
identifies the invertibles of $Z(\mathcal N)$ with $E$, and their
monodromy pairing $\beta$ is nondegenerate. These statements are
unchanged by passage to a Galois conjugate. A subgroup $L\le E$ is
isotropic if $\beta$ is trivial on $L\times L$. As $|E|$ is odd, this
is equivalent to requiring the corresponding pointed subcategory of
$Z(\mathcal N)$ to be Tannakian. Write $L^\perp$ for the annihilator
with respect to $\beta$.

\begin{theorem}\label{thm:lift}
Consider fusion categories with an odd-order invertible group $G$
and one nonempty orbit of noninvertible simples, all self-dual,
with odd total noninvertible multiplicity in $\rho^2$.
Their tensor equivalence classes are in bijection with the pairs
$(\mathcal N,L)$ above, up to tensor equivalences carrying the indicated
subgroup to the indicated subgroup. The constructions are
\[
 \cC\longmapsto(\cC^{G/H},\widehat{G/H}),\qquad
 (\mathcal N,L)\longmapsto\mathcal N_{\widehat L},
\]
where the first action is induced by inner conjugation and the second
construction is de-equivariantization by the central copy of
$\operatorname{Rep}(\widehat L)$. In these formulas
\[
 G=E/L,\qquad H=L^\perp/L,\qquad
 K=G/H\simeq\widehat L,\qquad
 t=|L|,\qquad s=nt=at^2 .
\]
The bijection restricts to pseudo-unitary categories on both sides.
\end{theorem}

We write the abelian groups additively and use half-braidings in the direction $c_{z,Y}:zY\to Yz$.
All actions are normalized at the identity. We suppress associativity
maps and the coherent structure maps of the action.

\begin{lemma}\label{lem:lift-inner}
Let a finite abelian group $K$ act by tensor autoequivalences $T_i$ on a
fusion category $\cC$, and let $z$ be an invertible central object
of $\cC^K$ with image $g$ in $\cC$. Write $k_z\in K$ for the element
whose value under each $\chi\in\widehat K$ is the monodromy of $z$
with the canonical central lift of the equivariant unit $\chi$.
There is a monoidal isomorphism
$\operatorname{Ad}_g\cong T_{k_z}$.
\end{lemma}

\begin{proof}
Write $I(X)=\bigoplus_{i\in K}T_iX$ for induction, with equivariance
given by left translation. The map $I(X)\to\chi\otimes I(X)$ acting by
$\chi(i)$ on the $i$th summand is equivariant. The half-braiding of
$\chi$ with $z$ is the ordinary interchange, so $c_{z,\chi}$ acts by
$\chi(k_z)$. By naturality and the half-braiding axiom, a nonzero
$(j,i)$ block of $c_{z,I(X)}$ requires
$\chi(j)=\chi(k_z)\chi(i)$ for all $\chi$. Thus $j=k_z+i$, and the
block at $i=0$ gives a natural isomorphism
\[
 D_X:gX\longrightarrow (T_{k_z}X)g.
\]
The diagonal inclusion $I(XY)\to I(X)I(Y)$ given on summand $i$ by
the inverse tensorator $T_i(XY)\to T_i(X)T_i(Y)$ is equivariant.
Naturality for this inclusion gives
\[
 D_{XY}=(\mathrm{id}_{T_{k_z}X}\otimes D_Y)
          (D_X\otimes\mathrm{id}_Y)
\]
under the tensorator of $T_{k_z}$. The unit component is therefore
the identity. Cancelling the final $g$ gives the claimed monoidal
isomorphism. In particular, for an equivariant object $V=(Y,u)$,
naturality for $I(Y)\to V$ with components $u_i:T_iY\to Y$ gives
\begin{equation}\label{eq:lift-half}
 c_{z,V}=(u_{k_z}\otimes\mathrm{id}_g)D_Y
 \quad\text{after forgetting equivariance.}
\end{equation}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
For $\cC$ as in Section~\ref{sec:odd-branch}, the preceding arguments
give $G$ abelian, $m=a$, $Z(\mathcal P)$ pointed for
$\mathcal P=\cC_{\rm pt}$, and a central lift of every $h\in H$.
These conclusions hold for all realizations, since a Galois conjugation
transports tensor equivalences, centers and half-braidings. A tensor
automorphism of the identity is trivial. Indeed its scalar on $\rho$
equals its square, since $\rho$ occurs in $\rho^2$, and $\rho$
tensor-generates $\cC$. Hence two isomorphic tensor autoequivalences admit
a unique monoidal isomorphism between them.

Conjugation by $g$ sends $X_u$ to $X_{u+2\bar g}$. Its class is trivial
exactly for $g\in H$, by the central lifts and the oddness of $t$.
Choose one conjugation functor for every coset. The unique monoidal
isomorphisms from their pairwise composites to the chosen representatives
satisfy the action pentagon by uniqueness. This gives an action of $K$,
unique up to equivalence, whose pullback along $G\to K$ is the usual
conjugation action. No group section of $G\to K$ is required.

By \cite[Proposition~6.1]{GSY}, $\mathcal P^G\simeq Z(\mathcal P)$.
Since this is pointed, every $g\in G$ admits a $G$-equivariant structure.
Transport it along the coherent isomorphism to the pulled-back action.
Its restriction to $H$ is then a character of $H$, since $g$ is
simple and the restriction of the action is trivial. Its inverse extends to a
character of $G$, so twisting gives a structure trivial on $H$, which
descends to $K$. The resulting $K$-equivariant structures on $g$ form a
torsor under $\widehat K$. This yields $nt$ invertibles in $\cC^K$.
Their group $E$ is abelian since inflation embeds it in the group of
invertibles of $Z(\mathcal P)$.

The noninvertibles form one free $K$-orbit, so their sum underlies a
unique simple $R$ in $\cC^K$. Indeed induction gives this object, and the equivariant structure identifies
the multiplicity spaces along the orbit with no stabilizer condition.
The object $R$ is self-dual and each invertible occurs once in $R^2$.
Since $d^2=a+atd$, its dimension satisfies
$(td)^2=s+s(td)$ for $s=at^2$. Hence the remaining multiplicity in
$R^2$ is $s$. The equivariant units $L=\widehat K$ give a central
Tannakian subcategory, and de-equivariantization recovers $\cC$
\cite[Theorem~4.18 and Proposition~4.19]{DGNO}.

Conversely, take $(\mathcal N,L)$ and set $K=\widehat L$,
$t=|L|$, $n=s/t$ and $a=s/t^2$. Here $a$ is an integer since
$L\subseteq L^\perp$ and $|L^\perp|=s/t$. The central functor
$\operatorname{Rep}(K)\to\mathcal N$ is fully faithful on underlying
objects. Thus de-equivariantization gives a fusion category $\cC$
with $\mathcal N\simeq\cC^K$ over $\operatorname{Rep}(K)$
\cite[Theorem~4.18, Proposition~4.19 and Remark~4.21]{DGNO}.
Let $U:\mathcal N\to\cC$ denote forgetting equivariance. For
$V,W\in\mathcal N$ the character decomposition of the $K$-action on
morphisms gives
\[
 \dim\Hom_{\cC}(UV,UW)
   =\sum_{\chi\in L}\dim\Hom_{\mathcal N}(V,\chi W).
\]
Thus the $Uz$ for $z\in E$ form a group $G=E/L$ of invertibles.
None occurs in $UR$. Its simple constituents form one $K$-orbit, since
distinct orbits would give equivariant summands of $R$.

To exclude multiplicity, consider the $K$-action on
$D=\operatorname{End}_{\cC}(UR)$. Each character space is a line,
and every nonzero vector on that line is invertible, since it comes
from an isomorphism $R\to\chi R$. Choose a self-duality
$f:R\to R^*$ in $\mathcal N$. The linear anti-automorphism
$x\mapsto (Uf)^{-1}x^*(Uf)$ of $D$ is $K$-equivariant by compatibility
of dualization with tensor functors. Here $x^*$ is the categorical
dual. In particular this transpose is scalar on each character line.
For nonzero homogeneous $x,y$ we have $xy=\lambda yx$ since the two
products have the same character. Transposition gives
$yx=\lambda xy$, hence $\lambda^2=1$. Moreover $x^t$ is scalar, so
$\lambda^t=1$. Oddness forces $\lambda=1$ and $D$ is commutative.

It follows that $UR$ is multiplicity-free with $\dim D=t$
constituents, on which $K$ acts freely. All simples have been
accounted for, since induction contains its argument after forgetting.
Duality is a $K$-equivariant involution of this orbit, hence trivial
by oddness and transitivity. With $d_R=\FPdim(R)$ the common
Frobenius--Perron dimension $\delta$ of these $t$ simples satisfies
\[
 \delta=d_R/t,\qquad \delta^2=a+n\delta .
\]
It is irrational since $s^2+4s\equiv5\pmod8$. For any such simple
$M$, comparing the rational and irrational parts of $\FPdim(M^2)$
shows that its $G$-stabilizer has order $a$, and that the total
noninvertible multiplicity is $n$, an odd number. Its $G$-orbit has
size $n/a=t$, as required.

The perfect pairing $\beta$ induces a surjection $E/L\to\widehat L$,
$Uz\mapsto\beta(z,-)|_L$, with kernel $L^\perp/L$.
Lemma~\ref{lem:lift-inner} identifies the associated autoequivalence
with conjugation by $Uz$. This conjugation translates the noninvertibles
by twice the class of $Uz$ in $G/H$, so it fixes $M$ precisely for
$Uz\in H$. Freeness gives $H=L^\perp/L$. The unique monoidal
isomorphisms recover the conjugation action coherently.

An equivalence of the original categories preserves the intrinsic
quotient $G/H$ and intertwines the conjugation actions by uniqueness.
Conversely, a tensor equivalence preserving $L$ preserves the central
subcategory, since the central lifts are unique. It transports its
regular algebra up to isomorphism, by uniqueness of the free transitive
$K$-set. Thus it induces a tensor equivalence of the
de-equivariantizations. This proves the asserted bijection.

Finally $\cC$ has a spherical structure by the Galois reduction in
Section~\ref{sec:odd-branch}, and its pivotal structure is unique.
The $K$-action therefore preserves it. The induced spherical structure
on $\mathcal N$ is again unique, since $R$ occurs in $R^2$ and generates
$\mathcal N$. The invertibles on either side have spherical dimension
one by oddness and the spherical dimension of $R$ is $t$ times that of
$\rho$. Positivity is therefore equivalent on the two sides.
\end{proof}

\subsection{The pointed center and tensor autoequivalences}

\begin{corollary}\label{cor:lift-center}
Write $\mathcal P=\cC_{\rm pt}$. There are a tensor equivalence and a
braided equivalence, respectively,
\begin{align*}
 Z_{\mathcal P}(\cC)&\simeq Z(\cC)_{\rm pt}\boxtimes\mathcal N,\\
 Z(\mathcal P)&\simeq Z(\cC)_{\rm pt}\boxtimes
                      \bigl(Z(\mathcal N)_{\rm pt}\bigr)^{\rm rev}.
\end{align*}
Here ${\rm rev}$ reverses the braiding. Under the second equivalence
the permutation $\iota$ of Proposition~\ref{prop:branching} is the identity
on the first factor and inversion on the second.
\end{corollary}

\begin{proof}
Inflation along $G\to K$ embeds $\mathcal N$ fully faithfully in
$\cC^G\simeq Z_{\mathcal P}(\cC)$. Let $\widetilde H$ be the image of
$Z(\cC)_{\rm pt}$ under restriction. Its objects are central in the
relative center. In fact their half-braidings in $\cC$ respect the
relative structures by naturality for each relative half-braiding.

A $G$-equivariant structure on $V$ gives maps $gV\to Vg$.
We take their inverses as relative half-braidings. For an inflated
object, the map at $h\in H$ from $hV$ to $Vh$ is the half-braiding
of the central lift of $h$, by the uniqueness of the trivialization of
$\operatorname{Ad}_h$. Hence the pointed part of the inflated image
centralizes $\widetilde H$ inside $Z(\mathcal P)$. Their intersection
is trivial by nondegeneracy of $\widetilde H$. Multiplication thus gives
a fully faithful tensor functor from $\widetilde H\boxtimes\mathcal N$
into the relative center. Indeed for $h,h'\in\widetilde H$ and simple
$V,V'$ in the inflated image, the space of morphisms from $hV$ to
$h'V'$ identifies by rigidity with $\Hom((h')^*h,V'V^*)$, which vanishes
unless $h=h'$. The dimensions agree since $at=n$.

For $z,f\in E$, let $g$ be the image of $z$ in $G$.
Theorem~\ref{thm:lift} identifies $k_z$ with $\bar g$. The monoidal
isomorphism of Lemma~\ref{lem:lift-inner} is the unique one used in
inflation. Formula~\eqref{eq:lift-half} thus identifies $c_{z,f}$ in
$Z(\mathcal N)$ with the inverse of the relative half-braiding of $f$
at $g$. This gives the reverse braiding in the second equivalence.
Finally $\iota$ fixes exactly $\widetilde H$ and preserves monodromy.
It preserves the second factor, where $x\iota(x)$ is fixed and hence
trivial. This proves the assertion about $\iota$.
\end{proof}

\begin{corollary}\label{cor:lift-metric}
For the positive spherical realization, let $q_{\mathcal N}$ be the
twist on $E$ in $Z(\mathcal N)$. The positive block $I_+$ of the
nonpointed factor of $Z(\cC)$ has metric group
$(E,q_{\mathcal N}^{-1})$. In particular, the first metric group can
be read off from the marked near-group category before computing this
block of the modular matrices.
\end{corollary}

\begin{proof}
For $x\in E\setminus\{0\}$, the two rows $(0,x)$ and $(0,-x)$ of the
branching matrix lie in a two-cycle of $\iota$ by
Corollary~\ref{cor:lift-center}. They have a unique common column
$Y_{[x]}$ of dimension $1+b$. Its dual gives the same pair of rows,
so $Y_{[x]}$ is self-dual. The odd pointed factor has no nonidentity
self-dual label, hence $Y_{[x]}$ belongs to the nonpointed factor.
The $(s-1)/2$ columns thus obtained exhaust $I_+$. Intertwining the
twist and the unnormalized modular matrix as in
Proposition~\ref{prop:branching} gives
\[
 \theta_{Y_{[x]}}=q_{\mathcal N}(x)^{-1},\qquad
 \widetilde S_{Y_{[x]},Y_{[y]}}
    =(1+b)\bigl(\beta(x,y)+\beta(x,y)^{-1}\bigr).
\]
Indeed the column of $R^{\mathsf t}$ at $(0,y)$ is the single basis
vector at $Y_{[y]}$, while its row at $Y_{[x]}$ has the two entries
at $(0,\pm x)$. Thus the functions $p_{[x]}$ in \eqref{eq:p-law}
are the sums of a character of $E$ and its inverse. Their multiplication
is precisely the pair $([x+y],[x-y])$, as required.
\end{proof}

\begin{corollary}\label{cor:lift-auto}
Write $\operatorname{Aut}_{\otimes}$ for tensor autoequivalences modulo
monoidal isomorphism, and use $(\mathcal N,L)$ to indicate the stabilizer
of the subgroup. There is a split exact sequence
\[
 1\longrightarrow K\longrightarrow
 \operatorname{Aut}_{\otimes}(\cC)\longrightarrow
 \operatorname{Aut}_{\otimes}(\mathcal N,L)\longrightarrow 1 .
\]
The kernel consists of the inner autoequivalences. Fixing the isomorphism
class of any noninvertible simple gives a complement to this kernel.
\end{corollary}

\begin{proof}
Each tensor autoequivalence of $\cC$ acts on $K=G/H$ and intertwines
the conjugation actions by unique monoidal isomorphisms. Equivariantizing
gives the displayed map. Conversely let $F$ preserve the marked subgroup
and let $A$ be the regular algebra of $\operatorname{Rep}(K)$ in
$Z(\mathcal N)$. The induced braided equivalence preserves this Tannakian
subcategory, so there is an algebra isomorphism $F(A)\simeq A$. Such a
choice induces a tensor autoequivalence on $A$-modules. First reindex
the $K$-action by the induced automorphism of the group of right
translations of $A$. The chosen algebra isomorphism then identifies
the central functors over $\operatorname{Rep}(K)$. Equivariantizing
the resulting functor recovers $F$ by naturality of
\cite[Proposition~4.19]{DGNO}. The intertwining is the one above since
$K$ acts faithfully on the orbit and the monoidal isomorphisms are unique.

The equivariantization of an autoequivalence of $\cC$ comes with
its own identification of the regular algebras. Using this identification
in the reverse construction recovers the original autoequivalence.
Thus if $F$ is tensor isomorphic to the identity, the only remaining
choice in this reconstruction is an algebra automorphism of $A$. These are
the translations by $K$, inducing the given $K$-action on $\cC$.
Conversely $T_k$ induces the identity class on $\cC^K$ by the equivariance
maps $u_k$. This gives exactness. The inner subgroup acts freely and
transitively on the noninvertible simples, so the stabilizer of any one
of them maps isomorphically onto the quotient.
\end{proof}

\subsection{The associator on the invertible objects}
\label{sec:lift-associator}

Suppose $\mathcal P\simeq\operatorname{Vec}_G^\omega$, with associator
$\omega(i,j,k)$ from $(ij)k$ to $i(jk)$. In Corollary~\ref{cor:lift-center}
the two factors of $Z(\mathcal P)$ forget to $H\hookrightarrow G$ and
$E\twoheadrightarrow G$ respectively. Thus the canonical Lagrangian
of objects supported at the identity is
\[
 \{(-(z+L),z):z\in L^\perp\}\ \subseteq\ (L^\perp/L)\times E.
\]
The marked metric group recovers the pointed tensor category, since
taking modules over the regular algebra of this Lagrangian recovers
$\mathcal P$. Equivalently, one can use
$\mathcal P^G\simeq Z(\mathcal P)$ and de-equivariantize by the
equivariant units.

For the restriction of $\omega$ to a cyclic subgroup there is an
explicit formula. Let $g=z+L$ have order $r$ in $G=E/L$.
Then
\begin{equation}\label{eq:lift-conductor}
 \prod_{j=0}^{r-1}\omega(g,jg,g)=q_{\mathcal N}(z)^{-r}.
\end{equation}
Indeed, write $c(j)$ for the scalar half-braiding of $(0,z)$ with
$jg$. Its axiom gives $c(j+1)=c(j)c(1)/\omega(g,jg,g)$, since the
other two associators cancel. Multiplying and using
$c(1)=q_{\mathcal N}(z)^{-1}$ proves the formula. Changing the lift
by $l\in L$ does not change the right hand side since
$\beta(z,l)^r=\beta(rz,l)=1$.

\begin{corollary}\label{cor:lift-cyclic}
Suppose $G=C_n$ is cyclic, $n=at$, and $o$ is the order of
$[\omega]\in H^3(C_n,\C^\times)$. Then
\[
 o\mid t,\qquad \gcd(a,t/o)=1,\qquad
 E\simeq C_{t/o}\times C_{no}.
\]
In particular, $E$ is cyclic exactly when $o=t$. For fixed $a,t$,
the realizations with cyclic $G$ and $o=t$ correspond bijectively
to near-group categories of type $(C_{at^2},at^2)$.
If every prime divisor of $t$ divides $a$, this covers every
realization with cyclic $G$.
\end{corollary}

\begin{proof}
Put $\zeta_j=\exp(2\pi i/j)$. For a chosen generator of $C_n$ we can
represent $\omega$ by
\[
 \omega(i,j,k)=\zeta_n^{u i\lfloor(j+k)/n\rfloor}
 \qquad (0\le i,j,k<n).
\]
Indeed the product on the left of \eqref{eq:lift-conductor} is invariant
under coboundaries and takes the $n$ distinct values $\zeta_n^u$ on
these cocycles. The cyclic resolution gives $H^3(C_n,\C^\times)=C_n$,
so $o=n/\gcd(n,u)$. In $Z(\mathcal P)$ take the character $y$ with
value $\zeta_n$ at the generator and a lift $x$ of this generator.
They generate its group of invertibles. The monodromy of $x$ with
$y$ is $\zeta_n$, and that with $nx$ is $q(x)^{2n}=\zeta_n^{2u}$
by the same half-braiding calculation. Thus $ny=0$ and $nx=2u y$.
These relations present a group of order $n^2$. Its invariant
factors are $n/o$ and $no$, since $n$ is odd.

By Corollary~\ref{cor:lift-center},
$C_{n/o}\times C_{no}\simeq C_a\times E$. At a prime $p\mid a$,
the exponent $v_p(a)$ of the cyclic direct summand must be one of
$v_p(n/o),v_p(no)$. It must in fact equal $v_p(n/o)$, since
$v_p(a)\le v_p(n)$ and equality with $v_p(no)$ forces $p\nmid o$.
At all other primes $v_p(o)\le v_p(t)$ follows from $o\mid n$.
This proves both arithmetic restrictions and the formula for $E$.

Conversely a cyclic metric group of order $at^2$ has a unique subgroup
of order $t$, which is isotropic. Apply Theorem~\ref{thm:lift}. For a
generator $z$ with $q_{\mathcal N}(z)=\zeta_{at^2}^{\kappa}$,
\eqref{eq:lift-conductor} gives $u\equiv-a\kappa\bmod n$ relative to
$g=z+L$. In particular $o=t$. The last assertion now follows from
$\gcd(a,t/o)=1$.
\end{proof}

For example, when $G=C_9$ and $|H|=3$, every realization has pointed
associator of order three. The tensor equivalence classes in this case
are indexed by those of near-group categories of type $(C_{27},27)$.

\section{Fusion categories with two simple dimensions}\label{sec:two}

The support calculation was made in the full category. The center
calculation concerned its adjoint subcategory. Here we pass back to the
full category, including nonsplit extensions.

\begin{lemma}\label{lem:passage}
Suppose $\mathcal D\subset\cC$ is a unitarizable fusion subcategory
stable under conjugation by the invertibles $G$ of $\cC$. If each
simple of $\cC$ is $Xg$ for some $X\in\mathcal D$ and $g\in G$, then
$\cC$ is unitarizable.
\end{lemma}
\begin{proof}
Let $\mathcal P=\cC_{\rm pt}$. The category $\mathcal E$ of objects
of $\mathcal D$ equipped with a half-braiding with $\mathcal P$ is
equivalent to $\mathcal D^G$ under the inner action
\cite[Proposition~6.1]{GSY}. Indeed, moving an invertible from
one side of an object to the other is the same as identifying the
conjugate with the object. The half-braiding axiom is the equivariance
identity. This works without trivializing the associator of
$\mathcal P$, since the scalar ambiguity in multiplying three
invertibles cancels against its dual in conjugation.

Transport this action to a unitary model of $\mathcal D$.
By Reutter's theorems \cite[Theorems~1 and~2]{Reu}, each functor
can be replaced by a unitarily tensor-structured $*$-equivalence and
the transported action isomorphisms are unitary. Thus the
equivariantization is unitarizable. Explicitly, restrict to objects
whose equivariance maps are unitary. The morphism spaces are closed
under adjoints. Every equivariant structure $u_g:T_g X\to X$ becomes
unitary after a change of inner product, since the positive invertible
endomorphism
\[
 h=\sum_{g\in G}(u_g^{-1})^*u_g^{-1}
\]
satisfies $u_k^*h u_k=T_k(h)$ by reindexing the sum. Conjugating by
$h^{1/2}$ makes the maps unitary.

The pointed category $\mathcal P$ is unitarizable, since a positive
real group cocycle of a finite group is a coboundary in positive
real coefficients. There is a tensor functor
\[
 \mathcal E\boxtimes\mathcal P\longrightarrow\cC,\qquad
 ((X,c),g)\longmapsto Xg .
\]
Its tensorator moves $g$ past the next factor $Y$ by the inverse of
$c_{Y,g}$. The two half-braiding identities give the tensorator
pentagon. The forgetful functor $\mathcal E\to\mathcal D$ is dominant,
by induction $\bigoplus_g T_gX$, so the displayed functor is dominant.
The conclusion follows from \cite[Lemma~3.6]{Chen}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
In the integral case $\cC$ has its canonical positive spherical
structure by \cite[Propositions~8.23--8.24]{ENO}. The center is
integral, since its forgetful functor preserves Frobenius--Perron
dimensions. Its global dimension is the square
of an odd integer. The center has finite braid images by
\cite[Theorem~1.1]{Sun}. It is unitarizable by
\cite[Corollary~8.8]{GRR}, and the forgetful functor
is dominant. Thus \cite[Lemma~3.6]{Chen} applies.

Suppose now that the common noninvertible Frobenius--Perron dimension
$d$ is not an integer. The group $G$ of invertibles acts transitively
on the noninvertible simples \cite[Lemma~2.6]{Sch}. In fact for
two such objects $X,Y$ in distinct orbits the product $YX^*$ would
have no invertible summand, giving $d^2\in d\Z$. Write $H$ for a
stabilizer, $a=|H|$ and $t=[G:H]$. The product $XX^*$ contains
precisely the elements of the stabilizer among the invertibles, each
once. Thus $d^2=a+kd$ for a nonnegative integer $k$.
For $k=0$ the total dimension is $2at$, contrary to odd norm.
Otherwise the total dimension $t(a+d^2)$ is quadratic, with norm
$t^2a(k^2+4a)$. Hence $a,t,k$ are all odd.

Propositions~\ref{prop:odd-support-pattern} and
\ref{prop:inverted-subgroup} now apply. With their notation, let
$r=|S_0|$ and let $A$ be the preimage of $S_0$ in $G$.
The adjoint subcategory $\mathcal D$ has invertible group $A$
and precisely $r$ noninvertible simples, all self-dual. Their common
stabilizer is $H$, and their common multiplicity in $\rho^2$ is $a$.
Section~\ref{sec:odd-branch} proves that $A$ is abelian and
that $\mathcal D$ is unitarizable whenever $\cC$ is pseudo-unitary.
There is also a direct way to obtain the unitarity assertion here.
By Theorem~\ref{thm:lift} the near-group cover of $\mathcal D$
is pseudo-unitary. Chen's Theorem~A \cite{Chen} unitarizes it, and
the dominant forgetful functor from the equivariantization gives
unitarizability of $\mathcal D$ by \cite[Lemma~3.6]{Chen}.
This route uses the structure assertion of Theorem~\ref{thm:minimal}
and avoids the Hodge argument in Section~\ref{sec:odd-data}.

Pseudo-unitarity passes to fusion subcategories by restriction
of the positive spherical structure. Every component for the
$G/A$-grading contains an invertible. Explicitly, $g$ and $g\rho$
have degree $gA$, as $\tau$ is the identity modulo $S_0$ and the
summands of $\rho^2$ have degree one. This grading is universal
since its neutral component is $\cC_{\rm ad}$. Lemma~\ref{lem:passage}
applies. Conversely a unitary model is pseudo-unitary.

Finally $k=ar=|A|$, and the marked category of Theorem~\ref{thm:lift}
for $\mathcal D$ has $|E|=ar^2$ and $|L|=r$. The Galois reduction of
Section~\ref{sec:odd-indicator} and the preceding argument give the
last assertion.
\end{proof}

\section{The near-group double at odd order}\label{sec:odd-neargroup-data}

We specialize to a pseudo-unitary near-group category $\mathcal N$ of
type $G+n$, where $G$ is abelian of odd order $n$ and $x$ is the
noninvertible simple. Put $d=\dim x$, so $d^2=n(1+d)$.
Write $q(g)$ for the twist of the central lift of $g$ and
$\beta_q(g,h)=q(g+h)/(q(g)q(h))$ for its polarization. Set
$\kappa(g,h)=\beta_q(g,h/2)$. Thus $\kappa(g,g)=q(g)$.
For $n>1$ we identify the prescribed bicharacter in a unitary
model, available by \cite[Theorem~A]{Chen}. We use the
half-braiding $c_{g,V}:gV\to Vg$. In Izumi's notation
\cite[(3.21)--(3.22) and \S7]{Izu}, $\alpha_h\rho=\rho$,
$c_{g,\rho}$ is a nonzero scalar multiple of $U(g)$ and
$\alpha_h(U(g))=\overline{\chi_h(g)}U(g)$. Thus
\[
 c_{g,\rho}=c_{g,\alpha_h\rho}
            =\alpha_h(c_{g,\rho})c_{g,h}
 \quad\Longrightarrow\quad c_{g,h}=\chi_h(g)=\chi_g(h).
\]
The positive spherical structure gives $q(g)=c_{g,g}$.
Polarization yields $\beta_q(g,h)=\chi_g(h)^2$, so
$\kappa(g,h)=\chi_g(h)$. This is the convention of
\cite[(4.49)--(4.50)]{EG14}. In comparing with
\cite[Definition~3.1]{GI} we take
$S^{\rm GI}_{ij}=S_{i^*,j}/\dim\mathcal N$ on the center
and leave $T$ unchanged. Only the pointed factor is affected
by dualizing the first index.

For any quadratic form $u$ on a finite
abelian group $A$ put $\mathcal G(u)=|A|^{-1/2}\sum_{a\in A}u(a)$.

\begin{corollary}[Explicit form of Theorem~\ref{thm:GI}]\label{cor:odd-ng-data}
The modular data of $Z(\mathcal N)$ satisfy the odd-order case of
Grossman and Izumi's Conjecture~3.7 \cite{GI}, the polarization
form of Evans and Gannon's Conjecture~2 \cite{EG14}.
There is a metric group $(L,u)$ of order $n+4$, with
$\mathcal G(q)\mathcal G(u)=-1$, such that the two involutive
metric groups in \cite[Definition~3.1]{GI} are
\[
 \begin{array}{c|c|c}
    \text{group}&\text{quadratic form}&\text{involution}\\ \hline
    G\times G & (k,l)\mapsto\kappa(k,l)&(k,l)\mapsto(l,k)\\
    G\times L & (m,z)\mapsto q(m)u(z)&(m,z)\mapsto(m,-z).
 \end{array}
\]
In the notation of \cite[Figure~1, Proposition~4.8 and \S4.3]{SWY},
for $k=1$ we have $J=(L\setminus\{0\})/\{\pm1\}$, all $m_j=1$,
and $Z_{[z]}$ is self-dual for every $[z]\in J$. Moreover
\begin{align*}
 \eta_{[z]}&=u(z),\\
 S_{[z],[w]}&=-d\bigl(\beta_u(z,w)+\beta_u(z,w)^{-1}\bigr),\\
 J_{[z],[w]}&=J\setminus\{[z+w],[z-w]\},\qquad
 m_{[z],[w],j}=1\quad(j\in J_{[z],[w]}).
\end{align*}
Here $S$ is unnormalized and a zero argument is ignored in the
set difference.
\end{corollary}

\begin{proof}
Schopieray, Wang and Yu give the pointed splitting, the labels outside
$J$ and the first block in \cite[Proposition~4.2, Corollary~4.3,
(40)--(41)]{SWY}. Their dimension $1+d$ is our $b$. We can
apply Theorem~\ref{thm:minimal} here independently of the general
restriction argument of Section~\ref{sec:odd-branch}. Indeed the
adjoint factor has dimension $D=n(n+4)b$ and trivial group of
invertibles. Its labels in $J$ have dimensions $m_jd$, where
$d^2=nb$. Their codegrees are $(n+4)/m_j^2$, hence rational.
The first block has codegree $n$, leaving just $D,D/b^2$
irrational. The twist order is odd by the norm condition.
By Theorem~\ref{thm:minimal}, the adjoint factor has $(n+3)/2$
labels of dimension $b-1=d$, and all its other labels have
dimensions $1,b,b+1$. Thus every object in their remaining family
has $m_j=1$, without the divisor restriction in
\cite[Corollary~4.5 and Note~4.6]{SWY}.
The multiplicity assertion also appears in
\cite[Proposition~4.4]{Chen}. For $n>1$ the two blocks in Theorem~\ref{thm:metric-pair} have
metric groups $(G,q^{-1})$ and $(L,u)$. The identification of the
first follows from \cite[(40)--(41)]{SWY} and the twists
$q(g)^{-1}$ there. Indeed the sum of a character and its inverse
obeys the sum-and-difference product in \eqref{eq:p-law}.
The Gauss-sum relation now gives
$\mathcal G(u)=-\overline{\mathcal G(q)}$. Formula
\eqref{eq:triple} gives the stated coefficients inside $J$.
For $n=1$ the two Fibonacci factors have opposite twists since
$B$ occurs in the induction of the unit and has twist one. The
same formulas hold with $L=\Z/5\Z$ and $u(z)=\exp(4\pi i z^2/5)$,
by the two Fibonacci matrices.

In the first triple the change of variables
$(m,v)\mapsto(m+v,m-v)$ gives the orthogonal product of $(G,q)$
with trivial involution and $(G,q^{-1})$ with inversion.
The second triple is already an orthogonal product with the same
fixed factor. Splitting off $(G,q)$ by \cite[Lemma~3.2]{GI}
leaves the two blocks just computed. The normalization constants
in \cite[Definition~3.1]{GI} are
\[
 \frac1n=\frac{d+2}{\dim\mathcal N},\qquad
 \frac1{\sqrt{n(n+4)}}=\frac d{\dim\mathcal N}.
\]
This also identifies the two unit-sector rows. In Evans and Gannon's
notation the four types of labels correspond to
\[
 \mathfrak a_m=(m,\one),\quad
 \mathfrak b_m=(m,B),\quad
 \mathfrak c_{m+v,m-v}=(m,[v]_+),\quad
 \mathfrak d_{m,z}=(m,[z]_-).
\]
For the family obtained by equivariantizing their untwisted cyclic
Haagerup--Izumi examples, this identification was given by
Gannon, Schopieray and Yadav \cite[Corollary~6.6]{GSY}.
\end{proof}

\paragraph{Conjugate spherical structures.}
For a complex realization the spherical structure is unique, since
$x^2$ contains every simple and every tensor automorphism of the
identity is trivial. Existence follows from
Lemma~\ref{lem:positive-model} by transport. Write
$d=(n+\varepsilon\sqrt{n(n+4)})/2$ for its spherical dimension.
For either sign $\varepsilon$ the same description holds after
replacing the second normalization constant by
$\varepsilon/\sqrt{n(n+4)}$ and the product of the two normalized
Gauss sums by $-\varepsilon$. Indeed an automorphism taking the
positive model to the given realization carries $\sqrt{n(n+4)}$
to $\varepsilon\sqrt{n(n+4)}$. Applying it to the product of
the two \emph{unnormalized} Gauss sums gives the stated sign.
The original normalization in \cite{GI} is the positive case.

\paragraph{The polarization in the last block.}
In the convention of \cite[Definition~3.1]{GI}, where the pointed
matrix uses the conjugate polarization, the last block of the
\emph{normalized} matrix is
\[
 S_{\mathfrak d_{m,z},\mathfrak d_{m',w}}
 =-\frac{d}{\dim\mathcal N}\,
    \overline{\beta_q(m,m')}
    \bigl(\beta_u(z,w)+\beta_u(z,w)^{-1}\bigr).
\]
The display in \cite[Proposition~7(b), arXiv version, p.~47]{EG14}
uses the half-pairings here. With its definitions, both pairings
in that entry require squares. The first is forced by the action of
$\mathfrak a_m$ and \cite[(4.50)]{EG14}. The second is forced by
balancing, as in \eqref{eq:quadratic-recovery}. The twists use the
original forms. This convention also gives $\tau_j=-2m$ for
$j=(m,[z])$ in \cite[(4.57)]{EG14}.

One can also see the first square directly from orthogonality.
Put $\lambda=n(d+2)$. For $z\ne0$ the Hermitian inner product
of the printed rows $\mathfrak a_g$ and $\mathfrak d_{m,z}$ is
\[
 \frac{nd^2}{\lambda^2}
     \bigl(\delta_{m,2g}-\delta_{m,g}\bigr)
 =\frac{\delta_{m,2g}-\delta_{m,g}}{n+4}.
\]
The first two label families give the negative term and the third
gives zero. For the last, the sum over $[w]$ of a nontrivial
character at $w$ plus its inverse is $-1$. For $n=3$ and
$g=m\ne0$ the result is $-1/7$. In the same example with
$u(z)=\exp(2\pi i z^2/7)$ the second square changes the cosine at
$z=w=1$ from $\cos(2\pi/7)$ to $\cos(4\pi/7)$, as required by
balancing.

\subsection{Indicators and the Sylow 3-subgroups}\label{sec:metric-3}

Write $\mathcal G_r(f)=|A|^{-1/2}\sum_{a\in A}f(a)^r$ for a
quadratic form $f$ on $A$, with the normalization independent of
$r$. The following indicator formula of Tucker
\cite[Theorem~4.8]{Tucker} now holds without a modular-data hypothesis.
Tucker writes his forms additively. Our diagonal forms are the
exponentials of twice his forms. In the notation of Corollary~\ref{cor:odd-ng-data},
\begin{equation}\label{eq:tucker-unconditional}
  \nu_r(x)=\tfrac12\bigl(|G[r]|+\mathcal G_r(q)\mathcal G_r(u)\bigr)
  \qquad (r\ge1),
\end{equation}
where $G[r]=\{g:rg=0\}$. Indeed, every noninvertible central
simple contains $x$ once on forgetting. In the indicator formula,
summing first over the adjoint factor gives
\[
 b+\frac{b+1}{2}\bigl(\sqrt n\,\overline{\mathcal G_r(q)}-1\bigr)
  +\frac{d}{2}\bigl(\sqrt{n+4}\,\mathcal G_r(u)-1\bigr).
\]
Multiply by $\sqrt n\,\mathcal G_r(q)$ and divide by $n(b+1)$.
The result follows from
$|\mathcal G_r(q)|^2=|G[r]|$ \cite[Lemma~4.10]{SWY}
and $(b+1)\sqrt n=d\sqrt{n+4}$.

The obstruction in \cite[Lemmas~3.8--3.9 and Remark~3.10]{GI} now gives
a restriction on both groups in Theorem~\ref{thm:metric-pair}.
We spell out the determinant condition when the $3$-rank is two.

\begin{corollary}\label{cor:metric-3}
For $s\ge3$, both $H_+$ and $H_-$ have $3$-rank at most two.
If one of them, $H_\varepsilon$ with $\varepsilon\in\{1,-1\}$,
has $3$-rank two, write $|H_\varepsilon|=3^{j+k}c$ with $3\nmid c$
and diagonalize its $3$-primary part as
\[
 \Z/3^j\Z\oplus\Z/3^k\Z,\qquad
 (x,y)\longmapsto\exp\bigl(2\pi i(u x^2/3^j+v y^2/3^k)\bigr).
\]
Then
\[
 \left(\frac{uv}{3}\right)=-\varepsilon\left(\frac{c}{3}\right).
\]
\end{corollary}
\begin{proof}
Grossman and Izumi's indicator identity \cite[\S3.1, Lemma~3.9]{GI}
in the case of trivial fixed subgroup gives
\[
 1=\nu_3(B)=\frac14
    \left|\mathcal G_3(q_+)+\mathcal G_3(q_-)\right|^2 .
\]
Indeed the rotation acts on a one-dimensional space since
$[B^2:B]=1$, so the absolute value of its trace is one.
The squared absolute Gauss sums are $|H_\pm[3]|$, and at most one
exceeds one since the orders differ by four. The triangle inequality
gives the rank bound. In rank two the two summands have lengths
$3$ and $1$, so they have opposite arguments.

Put $M=|H_{-\varepsilon}|=3^{j+k}c+4\varepsilon$.
Using the opposite normalized Gauss sums at $r=1$ gives
\[
 \frac{\mathcal G_3(q_\varepsilon)}{\mathcal G_1(q_\varepsilon)}
    =3\left(\frac{3}{M}\right).
\]
Here and below a composite odd denominator denotes a Jacobi symbol.
On the factor of order $c$ the corresponding ratio is
$\left(\frac3c\right)$. On the cyclic factor of order $3^j$
it is $\sqrt3\,i(-1)^j\left(\frac u3\right)$, by the odd cyclic
Gauss sum formula, and likewise with $k,v$ on the other factor.
Multiplying gives
\[
 -(-1)^{j+k}\left(\frac{uv}{3}\right)
       \left(\frac3c\right)=\left(\frac3M\right).
\]
Quadratic reciprocity gives
$\left(\frac3M\right)\left(\frac3c\right)
=(-1)^{j+k}\varepsilon\left(\frac c3\right)$,
as required.
\end{proof}

For the categories of Section~\ref{sec:odd-branch}, the group $E$
of the near-group cover maps onto $G$. Since $E$ is the first
metric group by Corollary~\ref{cor:lift-metric}, the $3$-rank of
$G$ is at most two. For a trivial pointed associator,
Corollary~\ref{cor:lift-center} gives the sharper bound
\[
  2\operatorname{rk}_3(G)
  =\operatorname{rk}_3(H)+\operatorname{rk}_3(E)
  \le \operatorname{rk}_3(H)+2 .
\]
This uses $Z(\operatorname{Vec}_G)_{\rm pt}$ with group
$G\times\widehat G$. For $H=1$ it gives the obstruction of
\cite[Corollary~3.11]{GI}, now with the odd-order hypothesis of
their conjecture proved. In this last case the obstruction also
follows from the Haagerup--Izumi center formula of \cite[Theorem~5.1]{GSY}.

For a nontrivial pointed associator the bound two can be attained
even when $H=1$. Take the near-group category of
Lemma~\ref{lem:lift-RW} for the pair $(9,9)$ and the Lagrangian
subgroup $3E$ of $E=C_9\times C_9$. The quotient is $C_3^2$.
The pointed class on the cyclic subgroup generated by the image
of $(1,0)$ has value $\exp(-2\pi i/3)$ by
\eqref{eq:lift-conductor}. Thus the restriction on the associator
in the sharper bound is essential.

\section{Cyclic Haagerup--Izumi associators}
\label{sec:lift-existence}

The untwisted cyclic family is given in \cite[Theorem~A]{GSY} and
\cite{Huang}. Evans and Riesen \cite[\S6.8]{ER} construct spherical
examples with pointed associator of full order. We include every
intermediate order, also when it shares primes with its complementary
divisor. The generator of the cyclic group will be fixed, so we can
specify the cohomology class itself.

\begin{theorem}\label{thm:lift-all}
For every odd $t$ and every class $\xi\in H^3(C_t,\C^\times)$
there exists a unitary Haagerup--Izumi category for $C_t$ whose
pointed associator represents $\xi$.

More generally, let $G=C_n$ with $n=at$ odd and $|H|=a$ a square.
The classes in $H^3(C_n,\C^\times)$ realized by unitary categories
with fusion rules \eqref{eq:odd-rules} and $m=a$ are exactly those
whose orders $o$ satisfy
\[
 o\mid t,\qquad \gcd(a,t/o)=1 .
\]
\end{theorem}

We record the form of the input from Radchenko and Wheeler that we
will use. It is important to retain the pairing, since the abstract
group of invertibles alone does not specify the isotropic subgroups.

\begin{lemma}\label{lem:lift-RW}
For positive odd $A\mid B$ there is a near-group category
of type $(C_B\times C_A,AB)$ whose central self-braiding form is
\[
 q_{\mathcal N}(x,y)=\exp\bigl(2\pi i(x^2/B-y^2/A)\bigr).
\]
\end{lemma}

\begin{proof}
Apply \cite[\S4.3, Proposition~10 and \S5.4, Theorem~12]{RW}
with the matrix following their Proposition~10,
\[
 \gamma=\begin{pmatrix}AB+1&A\\ B&1\end{pmatrix}.
\]
Its trace is $AB+2$, its lower left entry is positive and its
lower right entry is one. For $AB=1,3$ the additional identity
of \cite[Remark~3]{RW} follows from their Theorem~2, equation~(4),
with the positive choice of sign.
The row lattice $\Z^2(\gamma-1)$ is generated by $(B,0)$ and $(0,A)$.
The bicharacter in \cite[\S4.3]{RW} on the quotient is
\[
 b_\gamma((x,y),(X,Y))
   =\exp\bigl(2\pi i(-xX/B+yY/A)\bigr).
\]
To check its relation to the center, write $\alpha_g,\rho$ for the
generating endomorphisms of \cite[\S5.4]{RW}. They satisfy
$\alpha_g\rho=\rho$, $\rho\alpha_g=\operatorname{Ad}(U_g)\rho$ and
$\alpha_h(U_g)=b_\gamma(h,g)U_g$ by their equation (47) and the
compositions following it. The half-braiding of the central lift of
$\alpha_g$ at $\rho$ is a nonzero multiple of $U_g$ by simplicity.
At $\alpha_h\rho=\rho$ the half-braiding axiom now gives
\[
 c_{\alpha_g,\rho}
    =\alpha_h(c_{\alpha_g,\rho})\,c_{\alpha_g,\alpha_h}.
\]
Thus $c_{\alpha_g,\alpha_h}=b_\gamma(h,g)^{-1}$, proving the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift-all}]
Necessity follows from Corollary~\ref{cor:lift-cyclic}. For sufficiency
write $a=w^2$, $s=at^2$, and put
\[
 A=t/o,\qquad B=no .
\]
Then $AB=s$ and $B/A=ao^2$. Take the category in Lemma~\ref{lem:lift-RW}.
Choose a unit $v$ modulo $t$ such that $wv\equiv1\bmod A$.
This is possible since $\gcd(w,A)=1$ and units modulo $t$ map
onto units modulo $A$. In $C_B\times C_A$ set
\[
 L=\langle(aov,1)\rangle .
\]
Its first coordinate has order $t$, and it is isotropic since
\[
 \frac{(aov)^2}{B}-\frac1A=\frac{av^2-1}{A}\in\Z.
\]
The quotient by $L$ is cyclic of order $n$, generated by the image
of $z=(1,0)$. Apply Theorem~\ref{thm:lift} and
\eqref{eq:lift-conductor}. The value specifying the pointed class
is $q_{\mathcal N}(z)^{-n}=\exp(-2\pi i/o)$, of order $o$.

It remains to prescribe this value while keeping positive dimensions.
The two possible spherical dimensions of $\rho$ satisfy
$d^2=a+atd$ and lie in $\Q(\sqrt{s+4})$, since $a=w^2$.
The number $s+4$ is $5$ modulo $8$ and coprime to $t$.
An odd prime occurring to odd exponent in $s+4$ ramifies in this
quadratic field and is unramified in $\Q(\zeta_o)$. Thus the fields
intersect in $\Q$. An automorphism of $\C$ can send the computed
value to any primitive $o$th root and simultaneously send the
spherical dimension to the positive root. The resulting category
is pseudo-unitary, hence unitarizable by the preceding results.
Taking $a=1$ gives all classes in the first assertion.
\end{proof}

\begin{corollary}\label{cor:lift-local}
For arbitrary odd $n=at$ and $o\mid t$, suppose $a$ is a unit
square modulo $t/o$. There is a unitary realization with pointed
associator of order $o$. Every class of that order has a complex
realization, and each has a unitary realization if
$\sqrt{s(s+4)}\notin\Q(\zeta_o)$. This last condition always holds
when $s+4$ is not a square.
\end{corollary}

\begin{proof}
Choose $v$ with $av^2\equiv1\bmod(t/o)$ and $\gcd(v,t)=1$.
The same subgroup and generator give a class of order $o$. A
Galois conjugation can prescribe the class, or can make the
dimension positive while preserving the order. Both choices can
be made simultaneously under the field condition, since
$d=(s\pm\sqrt{s(s+4)})/(2t)$. If $s+4$ is not a square, an odd
prime occurring to odd exponent in $s+4$ ramifies in this quadratic
field and divides neither $s$ nor $o$.
\end{proof}

\subsection{The second group in the hyperbolic construction}
\label{sec:grw-period}

For an integral matrix $D$ write $\operatorname{coker}(D)=
\Z^2/\Z^2D$, using row vectors. The two groups associated with
$\gamma-I$ and $\gamma+I$ occur in the finite quantum dilogarithm
calculation of Garoufalidis, Radchenko and Wheeler
\cite[Theorems~1.8 and~1.9]{GRW}. We extract the second group after
passing to the positive dimension root and removing the pointed factor.
Only the twists are needed for this step.

\begin{lemma}\label{lem:grw-period}
Let $\gamma\in\mathrm{SL}_2(\Z)$ have trace $s+2$ with $s\ge3$ odd,
and put $\mu=s+4$. Use the near-group category of \cite{RW}
attached to $F_\gamma$ as in \cite[(62)]{GRW}.
For any positive Galois conjugate $\mathcal N$, the group $H_-$
of the negative block of $Z(\mathcal N)_{\rm ad}$ satisfies
\[
 H_-\simeq\operatorname{coker}(\gamma+I).
\]
In particular the part of the twist order supported on the primes
dividing $\mu$ is $\exp\operatorname{coker}(\gamma+I)$, both in
the full center and in its adjoint factor.
\end{lemma}

\begin{proof}
Let $D=\operatorname{coker}(\gamma^2-I)$, with the nondegenerate
quadratic form $Q$ of \cite[(61)]{GRW} for $\gamma^2$.
In the notation of \cite[(65) and \S4.3]{GRW}, the eigenspaces
$D_\pm$ for right multiplication by $\gamma$ split $D$ orthogonally.
In fact $|D|=s\mu$ is odd, so the projections $(I\pm\gamma)/2$
are defined, and $\gamma$ preserves $Q$. Multiplication by
$\gamma+I$ identifies $\operatorname{coker}(\gamma-I)$ with $D_+$,
and multiplication by $\gamma-I$ identifies
$\operatorname{coker}(\gamma+I)$ with $D_-$. The maps are injective
by cancellation over $\Q$ and their orders $s,\mu$ multiply to $|D|$.
In particular $Q|_{D_-}$ is nondegenerate.

By \cite[Theorem~1.8, (78) and Remark~4.9]{GRW}, the central
simples forgetting to the noninvertible simple are labeled by
\[
 j=y+z,\qquad y\in D_+,\quad
 z\in (D_-\setminus\{0\})/\{\pm1\}.
\]
Their twists are $Q(j)$ divided by a quadratic value on
$\operatorname{coker}(\gamma-I)$. Choose $h$ divisible by $s$
and congruent to $1$ modulo $\mu$. Since quadratic values on an
odd-order metric group have orders dividing the group order, the
$h$th powers are $Q(z)$, each sign orbit counted $s$ times.
Reversing the twist convention inverts all these values together.

After Galois conjugation the simples just used are precisely those
of dimension $b-1=(s+\sqrt{s\mu})/2$. By Theorem~\ref{thm:GI}
these are the products of the pointed simples with the labels of
the negative block. The same $h$th power removes the pointed
twists, leaving $q_-(w)$, each nonzero sign orbit of $H_-$ counted
$s$ times. Consequently the multiset of values of $q_-$ on $H_-$
is that of $Q|_{D_-}$ raised to a common power prime to $\mu$.
Here we cancel $s$, double the multiplicities and adjoin the
value at zero. The order of each torsion subgroup is thus the same
on the two sides, since for a metric group $(F,q)$ of odd order
\[
 \frac{1}{|F|}\left|\sum_{x\in F} q(x)^j\right|^2=|F[j]|
\]
by character orthogonality. These orders determine the abelian
group. Finally the least common multiple of the orders of all
$q_-(w)$ equals $\exp(H_-)$ by nondegeneracy of its polarization.
All other factors have twist order prime to $\mu$.
\end{proof}

\subsection{Prescribing the two groups of a near-group center}
\label{sec:lift-smith}

Changing the matrix in the construction of
Lemma~\ref{lem:lift-RW} allows us to prescribe the two abelian groups
independently. It is important that the change in the form on the
first group is a common unit power. In particular, all its isotropic
subgroups survive.

\begin{lemma}\label{lem:lift-smith}
Let $s>1$ be odd and put $\mu=s+4$. Choose positive integers
$A,C$ with $A^2\mid s$, $C^2\mid\mu$, and put $B=s/A$.
There is a near-group category $\mathcal N$ of type
$(C_B\times C_A,s)$ whose central self-braiding form is
\[
 q_{\mathcal N}(u,v)=\exp\bigl(2\pi i C(-u^2/B+v^2/A)\bigr).
\]
In every positive Galois conjugate its negative metric group has
underlying group
\[
 H_-\simeq C_{\mu/C}\times C_C.
\]
\end{lemma}

\begin{proof}
Since $\gcd(s,\mu)=1$, choose $d$ satisfying $d\equiv1\bmod A$ and
$d\equiv-1\bmod C$. Set
\[
 c=AC,\qquad a=s+2-d,\qquad b=(ad-1)/c,\qquad
 \gamma=\begin{pmatrix}a&b\\ c&d\end{pmatrix}.
\]
The two expressions
\[
 ad-1=sd-(d-1)^2=\mu d-(d+1)^2
\]
give divisibility by $A^2$ and $C^2$ respectively. Thus
$b\in c\Z$ and $\gamma\in\operatorname{SL}_2(\Z)$ has trace
$s+2$ and $c>0$. The entries of $\gamma-I$ have gcd $A$, since
$\gcd(c,d-1)=A$, and those of $\gamma+I$ have gcd $C$.
Their determinants are $-s$ and $\mu$. This gives the required
Smith forms, so Lemma~\ref{lem:grw-period} gives the assertion
about $H_-$.

For the first group use the row lattice quotient
$\Z^2/\Z^2(\gamma-I)$ as in \cite[\S4.3, Proposition~10]{RW}.
Its bicharacter evaluated on rows $v,w$ is
$\exp(2\pi i\,v M w^{\mathsf t}/s)$, where
\[
 M=\begin{pmatrix}-b&a-1\\1-d&c\end{pmatrix},
 \qquad\det M=-s .
\]
Put $z=(0,1)$ and $x=(C,(d-1)/A)$. In this ordered pair the
matrix becomes
\[
 \begin{pmatrix}z\\x\end{pmatrix}M
 \begin{pmatrix}z\\x\end{pmatrix}^{\mathsf t}
   =\begin{pmatrix} AC&0\\Cs&-Cs/A\end{pmatrix}.
\]
In particular the self-pairings have orders $B$ and $A$, and the
cross-pairings are trivial. Any relation between $z$ and $x$ has
coefficients divisible by $B$ and $A$ respectively. Since the
quotient has order $AB$, these are independent generators of the
stated orders. Taking inverse self-pairings as in
Lemma~\ref{lem:lift-RW} proves the formula.
\end{proof}

\begin{corollary}\label{cor:lift-smith-marks}
Let $s=at^2>1$, $o\mid t$, and suppose $a$ is a unit square modulo
$A=t/o$. For any $C^2\mid s+4$ there is a unitary realization of
\eqref{eq:odd-rules} on $C_{at}$ whose pointed class has order $o$
and whose negative block has group $C_{(s+4)/C}\times C_C$.
If $a$ is a square, the class of order $o$ can be prescribed.
\end{corollary}

\begin{proof}
With $B=ato$, the form of Lemma~\ref{lem:lift-smith} is the
$(-C)$th power of the form in Lemma~\ref{lem:lift-RW}, with
$\gcd(C,s)=1$. Use exactly the marked subgroup of
Corollary~\ref{cor:lift-local}. It remains isotropic, and the
pointed value at the generator is now $\zeta_o^C$. The same
Galois argument supplies positivity and, when $a$ is a square,
the prescribed class. The adjoint factors of the two centers agree
by Theorem~\ref{thm:lift-morita}, so the negative group is unchanged.
\end{proof}

\subsection{Recovering the cyclic pointed class from modular data}
\label{sec:lift-count}

Let $G=C_n$ and $s=at^2>1$. Retain the positive spherical structure.
Identify $H^3(C_n,\C^\times)$ with the $n$th roots of unity by
\eqref{eq:lift-conductor} for a chosen generator $g$. Denote the resulting
root by $\eta$. A new generator $jg$ replaces $\eta$ by $\eta^{j^2}$.

\begin{proposition}\label{prop:lift-detect}
Take the $n$th powers of the twists of all simple objects in $Z(\cC)$
of dimension $1+b$. The set of values of largest order is exactly the
orbit of $\eta$ under $\operatorname{Aut}(C_n)$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:lift-metric}, these simples are $hY_{[z]}$ with
$h\in H$ and $z\in E\setminus\{0\}$. The twist of $h$ has order dividing
$a$, and $Y_{[z]}$ centralizes $h$. Lift $g$ to $z_0\in E$ and write
$z=jz_0+l$ with $l\in L$. Since $L$ is isotropic and
$\beta(z_0,l)^n=1$, we get
\[
 \theta_{hY_{[z]}}^{\,n}=q_{\mathcal N}(z)^{-n}
   =q_{\mathcal N}(z_0)^{-nj^2}=\eta^{j^2}.
\]
The maximum order is $o=\operatorname{ord}(\eta)$, attained exactly
when $\gcd(j,o)=1$. Every unit modulo $o$ lifts to a unit modulo $n$.
This proves the assertion, including the case $o=1$.
\end{proof}

Let $\sigma_0(k)$ denote the number of positive divisors of $k$.

\begin{theorem}\label{thm:lift-count}
Let $t\ge3$ be odd, and put $\mu=t^2+4$. Among the unitary Haagerup--Izumi
categories for $C_t$, the number of distinct modular data of the
Drinfeld centers, up to simultaneous relabeling, is at least
\[
  \frac{\sigma_0(t^2)\sigma_0(\mu)}2.
\]
Equality holds if $\mu$ is squarefree. In particular the displayed
number is a lower bound for the number of Morita equivalence classes.
\end{theorem}

We prove a version for arbitrary stabilizers. Write $c(k)$ for the
number of distinct prime divisors of $k$.

\begin{proposition}\label{prop:lift-count-local}
Let $G=C_{at}$, $s=at^2>1$, $\mu=s+4$, and let $r$ count the primes
occurring to odd exponent in $\mu$. Fix an order $o$ of the pointed
associator occurring in a realization of \eqref{eq:odd-rules}. The
number of distinct modular data of unitary centers of this type is
at least
\[
  2^{c(ao)+r-1}.
\]
If $a$ is a unit square modulo $t/o$, the order $o$ occurs and the
bound improves to
\[
 2^{c(ao)-1}\sigma_0(\mu).
\]
In particular, if $a$ is a square or $t=1$, the total over all orders
is at least
\[
  2^{c(a)-1}\sigma_0(\mu)\prod_{\substack{p^e\parallel t\\p\nmid a}}(2e+1).
\]
All these bounds are equalities when $\mu$ is squarefree.
\end{proposition}

\begin{proof}
Start with a positive realization, passing to a Galois conjugate if
necessary. Let $P_0$ be the pointed metric group of $Z(\cC)$. Its
underlying group is $H=C_a$. Recall that the positive block has
metric group $H_+=(E,q_{\mathcal N}^{-1})$, and that
$P_0\oplus H_+$ is the metric group of $Z(\mathcal P)$.

We first describe the choices visible in $P_0$ and $H_+$. For each
$p\mid o$ there is one binary choice, the unit square class of the
primitive $p$-part of $\eta$. They are detected by
Proposition~\ref{prop:lift-detect}, since units modulo $n$ surject
onto units modulo $o$ and the latter have square index two at each
prime. For each $p\mid a$ with $p\nmid o$ there is a further binary
choice, the square class of the quadratic form on the cyclic group
$(P_0)_p$. The pointed twists detect it.

These $c(ao)$ choices determine both metric groups up to isometry.
Indeed the orbit of $\eta$ determines $\mathcal P$ and hence
$Z(\mathcal P)$. This fixes $(H_+)_p$ when $p\nmid a$. For
$p\mid a$ put $\alpha=v_p(a)$ and $f=v_p(t)=v_p(o)$, the latter
equality by Corollary~\ref{cor:lift-cyclic}. Then $E_p$ is cyclic
of order $p^{\alpha+2f}$ and the projection $z_p$ of the lift $z_0$
is a generator. Write
\[
 q_{\mathcal N}(z_p)=\zeta_{p^{\alpha+2f}}^{u_p},
 \qquad p\nmid u_p .
\]
If $f>0$, the $p$-part of $\eta$ is
$\zeta_{p^f}^{-u_p n/p^{\alpha+f}}$, which specifies the square
class of $u_p$. For all $f$, the form on $(P_0)_p$ is induced by
$q_{\mathcal N}$ on $L_p^\perp/L_p$ by the isotropic graph in
Section~\ref{sec:lift-associator}. Its value at the generator
$p^f z_p+L_p$ is $\zeta_{p^\alpha}^{u_p}$. Thus for $f=0$ the
pointed form supplies the square class of $u_p$ directly.

For the remaining metric group $(H_-,q_-)$, of order $\mu$, consider
the local Gauss sums
\[
 \mathcal G_p=\sum_{x\in(H_-)_p}q_-(x),\qquad p^j\parallel\mu .
\]
These sums are visible in the modular data. In the centralizer of
the invertibles take $m\equiv1\bmod p^j$ and $m\equiv0\bmod(\mu/p^j)$.
The negative block there gives
\[
 1+2\sum_{i\in I_-}\theta_i^m=(\mu/p^j)\,\mathcal G_p .
\]
If $j$ is odd, $\mathcal G_p$ has two conjugate values distinguished
by a sign. To see this, diagonalize the odd-primary form. The Gauss
sum of $x\mapsto\zeta_{p^k}^{u x^2}$ for $p\nmid u$ reduces by a
factor $p$ to that at exponent $k-2$ for $k\ge2$, by summing over
the last digit. The prime Gauss sum changes by the Legendre symbol
under a change of primitive root. Thus $\zeta_{p^j}\mapsto
\zeta_{p^j}^{v}$ multiplies $\mathcal G_p$ by $(\frac vp)^j$,
and $|\mathcal G_p|=p^{j/2}$.

It remains to count the simultaneous Galois choices. A nonsquare
unit at each prime dividing $ao$ reverses precisely its own square
class above. At each prime of odd valuation in $\mu$ it reverses
the local Gauss sign. These two prime sets are disjoint. The Chinese
remainder theorem permits all choices independently before imposing
positivity. The positive dimension
\[
 d=\frac{s+\sqrt{s\mu}}{2t}
\]
is preserved exactly when the product of the Legendre symbols at
the primes of odd valuation in $a\mu$ is one. Indeed $s\mu$ is
$5$ modulo $8$, and its squarefree part is the product of
$(-1)^{(p-1)/2}p$ at these primes. The prime Gauss sum gives the
quadratic action at each such factor. Thus there is exactly one
nontrivial sign condition. Every resulting conjugate is unitarizable,
and the visible choices give the first lower bound. In particular,
when $a=1$ we can vary the negative signs subject to this condition
while fixing $\Q(\zeta_{t^2})$ and hence the full positive block.

Suppose now that $a$ is a unit square modulo $t/o$. By
Corollary~\ref{cor:lift-smith-marks} we can choose independently
at each $p^j\parallel\mu$ the group
\[
 (H_-)_p=C_{p^{j-\ell}}\times C_{p^\ell},
 \qquad 0\le\ell\le\lfloor j/2\rfloor .
\]
These choices are distinguished by the $p$-part $p^{j-\ell}$ of the
twist order in the negative block. Indeed the order of a quadratic
form on an odd metric group equals its exponent, by nondegeneracy
of its polarization. For $2\ell<j$, a nonsquare unit gives two
distinct possibilities even if $j$ is even. To see this, isolate
the $p$-part of every negative twist by a common power congruent
to one modulo $p^j$ and zero modulo $\mu/p^j$. Raise the resulting
values to $p^{j-\ell-1}$. In orthogonal cyclic coordinates the
smaller summand disappears, and the nonidentity values are exactly
$\zeta_p^{u x^2}$ for $x\in\mathbb F_p^\times$ and a fixed unit $u$.
Multiplying $u$ by a nonsquare changes this set.

Thus for $2\ell<j$ we count two choices, and for $2\ell=j$ we
count one. Their sum over $\ell$ is $j+1$. All primes with odd
$j$ occur among the two-choice cases, so the same single condition
on the signs gives positivity for every tuple of groups. Multiplying
the local counts and the $2^{c(ao)}$ choices on the positive side,
then dividing by two, gives the improved bound.

If $\mu$ is squarefree, each $(H_-)_p$ is cyclic of prime order
and its Gauss sign specifies its isometry class. For fixed $P_0,H_+$
the normalized Gauss sum of $H_-$ is the negative of that of $H_+$
by Theorem~\ref{thm:metric-pair}. This fixes the product of the
$r$ signs, leaving at most $2^{r-1}$ choices. The three forms
determine the modular data, proving the matching upper bound.

Finally, different orders are distinguished by
Proposition~\ref{prop:lift-detect}. If $a$ is a square or $t=1$,
Corollaries~\ref{cor:lift-cyclic} and~\ref{cor:lift-local} give exactly
the orders $o\mid t$ with $\gcd(a,t/o)=1$. At $p^e\parallel t$
with $p\nmid a$, valuation zero of $o$ contributes one choice and
each positive valuation contributes two. At $p\mid a$ the valuation
of $o$ is forced and the factor two is already counted in $2^{c(a)}$.
Summing the improved bound gives the last formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift-count}]
Take $a=1$ in Proposition~\ref{prop:lift-count-local}. A braided
equivalence of the centers preserves their positive spherical structures,
so distinct modular data distinguish Morita equivalence classes.
\end{proof}

\subsection{The exact count for the hyperbolic matrix construction}
\label{sec:lift-matrix-count}

Here we restrict to the categories obtained from
\cite[Proposition~10 and Theorem~12]{RW} by taking any hyperbolic
matrix of the prescribed trace, any positive Galois conjugate and
any marking as in Theorem~\ref{thm:lift}. The determinant of the
pairing controls the remaining local choices even when $\mu$ has
repeated prime factors.

\begin{proposition}\label{prop:lift-matrix-count}
Fix odd $n=at$ with $s=at^2>1$, and put $\mu=s+4$. Within this
construction the pointed orders for $G=C_n$ are exactly the divisors
$o\mid t$ for which $a$ is a unit square modulo $t/o$. At each such
order the number of distinct modular data is exactly
\[
 2^{c(ao)-1}\sigma_0(\mu).
\]
In particular, for every odd $t\ge3$ the number in this construction
for $a=1$ equals the lower bound of Theorem~\ref{thm:lift-count}.
\end{proposition}

\begin{proof}
First consider an arbitrary integral matrix $\delta$ of determinant
one and trace $N+2$, with $N$ positive and odd. The bicharacter on
$\operatorname{coker}(\delta-I)$ of \cite[(61)]{GRW} has a matrix
$M/N$ with $\det M=-N$, as in Lemma~\ref{lem:lift-smith}.
Suppose $p^j\parallel N$ and the primary group is
$C_{p^e}\times C_{p^\ell}$ with $e+\ell=j$ and $e\ge\ell>0$.
Choose two rows representing orthogonal generators of these two
cyclic factors and collect the rows in $U$. They span modulo $p$,
since the quotient modulo $p$ has rank two. Write their self-pairings
as $\zeta_{p^e}^{\,u}$ and $\zeta_{p^\ell}^{\,v}$. In
$UMU^{\mathsf t}$ the diagonal entries are congruent to $Nu/p^e$
and $Nv/p^\ell$ modulo $N$, and the off-diagonal entries vanish
modulo $N$. Taking determinants modulo $p^{j+1}$ gives
\[
 -(\det U)^2\equiv (N/p^j)uv\pmod p .
\]
Here the errors in the diagonal entries contribute multiples of
$p^{j+1}$ since both entries are divisible by $p$. Thus the square
class of $uv$ is fixed. This conclusion is unchanged on passing from
self-pairings to their common unit powers, including the corresponding
quadratic form and its Galois conjugates.

Apply this first to $\delta=\gamma$ and $N=s$. At any $p\mid t/o$
we have $p\nmid a$ by Corollary~\ref{cor:lift-cyclic}. The primary
part of $E$ has rank two and contains a cyclic Lagrangian, since
the marked subgroup there is dual to $G_p$. An isotropic generator of
order $p^{j/2}$ must have coordinates $p^{(e-\ell)/2}x,y$ with $x,y$
units. Indeed when $e>\ell$ the first coordinate supplies this order
and isotropy forces the second to have full order, and when $e=\ell$
both coordinates must have full order. Thus $ux^2+vy^2\equiv0\bmod p$
and $-uv$ is a square modulo $p$. By the determinant congruence, so is
$s/p^j=a(t/p^{j/2})^2$. Since $p$ is odd this implies that $a$ is
a unit square modulo $t/o$, by lifting at each prime. Sufficiency and
the lower bound follow from Corollary~\ref{cor:lift-smith-marks}
and the proof of Proposition~\ref{prop:lift-count-local}.

Next take $\delta=\gamma^2$ and $N=s\mu$. At $p\mid\mu$ its primary
group is that of $H_-$. By the multiset calculation in the proof of
Lemma~\ref{lem:grw-period} and Lemma~\ref{lem:gauss-detect}, the
primary form on $H_-$ is isometric to a unit power of the form just
considered. For $e>\ell>0$ the determinant condition leaves at most
two choices for the pair of unit square classes, and for $e=\ell$
the determinant alone determines the form. For $\ell=0$ there are
again just two choices on the cyclic group. Consequently the local
upper counts are exactly the ones used for the lower bound in
Proposition~\ref{prop:lift-count-local}.

For completeness, the global Gauss sum condition divides the resulting
product by two even when $\mu$ is a square. If a prime occurs in
$\mu$ to odd exponent, then $e>\ell$ there and a nonsquare scaling
interchanges the two local choices and negates the Gauss sum.
Otherwise some prime occurs to odd exponent in $a$, since $s\mu$
is not a square. At this prime the positive group is cyclic of
odd valuation and interchanging its two square classes negates
its Gauss sum. In either case the Gauss sum relation in
Theorem~\ref{thm:metric-pair} imposes one sign condition. This
gives the matching upper bound.
\end{proof}

\begin{corollary}\label{cor:lift-near-count}
Fix $s>1$ odd. For each $A^2\mid s$, near-group categories of type
$(C_{s/A}\times C_A,s)$ obtained from the hyperbolic matrix construction
and positive Galois conjugation give exactly
\[
 2^{c(s/A^2)-1}\sigma_0(s+4)
\]
distinct center modular data. Over all these groups the total is
$\sigma_0(s)\sigma_0(s+4)/2$.
\end{corollary}

\begin{proof}
Take the trivial marking. The pointed group carries the inverse
of the positive block form, so these two forms vary together.
At a prime dividing $s$ the determinant argument gives at most
two local choices when the two elementary divisor exponents differ,
and one when they agree. The former primes are precisely those
dividing $s/A^2$. A nonsquare scaling distinguishes the two choices
there by taking the power one level below the larger exponent,
as in Proposition~\ref{prop:lift-count-local}. Lemma~\ref{lem:lift-smith}
allows every second group. The same sign condition divides the
product of local counts by two. Finally the pointed part distinguishes
different $A$, and summing $2^{c(s/A^2)}$ over $A^2\mid s$ gives
$\sigma_0(s)$.
\end{proof}

\subsection{A separable algebra from a matrix square}
\label{sec:izumi-algebra}

For the subfactor problem we need to control the second group in
the center and a multiplication on $\one+\rho$ simultaneously.
We construct the multiplication before de-equivariantizing.
The extra condition on the hyperbolic matrix is that it be the
square of an integral matrix of determinant $-1$.

\begin{theorem}\label{thm:izumi-algebra}
Let $t\ge3$ be odd and $\mu=t^2+4$. For every positive $C$ with $C^2\mid\mu$
there is a unitary Haagerup--Izumi category for $C_t$ with trivial
pointed associator, a connected separable algebra on $\one+\rho$,
and negative group $C_{\mu/C}\times C_C$. In particular one can
take the negative group to be cyclic.
\end{theorem}

\begin{proof}
Write $\delta=(t+\sqrt\mu)/2$. Take an integral matrix
\[
 M=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad
 \det M=-1,\qquad a+d=t,\qquad c>0,
\]
and set $\gamma=M^2=I+tM$. Its expanding fixed point
$\tau=(\delta-d)/c$ satisfies $M(\tau,1)^{\mathsf t}
=\delta(\tau,1)^{\mathsf t}$. In the notation of
\cite[(1)--(3), \S5.4]{RW} we have $\epsilon=\delta^2$
and $E=\Z^2/\Z^2(\gamma-I)=C_t\times C_t$. Denote the finite
quantum dilogarithm $F_\gamma^+$ by $f$, the Gaussian by $Q$,
and its polarization by $\beta$. Then
\[
 \beta(v,w)=\exp\bigl(2\pi i\,\det\begin{pmatrix}vM\\ w\end{pmatrix}/t\bigr).
\]
Here the determinant is that of the matrix with rows $vM,w$.
Let $L$ be the row image of $I+M^{-1}$ modulo $t$.
This matrix has determinant $-t$, and its entries have gcd one.
Indeed a prime dividing every entry would divide $t$ and give
$M\equiv-I$ modulo that prime, contradicting the trace since $t$
is odd. Thus $L$ and $E/L$ are cyclic of order $t$.
Since $M-M^{-1}=tI$, we have $vM=v$ modulo $t$ for $v\in L$.
The determinant of any two rows in $L$ vanishes modulo $t$,
so $L=L^\perp$ and $Q|_L=1$. By the half-braiding calculation in
Lemma~\ref{lem:lift-RW} the central self-braiding is $Q^{-2}$,
which gives the same orthogonal complement at odd order.
Write $R$ for the noninvertible endomorphism of the near-group
category $\mathcal N$ in \cite[\S5.4]{RW} and put $D=-t/f(0)$.

\emph{The finite quantum dilogarithm on the marked subgroup.}
We claim that
\begin{equation}\label{eq:izumi-diagonal}
 f(0)=\delta,\qquad f(l)=1\quad(0\ne l\in L).
\end{equation}
The first equality is the definition. For the second put
$J=\operatorname{diag}(-1,1)$, $X=JM$ and $Y=MJ$.
Then $\gamma=YX$, $X\tau=-\tau$ and $Y=JXJ$. The eta multiplier
of $\gamma$ is one. Indeed
$\eta(-\overline w)=\overline{\eta(w)}$ on the upper half-plane
gives $\mu_Y=\overline{\mu_X}$. The square roots in the two
transformations multiply with positive sign, since both denominators
$c\tau+d$ and $-c(X\tau)+d$ are $\delta>0$ at the real limit.
Thus $\mu_\gamma=\mu_Y\mu_X=1$.

Represent $0\ne l\in L$ by $(m,n)=(r,s)(I+M^{-1})$, so that
$m=(1-d)r+cs$. Set $k=1+dr-cs$ and
$z=(m\tau+n)/(\delta^{-2}-1)$. The eigenvector identity for $M$
gives
\[
 m\tau+n=(1+\delta^{-1})(r\tau+s),\qquad
 z/\delta-z=r\tau+s.
\]
For nonreal $w$, canceling the intermediate product in
\cite[(1)]{RW} gives
\[
 \Phi_{\gamma,m,0}(z;w)=
 \Phi_{X,m,k}(z;w)\,
 \Phi_{Y,k,0}\bigl(z/(cw+d);Xw\bigr).
\]
Both factors continue meromorphically to $w=\tau$. The reflection
and shift identities of \cite[\S2.2]{RW} yield
\begin{align*}
 \Phi_{Y,k,0}(z/\delta;-\tau)^{-1}
    &=\Phi_{X,1-k,1}(z/\delta;\tau)\\
    &=\Phi_{X,1-k+r,1+dr-cs}(z;\tau)
     =\Phi_{X,m,k}(z;\tau).
\end{align*}
There is no zero or pole here. Indeed $\delta$ preserves the lattice
$\Lambda=\Z\tau+\Z$ bijectively by unimodularity of $M$. If
$z\in\Lambda$, then $m\tau+n=-t\delta^{-1}z\in t\Lambda$,
contrary to $l\ne0$. This proves \eqref{eq:izumi-diagonal}.

The Fourier transform $\widehat f(x)=t^{-1}\sum_y\beta(-x,y)f(y)$
satisfies $\widehat f=\lambda Qf$ by \cite[Theorem~5(iii)]{RW}.
Summing over $L=L^\perp$ gives
$\sum_L\widehat f=\sum_L f=\delta+t-1\ne0$, hence $\lambda=1$.
Summing over a translate now gives, for each $i\in E$,
\begin{equation}\label{eq:izumi-coset}
 \frac1t\sum_{g\in L} Q(i+g)f(-i-g)
  =\frac1t\sum_{l\in L}\beta(i,l)f(l)
  =\mathbf1_{i\in L}+\frac{\delta-1}{t}
  =\mathbf1_{i\in L}+\frac{t}{t-D}.
\end{equation}

\emph{The multiplication in the near-group category.}
Use the Leavitt generators and their left inverses
$S_i,S'_i,T_i,T'_i$ of \cite[(44)--(48)]{RW}, so that
$S_i:\alpha_i\to R^2$ and $T_i:R\to R^2$.
Let $U_i$ be their representation of $E$ with
$R\alpha_i=\operatorname{Ad}(U_i)R$ and $\alpha_i R=R$.
We need the identities
\begin{equation}\label{eq:izumi-rU}
 R(U_l) S_i=S_{i-l},\qquad
 R(U_l) T_i=\frac{Q(i+l)}{Q(i)}\,T_{i+l}U_l .
\end{equation}
Indeed $R(U_l)$ intertwines $R^2$ with $R^2\alpha_l$.
By simplicity its product with $S_i$ is a multiple of $S_{i-l}$,
and its product with $T_i$ is a linear combination of $T_jU_l$.
Use $U_l S_0=S_0$, $U_lT_j=T_{j-l}$ and compare coefficients in
\[
 R(U_l)R(S_0)=R(S_0)
  =D^{-1}\sum_i S_i+D^{-1/2}\sum_i Q(i)T_iT_{-i}.
\]
This gives both formulas. For $l\in L$ write the central
half-braiding of $\alpha_l$ at $R$ as $\xi U_l$.
Naturality at $T_0$ gives
$\xi T_0U_l=\xi^2 R(U_l)U_lT_0=\xi^2 T_0U_l$,
so $\xi=1$.

The central lifts of $\alpha_l$ multiply strictly on $L$ since
$\alpha_l(U_k)=U_k$ there and $U_lU_k=U_{l+k}$. Their mutual
braidings are trivial. Let $A=\sum_{l\in L}\alpha_l$ be their
regular algebra and set
$B=A+R$. Retain the group multiplication on $A$ and its unit.
Write $W=\sum_{g\in L}T'_g$ and choose $p$ satisfying
\[
 p^2=\frac{D-t}{t\sqrt D}
\]
with the choice of $\sqrt D$ in \cite[\S5.4]{RW}. The remaining
components of multiplication are
\begin{align*}
 \alpha_l R\longrightarrow R &: 1 ,
 & R\alpha_l\longrightarrow R &: U_{-l},\\
 R^2\longrightarrow\alpha_l &: S'_l ,
 & R^2\longrightarrow R &: p W .
\end{align*}
The two actions of $A$ are related by its central half-braiding.
They commute since $\alpha_l(U_k)=U_k$ for $k,l\in L$.
For triples with two copies of $R$, associativity follows from
\begin{align*}
 \alpha_l(S'_k)&=S'_{k+l}, & \alpha_l(W)&=W,\\
 S'_k U_{-l}&=S'_k, & WU_{-l}&=W,\\
 S'_k R(U_{-l})&=S'_{k-l}, & W R(U_{-l})&=U_{-l}W .
\end{align*}
The last two identities follow from \eqref{eq:izumi-rU}.

\emph{The triple product of $R$.}
Its $\alpha_l$ component requires $S'_l W=S'_l R(W)$.
In the formula for $R(T'_g)$ of \cite[\S5.4]{RW}, multiplication
on the left by $S'_l$ leaves just
$t^{-1}\sum_k\beta(g+l,k)S'_l T'_k$ for $g,l\in L$.
Summing in $g$ proves the identity.

For the $R$ component the required equality is
\begin{equation}\label{eq:izumi-triple}
 \sum_{l\in L}S'_l+p^2 W^2
  =\sum_{l\in L}U_{-l}R(S'_l)+p^2 W R(W).
\end{equation}
Put $V_i=\sum_{l\in L}T'_{-i}T'_{i+l}$ for $i\in E$.
The formulas of \cite[\S5.4]{RW} give
\begin{align*}
 \sum_{l\in L}U_{-l}R(S'_l)
   &=\frac tD\sum_{l\in L}S'_l+
       \frac1{\sqrt D}\sum_{i\in E} Q(i)^{-1} V_i ,\\
 W R(W)&=\frac t{\sqrt D}\sum_{l\in L} S'_l+
 \sum_{i\in E}\frac{V_i}{t Q(i)}
          \sum_{g\in L}Q(i+g)f(-i-g).
\end{align*}
In the first line use $S'_iU_{-l}=\beta(l,i)S'_i$ and
$T'_iU_{-l}=T'_{i-l}$. In the second, the products
$T'_h R(T'_g)$ for $g,h\in L$ contribute
$\beta(g-i,h) S'_i/(t\sqrt D)$ and
$Q(i+g)f(-i-g)T'_{-i}T'_{i+h}/(tQ(i))$ summed over $i$.
Now $t/D+p^2t/\sqrt D=1$ and
$1/\sqrt D+p^2t/(t-D)=0$.
By \eqref{eq:izumi-coset} the remaining sum is
$p^2\sum_{i\in L}V_i=p^2W^2$. This proves \eqref{eq:izumi-triple}.

\emph{Separability and descent.}
Let $m$ be the multiplication on $B$ and $\pi_0:B\to\alpha_0$
the projection. The pairing $\pi_0m$ has inverse copairing
$i:\one\to B^2$ with components $1$ in $\alpha_l\alpha_{-l}$
for all $l\in L$ and $D S_0$ in $R^2$. The two duality identities
on $R$ are $D R(S'_0)S_0=D S'_0 R(S_0)=1$ by the same formulas
of \cite[\S5.4]{RW}. Invariance of the pairing gives a bimodule map
\[
 \Delta=(m\otimes1)(1\otimes i)=(1\otimes m)(i\otimes1).
\]
We have $mi=(t+D)\eta_B$ for the unit $\eta_B$ of $B$, by
$W S_0=0$ and $S'_l S_0=\delta_{l,0}$. Thus
$m\Delta=(t+D)\operatorname{id}_B$ and $t+D=t(1-1/\delta)\ne0$.

In the de-equivariantization $\cC=\mathcal N_A$, the multiplication
just constructed factors through $B\otimes_A B$ by associativity
and the compatibility of the two actions with the half-braiding.
Composing $\Delta/(t+D)$ with the quotient $B^2\to B\otimes_A B$
gives a bimodule section of the descended multiplication. Indeed
the quotient respects the outer $B$-actions, and the two bimodule
identities can be checked before passing to the balanced products.
Here $B=\one+\rho$ with $\rho$ the right module on $R$. This
module is simple since $R$ is simple in $\mathcal N$, and the product
$\rho^2\to\one$ is nonzero by the components $S'_l$.
Theorem~\ref{thm:lift} gives the Haagerup--Izumi rules for
$E/L=C_t$. The pointed class is trivial by \eqref{eq:lift-conductor}
since $E$ has exponent $t$. Pass to a positive Galois conjugate
and unitarize, transporting the algebra.

It remains to choose $M$. Put $c=C$, choose $a$ with
$2a\equiv t\bmod C$, and set $d=t-a$, $b=(ad+1)/C$.
Since $4(ad+1)=\mu-(a-d)^2$, we have $C\mid b$.
All entries of $\gamma+I=tM+2I$ are divisible by $C$, and their
gcd divides both $tC$ and $\det(\gamma+I)=\mu$. Thus the gcd is
exactly $C$. Lemma~\ref{lem:grw-period} and
Theorem~\ref{thm:lift-morita} give the asserted negative group.
\end{proof}

\begin{corollary}\label{cor:izumi-matrix}
For every matrix in the construction of \cite{RW} with
$\operatorname{coker}(\gamma-I)\simeq C_t\times C_t$ and trace
$t^2+2$, each positive Galois conjugate has a Lagrangian marking
whose de-equivariantization admits the algebra of
Theorem~\ref{thm:izumi-algebra}.
\end{corollary}

\begin{proof}
The first Smith invariant is $t$. Hence $M=(\gamma-I)/t$ is
integral, with trace $t$ and determinant $-1$. Cayley--Hamilton
gives $M^2=I+tM=\gamma$. The lower left entry is positive in the
convention of \cite{RW}. Apply the construction with the image
of $I+M^{-1}$ and transport the multiplication and bimodule
section under the chosen conjugation.
\end{proof}

\begin{proposition}\label{prop:izumi-diagonal-test}
Let $\mathcal N$ be constructed as in \cite[\S5.4]{RW} from a
finite quantum dilogarithm $f$ on a metric group $E$ of odd order
$t^2>1$. Let $L\le E$ be Lagrangian, and let $\rho$ be a
noninvertible simple of the associated de-equivariantization.
Then $\one+\rho$ admits a connected separable algebra exactly when
\[
 f(l)=1\qquad (0\ne l\in L).
\]
Such an algebra on this object is unique up to isomorphism.
\end{proposition}

\begin{proof}
Use the notation of Theorem~\ref{thm:izumi-algebra}. The arguments
from the Fourier transform through descent use only $L=L^\perp$,
$Q|_L=1$, the displayed condition and $f(0)^2=tf(0)+1$.
Indeed $\sum_L f=f(0)+t-1\ne0$ for either root. They give an
algebra on the sum of the unit and the simple module supported on
$R$ with right action $U_{-l}$. All noninvertible simples are related by inner
autoequivalences, since conjugation translates their indices by
doubles in the odd group $E/L$.

For necessity choose this right module and normalize the unit.
Precomposing the multiplication with $B^2\to B\otimes_A B$ gives
an algebra in $\mathcal N$ on $B=A+R$ with the prescribed left
and right $A$-actions. The identity for $\alpha_l R R$ forces the
components $R^2\to\alpha_k$ to be $a S'_k$ for a common scalar $a$,
and forces $R^2\to R$ to be a combination of $T'_g$ with
$g\in L^\perp=L$. The identity for $R\alpha_l R$ makes these last
coefficients equal, so that this component is $pW$.
If $a=0$, the summand $\rho$ is a proper right ideal of the
descended algebra. Its regular module is simple, since separability
gives semisimplicity and connectedness gives a one-dimensional
endomorphism algebra. Thus $a\ne0$, and we rescale $R$ to get $a=1$.

If $p=0$, the $S'_0$ coefficient of \eqref{eq:izumi-triple} gives
$t/D=1$, impossible. In the $\alpha_l$ component of the triple
product, \cite[\S5.4]{RW} gives $S'_l R(W)=\lambda S'_l W$ before
setting $\lambda=1$. Hence $\lambda=1$. Comparing the $S'_0$ and
$V_i$ coefficients in \eqref{eq:izumi-triple} now forces the
stated value of $p^2$ and \eqref{eq:izumi-coset}, with $\delta=f(0)$.
As $i$ varies modulo $L$, the characters $\beta(i,-)|_L$ exhaust
$\widehat L$. Fourier inversion gives $f(l)=1$ for $0\ne l\in L$.
The two choices of $p$ are exchanged by $-\operatorname{id}_R$,
which is a module map. This proves uniqueness.
\end{proof}

\begin{corollary}\label{cor:izumi-unique}
For $f$ as in Proposition~\ref{prop:izumi-diagonal-test} at most
one Lagrangian $L$ satisfies $f(l)=1$ for all $0\ne l\in L$.
For $f=F_\gamma^+$ with $\gamma$ as in \cite{RW} of trace $t^2+2$,
such a subgroup exists if and only if
$\operatorname{coker}(\gamma-I)\simeq C_t\times C_t$.
In this case $L$ is the image of $I+M^{-1}$ modulo
$t$, where $M=(\gamma-I)/t$.
\end{corollary}

\begin{proof}
Suppose $L$ satisfies the condition. By
Proposition~\ref{prop:izumi-diagonal-test} the associated
Haagerup--Izumi category $\cC$ with group $G=E/L$ has a connected
separable algebra $B=\one+\rho$. Write
$U=\operatorname{Aut}_{\otimes}(\mathcal N)$. As $L=L^\perp$,
\eqref{eq:core-BrPic} and Corollaries~\ref{cor:Q-BrPic}
and~\ref{cor:lift-auto} give
\[
 |U|=|\operatorname{BrPic}(\cC)|=
 |\operatorname{Out}_{\otimes}(\cC)|=|\operatorname{Stab}_U(L)|.
\]
Thus $U$ fixes $L$. Any other such marking gives a category of
Q-system type in the same Morita class by
Theorem~\ref{thm:lift-morita}. By Theorem~\ref{thm:unique-Q}
it is tensor equivalent to $\cC$, so the marking belongs to the
$U$-orbit of $L$ by Theorem~\ref{thm:lift}. This proves uniqueness.

To see directly that its pointed class vanishes, consider free right
$B$-modules. The $gB$ for $g\in G$ are distinct simples, and
\[
 \dim\Hom_B(g\rho B,hB)=\delta_{g,h},\qquad
 \dim\Hom_B(g\rho B,h\rho B)=1+\delta_{g,h}
\]
by adjunction and the fusion rules. Thus $g\rho B$ is the sum of
$gB$ and a simple independent of $g$. This common simple is fixed
by $G$, so it gives a rank-one module category over the pointed
subcategory, trivializing the associator. By
Corollary~\ref{cor:lift-center}, $E\simeq G\times\widehat G$.
For $F_\gamma^+$, the group $E$ has at most two generators, so
$G$ must be cyclic. Conversely, existence for $E=C_t\times C_t$
and the stated formula for $L$ follow from
Corollary~\ref{cor:izumi-matrix} and \eqref{eq:izumi-diagonal}.
\end{proof}

\section{The cyclic twist and subfactors of Izumi type}
\label{sec:subfactor}

Evans and Gannon ask for an operator algebra interpretation of the
cyclic twist in their equation (3.3) and for subfactors realizing the
untwisted data \cite[\S4.1, Question~5 and Conjecture~1]{EG11}.
Here $t$ is their $\nu$, $\mu=t^2+4$, $m=(\mu-1)/2$ and
$d=(t+\sqrt{\mu})/2$. Assume $t\ge3$ is odd. We use $e(x)=\exp(2\pi i x)$
and normalize $S$ as in their equation (3.3).

\begin{proposition}\label{prop:cyclic-obstruction}
For each $u\in\Z/t$ there is a Haagerup--Izumi system of finite-index
endomorphisms of a hyperfinite type $\mathrm{III}_1$ factor $M$,
with invertible generator $\alpha$ and a unitary $V\in M$ satisfying
\begin{equation}\label{eq:eg-obstruction}
 \alpha^t=\operatorname{Ad}(V),\qquad \alpha(V)=e(-u/t)V .
\end{equation}
In every such system $u$ is the parameter of the first metric group
in $\mathcal D^u\mathrm{Hg}_t$. The order of the twist matrix of the
center is
\begin{equation}\label{eq:eg-period}
 \operatorname{ord}(T)=t\,\operatorname{ord}(u)\,\exp(H_-),
\end{equation}
where $\operatorname{ord}(u)$ denotes additive order and $H_-$ is
the metric group of order $\mu$.
\end{proposition}

\begin{proof}
Realize the unitary category of Theorem~\ref{thm:lift-all} in
$\operatorname{End}_0(M)$ by \cite[Theorem~2.1]{Izu}. Its invertible
generator is an automorphism of outer period $t$. Write
$\alpha^t=\operatorname{Ad}(V)$. Commutation of $\alpha$ with
$\alpha^t$ gives $\alpha(V)=\kappa V$ for a scalar $\kappa$, and
$\alpha^t(V)=V$ gives $\kappa^t=1$. This is the Connes obstruction
computed at $t=3$ in \cite[Example~12.14]{Izu}.

To fix the sign, use representatives $\alpha^i$, $0\le i<t$, and
intertwiners
\[
 m_{ij}=(V^*)^{\lfloor(i+j)/t\rfloor}:
 \alpha^i\alpha^j\longrightarrow\alpha^{[i+j]_t}.
\]
Reducing a triple first on the left gives $(V^*)^{\lfloor(i+j+k)/t\rfloor}$.
Reducing first on the right introduces the additional factor
$\kappa^{-i\lfloor(j+k)/t\rfloor}$ from $\alpha^i(m_{jk})$.
The ratio, right over left, is the associator from $(ij)k$ to $i(jk)$.
Thus \eqref{eq:lift-conductor} gives $\kappa^{-1}=e(u/t)$.
The simple noninvertible $\rho$ gives an irreducible subfactor
$\rho(M)\subset M$ of index $d^2$. Its even system is generated by
$\rho\bar\rho=\rho^2$, which contains all noninvertible simples,
whose products in turn contain every invertible.

By Corollaries~\ref{cor:lift-center} and~\ref{cor:lift-metric} the
first group is the metric group of the pointed center. In the
presentation of Corollary~\ref{cor:lift-cyclic} choose the lift $x$
of the generator with $q_+(x)=e(u/t^2)$, translating by a character
$y$ if necessary. Then
\[
 ty=0,\qquad tx=2uy,\qquad
 q_+(hx+jy)=e(uh^2/t^2+hj/t).
\]
The sign classes of $iy$ and $hx+jy$ for $1\le i,h\le(t-1)/2$
and $j\in\Z/t$ give the labels $a_i,c_{h,j}$ of
\cite[(3.3)]{EG11}, as in \cite[\S8.7]{ER}. Polarization gives
$e(2uhh'/t^2+(hj'+h'j)/t)$, yielding precisely their cosine block.
Replacing the outer generator by its $j$th power for $j$ prime to $t$
replaces $u$ by $j^2u$.

On any metric group of odd order, the least common multiple of the
orders of the quadratic values equals the exponent. Indeed
$q(z)^2=\beta_q(z,z)$ and $q(z)^{\operatorname{ord}(z)^2}=1$ give
one divisibility, and nondegeneracy of the polarization gives the
other. The two exponents are coprime and the first is
$t\,\operatorname{ord}(u)$ by Corollary~\ref{cor:lift-cyclic}.
This proves \eqref{eq:eg-period}.
\end{proof}

We make the sign restriction in \cite[\S3.3]{EG11} explicit.
For a set $P$ of primes dividing $\mu$, choose a unit $\ell$ modulo
$t^2\mu$ which is $1$ modulo $t^2$ and is a nonsquare modulo precisely
the primes in $P$ among those dividing $\mu$. Write
$\mathcal D^{u,P}\mathrm{Hg}_t$ for the result of applying
$\sigma_\ell$ to \cite[(3.3)]{EG11}. This extends their notation to
all $P$. We call $P$ admissible if
\begin{equation}\label{eq:eg-parity}
 \sum_{p\in P} v_p(\mu)\equiv0\pmod 2 .
\end{equation}
Indeed all primes dividing $\mu$ are $1$ modulo $4$, so
$\sigma_\ell(\sqrt{\mu})/\sqrt{\mu}=(\ell/\mu)$, the Jacobi symbol.
For admissible $P$ the negative metric group in the displayed data is
\[
 C_\mu,\qquad q_-(z)=e(m\ell z^2/\mu).
\]
Here $2m\equiv-1\bmod\mu$ gives the prescribed negative cosine block.
In the notation of Theorem~\ref{thm:metric-pair}, $b=d^2$ and
$1+b=d\sqrt\mu$. Dividing its matrix by $t(1+b)$ gives first-row
entries $(1-t/\sqrt\mu)/(2t)$, $(1+t/\sqrt\mu)/(2t)$,
$1/t$ and $1/\sqrt\mu$, respectively. This checks the normalization
and the remaining blocks of (3.3).

\begin{theorem}\label{thm:eg-subfactor}
For every odd $t\ge3$ and every $u\in\Z/t$,
$\mathcal D^{u,P}\mathrm{Hg}_t$ is realized by a subfactor double
if and only if $P$ is admissible. One can take the subfactor
$\rho(M)\subset M$ of index $d^2$ in a system satisfying
\eqref{eq:eg-obstruction}.

The datum occurs for a subfactor of Izumi type $C_t$ of index
$1+d$ if and only if $P$ is admissible and $u=0$.
The doubles of subfactors of Izumi type $C_t$ have at least
$\sigma_0(\mu)/2$ distinct modular data. Exactly $2^{k-1}$ of
their distinct data have cyclic negative group, where $k$ is the
number of distinct prime divisors of $\mu$.
\end{theorem}

\begin{proof}
Take $a=C=1$ in Corollary~\ref{cor:lift-smith-marks}. This gives
a unitary realization for the specified $u$ with $H_-$ cyclic of
order $\mu$, even when $\mu$ has repeated prime factors.
Write $q_-(z)=e(cz^2/\mu)$ with $c$ a unit. The normalized Gauss sum
of the first group is $1$ by summation over $j$. The second is
therefore $-1$, so $(c/\mu)=-1$ by the quadratic Gauss sum.
Also $(m/\mu)=-1$ since $\mu\equiv5\bmod8$.
For any admissible $P$ choose $v$ by
\[
 v\equiv1\pmod{t^2},\qquad vc\equiv m\ell\pmod\mu.
\]
Then $(v/\mu)=1$. Applying an extension of $\sigma_v$ to the category
preserves the positive dimensions and the pointed class, and gives
the required second form. The conjugate is unitarizable by
Theorem~\ref{thm:two}, since the norm of $t(1+d^2)$ is $t^2\mu$.
Proposition~\ref{prop:cyclic-obstruction} gives the endomorphism
realization. For inadmissible $P$, the vacuum-row ratio for $d_l$ in
\cite[(3.3)]{EG11} is sent to $t(t-\sqrt\mu)/2<0$, which contradicts
positivity of statistical dimensions.

For $u=0$ start instead with $C=1$ in Theorem~\ref{thm:izumi-algebra}.
The same Galois argument applies because $H_-$ is cyclic. It
preserves the connected separable algebra $\one+\rho$, since
it transports the multiplication and a bimodule section of it.
After unitarizing the category, the algebra is isomorphic to a special
$C^*$-Frobenius algebra by \cite[Theorem~4.13]{GYZ}. Thus it gives a
connected Q-system and the associated $3^{C_t}$ subfactor of index
$1+d$ \cite[\S6.1 and Theorem~7.3]{Izumi3}. In detail,
\cite[Remark~2.9 and Theorem~A.1]{GSY} gives a Hermitian matrix satisfying
(E1), (E3), (C) and (2.9) with their parameters $d=d_+$ and
$\omega=1$. Replacing conjugates by transposed entries gives
exactly (4.1)--(4.3) of \cite{EG11}. Hence the subfactor is of
the required Izumi type.

Conversely this Q-system forces the pointed class of the even
system to be trivial by \cite[Lemma~7.1]{Izumi3}. Its twist order
thus divides $t\mu$ by \eqref{eq:eg-period}. The specified matrices
have order $t\,\operatorname{ord}(u)\mu$ for $T$, forcing $u=0$.
Finally the twists of order $\mu$ are exactly $e(m\ell z^2/\mu)$
for units $z$. They distinguish all local square classes of $\ell$.
There is at least one prime of odd valuation in $\mu$, so
\eqref{eq:eg-parity} leaves $2^{k-1}$ sets $P$.
These exhaust the cyclic negative groups, since for every admissible
coefficient $c$ the unit $c/m$ has Jacobi symbol $1$.

To count beyond the cyclic case, use all $C^2\mid\mu$ in
Theorem~\ref{thm:izumi-algebra}. At each $p^j\parallel\mu$ this
supplies the groups $C_{p^{j-l}}\times C_{p^l}$ for
$0\le l\le\lfloor j/2\rfloor$. As in the proof of
Proposition~\ref{prop:lift-count-local} there are two choices by
Galois conjugation when $2l<j$, and we count one when $2l=j$.
All positive conjugates retain the algebra. The single positivity
condition leaves $\tfrac12\prod_{p^j\parallel\mu}(j+1)$ data.
\end{proof}

Thus the cardinality condition on $P$ in \cite[\S\S3.3, 4.1]{EG11}
needs multiplicities. For $t=39$, $\mu=5^2\cdot61$ and $P=\{5,61\}$,
one may take $\ell\equiv2\bmod\mu$. Both Legendre symbols are $-1$,
but $(\ell/\mu)=-1$. This disproves the first assertion of
Conjecture~1 as stated in the preprint. In fact every positive
$t\equiv39\bmod250$ gives an example, since $v_5(\mu)=2$ and
$\mu\equiv5\bmod8$ forces some other prime to occur to odd exponent.
The second assertion follows already from the untwisted data in
\cite[\S5.1 and Theorem~5.1]{GSY}. For an odd abelian $K$ of order $t$
the two groups are $K\times\widehat K$ and $H_-$, giving
$\operatorname{ord}(T)=\exp(K)\exp(H_-)\mid t\mu$.
The case $t=1$ is \cite[Theorem~5(a)]{EG11}.

Two further expectations in \cite[p.~40]{EG11} concern repeated
prime factors and uniqueness. For each $C^2\mid\mu$,
Theorem~\ref{thm:izumi-algebra} and \eqref{eq:eg-period} give
an Izumi subfactor with twist order $t\mu/C$. Thus every prime
square $p^2\mid\mu$ gives an additional datum of order $t\mu/p$,
as in the example at $t=11$ in \cite[(4.12)]{EG11}.
If $\mu$ is composite then $\sigma_0(\mu)\ge4$ since $\mu$ is
not a square. Hence uniqueness of the subfactor requires $\mu$
to be prime. The converse already fails at $t=15$, where
$\mu=229$ and \cite[Corollary~5.9]{GSY} gives three pairwise
Morita inequivalent examples with identical center modular data.

For the extreme orders of the pointed class, Evans and Riesen
\cite[\S\S6.8, 8.7]{ER} and \cite[Theorem~1 and \S5]{ER0}
give spherical realizations with negative dimension root and cyclic
second form $e(z^2/\mu)$, for $u=1$ and $u=0$ respectively. The
untwisted result is announced with a separate working manuscript.
Their examples also yield the two extreme orders in the first
assertion by Galois conjugation and unitarization.
For the second assertion Gannon, Schopieray and Yadav
\cite[Theorems~A(1) and~2.8]{GSY} construct the required algebra
at every odd order. See also the independent cyclic construction
of Huang \cite{Huang}. The group $H_-$ is automatically cyclic
for square-free $\mu$, and \cite[Table~1]{GSY} includes cyclic
examples at $t=11,29,39$ as well. Theorem~\ref{thm:izumi-algebra}
ensures both properties simultaneously at every odd order.

\section{Morita equivalence and partial equivariantization}
\label{sec:lift-morita}

Write $\mathcal C(A,q)$ for the pointed braided category of a metric
group. Let $q_{\mathcal N}$ be the self-braiding form on the invertibles
of $Z(\mathcal N)$, and let $\bar q$ be its reduction to $L^\perp/L$.
For odd order this is also the twist form, as the positive and spherical
structures on the pointed subcategory agree. A subgroup $J$ of a metric
group is Lagrangian if $J=J^\perp$.

\begin{theorem}\label{thm:lift-morita}
For the pair of Theorem~\ref{thm:lift} one has a braided equivalence
\[
 Z(\cC)\simeq
 \mathcal C(L^\perp/L,\bar q)\boxtimes Z(\mathcal N)_{\rm ad}.
\]
Consequently, two such categories are categorically Morita equivalent
exactly when their reduced metric groups are isometric and their
adjoint factors $Z(\mathcal N)_{\rm ad}$ are braided equivalent.

Moreover, $\cC$ is an equivariantization of an odd-order
Haagerup--Izumi category by a subgroup of its inner autoequivalences
if and only if $(L^\perp/L,\bar q)$ contains a Lagrangian subgroup.
\end{theorem}

\begin{proof}
For the regular algebra $A$ of $\operatorname{Rep}(\widehat L)$,
Schauenburg's equivalence \cite[Theorem~3.20]{DMNO} identifies
$Z(\cC)$ with the category of local $A$-modules in $Z(\mathcal N)$.
By \cite[Corollary~3.15]{SWY}, the latter center splits into its
pointed part and its adjoint part. The algebra belongs to the pointed
factor, where local modules realize precisely the metric reduction
\cite[proof of Proposition~5.17]{DMNO}. This proves the displayed
equivalence. The pointed part and its centralizer are intrinsic, so
the Morita criterion follows from the characterization by braided
equivalence of centers \cite[Theorem~3.1]{ENOext}.

A Lagrangian subgroup of the residual metric group lifts to a
Lagrangian $L'\subseteq E$ containing $L$. By Theorem~\ref{thm:lift},
$\mathcal D=\mathcal N_{\widehat{L'}}$ is a Haagerup--Izumi category
and $\mathcal N\simeq\mathcal D^{\widehat{L'}}$ for its conjugation
action. Put $J=\ker(\widehat{L'}\to\widehat L)$. De-equivariantization
by the smaller marked subgroup $L$ gives $\cC\simeq\mathcal D^J$.
Indeed the corresponding algebra in $\mathcal D^{\widehat{L'}}$
is the function algebra on $\widehat{L'}/J$. Taking the fiber at the
identity coset turns an equivariant module into a $J$-equivariant
object. Translating that fiber to all cosets is the inverse, and the
relative tensor product is fiberwise. Conversely, for any subgroup of
the inner action of an odd-order Haagerup--Izumi category, this same
argument realizes its equivariantization by taking $L$ to be the
annihilator of the subgroup in the full Lagrangian $L'$. Thus $L'/L$
is Lagrangian in $L^\perp/L$.
\end{proof}

\begin{corollary}\label{cor:lift-examples}
Let $N=tu$ be odd and $C_j$ the cyclic group of order $j$. The fusion
rules \eqref{eq:odd-rules} admit a unitary realization with
\[
 G=C_N\times C_u,\qquad H=C_u\times C_u,\qquad m=u^2 ,
\]
where the first $C_u$ of $H$ is the subgroup of order $u$ in $C_N$.
For $N=15$ and each of $t=3,5$ there are at least three pairwise
non-Morita-equivalent realizations of the stated rules whose centers
have identical modular data.
\end{corollary}

\begin{proof}
Start with an untwisted positive Haagerup--Izumi category $\mathcal D$
for $C_N$ as in \cite[Theorem~A]{GSY}, taking the positive conjugate
if necessary. For $N=1$ take a Fibonacci category. Write
$\mathcal N=\mathcal D^{C_N}$. Since the pointed associator is trivial,
$\mathcal N_{\rm pt}\simeq Z(\operatorname{Vec}_{C_N})$ as fusion
categories, and the marked Lagrangian is the character subgroup.
By Corollary~\ref{cor:lift-center} the metric on $E$ is the inverse of
the hyperbolic form on $C_N\times\widehat{C_N}$. Let $L$ be the subgroup
of order $t$ of the character subgroup. Then
\[
 E/L=C_N\times(\widehat{C_N}/L),\qquad
 L^\perp/L=C_u\times(\widehat{C_N}/L).
\]
The result on the rules and unitarity now follows from
Theorem~\ref{thm:lift} and the preceding unitarizability theorem.

Use the three order-fifteen categories of \cite[Corollary~5.9]{GSY}.
Their centers have identical modular data and are pairwise braided
inequivalent. In each case the full Lagrangian gives
$Z(\mathcal N)_{\rm ad}\simeq Z(\mathcal D)$ by
Theorem~\ref{thm:lift-morita}. Passing to $L$ adds the same hyperbolic
pointed factor in all three cases. Thus equality of modular data
persists, while the braided inequivalence of the adjoint factors
precludes Morita equivalence.
\end{proof}

\section{Reconstruction from the indicators of one simple}
\label{sec:indicator-reconstruction}

For a metric group $A$ with quadratic form $q_A$ put
$g_r(A)=|A|^{-1/2}\sum_{x\in A}q_A(x)^r$. We first recall the
elementary odd-order reconstruction argument.

\begin{lemma}\label{lem:gauss-detect}
For an odd-order metric group $A$, all $g_r(A)$ are nonzero and
the sequence $(g_r(A))_{r\ge1}$ determines $A$ up to isometry.
\end{lemma}
\begin{proof}
Character orthogonality gives $|g_r(A)|^2=|A[r]|$, since $q_A^r$
is trivial on $A[r]$ at odd order. Taking $r=p^j$ therefore recovers
the elementary divisors for every prime $p$. We can isolate the
$p$-primary factor by taking $r$ divisible by the exponent away
from $p$ and prescribing its residue modulo the $p$-part of the
exponent. The omitted factors then contribute the positive square
root of their order.

For an odd prime $p$, diagonalize the $p$-primary form into cyclic
terms $\exp(2\pi i u x^2/p^k)$ with $p\nmid u$.
Indeed, at the largest order $p^k$ the polarization has a primitive
$p^k$th root as a value. Since $2$ is invertible, some diagonal
value is primitive, and its cyclic summand splits off orthogonally.
Proceed by induction. For $j$ decreasing from the largest exponent
index to one, use $r=p^{j-1}$. The terms of order below $p^j$
contribute only their known positive square roots. The terms of
larger order have already been determined. At order $p^j$, each
remaining term contributes
\[
 p^{(j-1)/2}\epsilon_p\left(\frac up\right),\qquad
 \epsilon_p=\begin{cases}1&p\equiv1\pmod4,\\ i&p\equiv3\pmod4.\end{cases}
\]
This is the ordinary prime Gauss sum. Thus the determinant square
class at every level is determined. Together with the rank it
classifies that level, by the classification over $\mathbb F_p$
and lifting an isometry one power of $p$ at a time. Explicitly, an
error $p^i D$ in a symmetric unimodular matrix $M$ is removed
modulo $p^{i+1}$ by the basis change
$I-\tfrac12p^i M^{-1}D$.
\end{proof}

\begin{theorem}\label{thm:single-indicator}
For the pseudo-unitary categories of Section~\ref{sec:odd-branch},
the following data determine one another.
\begin{enumerate}
\item The sequence $(\nu_r(X))_{r\ge1}$ of any one noninvertible
simple $X$.
\item The multiset of twists of the simple objects of the center,
with neither dimensions nor labels.
\item The modular data of the center up to simultaneous relabeling.
\end{enumerate}
No identification of the fusion rings or choice of pointed
associator is required.
\end{theorem}
\begin{proof}
Write $P_0$ for the pointed metric group of the center, of order
$a$, and $H_+,H_-$ for the two metric groups of orders $s,s+4$.
For $s=1$ use the groups of orders one and five described in
Corollary~\ref{cor:odd-ng-data}. Each noninvertible central simple
contains every noninvertible $X$ exactly once on forgetting.
Indeed the dimensions $b,b+1,b-1$ have the same coefficient
of $td$ in \eqref{eq:odd-support}, where $d=\dim X$.
Thus the third datum gives the first by
\[
 \nu_r(X)=\frac{1}{\dim\cC}\!
   \sum_{\substack{Y\in\Irr Z(\cC)\\ d_Y>1}}d_Y\theta_Y^r .
\]
Here $\dim\cC$ is the positive square root of the dimension of the
center. The third datum also gives the second.

Conversely $d=\max_{r\ge1}|\nu_r(X)|$, by the same formula since
the maximum is attained at the twist order and induction multiplies
dimensions by $\dim\cC$. As $d$ is irrational, the relation
$d^2=a+nd$ recovers $a,n$, hence $t=n/a$ and $s=nt$. Summing over
the two sign quotients, using $d_\pm=b\pm1$ and
$d_\pm\sqrt{|H_\pm|}=(1+b)\sqrt s$, gives
\begin{equation}\label{eq:indicator-two-sums}
 2\nu_r(X)=g_r(P_0\oplus H_+)+g_r(P_0\oplus H_-).
\end{equation}
Indeed the constant terms cancel by $2b=d_++d_-$.

If instead only the twists are given, write
$T_r=\sum_Y\theta_Y^r$ for their unweighted power sums. Their
number is $R=a(s+3)=n^2+3a$. Since $1\le a\le n$ we have
$n^2<R<(n+2)^2$, recovering the odd integer $n$ and then $a$.
Here the splitting gives
\begin{equation}\label{eq:unweighted-twists}
 T_r=\sqrt a\,g_r(P_0)
   \left(1+\frac{\sqrt{s}\,g_r(H_+)+\sqrt{s+4}\,g_r(H_-)}2\right).
\end{equation}

We can now treat both inputs at once. In either case we know
\[
 U_r=g_r(P_0)\bigl(A+B g_r(H_+)+C g_r(H_-)\bigr),
\]
with $(A,B,C)=(0,1,1)$ for $U_r=2\nu_r(X)$ and
$(A,B,C)=(1,\sqrt{s}/2,\sqrt{s+4}/2)$ for $U_r=T_r/\sqrt a$.
On an odd-order metric group the order of $q(x)$ divides that of
$x$, by $q(x)^2=\beta_q(x,x)$ and $q(x)^{\operatorname{ord}(x)^2}=1$.
Since $a\mid s$, the first two factors $P_0,H_+$ have periods
dividing $s$, and the last has period dividing $s+4$.
The two moduli are coprime. Taking $r\equiv0\bmod s$ and varying
$r\bmod(s+4)$ first recovers $g_r(H_-)$ at every residue. For
each fixed residue modulo $s$ take the difference at residues
zero and one modulo $s+4$. This recovers $g_r(P_0)$, since
$g_0(H_-)=\sqrt{s+4}>|g_1(H_-)|$. We can now divide by
$g_r(P_0)$ and solve for $g_r(H_+)$.
Lemma~\ref{lem:gauss-detect} recovers the three metric groups.
The pointed splitting and Theorem~\ref{thm:metric-pair} give the
full modular data.
\end{proof}

In particular Morita equivalent categories in this class have
the same noninvertible indicators, since their centers are braided
equivalent with the canonical positive spherical structures.
For a fixed fusion ring and trivial pointed associator this proves
the assertion of Tucker's Conjecture~5.6 \cite{Tucker} in this class.
Indeed the remaining indicators are $\nu_r(g)=[rg=0]$.
This includes odd-order near-groups of type $G+|G|$, since their
unique noninvertible simple gives a rank-one module category over
the pointed subcategory.

\begin{corollary}\label{cor:homocyclic-indicators}
Suppose every Sylow subgroup of $G$ is homocyclic, that is,
a direct sum of cyclic groups of the same order at each prime.
For fixed $G$, any of the three data of
Theorem~\ref{thm:single-indicator} also determines the indicators
of all invertible simples up to an automorphism of $G$, for
arbitrary pointed associator.
\end{corollary}
\begin{proof}
Corollaries~\ref{cor:lift-center} and~\ref{cor:lift-metric}
identify the metric group of $Z(\mathcal P)$ with
$D=P_0\oplus H_+$. Write $q$ for its quadratic form and
$\pi:D\to G$ for the forgetful map. Its kernel is the
character group $\widehat G$, paired by monodromy with $G$.
Therefore for any lift $z$ of $g$ the indicator formula in
$\mathcal P$ gives
\[
 \nu_r(g)=\frac1n\sum_{\chi\in\widehat G}q(z+\chi)^r
         =[rg=0]q(z)^r .
\]
The inherited spherical structure gives the same indicators in
$\cC$. The formula factors over the primary components.

Fix a prime $p$ and put $G_p=(\Z/p^e\Z)^k$. On $D_p$ the form
$q^{p^e}$ descends to a possibly degenerate form $Q$ on $G_p$,
since the character subgroup is isotropic of exponent $p^e$.
Quotienting by the radical of the polarization gives the same
nondegenerate form on either side, so this quotient is determined
by $D_p$. Here a quadratic form is trivial on its radical by odd
order. Any two surjections from $G_p$ to that quotient differ by
an automorphism of $G_p$. Indeed, modulo $p$ they differ by an
invertible matrix. Lift that matrix, then correct the images of
the basis vectors by elements of $pG_p$ using surjectivity.
The corrected matrix remains invertible. This recovers $Q$ up
to automorphism.

Write a nonzero $g\in G_p$ as $p^j h$ with $h$ of order $p^e$.
If $rg=0$, the primary contribution to $\nu_r(g)$ is
$Q(h)^{r p^{2j}/p^e}$ by lifting $h$ first. This exponent
is integral since $p^{e-j}\mid r$. Thus $Q$ suffices, proving
the claim.
\end{proof}

\subsection{The twist spectrum at rank \texorpdfstring{$2g$}{2g}}
\label{sec:minimal-spectrum}

\begin{theorem}\label{thm:minimal-spectrum}
Among the modular categories of Corollary~\ref{cor:galois-core},
the multiset of twists determines the modular data up to simultaneous
relabeling. Neither the order of the pointed factor nor the spherical
dimensions need be specified.
\end{theorem}

\begin{proof}
For a metric group $A$ write $F_r(A)=\sum_{x\in A}q_A(x)^r$.
At odd order $F_1(A)/\sqrt{|A|}$ is a fourth root of unity,
real for $|A|\equiv1\bmod4$ and imaginary otherwise. Also
$F_2(A)=(\frac{2}{|A|})F_1(A)$. These facts follow on cyclic
summands from the odd Gauss sum formula. We will use
Lemma~\ref{lem:gauss-detect} to recover a metric group from
its sums.

Write $P$ for the pointed factor of order $g$, and $\mathcal A$
for its centralizer. Put
\[
 T_r=\sum_j\theta_j^r,\qquad h=T_0,\qquad
 W_\pm=|T_1\pm T_2|^2 .
\]
We first show how to read off $g$ and the type of $\mathcal A$.
Suppose $\mathcal A$ has the two metric groups $H_+,H_-$ of
orders $s,s+4$ with $s\ge3$. By Theorem~\ref{thm:metric-pair}
and Galois conjugacy, $h=g(s+3)$ and
\begin{equation}\label{eq:minimal-spectrum}
 2T_r=F_r(P)\bigl(2+F_r(H_+)+F_r(H_-)\bigr).
\end{equation}
The normalized first sums $\mu,\nu$ of $H_+,H_-$ are fourth
roots with the same square. The symbols $(\frac2s)$ and
$(\frac2{s+4})$ are opposite. Thus, as an unordered pair,
\[
 \frac{\{W_+,W_-\}}g=
 \begin{cases}
 \{s+4,\ |2+\mu\sqrt s|^2\},&(\frac2s)=1,\\
 \{s,\ |2+\nu\sqrt{s+4}|^2\},&(\frac2s)=-1.
 \end{cases}
\]
The entry closest to $h$ in the original pair is $h+g$ in
the first case and $h-3g$ in the second. Indeed, for imaginary
$\mu,\nu$ the other entry coincides with the first or is $h+5g$,
respectively. For real $\mu,\nu$ it is $h+g(1\pm4\sqrt s)$
or $h+g(5\pm4\sqrt{s+4})$, respectively, with $s\ge5$.
Consequently the closest value determines $g$ and then $s$.

We check all the Fibonacci cases at the same time. Put
$\zeta=\exp(2\pi i/5)$. Each factor contributes $1+\zeta^{ar}$
to the product giving $T_r$, with $a=\pm1,\pm2$.
This also follows directly from balancing
$\theta^2+d\theta+1=0$, $d^2=1+d$. Since
$(1+\zeta^a)(1+\zeta^{-2a})=-\zeta^{2a}$,
a single factor gives
\[
 \{W_+,W_-\}/g=\{3\pm2\operatorname{Re}(\zeta^{2a})\}.
\]
For two factors with exponents $a,b$ the corresponding pair is
\[
 \{c\pm2\operatorname{Re}(\zeta^{2(a+b)})\},\qquad
 c=\begin{cases}
 7& b=\pm a\pmod5,\\
 2& b\ne\pm a\pmod5.
 \end{cases}
\]
Here $|1+\zeta^a|$ is $\varphi$ for $a=\pm1$ and
$\varphi^{-1}$ for $a=\pm2$, with $\varphi=(1+\sqrt5)/2$.
Both entries are irrational except for $b=-a$, when they are
$5,9$. In that case the closest-value rule gives $s=1$.
Thus two irrational entries identify the other Fibonacci cases,
and $h=2g$ or $4g$ distinguishes them since $g$ is odd.
In all Fibonacci cases $|T_1|/\sqrt g$ gives the number of
exponents of each absolute value. The quotient
$T_1/\overline{T_1}$ gives $\zeta^{\sum a}$ up to sign, which
uniquely determines the sum modulo five. These data determine
the unordered exponents. Dividing out the nonzero Fibonacci
factors for every $r$ recovers $F_r(P)$ and finishes these cases.

Return to $s\ge3$. Choose between the given spectrum and its
square by taking the smaller of $|T_1|$ and $|T_2|$ as the first
absolute sum. This chooses the positive spherical realization.
Indeed for a positive realization the normalized sums are
opposite, so
\[
 F_1(H_+)F_1(H_-)=(-1)^{(s+1)/2}\bigl(2b-s-2\bigr),
 \qquad b=c_B .
\]
This equality persists under Galois conjugation. The normalized
sums are thus opposite exactly when $b$ is the larger root.
The automorphism squaring the odd-order roots of unity negates
the product on the left by the two Jacobi symbols. It therefore
interchanges the two dimension choices.
Put $u=(\sqrt{s+4}+\sqrt{s})/2$. The normalized absolute sums
$|T_r|/\sqrt g$ for $r=1,2$ are $|1\pm\mu/u|$ on the positive
side and $|1\pm\mu u|$ on the other. The former is smaller
for imaginary $\mu$ since $u>1$, and for real $\mu$ since then
$u-1/u=\sqrt s>2$.

Work with this positive choice, so $\nu=-\mu$. From
\[
 T_1/\sqrt g=\omega(1-\mu/u),\qquad
 \omega=F_1(P)/\sqrt g ,
\]
we recover $\mu$. For real $\mu$ use absolute values. For
imaginary $\mu$ the two possible factors have arguments strictly
between $-\pi/4$ and $\pi/4$, so they are distinct even modulo
the fourth roots of unity.

It remains to separate the pointed factor, whose order may share
primes with both metric groups. Write $P=P_+\oplus P_-\oplus P_*$
according as the primes divide $s$, divide $s+4$, or divide neither.
Take coprime moduli $s|P_+|,(s+4)|P_-|,|P_*|$ and denote the
residues of $r$ by $x,y,z$. On an odd-order metric group every
$q_A(v)$ has order dividing the order of $v$, by homogeneity
and $q_A(v)^2=\beta_{q_A}(v,v)$. Thus the Chinese remainder
theorem lets us vary the three residues independently. We know
the three group orders by factoring $g$. Setting $x=y=0$
first recovers $F_z(P_*)$ from \eqref{eq:minimal-spectrum}.
Taking $z=0$ and dividing by $|P_*|$ leaves the array
\[
 M_{xy}=P_x Q_y(2+A_x+B_y),
\]
where $P_x=F_x(P_+)$, $Q_y=F_y(P_-)$,
$A_x=F_x(H_+)$ and $B_y=F_y(H_-)$. We know all four values at
zero and $A_1=\mu\sqrt s$, $B_1=-\mu\sqrt{s+4}$.
The entries $M_{10},M_{01}$ therefore determine $P_1,Q_1$,
since $2+s>\sqrt{s+4}$ and $2+s+4>\sqrt s$.
Now
\[
 \frac{M_{x0}}{Q_0}-\frac{M_{x1}}{Q_1}=P_x(B_0-B_1),\qquad
 \frac{M_{0y}}{P_0}-\frac{M_{1y}}{P_1}=Q_y(A_0-A_1).
\]
Both differences of the known factors are nonzero. This gives
$P_x,Q_y$ everywhere. They never vanish, so the row and column
at zero recover $A_x,B_y$. The three metric groups and hence
the modular data now follow. If the spectrum was squared, apply
the inverse cyclotomic automorphism to return to the original
data.
\end{proof}

\subsection{Preserving the stabilizer in the homocyclic case}
\label{sec:homocyclic-marking}

An automorphism of the invertible group acts on the fusion rules
\eqref{eq:odd-rules} if it preserves the subgroup $H$. We strengthen
Corollary~\ref{cor:homocyclic-indicators} accordingly.

\begin{proposition}\label{prop:homocyclic-marking}
Under the hypotheses of Corollary~\ref{cor:homocyclic-indicators},
two categories with the same invertible group $G$ and the same
modular data of their centers admit
a based-ring isomorphism preserving all higher indicators.
\end{proposition}

\begin{proof}
It suffices to match $H$ at each prime while preserving the form
$Q$ of that corollary. The isomorphism on invertibles then induces
one on the cosets indexing the noninvertibles. We work with
additive quadratic forms taking values in $\Q/\Z$.

Fix $p$ and abbreviate $G_p$ to $V=R^k$, where
$R=\Z/p^e\Z$. Write $D=D_p$ and $H=H_p$ in this proof.
The projection $\pi:D\to V$ has Lagrangian kernel $V^\vee$,
identified by the polarization with the characters of $V$.
The subgroup $H$ has a distinguished lift isometric to $(P_0)_p$,
by Corollary~\ref{cor:lift-center}. Its elements have order
dividing $p^e$. Thus $H$ lies in $U=\operatorname{rad} Q$,
where $Q(\pi z)=p^e q_D(z)$. We show that the isometry class of
$(P_0)_p$ determines the orbit of $H$ under the isometries of
$(V,Q)$.

Diagonalize $Q$ over $R$, writing
\[
 V=\bigoplus_{i=0}^e V_i,\qquad
 Q(x)=p^{-e}\sum_{i<e}p^i x_i^{\mathsf t}M_i x_i
       \pmod{\Z},
 \qquad
 U=\bigoplus_{i=1}^e p^{e-i}V_i
\]
with $M_i$ symmetric unimodular. This is ordinary elimination
starting with an entry of least valuation, made diagonal using
that $2$ is a unit. On $U'= \bigoplus_{0<i<e}p^{e-i}V_i$ use
coordinates $v_i\bmod p^i$ corresponding to $p^{e-i}v_i$.
Equip $U'$ with the nondegenerate form
\[
 F(v)=\sum_{0<i<e}p^{-i}v_i^{\mathsf t}M_i v_i .
\]
Extend it by zero on $V_e$.

There is a group section of $\pi$ over $U$ with form $-F$.
Indeed choose lifts $X$ of the coordinate basis of $V$, writing
$Xx$ for their integral linear combination. We may arrange
\[
 q_D(Xx)=p^{-2e}\sum_{i<e}p^i x_i^{\mathsf t}M_i x_i .
\]
The difference has denominator dividing $p^e$ and any such
quadratic polynomial is removed by adding characters to the
chosen lifts. Identify a character $y$ with the function
$x\mapsto p^{-e} y^{\mathsf t}x$. Pairing with the lifts shows
$p^e X_i v=2p^i M_i v$ in the character subgroup for $i<e$,
and $p^e X_e v=0$. Hence the maps
\[
 p^{e-i}v\longmapsto p^{e-i}X_i v-2M_i v
 \quad(0<i<e),\qquad v\longmapsto X_e v\quad(i=e)
\]
are well defined and have the asserted form.

For a finite abelian $p$-group $W$ write
\[
 W^{(i)}=W[p^i]/\bigl(W[p^{i-1}]+pW[p^{i+1}]\bigr).
\]
Multiplying an additive form by $p^{i-1}$ on $W[p^i]$ gives its
level-$i$ form on this vector space, with values in
$p^{-1}\Z/\Z$. For a nondegenerate form these level forms are
nondegenerate and classify the group with its form, by the
diagonalization and lifting argument of Lemma~\ref{lem:gauss-detect}.

Let $f$ be the form on $H$ from its distinguished lift. The two
lifts of $H$ differ by a homomorphism $\chi:H\to V^\vee$, so
\[
 f(h)=-F(h)+\chi(h)(h).
\]
For $h\in H[p^i]$ with $i<e$, the character $\chi(h)$ has
order dividing $p^i$ and $h\in pV$. Thus $p^{i-1}\chi(h)(h)=0$.
It follows that $H^{(i)}\to U^{(i)}$ is an isometric embedding
for the level forms of $f$ and $-F$ for $i<e$. At level $e$
the map is injective since it is induced by an inclusion of
groups killed by $p^e$, since $pW\subseteq W[p^{e-1}]$ there.

Split off the free $R$-summands of $H$. Their projection to
$V_e$ is a direct summand by the level-$e$ injection. A change
of basis of $V_e$ and a shear $V_e\to U'$ carry those summands
to a fixed coordinate subspace of $V_e$. Both preserve $Q$.
The remaining summands project injectively to $U'$ by the
lower-level injections. Indeed independent images at all levels
extend to generators of $U'$ by completing the bases of
$U'^{(i)}$ and lifting to elements killed by $p^i$. The resulting
map of groups is an isomorphism, since modulo $p$ its matrix is
block triangular with invertible diagonal blocks.
Their $V_e$-components can therefore be removed by a shear
$\bigoplus_{i<e} V_i\to V_e$, since a homomorphism from a subgroup
to $R$ extends by character duality. Again this preserves $Q$.
These changes leave the lower-level embeddings unchanged.

The image in $U'$ is now a nondegenerate summand for $F$, with
level forms prescribed by $-f$. Its orthogonal complement is
also determined up to isometry, by cancellation over
$\mathbb F_p$ at each level. Thus the possible images are
conjugate by isometries of $(U',F)$.

Finally every such isometry lifts to an isometry of $(V,Q)$.
Let $l$ be the total rank of the blocks $0<i<e$. On them put
$N=\operatorname{diag}(p^i I)$ and
$J=\operatorname{diag}(p^{-i}M_i)$, lifting the matrices to the
$p$-adic integers. A matrix $A$ lifting the given isometry on
$U'$ preserves the sublattice $N\mathbb Z_p^l$
and is invertible over $\mathbb Z_p$, as seen modulo $p$.
The matrix $A^{\mathsf t}JA-J$ is integral. Hence
\[
 Z=J^{-1}(A^{\mathsf t}JA-J)
\]
is self-adjoint for $J$ and has image in the same sublattice.
Since $J^{-1}\mathbb Z_p^l=N\mathbb Z_p^l$, all entries of $Z$
are divisible by $p$. The series $C=(I+Z)^{-1/2}$ converges, as
$\binom{-1/2}{j}=(-1)^j\binom{2j}j/4^j$ is $p$-integral. It acts trivially
modulo that sublattice. Thus $AC$ still lifts the given isometry
and satisfies $(AC)^{\mathsf t}J(AC)=J$. The integral matrix
$N^{-1}ACN$ preserves $NJN$ and restricts to the prescribed
action under $v\mapsto p^eN^{-1}v$. Reducing modulo $p^e$ and
acting identically on $V_0,V_e$ gives the required lift.
\end{proof}

\subsection{Two generators in each primary component}
\begin{proposition}\label{prop:lift-two-generators}
Suppose that each primary component of
$D=P_0\oplus H_+$ can be generated by at most two elements.
For a fixed group $G$, the three equivalent data in
Theorem~\ref{thm:single-indicator} determine the pointed tensor category
$\mathcal P$ with its marked subgroup $H$ up to tensor equivalence.
\end{proposition}

\begin{proof}
The metric group $D$ is that of $Z(\mathcal P)$ by
Corollaries~\ref{cor:lift-center} and~\ref{cor:lift-metric}. The
character subgroup $\widehat G$ is a Lagrangian. We show that at
each prime the orthogonal group acts transitively on Lagrangians
of this abstract group type.

Fix an odd prime $p$. A cyclic $D_p$ has at most one subgroup of
any given order. Otherwise diagonalize $D_p$ as
$C_{p^\alpha}\oplus C_{p^\beta}$ with $0<\alpha\le\beta$. Write its
form as
\[
 q(x,y)=\exp\bigl(2\pi i(u x^2/p^\alpha+v y^2/p^\beta)\bigr),
 \qquad p\nmid uv .
\]
If a Lagrangian $J$ has type
$C_{p^h}\oplus C_{p^{m-h}}$, where $2m=\alpha+\beta$ and $2h\le m$,
then $J[p^h]=D_p[p^h]$ by cardinalities. In fact $J[p^h]$ has order
$p^{2h}$, the largest possible order of $D_p[p^h]$. Its isotropy
forces $2h\le\alpha$. Its orthogonal complement is $p^hD_p$, so
reduction by this characteristic subgroup leaves a cyclic Lagrangian
in a group with the same coefficients $u,v$ and exponents
$\alpha'=\alpha-2h$, $\beta'=\beta-2h$.

For $\alpha'=0$ the reduced subgroup is unique. Otherwise a generator
of the reduced Lagrangian has order $p^{(\alpha'+\beta')/2}$.
If $\beta'>\alpha'$ the second coordinate must supply this order.
Its contribution to the form has exact denominator $p^{\alpha'}$,
so the first coordinate is a unit. For $\beta'=\alpha'$ at least
one coordinate is a unit, and isotropy forces both to be units.
After rescaling we obtain a generator
\[
 (1,p^{(\beta'-\alpha')/2}z),\qquad
 u+v z^2\equiv0\pmod{p^{\alpha'}} .
\]
The two roots differ by sign, since $p$ is odd and $z$ is a unit.
A coordinate reflection lifts to the original $D_p$ and identifies
the two subgroups, since $J$ is the full preimage of its reduction.

Combining the primary isometries identifies the character subgroups.
De-equivariantizing recovers $\mathcal P$ as in
Section~\ref{sec:lift-associator}. The resulting equivalence also
preserves $H$. Indeed if $G_p$ is cyclic then $H_p$ is the unique
subgroup of its order. If $G_p$ is noncyclic then $E_p$ already
requires two generators, since $E_p$ surjects onto $G_p$. As
$D_p=(P_0)_p\oplus E_p$ on underlying groups, $H_p$ is then trivial.
\end{proof}

\section{Pointed subcategories in one Haagerup--Izumi Morita class}
\label{sec:lift-ranktwo}

For an odd-order unitary Haagerup--Izumi category $\cC$, let $D$
be the metric group of $Z(\mathcal P)$. By
Corollaries~\ref{cor:lift-center} and~\ref{cor:lift-metric} it is
the positive metric group $H_+$ of the center of $\cC$.

\begin{proposition}\label{prop:lift-all-marks}
The pointed tensor categories of all unitary Haagerup--Izumi
categories Morita equivalent to $\cC$ are parametrized up to tensor
equivalence by the orbits of Lagrangian subgroups $J\le D$ under
the orthogonal group of $D$. The group of invertibles associated to
$J$ is $D/J\simeq\widehat J$.
\end{proposition}

\begin{proof}
The proof of Theorem~\ref{thm:single-indicator} recovers $D$ from
the modular data of the center, so every category in question has
this same metric group. The character subgroup of its pointed center
specifies a Lagrangian. Conversely write $\cC$ as the de-equivariantization
of $\mathcal N$ by Theorem~\ref{thm:lift}. The metric group of
$Z(\mathcal N)_{\rm pt}$ is $D$ with inverse form. Use any $J$ in
place of the marked Lagrangian of $\mathcal N$. By
Theorem~\ref{thm:lift-morita} the result has center
$Z(\mathcal N)_{\rm ad}$ and hence stays in the given Morita class.
Its pointed center has character subgroup $J$ by the graph of
Section~\ref{sec:lift-associator}. An isometry carrying one such
subgroup to another identifies their regular algebras and hence the
pointed tensor categories. Conversely a tensor equivalence of pointed
categories induces an equivalence of centers preserving the objects
supported at the identity. Finally the perfect pairing identifies
$D/J$ with $\widehat J$.
\end{proof}

For an element $x$ of finite order $k$ in a pointed group write
$\eta_x=\prod_{\ell=0}^{k-1}\omega(x,\ell x,x)$. For $G=C_k\times C_j$
with $j\mid k$ and ordered generators $x,y$, the three roots
\begin{equation}\label{eq:lift-triple}
  \eta_x,\qquad \eta_y,\qquad
  \eta_{x+y}\eta_x^{-1}\eta_y^{-k/j}
\end{equation}
specify the cohomology class. Indeed $H^3(G,\C^\times)$ has order
$kj^2$ by the integral K\"unneth formula in degree four. The two
cyclic carry cocycles give arbitrary $k$th and $j$th roots in the
first two positions and one in the third. The mixed cocycle
\[
 ((a,b),(c,d),(e,f))\longmapsto
 \zeta_j^{\,b\lfloor(c+e)/k\rfloor}
\]
uses the representatives $0\le c,e<k$ and gives $\zeta_j$ in the
third position and one in the others. The cocycle identity is the
carry identity for addition modulo $k$.

\begin{theorem}\label{thm:lift-cyclic-morita}
Let $t\ge3$ be odd. In the Morita class of a unitary cyclic
Haagerup--Izumi category of order $t$ and pointed class of order $o$,
the groups of invertibles of the unitary Haagerup--Izumi categories
are precisely
\[
 C_k\times C_j,\qquad k=t/j,\qquad j^2\mid t/o.
\]
For each such group the pointed tensor category is unique up to
tensor equivalence. If the cyclic class has value $\zeta_o^u$ at
a generator, take $u$ prime to $t$ by lifting modulo $o$. Then for
suitable generators of $C_k\times C_j$ its class has triple
\begin{equation}\label{eq:lift-ranktwo-class}
 \bigl(\zeta_{jo}^u,\,1,\,\zeta_j^{2u}\bigr).
\end{equation}
In particular it has order $jo$.

Conversely a unitary Haagerup--Izumi category on $C_k\times C_j$,
$j\mid k$, is Morita equivalent to one on $C_{kj}$ exactly when its
pointed class has the form \eqref{eq:lift-ranktwo-class} in some
generators, for some $o\mid k/j$ and $u$ prime to $kj$.
Every displayed class occurs.
\end{theorem}

\begin{proof}
Put $A=t/o$ and $B=to$. By Corollary~\ref{cor:lift-cyclic} the group
underlying $D$ is $C_B\times C_A$. If $J$ is a Lagrangian of type
$C_k\times C_j$ with $j\mid k$, then $D[j]=J[j]$ by cardinalities.
Isotropy forces $j^2\mid A$ by diagonalizing at each prime as in
Proposition~\ref{prop:lift-two-generators}. That proposition and
Proposition~\ref{prop:lift-all-marks} also give uniqueness of the
pointed category for a fixed group.

We give coordinates for $D$. For the cyclic pointed category take
a lift $z$ of its generator in $D$. Then $q(z)^t=\zeta_o^u$.
Multiplying $z$ by a character changes $q(z)$ by an arbitrary
$t$th root, so choose $q(z)=\zeta_B^u$. Let $w$ be the character
paired with $z$ by $\zeta_t^{2u}$. It generates the character subgroup.
Since $q(w)=1$ and the polarization on $z,z$ is $\zeta_B^{2u}$,
the element $w-oz$ is orthogonal to $z$ and has value
$\zeta_A^{-u}$. The element $z$ has order $B$, and its cyclic
subgroup is nondegenerate. Thus the orthogonal complement has
order $A$ and is generated by $w-oz$. In these coordinates
\[
 q(c,d)=\exp\bigl(2\pi i u(c^2/B-d^2/A)\bigr),
 \qquad w=(o,1).
\]

For $j^2\mid A$ take $J=D[j]+\langle jw\rangle$. The first summand
is isotropic, its orthogonal complement is $jD$, and $w$ is isotropic.
The intersection has order $j$, so $|J|=j^2(t/j)/j=t$.
In the quotient put $x=z+J$ and $y=w+J$. They generate since $z,w$
generate $D$. We have $jy=0$, and $kx=0$ follows from
$(A/j)(w-oz)\in D[j]$ and $j\mid A/j$. As the quotient has order
$kj$, these give independent generators of orders $k,j$.
Computing $q(z)^k$, $q(w)^j$ and $\beta_q(z,w)^k$ now gives
\eqref{eq:lift-ranktwo-class} by \eqref{eq:lift-conductor}.

Every value $\zeta_o^u$ on $C_t$ is realized by
Theorem~\ref{thm:lift-all}, so the construction realizes every
displayed triple. If a category has such a triple, its pointed
category is equivalent to the one just constructed. Thus its $D$
also contains a cyclic Lagrangian. Using this subgroup in
Proposition~\ref{prop:lift-all-marks} gives a cyclic member of
its own Morita class.
\end{proof}

The case $o=1$ includes the noncyclic carry classes obtained from
untwisted cyclic subgroup duals in \cite[\S4.2]{GSY}. For example,
at $t=27$ a cyclic class of order three allows a second group
$C_9\times C_3$ with pointed class of order nine. A cyclic class
of order nine allows only the cyclic group.

\begin{corollary}\label{cor:lift-ranktwo-count}
Fix odd $j\mid k$ with $t=jk\ge3$. Among the unitary
Haagerup--Izumi categories on $C_k\times C_j$ whose Morita class
has a cyclic member, the number of pointed tensor categories up
to tensor equivalence is exactly
\[
 \prod_{p^e\parallel k/j}(2e+1).
\]
The number of distinct modular data of their centers is at least
$\sigma_0(\mu)/2$ times this product, with equality when
$\mu=t^2+4$ is squarefree.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:lift-cyclic-morita} the possible centers are
exactly those arising from cyclic members whose pointed classes have
orders $o\mid k/j$. The number of possible positive metric groups
is the number of cyclic class orbits for these orders. Indeed the
orbit determines $D$, and the cyclic Lagrangian is unique up to
isometry by Proposition~\ref{prop:lift-two-generators}. The same
uniqueness for $C_k\times C_j$ shows that these metric groups count
the pointed categories on this group as well. Summing $2^{c(o)}$
over $o\mid k/j$ gives the product. The modular data count follows
by summing Proposition~\ref{prop:lift-count-local} over the same orders.
\end{proof}

\subsection{The stabilizer in a based ring isomorphism}
\label{sec:lift-counter}

There is a separate issue when all the noninvertible simples are
self-dual. In this case even the pointed categories can be tensor
equivalent and all indicator sequences can agree as a multiset,
while every identification preserving the fusion rules changes some
indicator. The obstruction is the position of the stabilizer $H$.

\begin{proposition}\label{prop:lift-counter}
For every prime $p\ge5$ and every $r\ge2$, put $P=p^r$.
There are $p^{r-1}$ pairwise Morita equivalent unitary categories
with the same based ring \eqref{eq:odd-rules}, with
\[
 G=C_{P^3}\times C_P,\qquad H\simeq C_{P^2}.
\]
Their pointed categories are tensor equivalent, and they have the
same multiset of indicator sequences of simple objects. No based
ring isomorphism between two of them preserves all the indicators.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:lift-RW} with the factors reversed to obtain one
near-group category on $E=C_{P^2}\times C_{P^4}$ with form
\[
 q_{\mathcal N}(u,v)=\exp\bigl(2\pi i(-u^2/P^2+v^2/P^4)\bigr).
\]
We may take the positive conjugate with this same form. Indeed
$s=P^6$ is a square and the field argument of
Theorem~\ref{thm:lift-all} works with $\Q(\zeta_{P^4})$ in place of
$\Q(\zeta_o)$. For $0\le h<P$ with $h\equiv2\bmod p$, set
\[
 L_h=\langle(P,P^2h)\rangle.
\]
This is isotropic of order $P^2$. In $E/L_h$ write
$x=(0,1)+L_h$ and $y=(1,Ph)+L_h$. These elements generate, with
$P^3x=Py=0$, and the order of the quotient is $P^4$. Hence $x,y$
are independent generators of orders $P^3,P$.

Choose $k$ with $hk\equiv1\bmod P$. Then $(1,Pk)\in L_h^\perp$
and its image
\[
 w_h=y+P(k-h)x
\]
has order $P^2$, since $k-h$ is a unit modulo $p$. It generates
$H_h=L_h^\perp/L_h$ and has quadratic value
$\zeta_{P^2}^{\,k^2-1}$. The coefficients $k^2-1$ are units with
the same residue modulo $p$, so their ratios are squares modulo
$P^2$. The reduced metric groups are therefore isometric. By
Theorems~\ref{thm:lift} and~\ref{thm:lift-morita} the corresponding
categories are unitary up to tensor equivalence and Morita equivalent
to one another. Their based rings are isomorphic, since scaling $x$
by a unit can carry any $H_h$ to any other and \eqref{eq:odd-rules}
depends only on the pair $(G,H_h)$.

By \eqref{eq:lift-conductor} the triple \eqref{eq:lift-triple} is
\[
 \bigl(\zeta_P^{-1},\ \zeta_P^{\,1-h^2},\ 1\bigr).
\]
Here the mixed polarization on the chosen lifts has order dividing
$P^3$. All ratios of the units $1-h^2$ are squares modulo $P$, so
scaling $y$ identifies these pointed categories. The indicators on
the noninvertibles agree by Theorem~\ref{thm:single-indicator}.
This gives equality of the multisets.

Now take parameters $h,h'$ and write primes on the target generators.
An isomorphism on the group of invertibles has the form
\[
 x\longmapsto\alpha x'+\delta y',\qquad
 y\longmapsto P^2\gamma x'+\lambda y'
\]
with $\alpha,\lambda$ units. Preservation of $\nu_{P^3}(x)$ and
$\nu_P(y)$ requires, modulo $P$,
\[
 \alpha^2\equiv1,\qquad
 \lambda^2(1-(h')^2)\equiv1-h^2.
\]
Indeed the mixed pairing disappears in both powers, and the extra
$y'$ and $P^2x'$ terms contribute one in the respective powers.
A based ring isomorphism must also send $H_h$ to $H_{h'}$, forcing
\[
 \alpha(h^{-1}-h)\equiv
 \lambda((h')^{-1}-h')\pmod P
\]
by comparing the two coordinates of the image of $w_h$.
Squaring and substituting the first two congruences gives
$h^{-2}-1\equiv(h')^{-2}-1\bmod P$. Thus $h^2\equiv(h')^2\bmod P$.
Since $h+h'\equiv4\bmod p$ we obtain $h=h'$, as claimed.
\end{proof}

For $p=3$ the same construction gives $3^{r-2}$ examples for
$r\ge3$, now with $H\simeq C_{P^2/3}\times C_3$. Take $h\equiv4\bmod9$.
Then $1-h^2$ has valuation one. In coordinates $a x+b y$ the
stabilizer condition is
\[
 a\equiv P b(h^{-1}-h)\pmod {P^2},
\]
so $H_h=\langle w_h,P^2x\rangle$ and scaling $x$ still identifies
the subgroups. The cyclic summand generated by $w_h$ has order
$P^2/3$ and is nondegenerate, since its quadratic value has this
order. Its form is fixed up to isometry because $(k^2-1)/3$ has
fixed nonzero residue modulo three. Its orthogonal complement has
order three and is also fixed, since the normalized Gauss sum is
unchanged under isotropic reduction. Indeed the sum over each
$L_h$-coset vanishes off $L_h^\perp$ and the remaining terms give
the reduced sum with multiplicity $|L_h|$. Scaling $y$ again identifies
the pointed categories. In the last two congruences of the proof,
divide both sides by three before squaring and substituting modulo
$P/3$. This gives $(h^{-2}-1)/3\equiv((h')^{-2}-1)/3\bmod(P/3)$,
again forcing $h=h'$.

\section{Recovery from a connected \'etale algebra}\label{sec:data-realization}

Let $\mathcal A$ be a positive modular category with the two blocks
of Theorem~\ref{thm:metric-pair}, where $s\geq3$. Write $C_u$ for the
label of $\{\pm u\}$ in $H_+$ and $D_v$ for the label of $\{\pm v\}$
in $H_-$, with nonzero indices. Their dimensions are $b+1$ and $b-1$.
We have
\[
 b+b^{-1}=s+2,\qquad (b-1)^2=sb,\qquad
 \dim\mathcal A=s(1+b)^2.
\]
Yu \cite[Theorems 3.5 and 3.8]{YuSL} recovered a near-group category
from a nontrivial connected \'etale algebra when the two Weil summands
have prime levels $p$ and $p+4$. At composite orders there can be
additional simples of twist one, and the algebra can be larger.

\begin{theorem}\label{thm:recover-core}
The following conditions are equivalent.
\begin{enumerate}
\item[(i)] $\mathcal A$ contains a connected \'etale algebra other than the
unit which is not Lagrangian.
\item[(ii)] $\one+B$ admits a connected \'etale algebra structure.
\item[(iii)] $\mathcal A$ is braided equivalent to the adjoint subcategory
of the center of a pseudo-unitary near-group category of type $(G,s)$
with $|G|=s$.
\end{enumerate}
Every algebra $L$ in the first condition contains such an algebra
$\one+B$. There is an isotropic subgroup $H\le H_+$ of order $k$ with
\[
 L\simeq\one+B+2\sum_{u\in(H\setminus\{0\})/\{\pm1\}}C_u .
\]
For every connected \'etale algebra of this form, even a Lagrangian
one, the category $\mathcal A_L$ has $s/k$ invertibles forming an abelian
group and $k$ noninvertible simples forming a single orbit. The latter
are self-dual and have dimension $(b-1)/k$. Their stabilizer has order
$h=s/k^2$ and each of their squares contains every noninvertible
simple with multiplicity $h$.
\end{theorem}

\begin{proof}
Let $L$ be any nontrivial connected \'etale algebra. Write
$\mathcal D=\mathcal A_L$, $\mathcal E=\mathcal A_L^0$ and
$F:\mathcal A\to\mathcal D$ for the free module functor. For a simple
local module $M$ put $r_{XM}=[F(X):M]$. We use
\cite[Corollaries 3.30 and 3.32]{DMNO} and
\cite[Theorem 3.2]{SWY}, with $S$ unnormalized. The twist of $L$ is
trivial \cite[Lemma 2.2.4]{SchTw}. All dimensions are positive by
\cite[Theorem 1.18 and Remark 1.19]{KO}, and
the vacuum column of the normalized intertwining relation reads
\begin{equation}\label{eq:data-vac}
 \frac{S_{X,L}}{\dim L}=\sum_M r_{XM}\dim M .
\end{equation}

\emph{The coefficient of $B$.}
Write $x=[L:B]$, $y=\sum_{[u]}[L:C_u]$ and
$z=\sum_{[v]}[L:D_v]$. Put $a=1+y-z$ and $p=x+y+z$.
Then $\dim L=a+pb$, and the left side of \eqref{eq:data-vac}
for $X=B$ is
\[
 \lambda=\frac{ba+p}{a+pb}.
\]
It is nonzero since $b$ is irrational and $p>0$. Thus $\lambda\ge1$
by \eqref{eq:data-vac}, so $a-p=1-x-2z\ge0$.
If $x=0$, then $z=0$ and $y\ge1$. This gives
$1<\lambda=1+(b-1)/(1+y(1+b))<2$.
But $\lambda$ is an algebraic integer and its conjugate is
$\lambda^{-1}$, so its trace would be an integer strictly between
$2$ and $5/2$. Thus $x=1$, $z=0$ and $\lambda=1$.
Consequently $k=1+y$ gives $\dim L=k(1+b)$ and
$\dim\mathcal E=s/k^2=h$, a rational algebraic integer.
Only the vacuum column contains $B$. Every $D_v$ row vanishes in
the branching matrix, by \eqref{eq:data-vac}.

\emph{The local modules.}
Each nontrivial simple local module restricts to a sum of $C_u$'s.
Its dimension is an integer since it is an algebraic integer of the
form $j/k$. None is self-dual. Indeed the twist order is odd, and
the Galois image of the vacuum in Lemma~\ref{lem:odd-square} is the
vacuum itself because all dimensions are rational. The square
identity there proves the claim.

On $H_+$ set $m(0)=2$, $m(u)=[L:C_u]$ for $u\ne0$, and define
\[
 w(u)=\frac1k\sum_{v\in H_+}m(v)\beta_+(u,v).
\]
Since $\sum m(v)=2k$, we have $w(0)=2$ and $|w(u)|\le2$.
For $u\ne0$, equation \eqref{eq:data-vac} gives
$w(u)=\sum_M r_{C_u M}\dim M$.
The nontrivial modules occur in dual pairs with equal multiplicities
because $C_u$ is self-dual. Therefore $\mathcal E$ is pointed,
$0\le m(u)\le w(u)\le2$ and $w(u)-m(u)$ is even.

Let $J$ be generated by the support of $m$. Then
$\{u:w(u)=2\}=J^\perp$ by equality in the triangle inequality.
Fourier inversion gives
$m(v)=(k/s)\sum_u w(u)\overline{\beta_+(u,v)}$.
Hence $H=\{v:m(v)=2\}$ is the annihilator of the support of $w$,
so it is a subgroup. It is isotropic because $L$ has trivial twist.
Write $l=|H|$. There are $2(k-l)$ values of $u$ with $m(u)=1$,
exactly the points with $w(u)=1$. Since $\sum w(u)=2s/k$,
\[
 |J|\ge 2k-l,\qquad |J^\perp|=k(h-1)+l.
\]
If $h>1$, the inequality
$s=|J|\,|J^\perp|\ge(2k-l)(k(h-1)+l)$ gives
$(k-l)(k(h-2)+l)\le0$. Thus $l=k$ and $m=2\mathbf{1}_H$ in this
case.

\emph{Inverting the free module matrix.}
Use the inner product on the Grothendieck group for which the
simples are orthonormal. In this group put
\[
 R=F(B)-\one,\qquad U_u=F(C_u)-R\ (u\ne0),\qquad U_0=2\one .
\]
Here $R$ is an object, but $U_u$ is initially a virtual class.
By adjunction, $\langle F(X),F(Y)\rangle=\dim\Hom(XY^*,L)$.
Using Lemma~\ref{lem:two-blocks} and \eqref{eq:triple} gives
\begin{align*}
 \|R\|^2&=k,\qquad
 \|F(D_v)\|^2=\langle F(D_v),R\rangle=k,\\
 \langle F(C_u),R\rangle&=k,\qquad
 \langle F(C_u),F(C_v)\rangle=k+m(u+v)+m(u-v).
\end{align*}
In the last two terms $u,v$ are nonzero elements of $H_+$.
For example $D_v^2$ contains the unit and each $C_u$ once and
omits $B$, while $BD_v$ contains $B$ and each $C_u$ once.
It follows that $F(D_v)=R$ and
\[
 \langle R,U_u\rangle=0,\qquad
 \langle U_u,U_v\rangle=m(u+v)+m(u-v).
\]
In addition,
\begin{equation}\label{eq:data-module-pair}
 R U_u=2R,\qquad U_u U_v=U_{u+v}+U_{u-v}.
\end{equation}
Indeed $C_uD_v=W=B^2-\one$ gives the first identity. In the
second use $C_uC_v=W+C_{u+v}+C_{u-v}$, with $C_0=\one+B$
in this formula. All the free module classes are central.

No constituent $Y$ of $R$ is invertible. It occurs in every
$F(D_v)$, whence
\[
 \dim Y\ge\frac{(s+3)(b-1)}{2k(1+b)}
      \ge \frac{s+3}{2\sqrt{s+4}}>1.
\]
The integrality of $w$ and Fourier inversion give $m(2u)=m(u)$
by applying the cyclotomic automorphism at two. Hence
$\|U_u\|^2=2+m(u)$ and $[U_u:\one]=m(u)$. When $m(u)=2$,
$U_u=2\one$. When $m(u)=1$, subtracting the unit leaves a class of
squared norm two and dimension one, necessarily a difference $Y-Z$
of simples. When $m(u)=0$, $U_u$ is either a pair of distinct
invertibles or a difference of simples. In both difference cases
$[R:Y]=[R:Z]\ge1$, by orthogonality and positivity of $F(C_u)$.
In particular dominance shows that every noninvertible occurs in $R$.

Let $I$ be right adjoint to forgetting $Z(\mathcal D)\to\mathcal D$.
By \cite[Corollary 3.30 and Remark 3.31]{DMNO},
$Z(\mathcal D)\simeq\mathcal A\boxtimes\mathcal E^{\rm rev}$ with
forgetting $(X,g)\mapsto F(X)g$. This equivalence preserves the positive
ribbon structures. The twist order is odd, and the inverse of squaring
takes the vacuum to $(B,\one)$ since $\mathcal E$ is pointed.
Proposition~\ref{prop:odd-indicator} now identifies $R$ with the sum
of the nonunit self-dual simples, each once. Thus the noninvertible
simples are all self-dual and there are exactly $k$ of them.

The induction formula
\cite[Proposition 5.4]{ENO} and adjunction give
\begin{equation}\label{eq:module-rank}
 \operatorname{rank}\mathcal D=\|I(\one)\|^2
 =\sum_{X,g}r_{Xg}^2=(k+l)+(h-1)k=hk+l .
\end{equation}
Indeed the vacuum contributes $2+\sum_{[u]}m(u)^2=k+l$.
Every other column has only simple entries of multiplicity one,
by the dual pairing and $w\le2$, and their number is $k$ by dimensions.

Suppose from now on that $m=2\mathbf{1}_H$, as already proved
for $h>1$. The Gram formula shows that $U_u$ depends only on
the sign orbit of $u+H$, with distinct nonzero orbits giving
orthogonal vectors. By \eqref{eq:module-rank} there are $hk-1$
nonidentity invertibles and exactly $(hk-1)/2$ nonzero orbits.
Thus every such orbit gives an invertible pair. Each pair
is stable under conjugation because $U_u$ is central. The group
has odd order, so the conjugation action on each pair is trivial.
Hence the group is abelian. Moreover $gR=R$ for every invertible
$g$, by the first identity of \eqref{eq:data-module-pair} and
equality in the triangle inequality for the two permuted copies
of $R$.

\emph{The multiplicities in $R$.}
For any noninvertible $Y$, each nonunit simple $X\in\mathcal A$
has $[F(X):Y]=1$. The underlying object of $Y$ therefore has
dimension $b^2-1$, giving $\dim Y=d=(b-1)/k$ and $d^2=h+hk d$.
For any two of them $Y,Z$, dimension comparison shows that
$YZ^*$ contains exactly $h$ invertibles. These are the $g$ with
$gZ=Y$, proving transitivity and the stabilizer formula.
Self-duality gives $Yg=g^{-1}Y$.
Thus $Y^2$ commutes with the group. Conjugation acts on the
noninvertibles by squares and is transitive since the group is odd.
Each noninvertible therefore occurs $h$ times in $Y^2$.

\emph{The subalgebra.}
Since $\mathcal E\subseteq\mathcal D_{\rm pt}$,
\cite[Theorem 4.10 and Remark 4.12]{DMNO} assign to
$\mathcal D_{\rm pt}$ a connected \'etale subalgebra $A\subseteq L$
of dimension $\dim\mathcal D/\dim\mathcal D_{\rm pt}=1+b$.
The decomposition of $L$ gives $A\simeq\one+B$.

This proves (i) $\Rightarrow$ (ii). Taking $L=\one+B$ gives
$k=1$, $h=s$, hence $\mathcal D$ is a near-group category of type
$(G,s)$ and $Z(\mathcal D)_{\rm ad}\simeq\mathcal A$ since
$\mathcal A$ has no nontrivial invertibles.

Conversely, let $\mathcal N$ be a near-group category as in (iii)
with noninvertible simple $x$. By \cite[Corollaries 3.12 and 3.15]{SWY}
its center is the product of its pointed part of order $s$ with
$\mathcal A$. Restrict forgetting to
$U:\mathcal A\to\mathcal N$. Proposition~\ref{prop:odd-indicator}
gives $U(B)=\one+x$, so $U$ is dominant since $x$ generates.
For its right adjoint $U^R$,
\cite[Lemmas 3.5 and 3.11]{DMNO} give a connected \'etale algebra
$A=U^R(\one)$ with
\begin{equation}\label{eq:core-recover-near}
 \mathcal N\simeq\mathcal A_A,\qquad
 \dim A=\dim\mathcal A/\dim\mathcal N=1+b.
\end{equation}
By adjunction $A$ contains $\one+B$, hence equals it.
This algebra is not Lagrangian since $s>1$.
\end{proof}

\begin{corollary}\label{cor:core-etale-extension}
If $\one+B$ admits a connected \'etale algebra structure, this
structure is unique up to unique isomorphism. The connected \'etale
algebras containing it, including the Lagrangian ones, are classified
by the isotropic subgroups of $(H_+,q_+)$.
\end{corollary}

\begin{proof}
Fix a nonzero evaluation $e:B^2\to\one$ and a nonzero map $p:B^2\to B$.
The multiplication on $B^2$ has the form $a e+c p$, with $a\ne0$
by nondegeneracy of the pairing \cite[Remark 3.4]{DMNO}.
In the component $B^3\to B$ associativity says
\[
 a(e\otimes1-1\otimes e)
 +c^2\bigl(p(p\otimes1)-p(1\otimes p)\bigr)=0 .
\]
The first difference is nonzero. Composing with a coevaluation on
the first two strands gives multiples of the identity of respective
moduli $b$ and $1$ after duality normalization. Thus $c\ne0$ and
$a/c^2$ is fixed. Rescaling the $B$ summand now proves the
uniqueness assertion.

Put $A=\one+B$. By \cite[Proposition 3.16]{DMNO} the extensions
correspond to connected \'etale algebras in the pointed category
$\mathcal A_A^0$ of order $s$. These are its isotropic subgroups.
The regular algebra of each such symmetric subcategory is the unique
one with full support there. Indeed translation by a nonzero
homogeneous element is invertible by the nondegenerate pairing, so
each occupied component is a line. The support is a subgroup with
trivial twist. On this subgroup the ratio of two commutative
multiplications is a symmetric cocycle, a coboundary since
$\C^\times$ is divisible.

For $k=1$ in the proof above, $U_u$ pairs a nonidentity invertible
$g$ with $g^{-1}$ and both restrict to $C_u$. This identifies
the sign orbits of local simples with those in $H_+$, preserving
the two-valued product by \eqref{eq:data-module-pair} and the
twist by locality. Subgroups correspond under this identification
since a union of sign orbits containing zero is a subgroup precisely
when closed under both outputs of the product. The underlying
object of the extension is therefore the displayed object in
Theorem~\ref{thm:recover-core}. Its copy of $A$ is unique since
both summands occur once.
\end{proof}

\subsection{Morita equivalence and automorphisms}

\begin{corollary}\label{cor:near-reconstruction}
Let $\mathcal N$ be a complex near-group category of type
$(G,|G|)$ for $|G|$ odd, and let $\mathcal A=Z(\mathcal N)_{\rm ad}$.
The braided equivalence class of $\mathcal A$ determines
$\mathcal N$ up to tensor equivalence. In particular, two such
near-group categories are categorically Morita equivalent if and
only if they are tensor equivalent. Restriction of the center
functor induces an isomorphism
\[
 \operatorname{Aut}_{\otimes}(\mathcal N)
 \ \xrightarrow{\ \sim\ }\ \operatorname{Aut}_{\rm br}(\mathcal A)
\]
on isomorphism classes of autoequivalences.
\end{corollary}

\begin{proof}
For a positive realization, the preceding recovery applies to
$\mathcal A$ by Theorem~\ref{thm:GI}. For $s=|G|=1$ we have
$\mathcal A=Z(\mathcal N)$, with $B=(x,x)$ under the product
description of the Fibonacci center. In particular $U(B)=\one+x$
and $[B^2:B]=1$, so the same recovery and uniqueness apply.
In every case $s$ is determined by
$\FPdim(\mathcal A)=s(1+b)^2$, strictly increasing in $s$, and
$B$ is the unique simple of Frobenius--Perron dimension $b$.
Thus \eqref{eq:core-recover-near} and uniqueness of the algebra
on $\one+B$ transport back from a positive Galois conjugate by
Lemma~\ref{lem:positive-model}. This argument can be applied
separately to the two categories. A braided equivalence of the
adjoint factors carries the algebra to the algebra, hence gives
a tensor equivalence of their module categories. A Morita
equivalence gives such a braided equivalence by
\cite[Theorem 3.1]{ENOext}.

For the assertion about groups, work in the model
$\mathcal N=\mathcal A_A$ of \eqref{eq:core-recover-near}.
By \cite[Corollary 3.30 and Remark 3.31]{DMNO} the canonical
central lift of the free module functor $U$ identifies
$\mathcal A$ with the adjoint factor. Each braided autoequivalence
$T$ of $\mathcal A$ has a unique algebra isomorphism $T(A)\simeq A$.
Transport of modules along $T$ therefore gives a tensor
autoequivalence of $\mathcal N$. Its center functor takes the
central lift of $U(X)$ to that of $U(TX)$, since the half-braiding
is induced by the braiding of $X$. This proves surjectivity.

If $Z(V)$ restricts to the identity up to braided isomorphism,
we have a monoidal isomorphism $\eta:VU\simeq U$. On
$\Hom_{\mathcal N}(U(-),\one)$, applying $V$ and identifying the
images by $\eta$ induces an algebra automorphism of the representing
object $A$ by monoidality. It is the identity by uniqueness.
Rigidity identifies $\Hom_{\mathcal N}(UX,UY)$ with
$\Hom_{\mathcal N}(U(Y^*X),\one)$, so the same holds on every
morphism between free modules. Thus $\eta$ is natural on the full
subcategory of free modules and extends to $V\simeq\mathrm{Id}$
by splitting idempotents.
\end{proof}

For the category $\cC$ of Theorem~\ref{thm:lift-morita} this gives
\begin{equation}\label{eq:core-BrPic}
 \operatorname{BrPic}(\cC)\simeq
 O(L^\perp/L,\bar q)\times\operatorname{Aut}_{\otimes}(\mathcal N).
\end{equation}
Indeed \cite[Theorem 1.1]{ENOHom} identifies the left side with
the braided autoequivalences of the center. Each preserves the
pointed factor and its centralizer. Under multiplication from
their Deligne product, the tensorator identifies it with the
product of its restrictions, monoidally by braidedness. Apply
\cite[Proposition 2.41]{DGNO} to the pointed factor and
Corollary~\ref{cor:near-reconstruction} to the other one.

\subsection{Lagrangian algebras with an odd multiplicity}

For the dual of the algebra on $\one+\rho$ in the cyclic
Haagerup--Izumi setting, \cite[\S4.3, (4.3) and Appendix E.4]{GSY}
gives the simple dimensions and multiplication by a generator.
Here we derive the whole multiplication table from the multiplicities
of a Lagrangian algebra, without an initial Haagerup--Izumi category.

\begin{proposition}\label{prop:mixed-lagrangian}
Suppose a connected \'etale algebra $L$ contains a $C_u$ with odd
multiplicity. Then $s=k^2$ and $(H_+,q_+)$ is a hyperbolic metric
group with complementary Lagrangian subgroups $P,Q$ of order $k$.
As an object,
\[
 L=\one+B+
 \sum_{u\in(P\setminus\{0\})/\{\pm1\}}C_u+
 \sum_{v\in(Q\setminus\{0\})/\{\pm1\}}C_v .
\]
The underlying object determines the unordered pair of subgroups.
The fusion category $\mathcal A_L$ has rank $k+1$, no proper
nontrivial fusion subcategory and only self-dual simples.
Up to interchanging $P,Q$, its nonunit simples are $W_0,X_p,Y_q$
of dimensions $d,d+1,d-1$ respectively, where $d=(b-1)/k$ and
$p,q$ run over nonzero sign orbits of $P,Q$. Write
\[
 R=W_0+\sum_{[p]}X_p+\sum_{[q]}Y_q,\qquad
 X_0=W_0+\one,\qquad Y_0=W_0-\one .
\]
The fusion ring is commutative, with products
\begin{align*}
 W_0^2&=\one+R, & X_pY_q&=R,\\
 W_0X_p&=R+X_p, & X_pX_{p'}&=R+X_{p+p'}+X_{p-p'},\\
 W_0Y_q&=R-Y_q, & Y_qY_{q'}&=R-Y_{q+q'}-Y_{q-q'}.
\end{align*}
Zero indices occur only on the right as virtual-class conventions.
The ordering of the two subgroups is determined by the algebra,
through the signs in $U_p=\one+X_p-W_0$ and $U_q=\one+W_0-Y_q$.
\end{proposition}

\begin{proof}
Keep the notation of Theorem~\ref{thm:recover-core}. We have $h=1$
and $w=m$. Choose $u$ with $m(u)=1$, so $U_u=\one+Y-Z$ for
two noninvertibles $Y,Z$ in $R$. If a nonidentity invertible
existed it would belong to some $U_v$ consisting of two
nonidentity invertibles. Since
$\langle U_v,U_{v+u}\rangle\ge m(u)=1$, $U_{v+u}$ would be another
such pair. But
\[
 \langle U_v U_{v+u},U_u\rangle
 =\langle U_{2v+u}+U_u,U_u\rangle\ge3,
\]
while the left side counts units and is at most two.
Thus the unit is the only invertible. Since $R$ is the sum of
all $k$ noninvertibles, \eqref{eq:module-rank} gives $l=1$.

It remains to reconstruct the subgroups. Write
$S_0=\{u:m(u)=1\}$, of size $2(k-1)$. Join two elements of $H_+$
when their difference belongs to $S_0$. Since
$\widehat m=k m$, the adjacency matrix $T$ has eigenvalues
$2k-2,k-2,-2$, with the first eigenspace consisting of constants.
Thus $T^2=(k-4)T+(2k-4)I+2\mathbf J$, with $\mathbf J$ the
all-ones matrix. Adjacent vertices have $k-2$ common neighbors,
nonadjacent distinct ones have two. In the graph induced on
$S_0$, each vertex has degree $k-2$. If three vertices of $S_0$
were independent, their neighbor sets inside $S_0$ would
intersect pairwise in at most one vertex because zero is already
a common neighbor. Hence $3(k-2)-3\le 2(k-1)-3$, impossible for
$k\ge5$. When $k=3$ this local graph is a matching.
For $k\ge5$ the local complement is triangle-free and regular of
degree $k-1$ on $2(k-1)$ vertices. The two disjoint neighborhoods
of the ends of any edge are independent and exhaust the vertices,
so the complement is complete bipartite. Thus in every case $S_0$
is a disjoint union of two cliques of size $k-1$. Each clique,
with zero adjoined, is closed under differences. Indeed $-u$ is
adjacent to $u$ by $m(2u)=m(u)$, and for distinct vertices in
one clique their difference is in $S_0$ and adjacent to the first.
This gives the asserted $P,Q$, isotropic by the twist condition.

For a nonzero sign orbit in $P$ take the difference $U_u-\one$,
and for one in $Q$ take $\one-U_v$. These $k-1$ differences of
simple classes have pairwise inner product one by the Gram formula.
They must all share an endpoint with the same sign. In fact two
differences with inner product one share just such an endpoint,
and a third meeting only the other two endpoints would have to
use the same sign twice. Exchanging $P,Q$ if necessary, write the
differences as $X_u-W_0$ and $Y_v-W_0$. This accounts for all
$k$ noninvertibles. They are self-dual because the differences
are self-dual. Their dimensions are obtained by adding $1$ and
$-1$ respectively to $\dim W_0$, and $\dim R=b-1$ gives
$\dim W_0=d$. Self-duality of every simple implies commutativity.

For nonzero $p\in P$ and $q\in Q$, the Gram formula gives
$U_{p+q}=U_{p-q}=X_p-Y_q$. Indeed each has squared norm two
and inner product two with $U_p+U_q-2\one=X_p-Y_q$.
Set $S_P=\one+\sum_{[p]}U_p$ and $S_Q=\one+\sum_{[q]}U_q$.
Summing \eqref{eq:data-module-pair} over the two subgroups yields
\[
 U_p S_P=2S_P,\qquad
 U_p S_Q=kU_p+2S_Q-2k\one,
\]
and the identities with the roles reversed. Since
$R=kW_0+S_P-S_Q$ and $R U_u=2R$, it follows that
\[
 W_0U_p=2W_0+U_p-2\one,\qquad
 W_0U_q=2W_0-U_q+2\one .
\]
Moreover $S_P S_Q=\one+\sum_{[u]\ne[0]}U_u
=k(S_P+S_Q-k\one)$, the sum running over $H_+$ modulo sign.
Expand $F(B^2)$ to get
$R^2=k^2R+S_P S_Q$. As $R(S_P-S_Q)=0$ and
$S_P^2=k S_P$, $S_Q^2=k S_Q$, squaring
$kW_0=R-S_P+S_Q$ gives $W_0^2=\one+R$.
Substituting $X_p=W_0+U_p-\one$ and $Y_q=W_0-U_q+\one$
in \eqref{eq:data-module-pair} gives the remaining products.

Finally any proper nontrivial connected \'etale
subalgebra of $L$ would be non-Lagrangian and hence contain
$\one+B$, contrary to Corollary~\ref{cor:core-etale-extension}.
The assertion about fusion subcategories follows from
\cite[Theorem 4.10]{DMNO} applied to this Lagrangian algebra.
\end{proof}

\subsection{Module categories of odd Haagerup--Izumi categories}
\label{sec:mixed-modules}

Call a Haagerup--Izumi category of \emph{$Q$-system type} if
$\one+\rho$ admits a connected separable algebra structure for
some noninvertible simple $\rho$. In odd order all such $\rho$
are conjugate by invertibles. Gannon, Schopieray and Yadav
\cite[Theorem 4.4]{GSY} classified the indecomposable module
categories in the unitary cyclic untwisted case of $Q$-system type.
We give a parametrization for arbitrary odd order. The test for
an extra module category is performed on a specified Morita dual.

Assume $s=k^2>1$ and $\one+B$ is a connected \'etale algebra in
$\mathcal A$. For a Lagrangian subgroup $J$ of $H_+$, write
\[
 L_J=\one+B+2\sum_{[u]\in (J\setminus\{0\})/\{\pm1\}} C_u,\qquad
 \mathcal C_J=\mathcal A_{L_J}.
\]
By Theorem~\ref{thm:recover-core} and
Corollary~\ref{cor:core-etale-extension}, $L_J$ exists uniquely
up to algebra isomorphism and $\mathcal C_J$ has Haagerup--Izumi
rules. For $P,Q$ ordered as in Proposition~\ref{prop:mixed-lagrangian}
call $Q$ the subgroup indexed by the simples of dimension $d-1$.

\begin{theorem}\label{thm:mixed-modules}
Up to isomorphism, the Lagrangian algebras in $\mathcal A$ are
the $L_J$ and exactly one further algebra for each Lagrangian
subgroup $Q$ for which $\mathcal C_Q$ is of $Q$-system type.
This further algebra has the ordered pair $(P,Q)$ of
Proposition~\ref{prop:mixed-lagrangian} for some complement $P$.
In particular $\mathcal C_Q$ has trivial pointed associator.

For any fixed $J$, the corresponding indecomposable semisimple
$\mathcal C_J$-module categories have ranks
\[
 2|J\cap J'|\quad\text{for }L_{J'},\qquad
 |J\cap P|+|J\cap Q|\quad\text{for the pair }(P,Q).
\]
Every pseudo-unitary Haagerup--Izumi category of odd order $k>1$
arises as such a $\mathcal C_J$.
\end{theorem}

\begin{proof}
For a Lagrangian algebra $L$ let $\mathcal D=\mathcal A_L$.
Under the canonical identification $Z(\mathcal C_J)\simeq\mathcal A$,
\cite[Proposition 4.8 and Remark 4.9]{DMNO} associate to $L$ an
indecomposable module category $\mathcal Y$ over $\mathcal C_J$
with dual $\mathcal D$. On $\mathcal Y$ the two actions of a central
object agree. Write $F_J$ and $F$ for the free module functors
to the two factors. By \cite[Corollary 3.15]{ShimizuEnds},
\begin{equation}\label{eq:mixed-trace}
 F_J(L)=\sum_{m\in\Irr(\mathcal Y)}
 \underline{\End}_{\mathcal C_J}(m),\qquad
 \operatorname{rank}\mathcal Y=\langle L_J,L\rangle .
\end{equation}
Indeed the end in that formula is the sum of the internal
endomorphisms of the simples, and taking the coefficient of the
unit gives the rank. Thus $[F_J(L):X]$ is the trace of $X$ on
the module basis. The two rank formulas follow immediately.

We recall two details of the internal endomorphism construction.
Each simple $m$ recovers $\mathcal Y$ as modules over its connected
separable internal endomorphism algebra, with $m$ going to the
regular module \cite[Theorem 7.10.1 and Proposition 7.11.1]{EGNO}.
Separability follows since the bimodule category is the semisimple
dual, so multiplication splits as a bimodule map.
For a self-dual simple $Z$ of dimension greater than one with
$[Z^2:Z]=1$, the uniqueness proof for $\one+B$ applies to
connected separable algebras on $\one+Z$ without commutativity.
The unit coefficient of multiplication on $Z^2$ is nonzero since
otherwise $Z$ would be a proper right ideal of the simple regular
module. In particular the algebra has no nontrivial automorphisms.

\emph{From an odd multiplicity to a $Q$-system.}
Take $L$ of type $(P,Q)$ and put $J=Q$. Write $G$ for the
invertibles of $\mathcal C_Q$ and $R_C=\sum_{g\in G}g\rho$.
For nonzero $p\in P,q\in Q$,
\[
 F_Q(C_q)=R_C+2\one,\qquad
 F_Q(C_p)=R_C+g_p+g_p^{-1},
\]
where the pairs exhaust $G\setminus\{1\}$ as $[p]$ varies.
Hence $F_Q(L)=k\one+\sum_{g\in G}g+kR_C$.
By \eqref{eq:mixed-trace} the rank is $k+1$ and every nonidentity
$g$ fixes one simple. Burnside's formula gives two orbits.
Their sizes divide $k$ and sum to $k+1$, so they are $k$ and $1$.
The fixed simple gives a rank-one module category over the pointed
part and therefore trivializes its associator.

In the next display write the simple labels also for their action
matrices on $\mathcal Y$. The images of $B$ give $R=R_C$.
Comparing the images of $C_q,C_p$ gives
\[
 Y_q=W_0-I,\qquad X_p=W_0-I+g_p+g_p^{-1},\qquad
 k(W_0-I)=\sum_{g\in G} g(\rho-I).
\]
The last equality follows by summing in $R$. Its trace gives
$\Tr Y_q=k-2$, by \eqref{eq:mixed-trace}. Since $Y_q$ commutes
with $G$, its diagonal is constant on the free orbit. That constant
must be zero by nonnegativity. Thus $W_0$ has diagonal one there,
and every $X_p$ has diagonal zero. For any free vertex $m$ this gives
\[
 \underline{\End}_{\mathcal D}(m)=\one+W_0,\qquad
 \underline{\End}_{\mathcal C_Q}(m)=\one+g\rho
\]
for some $g$. Indeed the last matrix identity at $(m,m)$ gives
$\sum_g[g\rho m:m]=1$. Translating $m$ we can take $g=1$.
By algebra uniqueness the $\mathcal C_Q$-module category and
hence $L$ are determined by $Q$.

\emph{The converse and the ordering.}
Suppose $\one+\rho$ is a connected separable algebra in
$\mathcal C_Q$. Free modules on the $g$ are distinct simples $m_g$.
The free module on $g\rho$ is $m_g+z$ with $z$ a common simple,
by adjunction and $[\rho^2:g\rho]=1$. These exhaust the simples,
and $z$ is fixed by $G$. In particular
$\underline{\End}(m_g)=\one+g^2\rho$.
A module autoequivalence must preserve the free orbit and the
internal endomorphism of $m_1$, hence it fixes $m_1$. Such an
autoequivalence is induced by an algebra automorphism of
$\one+\rho$, so is trivial. Thus the dual has no nonidentity
invertibles and the corresponding Lagrangian algebra has odd
multiplicities by Theorem~\ref{thm:recover-core}.

Write $(P',Q')$ for its ordered pair. The rank formula gives
$|Q\cap P'|+|Q\cap Q'|=k+1$, so $Q$ equals one of $P',Q'$.
If $Q=P'$, comparing central actions as above would instead give
$k(W_0+I)=\sum_g g(\rho+I)$. On a free diagonal entry its right
side is two by the internal endomorphism calculation. This is
impossible for $k\ge3$. Thus $Q=Q'$.

Finally an arbitrary pseudo-unitary odd Haagerup--Izumi category
has center $\mathcal A=Z(\mathcal N)_{\rm ad}$ by
Theorem~\ref{thm:lift-morita} with $L=L^\perp$. Its canonical
Lagrangian algebra is of the form $L_J$ because the category has
nonidentity invertibles. This proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:mixed-Q}
In Proposition~\ref{prop:mixed-lagrangian}, the object $\one+W_0$
in $\mathcal D=\mathcal A_L$ admits a connected separable algebra
structure if and only if $\one+B$ in $\mathcal A$ admits a connected
\'etale algebra structure.
\end{corollary}

\begin{proof}
The forward construction from $\one+B$ is in the proof of
Theorem~\ref{thm:mixed-modules}. Conversely take modules over an
algebra on $\one+W_0$ and write $T$ for the free module functor.
Its Gram matrix is $I+N_{W_0}$. Thus
\[
 T(\one)=m,\quad T(W_0)=m+z,\quad
 T(Y_q)=z,\quad T(X_p)=z+m_p+m'_p
\]
with all the indicated simples distinct. Indeed the first two
rows identify $m,z$. Each $T(Y_q)$ has norm one and contains
$z$, and the remainders $T(X_p)-z$ are pairwise orthogonal of
squared norm two. By adjunction the objects $m_p,m'_p$ each have
underlying object $X_p$, of the same dimension $d+1$ as the
underlying object of $m$.

Equal underlying dimensions give equal dimensions of internal
endomorphisms. In fact, writing $M_X$ for the action matrices,
the matrix $P=\sum_X d_X M_X$ is symmetric and strictly positive
by indecomposability. Since $P^2=(\dim\mathcal D)P$ it has rank
one, and its positive eigenvector is given by the underlying
dimensions. The diagonal entries are the dimensions in question.
Hence the internal endomorphisms of $m_p,m'_p$ have dimension
$1+d$. Comparing coefficients of $1,d$ forces the object
$\one+W_0$ each time. Algebra uniqueness gives module
autoequivalences carrying $m$ to these simples. The dual therefore
has nonidentity invertibles. Its Lagrangian algebra in
$Z(\mathcal D)=\mathcal A$ must be of even multiplicity, so
contains $\one+B$ by the subalgebra argument in
Theorem~\ref{thm:recover-core}.
\end{proof}

\subsection{Module categories of the marked near-group quotients}
\label{sec:subgroup-modules}

Return to the pair $(\mathcal N,L)$ of Theorem~\ref{thm:lift},
where $s=|E|=at^2>1$, $n=|G|=at$ and $t=|L|$. Put
\[
 U=L^\perp/L,\qquad \mathcal U=\mathcal C(U,\bar q),\qquad
 \mathcal P=\cC_{\rm pt}=\operatorname{Vec}_G^\omega .
\]
We write $\mathcal A=Z(\mathcal N)_{\rm ad}$, so
$Z(\cC)=\mathcal A\boxtimes\mathcal U$ by
Theorem~\ref{thm:lift-morita}. First work with positive dimensions.
Let $A=\one+B$ in $\mathcal A$. Equation~\eqref{eq:core-recover-near}
and \cite[Corollary 3.30]{DMNO} identify
$\mathcal A_A^0$ with the reverse of $Z(\mathcal N)_{\rm pt}$.
Thus the local modules over $A\boxtimes\one$ have metric group
\[
 \mathcal V=(E,q_{\mathcal N}^{-1})\oplus(U,\bar q),
\]
the metric group of $Z(\mathcal P)$ by
Corollary~\ref{cor:lift-center}. Identify $H_+$ with the first group
using the labels of Corollary~\ref{cor:lift-metric}. Equivalently
one may label its sign orbits by the restrictions of the local
simples as in Corollary~\ref{cor:core-etale-extension}.

\begin{theorem}\label{cor:subgroup-modules}
The indecomposable semisimple $\cC$-module categories fall into
two classes, with the following parameters up to equivalence.
\begin{enumerate}
\item[(i)] Those with $n$ invertibles in the dual correspond to
Lagrangian subgroups $T$ of $\mathcal V$. They are precisely the
categories of modules over twisted subgroup algebras
$R_{K,\psi}=\bigoplus_{g\in K}g$ for $K\le G$, one for each
trivialization $\psi$ of $\omega|_K$ modulo coboundaries.
\item[(ii)] The remaining classes correspond to pairs consisting of
an algebra $\Lambda$ with an odd $C_u$ multiplicity from
Theorem~\ref{thm:mixed-modules} and a Lagrangian subgroup $J$
of $U$. The list is empty unless $s$ is a square.
Their duals are $\mathcal A_\Lambda\boxtimes\mathcal U_J$,
where the subscript $J$ denotes modules over its regular algebra.
These duals have $\sqrt a$ invertibles.
\end{enumerate}
The classification transports to every complex realization by
Galois conjugation. For a Haagerup--Izumi category, $U$ is trivial,
the ranks in (i) are $2[G:K]$, and the number of classes in (ii)
equals the number of subgroup algebras in (i) whose dual is of
$Q$-system type.
\end{theorem}

\begin{proof}
By \cite[Proposition 4.8 and Remark 4.9]{DMNO} it suffices to
classify Lagrangian algebras $D$ in $Z(\cC)$. In the corresponding
dual category $\mathcal D$, the forgetful functor from its center
has right adjoint taking the unit to $D$. Restrict the functor to
$\mathcal A$. Its right adjoint at the unit is the subalgebra
$D_0=D\cap\mathcal A$ supported on the neutral $\mathcal U$-label,
since composition of right adjoints projects to that component.
By \cite[Lemmas 3.5 and 3.11]{DMNO} it is connected \'etale and
\[
 \dim D_0\ge\frac{\dim\mathcal A}{\dim\mathcal D}
 =\frac{s(1+b)^2}{n(1+b)}=t(1+b)>1 .
\]

If $D_0$ has an odd $C_u$ multiplicity then it is Lagrangian in
$\mathcal A$ by Proposition~\ref{prop:mixed-lagrangian}.
Its local modules in the product form $\mathcal U$. Hence every
Lagrangian extension is a product $D_0\boxtimes R_J$ as in (ii),
by \cite[Proposition 3.16]{DMNO}. The pointed factor of the dual
has $\sqrt a$ simples and the other factor has no nonidentity
invertibles. Otherwise $D_0$ contains the unique copy of $A$ by
the subalgebra argument in Theorem~\ref{thm:recover-core}.
Lagrangian extensions now correspond to Lagrangian subgroups of
$\mathcal V$, without any quotient by automorphisms since
$\operatorname{Aut}(A)=1$.

It remains to identify the latter classes inside $\cC$.
Each indecomposable semisimple $\mathcal P$-module category has
a single $G$-orbit. The internal endomorphism of a simple with
stabilizer $K$ is $R_{K,\psi}$. Its multiplication scalars
come from composing stabilizer isomorphisms, and changing their
bases changes $\psi$ by a coboundary. Conversely a trivialization
makes the restriction to $K$ equivalent to the untwisted pointed
category, where the subgroup algebra is separable by averaging.
Every $g\in G$ has a central lift in $\mathcal P$ since
$Z(\mathcal P)$ is pointed and forgetting is dominant. Thus
conjugation by $g$ preserves each algebra up to isomorphism.
By \cite[Proposition 4.8]{DMNO} their number is the number of
Lagrangian subgroups of $\mathcal V$.

View $R=R_{K,\psi}$ in $\cC$. For a simple right module $m$
with underlying dimension $v$, the internal endomorphism has
dimension $v^2/|K|$, by the rank-one matrix argument in
Corollary~\ref{cor:mixed-Q} normalized at the regular module.
The support is a single right $K$-orbit, since every homogeneous
summand of $R$ acts invertibly. On a noninvertible orbit $v$ is
a positive integral multiple of $d=\FPdim(\rho)$ and $d^2$ is
irrational. Hence a module equivalence must take the regular
module to a module on an invertible orbit. The latter modules
are exactly the simple free modules $gR$, whose internal
endomorphism algebras $gRg^*$ are isomorphic to $R$ by the
central lifts. This proves distinctness.

The $R$-bimodules in $\mathcal P$ form a fusion subcategory of
the dual of dimension $n$. It is pointed since its center is
braided equivalent to $Z(\mathcal P)$ and forgetting is dominant.
Thus none of these classes occurs in (ii), as $n>\sqrt a$.
The count therefore exhausts (i). Moreover an invertible
$R$-bimodule is the image of the regular module under the
corresponding module autoequivalence. It lies in $\mathcal P$
by the same internal dimension argument. This proves the number
of invertibles.
For Haagerup--Izumi rules $K$ acts freely on both kinds of simples,
giving two copies of $[G:K]$ free-module classes. The last count
follows from Theorem~\ref{thm:mixed-modules}.
\end{proof}

The ranks also have a uniform description. Let $T_0$ correspond
to the regular module category and put $\iota(x,u)=(-x,u)$ on
$E\oplus U$. The ranks for $T$ in (i) and $(\Lambda,J)$ in (ii)
are respectively
\begin{align*}
 &|T_0\cap T|+|T_0\cap\iota T|,\\
 &|T_0\cap(P\times J)|+|T_0\cap(Q\times J)|,
\end{align*}
where $(P,Q)$ is the pair of $\Lambda$. Indeed in
\eqref{eq:mixed-trace} one pairs the two Lagrangian algebras.
On forgetting a local module, $(0,u)$ gives $(\one+B)\boxtimes u$
and $(x,u)$ with $x\ne0$ gives $C_x\boxtimes u$. This counts
the two signs separately, including the double contribution at zero.

\begin{proposition}\label{prop:subgroup-dual-rules}
For the dual $\mathcal D$ of type (i), put
\[
 M=T\cap E,\qquad J=T\cap U,\qquad j=|J|,\qquad
 \Gamma=(E\oplus U)/T .
\]
Then $|M|=tj$, the invertibles form $\Gamma$, and
$\mathcal D_{\rm ad}\simeq\mathcal N_{\widehat M}$.
The $tj^2$ noninvertible simples have dimension $d/j$ and are
indexed by $(x,u)\in\widehat M\times\widehat J$.
Write $\pi:\Gamma\to\widehat M\times\widehat J$ for restriction
of the two metric pairings to $M,J$, using $q_{\mathcal N}$
on $E$. If $\pi(g)=(y,v)$ then
\begin{align*}
 gX_{x,u}&=X_{x+y,u+v},\qquad X_{x,u}g=X_{x-y,u+v},\\
 X_{x,u}X_{y,v}
 &=\sum_{\pi(g)=(x-y,u+v)} g
   +\frac a{j^2}\sum_{z\in\widehat M}X_{z,u+v}.
\end{align*}
Exactly $tj$ noninvertible simples are self-dual.
\end{proposition}

\begin{proof}
By $T=T^\perp$ its projections are $M^\perp$ and $J^\perp$.
Hence $n=|M|\cdot a/j$ and $|M|=tj$. First take modules over
$A\boxtimes\one$, obtaining $\mathcal N\boxtimes\mathcal U$,
and then over the regular algebra of $T$. These are modules
over the original Lagrangian algebra by
\cite[\S3.6, Proposition 3.16]{DMNO}. The tensor products agree because
balancing first over $A$ and then over the extension imposes
exactly the latter balancing relation. With the right-module
convention of \cite[(16)]{DMNO}, the half-braiding of a local
module with an arbitrary module is induced by the inverse
braiding in reversed order. Thus on $M$ the relevant central
lifts are the lifts in $Z(\mathcal N)_{\rm pt}$.

Take the quotient first by $M$. This gives
$\mathcal N_{\widehat M}\boxtimes\mathcal U$, where the first
factor has the rules in Theorem~\ref{thm:lift} with $|M|=tj$
and stabilizer of order $s/|M|^2=a/j^2$. The remaining subgroup
$T/M$ acts freely on the $\mathcal U$ labels, with image
$J^\perp$. All free modules on simples are therefore simple,
and two are isomorphic exactly on the same orbit. The first
factor embeds fully faithfully at the neutral $\mathcal U$ label.
The projection of $T$ to $E$ is $M^\perp$, so translation by
$T/M$ fixes the noninvertible labels in that factor. Consequently
the noninvertibles have indices $\widehat M$ and
$U/J^\perp=\widehat J$. Multiplying representatives in the two
factors gives the displayed rules. Products with the dual
generate exactly the neutral component, since in the first factor
a noninvertible square contains every noninvertible simple.
\end{proof}

\subsection{Finite quantum dilogarithms on hyperbolic groups}
\label{sec:hyperbolic-fourier}

The cubic equations of Radchenko and Wheeler and of Gannon,
Schopieray and Yadav have quite different index sets. On a
hyperbolic group a Fourier transform in one variable identifies
the two systems, without a positivity hypothesis.

\begin{proposition}\label{prop:hyperbolic-fourier}
Let $G$ be abelian of odd order $k>1$ and give
$E=G\oplus\widehat G$ the quadratic form $Q(g,\chi)=\chi(g)$.
Finite quantum dilogarithms $f$ on $(E,Q)$ in the sense of
\cite[Definition 4]{RW} correspond bijectively to complex
Haagerup--Izumi matrices on $G$ in \cite[Definition 2.1]{GSY}.
The formulas are
\begin{equation}\label{eq:data-partial}
 A_{g,h}=\frac1k\sum_{\chi\in\widehat G}\chi(h) f(g,\chi),
 \qquad f(g,\chi)=\sum_{h\in G} A_{g,h}\chi(-h).
\end{equation}
Here $d=-1/f(0)$, the Fourier multiplier of $f$ is one,
and the $Q$-system boundary is equivalent to
$f(0,\chi)=1$ for every nontrivial $\chi$.
\end{proposition}

\begin{proof}
Write $\beta$ for the polarization of $Q$. By
\cite[Theorem 5]{RW} we have
\[
 d^2=kd+1,\qquad
 k^{-1}\sum_y\beta(-x,y) f(y)=\lambda Q(x) f(x),
 \qquad \lambda^3=k^{-1}\sum_x Q(x)^{-1}=1 .
\]
Denote the first transform in \eqref{eq:data-partial} for now
by $P$. At $x=(g,\chi)$ the Fourier equation reads
$\sum_r P_{r,-g}\chi(-r)=\lambda\sum_r P_{g,r}\chi(g-r)$,
so $P_{p,q}=\lambda P_{-q,p-q}$. The cubic equation
\cite[(31)]{RW} is
\[
 \frac1k\sum_z f(x+z)f(y+z)Q(z)f(-z)
     =\beta(x,y) f(x) f(y)-\lambda/d.
\]
Take $x=(g,\chi)$, $y=(h,\psi)$ and compare the coefficient
of $\chi(-p)\psi(-q)$. With $z=(r,\eta)$, summation over
$\eta$ gives
\[
 \sum_r P_{r+g,p}P_{r+h,q}P_{-r,p+q-r}
  =P_{g,p+h}P_{h,q+g}-\frac{\lambda}{d}\delta_{p,0}\delta_{q,0}.
\]
Apply the symmetry once to each factor on the left. The three
multipliers cancel. With $m=r-p-q$, $a=-p$, $b=-q$,
$i=q+g$ and $j=p+h$, the matrix $A=\lambda P$ satisfies
\[
 \lambda^{-1}\sum_m A_{m,a+b} A_{a,m+i} A_{b,m+j}
  =A_{a+j,i} A_{b+i,j}-d^{-1}\delta_{a,0}\delta_{b,0}.
\]
These are (E1) and (C) of \cite{GSY}, so their Theorems 2.3
and 2.4 give the full equations and $\lambda=1$.

Conversely, for a complex Haagerup--Izumi matrix the multiplier
is one. Equations (E1) and (E2) give $f(0)=-1/d$, and the
coefficient comparison is reversible, yielding (31) with
nonzero constant $1/d$. Finally $A_{0,h}=A_{h,0}$. Thus the
stated condition on the character subgroup is equivalent to
$A_{h,0}=\delta_{h,0}+(f(0)-1)/k=\delta_{h,0}-1/(d-1)$.
\end{proof}

\subsection{Uniqueness of the \texorpdfstring{$Q$}{Q}-system marking}
\label{sec:unique-Q}

In the cyclic case Gannon, Schopieray and Yadav
\cite[Theorem 4.4, Proposition 4.5 and Theorem E.23]{GSY}
exclude a second $Q$-system by a trace argument after a partial
Fourier transform along a Hall subgroup. We use their trace
argument in a twisted group algebra. The two additional points are
a cocycle implicit in Izumi's equations and the Fourier correspondence
above, which turns a second marking into a sum over a subgroup
with a multiplier.

\begin{theorem}\label{thm:unique-Q}
Let $\cC$ be a complex Haagerup--Izumi category of $Q$-system
type for an abelian group $G$ of odd order $k>1$. Its indecomposable
semisimple module categories are precisely the twisted subgroup
classes in Theorem~\ref{cor:subgroup-modules} and the single
additional class of modules over $\one+\rho$. Only the regular
module category has dual of $Q$-system type. In particular, two
complex Haagerup--Izumi categories of $Q$-system type of odd order
are Morita equivalent if and only if they are tensor equivalent.
\end{theorem}

\begin{proof}
Take a positive Galois conjugate and unitarize by
Theorem~\ref{thm:two}. Let $(\mathcal N,L)$ be the pair of
Theorem~\ref{thm:lift}. Write $E$ for its group of order $k^2$.
By Theorem~\ref{thm:mixed-modules}, $L$ has a Lagrangian complement.
In the notation of \cite[Theorem 9.1]{Izu}, take $Q=a$ and
$f=k b$. Indeed, multiplying (9.5) by $k^2$ and replacing the
summation index $g$ by $-z$ gives \cite[(31)]{RW} with nonzero
constant $ck/\FPdim_{\mathcal N}(\rho_{\mathcal N})$,
where $\rho_{\mathcal N}$ is the noninvertible simple. Here we use
(9.4) and the inverse pairing as polarization, as in
\cite[\S5.4, footnote 10]{RW}. The endomorphism formulas there
are Izumi's formulas with the adjoints of the generating isometries
written as left inverses. Thus the calculation in
Proposition~\ref{prop:izumi-diagonal-test} applies in this unitary
model. The central form is $Q^{-2}$ by the half-braiding computation
of Lemma~\ref{lem:lift-RW}. Its isotropic subgroups agree with
those for $Q$ by odd order.

Use the complementary pair to identify $(E,Q)$ with
$G\oplus\widehat G$, $Q(g,\chi)=\chi(g)$ and $L=\widehat G$.
By Proposition~\ref{prop:izumi-diagonal-test}, $f=1$ on the
nonzero elements of $L$. Thus \eqref{eq:data-partial} gives a
matrix $A$ with the $Q$-system boundary. It is Hermitian since
$\overline{f(x)}=Q(x) f(-x)$ gives
$\overline{A_{g,h}}=A_{-g,h-g}=A_{h,g}$.
Write $d=(k+\sqrt{k^2+4})/2$, $\kappa=1/(d-1)$ and
$\gamma=\sqrt d/(d-1)$. The symmetries and boundary are
\[
 A_{p,q}=A_{-q,p-q}=A_{q-p,-p}=\overline{A_{q,p}},
 \qquad A_{p,0}=\delta_{p,0}-\kappa .
\]

\emph{The cocycle.}
The odd-group form of \cite[Lemma 6.2, (6.4)--(6.5)]{Izumi3} gives
\begin{equation}\label{eq:izumi-phase}
 A_{-x,p}A_{x,q}-A_{p+x,q}A_{q-x,p}
     =\kappa(\delta_{p+x,q}-\delta_{x,0}).
\end{equation}
In the conventions of \cite[Definition 2.1 and (C)]{GSY},
take $(g,h,k,l)=(-x,x,p,q)$ in the cubic relation. In the sum,
use $A_{r,0}=\delta_{r,0}-\kappa$ and
$A_{-x,r+p}=A_{r+p+x,x}$, and apply (E3) to the constant part.
This gives \eqref{eq:izumi-phase}. Putting $x=0$ gives
$|A_{p,q}|=\gamma$ for $p,q,p-q$ all nonzero.

Define $\phi(a,b)=A_{a,a+b}/\gamma$ if $a,b,a+b$ are nonzero,
and $\phi(a,b)=1$ otherwise. Then $\phi$ is a normalized
circle-valued two-cocycle. In fact, for $a,b,c,a+b,b+c,a+b+c$
all nonzero, take $x=-a$, $p=a+b$, $q=b+c$ in
\eqref{eq:izumi-phase}. The symmetries give
\[
 \phi(a,b)\overline{\phi(a,b+c)}
   =\phi(b,c)\overline{\phi(a+b,c)} .
\]
This is the cocycle identity. When a single argument is zero the
identity is immediate. The cases $a+b=0$, $b+c=0$ and $a+b+c=0$
follow respectively from
\[
 \phi(-a,c)=\overline{\phi(a,c-a)},\qquad
 \phi(a+b,-b)=\overline{\phi(a,b)},\qquad
 \phi(a,b)=\phi(b,-a-b),
\]
all consequences of the same symmetries and the boundary convention.

\emph{A second marking.}
Suppose another Lagrangian $L'$ gives a category of $Q$-system
type. Let $K$ be its image in $G$, which is nontrivial since
$L'\ne L$. Then $L'\cap\widehat G=K^\perp$ by isotropy and
cardinality. For $l\in K$, choose $(l,\chi_l)\in L'$ and set
$\psi(i,l)=\chi_l(i)$ for $i\in K$. This is a well-defined
alternating bicharacter, since $Q|_{L'}=1$.
For $0\ne l\in K$, average the identity $f(l,\chi_l\chi)=1$
over $\chi\in K^\perp$. By \eqref{eq:data-partial} this gives
\[
 1=\sum_{i\in K}\psi(i,l)^{-1}A_{l,i}.
\]
Taking complex conjugates gives
\begin{equation}\label{eq:Q-sum}
 \sum_{i\in K}\psi(i,l) A_{i,l}=1\qquad(0\ne l\in K).
\end{equation}
This is the analogue of \cite[(E.40)]{GSY} for a subgroup
with a multiplier, without a complement assumption on $K$.

\emph{The trace.}
In the twisted group algebra of $K$ for the cocycle
$\psi\phi|_{K\times K}$, write $e_i$ for the standard basis and
$T=\sum_{i\ne0} e_i$. Put $m=|K|>1$. Since
$\psi(i,-i)\phi(i,-i)=1$, the coefficient of $e_0$ in $T^2$
is $m-1$. For $l\ne0$ the remaining coefficients are
\[
 [T^2:e_l]=\frac1\gamma\sum_{i\ne0,l}\psi(i,l)A_{i,l}
   =\frac{1+2\kappa}{\gamma}
   =\frac{d+1}{\sqrt d}=\lambda
\]
by \eqref{eq:Q-sum}. Thus $T^2=(m-1)e_0+\lambda T$.
As in \cite[Theorem E.23]{GSY}, left multiplication by $T$ has
trace zero. Its two possible eigenvalues are distinct and of
opposite signs, so both occur. If one has multiplicity $r$,
their product and the trace give
\[
 \lambda^2=\frac{(m-1)(m-2r)^2}{r(m-r)}\in\Q .
\]
But $\lambda^2=d+d^{-1}+2=\sqrt{k^2+4}+2$ is irrational.
Thus $L$ is the unique marking of $Q$-system type.
Theorems~\ref{thm:mixed-modules} and~\ref{cor:subgroup-modules}
now give the list and the uniqueness of the regular class, since
the additional class has dual with trivial group of invertibles.
\end{proof}

Consequently in Theorem~\ref{thm:mixed-modules} there is at
most one algebra with an odd $C_u$ multiplicity. Indeed if
$\mathcal C_Q$ is of $Q$-system type, the only subgroup class
over $\mathcal C_Q$ with dual of that type is the regular class.
In Theorem~\ref{cor:subgroup-modules} the number of classes in
(ii) is therefore either zero or the number of Lagrangian
subgroups of $U$.

\begin{corollary}\label{cor:Q-BrPic}
For $\cC$ as in Theorem~\ref{thm:unique-Q}, choose a positive
Galois conjugate. Its matrix may be taken to satisfy
\[
 A_{x,y}=\gamma z(x)z(y-x)\overline{z(y)}
 \quad(x,y,x-y\ne0)
\]
for a function $z:G\to\mathbb T$ with $z(0)=1$ and
$z(-x)=\overline{z(x)}$. For such a choice,
\[
 \operatorname{BrPic}(\cC)\simeq
 \operatorname{Out}_{\otimes}(\cC)\simeq
 \{\sigma\in\operatorname{Aut}(G):(z\circ\sigma)/z\in\widehat G\}.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:unique-Q} implies that every invertible bimodule
category is regular as a left module category. Its right action
therefore comes from a tensor autoequivalence, up to conjugation
by an invertible. This gives the first isomorphism. These groups
are unchanged by transport to a positive Galois conjugate.
In the unitary model one may use unitary autoequivalences by
\cite[Theorems 1 and 2]{Reu}. By \cite[Theorem 4.13]{GYZ} and
\cite[Lemma 7.1 and Theorem 7.3]{Izumi3} the category itself
has an endomorphism model with a Hermitian matrix satisfying the
$Q$-system boundary. Apply the cocycle calculation in the proof
of Theorem~\ref{thm:unique-Q} to this matrix.

Use \cite[(5.11)]{Izumi3} to multiply $A$ by the alternating
bicharacter representing the inverse of the class of $\phi$.
This multiplies $\phi(a,b)$ by that same bicharacter at $(a,b)$,
so the resulting cocycle is a coboundary $\delta z$.
Normalization and $\phi(a,-a)=1$ give the assertions about $z$.
All matrix entries are nonzero. By \cite[Theorem 5.10 and the
discussion following Remark 5.11]{Izumi3}, the outer group is
the stabilizer under $H^2(G,\mathbb T)\rtimes\operatorname{Aut}(G)$.
For a stabilizing pair the alternating factor is symmetric, being
a ratio of coboundaries. Thus it is trivial in odd order. Preserving
$\delta z$ is equivalent to $(z\circ\sigma)/z$ being a character.
\end{proof}

\begin{corollary}\label{cor:Q-orbits}
For the categories of Theorem~\ref{cor:subgroup-modules}, the
tensor equivalence classes of the duals are the orbits of
$\operatorname{Aut}_{\otimes}(\mathcal N)\times O(U,\bar q)$.
In (i) the two factors act on $T$ through the two coordinates
of $E\oplus U$. In (ii) the first factor fixes $\Lambda$ and the
second acts on $J$. The outer tensor automorphism group of each
dual is its stabilizer.

In the model of Corollary~\ref{cor:Q-BrPic} write $S_z$ for the
displayed group. The subgroup duals are classified by $S_z$-orbits
of pairs $(K,[\psi])$, with $K\le G$ and $[\psi]\in H^2(K,\mathbb T)$,
under transport of both entries. The unique remaining dual, that
of $\one+\rho$, has tensor automorphism group $S_z$.
\end{corollary}

\begin{proof}
Two left module categories have tensor equivalent duals exactly
when they are in the same Brauer--Picard orbit. Indeed identifying
the duals and composing one Morita equivalence with the inverse
of the other gives the required invertible bimodule category.
Under transport to the dual the stabilizer becomes that of its
regular left module category, hence its outer tensor automorphism
group.

Equivalently we act on the Lagrangian algebras by braided
autoequivalences of the center. Indeed, transporting the chosen
center identification transports the right adjoint at the unit.
In \eqref{eq:core-BrPic} the action on $\mathcal A$ preserves
$A=\one+B$ up to unique algebra isomorphism. Its action on local
$A$-modules is the restriction of the center action on
$Z(\mathcal N)_{\rm pt}$ with reversed braiding, by the central
lift in Corollary~\ref{cor:near-reconstruction}. This gives the
stated action on $E$. The action on $U$ is independent, and
the uniqueness of $\Lambda$ gives (ii).

Finally, by the proof of \cite[Theorem 5.10]{Izumi3} the cohomology
coordinate of an outer automorphism records the tensor structure
on the pointed subcategory. We have made this coordinate trivial,
so the action on subgroup algebras is ordinary transport by $S_z$.
The last class is fixed since its dual has no nonidentity
invertible object. In this case all inner automorphisms are trivial.
\end{proof}

\begin{corollary}\label{cor:cyclic-modules}
Let $\cC$ be a Haagerup--Izumi category over $\C$ with invertibles
$C_k$ of odd order $k>1$. Let $o$ be the order of its pointed
associator class. For each $h\mid k/o$, the subgroup algebra of
order $h$ gives an indecomposable module category of rank $2k/h$.
If $o>1$, this list is complete. If $o=1$, there is at most one
additional class. It occurs exactly when the dual for some Hall
subgroup is of $Q$-system type. If that subgroup has order $h$,
the extra class has rank $h+k/h$.
\end{corollary}

\begin{proof}
We may again pass to a positive Galois conjugate without changing
$o$. Write $\cC=\mathcal C_J$.
By Corollaries~\ref{cor:lift-center}, \ref{cor:lift-metric}
and~\ref{cor:lift-cyclic},
the first metric group is the group of the pointed center,
with presentation and form
\[
 ky=0,\qquad kx=2uy,\qquad
 q_+(a x+b y)=\exp\bigl(2\pi i(ua^2/k^2+ab/k)\bigr),
 \qquad \gcd(k,u)=k/o .
\]
Here $y$ generates the character subgroup. By \eqref{eq:lift-conductor}
applied to $(k/h)x$, the restriction of the associator to the
subgroup of order $h$ is trivial in cohomology precisely when
$\exp(2\pi i u/h)=1$, or $h\mid k/o$.
The trivialization is unique modulo coboundaries since
$H^2(C_h,\C^\times)=0$. Theorem~\ref{cor:subgroup-modules}
gives $\sigma_0(k/o)$ subgroup classes and their ranks.
If $o>1$ the metric group has exponent $ko>k$,
precluding a complementary pair of Lagrangian subgroups.

Let $o=1$. In the hyperbolic group $C_k\times C_k$ a Lagrangian
subgroup with a complement must be cyclic since it is dual to its
complement. The subgroup $J$ is also cyclic. Indeed the invertible
pairs of $\mathcal C_J$ have the sign-orbit products of $H_+/J$
by \eqref{eq:data-module-pair}. These determine element orders by
the recurrence $U_{(j+1)u}=U_u U_{ju}-U_{(j-1)u}$, and
$H_+/J$ is dual to $J$. On each primary component a cyclic
Lagrangian is a coordinate axis, since one coordinate of a generator
is a unit and isotropy makes their product zero. Thus a subgroup
$Q$ with a complement $P$ has $|J\cap Q|=k/h$ for a Hall divisor
$h$ and $|J\cap P|=h$. The dual $\mathcal C_Q$ is the subgroup
dual of order $h$ by its module rank. This proves the test for
the extra class and its rank by Theorem~\ref{thm:mixed-modules}.
Uniqueness follows from Theorem~\ref{thm:unique-Q}, or in this
cyclic case directly from \cite[Theorem 4.4]{GSY} applied to
the untwisted category $\mathcal C_Q$ of $Q$-system type.
\end{proof}

\subsection{The matrix of the de-equivariantization}
\label{sec:hyperbolic-condensation}

\begin{proposition}\label{prop:hyperbolic-condensation}
In Proposition~\ref{prop:hyperbolic-fourier}, let
$\mathcal N(f)$ be the near-group category of \cite[\S5.4]{RW}.
The de-equivariantization at $L=\widehat G$ is tensor equivalent
to the category reconstructed in \cite[Theorem 2.5]{GSY} from
$A^{\mathsf t}$, with $A$ as in \eqref{eq:data-partial}.
\end{proposition}

\begin{proof}
We give the projections explicitly to specify the transpose and
the normalization. Use $\alpha$, $R$, $S$, $T$, $U$ as in
\eqref{eq:izumi-rU}, write $\alpha_i$ for $\alpha_{(i,1)}$ and
$\alpha_\chi$ for $\alpha_{(0,\chi)}$, and make the same convention
for $U$. Set $D=kd$ and choose $\sqrt D=\sqrt k\sqrt d$.
The regular algebra is $\mathcal L=\bigoplus_\chi\alpha_\chi$.
Its central structure on the $\chi$ component at $\alpha_i$ is
$\chi(-i)$ and at $R$ it is $U_\chi$, by the argument preceding
\eqref{eq:izumi-triple}. Write $W_i=\alpha_i\mathcal L$.
The right module $V_i$ has underlying object $R$ and right
action $\chi(-i)U_{-\chi}$, hence left action $\chi(-i)$.
These are the $k$ distinct noninvertibles, since $R$ is simple
and the right actions differ. We use additive indices for
characters in subscripts.

Realize each relative tensor product as the image of the
averaging idempotent for $\widehat G$. The projections of products
involving at least one invertible are as follows. The index
$\chi$ refers to the invertible input, or the first one if
both are invertible.
\[
\begin{array}{ll}
 W_i W_j\longrightarrow W_{i+j} &
 k^{-1/2}\chi(-j) \quad(\chi,\eta\mapsto\chi+\eta),\\
 W_i V_j\longrightarrow V_{i+j} & k^{-1/2}\chi(-j),\\
 V_i W_j\longrightarrow V_{i-j} & k^{-1/2}\chi(j-i)U_{-j-\chi}.
\end{array}
\]
In particular the projections involving $W_0$ are the usual
unit maps divided by $\sqrt k$. The equivalence from the
reconstructed category uses $\sqrt k\,\mathrm{id}_{\mathcal L}$
as its unit constraint.
For $V_i V_j$ take the projections
\begin{align*}
 q_{ij}: V_i V_j\longrightarrow W_{i-j},\qquad
  &(q_{ij})_\eta=\eta(j) S'_{i-j,\eta},\\
 p^l_{ij}: V_i V_j\longrightarrow V_l,\qquad
  &p^l_{ij}=k^{-1/2}\sum_\eta \eta(i-j)T'_{l-i,\eta}.
\end{align*}
Here the two subscripts on $S',T'$ are the coordinates in $E$.
The inclusions reverse the displayed components, replacing
primed generators by unprimed ones, characters by their inverses
and $U$ by $U^{-1}$. For example the balancing condition for
a projection $p$ on $V_i V_j$ reads
$pU_{-\chi}=\chi(i-j)p$, which follows from
$T'_xU_{-\chi}=T'_{x-\chi}$ and
$S'_{i-j,\eta}U_{-\chi}=\chi(i-j) S'_{i-j,\eta}$.
Both outer actions are respected by \eqref{eq:izumi-rU} and
$\alpha_\chi(T'_{r,\eta})=\chi(r)T'_{r,\eta}$.
The products of projections with inclusions are the required
Kronecker deltas by \cite[(44)]{RW}. The summands exhaust each
product by the fusion rules.

The associativity matrices with an invertible input are the
identity on the corresponding paths. For clarity, put $w$ for
the character of $W_x$ and suppress the common powers of $\sqrt k$.
For the three positions of $W_x$ among $V_i,V_j$, the two
bracketings yield the same coefficients below. In the first
two rows the column for a noninvertible output $V_l$ records
the coefficient of $T'_{l-i-x,\eta}$ and $T'_{l-i,\eta}$,
respectively. In the last row it is the coefficient of
$U_{-x-w}T'_{l+x-i,\eta}$. The invertible column uses the
component $\eta$ of the output.
\[
\begin{array}{c|cc}
 &\text{invertible}&V_l\\ \hline
 W_x V_i V_j & w(-i)\eta(j)&w(-i)\eta(x+i-j)\\
 V_i W_x V_j & w(-j)\eta(x+j)&w(-j)\eta(i-x-j)\\
 V_i V_j W_x &(\eta-w)(j-x)&w(-l)\eta(i-j)
\end{array}
\]
Indeed in the middle row $U_{-x-w}$ shifts the subscript of
$T'$ by $-x-w$. In the last row use
$S'_aR(U_{-y})=S'_{a-y}$ and
$T'_aR(U_{-y})=Q(a)U_{-y}T'_{a+y}/Q(a+y)$.
For two or three invertibles the same comparison just uses
$U_x U_y=U_{x+y}$ and $\alpha_x(U_y)=\beta(x,y)U_y$.

It remains to compare the two bracketings of $V_0^3$, since every
$V_i=W_iV_0$ and the mixed associativity matrices are trivial.
Set
\[
 u=k^{-1/2}\sum_\eta S'_{0,\eta},\qquad
 v_i^l=p^l_{i0}p^i_{00}.
\]
These are paths through the first pair, with $u$ ending at $V_0$.
The paths through the last pair have the expansions
\begin{align*}
 k^{-1/2}\sum_\eta U_{-\eta}R(S'_{0,\eta})
     &=d^{-1}u+d^{-1/2}\sum_i v_i^0,\\
 (q_{0j})_\eta R(p^j_{00})
     &=(q_{-j,0})_\eta p^{-j}_{00},\\
 p^l_{0j}R(p^j_{00})
     &=\delta_{l,0}d^{-1/2}u+\sum_i A_{i+j,l}v_i^l .
\end{align*}
The first line follows by expanding the formula for $R(S')$
as in \eqref{eq:izumi-triple}. In the second line the only
surviving term of $R(T')$ is the one with $S S'T'$, and
summation over the character of the inner $T'$ selects $-j$
in the first coordinate. In the last line the term with $T S'$
gives $\delta_{l,0}D^{-1/2}\sum_\eta S'_{0,\eta}$.
For the cubic term let the outer and inner indices of $T'$
be $(l,\mu)$ and $(j,\chi)$. At summation index $(a,\eta)$
the term is
\[
 k^{-2}\chi(a+j+l)\eta(j) f(-a-j,-\eta-\chi)
          T'_{-a,-\eta}T'_{a+l,\eta+\mu}.
\]
Put $i=a+l$. Summing over $\chi$ gives the factor
$k^{-1}\eta(-i) A_{l-i-j,-i-j}$. The matrix entry is
$A_{i+j,l}$ by (E1), and the sum over $\eta,\mu$ gives $v_i^l$
with precisely this coefficient.

For the matrix $B$ of \cite[(E.17)--(E.19)]{GSY}, the same
three expansions have $B_{l,i+j}$ in the last line, as one sees
by composing (E.19) on the left with $t'_{l-j}$. Hence
$B=A^{\mathsf t}$. This transpose satisfies the matrix equations
as well. Indeed, (E1) rotates the left side of (C) for the
transpose to (C) for $A$ with
$(m,g,h,k,l)$ replaced by $(m-g-h,-g,-h,k+h,l+g)$.
The displayed projections identify all associativity matrices
and the unit maps, hence give a tensor equivalence.
\end{proof}

\subsection{Involutions of odd near-group categories}
\label{sec:lift-fixed}

Let $\mathcal N$ have near-group type $(E,s)$ with $s=|E|>1$ odd.
Use a positive conjugate and unitarize by Theorem~\ref{thm:two}.
We use Izumi's notation $\langle\ ,\ \rangle,a,b,c$ for its data
in \cite[Theorem~9.1]{Izu}. In this subsection $d$ is the positive
root of $d^2=sd+s$. The pairing is a nondegenerate symmetric
bicharacter and $a(-x)=a(x)$,
$a(x+y)\langle x,y\rangle=a(x)a(y)$. Thus
$a(x)=\langle -x,x/2\rangle$ has odd order. Choose its unique
odd-order square root and set
\[
 W(0)=0,\qquad W(x)=\sqrt{s}\,b(x)a(x)^{1/2}\quad (x\ne0).
\]

\begin{theorem}\label{prop:lift-fixed}
The group $\operatorname{Aut}_{\otimes}(\mathcal N)$ has odd order
unless $s+4=r^2$ is a square. In the latter case let $E_+,E_-$ be
the subgroups of orders $r-2,r+2$ respectively, so
$E=E_+\oplus E_-$. There is an involution if and only if
$W(x)=1$ for all nonzero $x\in E_-$. It is then unique and central,
acting by $(x,y)\mapsto(x,-y)$.
\end{theorem}

\begin{proof}
A Galois conjugation preserves the tensor autoequivalence group.
By \cite[Theorem~1]{Reu} and \cite[Corollary~13.5]{Izu} this group
identifies with the automorphisms of $E$ preserving the pairing,
$a$ and $b$. Put
$\widehat b_+(u)=s^{-1/2}\sum_x\langle u,x\rangle b(x)$.
With this sign, \cite[(9.8)]{Izu} reads
$\widehat b_+(u)=c\,a(u)b(u)$. Together with
\cite[(9.2)--(9.5)]{Izu} this gives
\[
 \widehat b_+(u)=c\,\overline{b(-u)},\quad
 b(0)=-1/d,\quad |b(x)|^2=1/s-[x=0]/d,\quad
 \overline{b(x)}=a(x)b(-x)
\]
and
\[
 \sum_g b(g+h)b(g+k)\overline{b(g)}
   =\langle h,k\rangle^{-1}b(h)b(k)-\frac{c}{d\sqrt s}.
\]
Fix $h\ne0$ and Fourier transform this last identity in $k$.
For $u\ne0$ the constant disappears and division by
$\widehat b_+(u)$ gives
\[
 \sum_g\langle -u,g\rangle\,\overline{b(g)}b(g+h)
     =b(h)\frac{\overline{b(h-u)}}{\overline{b(-u)}}.
\]
For $u=0$ the left hand side is $-1/d$ by Fourier inversion
of $|\widehat b_+|^2=|b|^2$.

Suppose $\sigma$ is an involution. Decompose $E=A\oplus B$ into
the $+1$ and $-1$ subgroups of $\sigma$, using odd order. They
are orthogonal since $\sigma$ preserves the pairing. For $x\in B$
we have $b(-x)=b(x)$, so $W$ restricts to an even function taking
values in $\{1,-1\}$ off zero. For $0\ne h\in B$ put
\[
 T_h(u)=\sum_g\langle -u,g+h/2\rangle\,\overline{b(g)}b(g+h).
\]
We have $T_h(0)=T_h(h)=-1/d$. For $u\in B\setminus\{0,h\}$ the
Fourier identity becomes
\[
 T_h(u)=s^{-1/2}W(h)W(u-h)W(u).
\]
Indeed $a(u-h)=a(u)a(h)\langle u,h\rangle$, so the square roots
cancel the extra character factor. Summing over $u\in B$ gives
\begin{equation}\label{eq:lift-sign-sum}
 -2/d+s^{-1/2}W(h)(W*W)(h)
   =|B|\sum_{x\in A}\overline{b(x-h/2)}b(x+h/2)=1 ,
\end{equation}
where the convolution is on $B$. In the last sum the two arguments
are interchanged by $\sigma$, and each summand is $1/s$.

Thus $r=\sqrt{s}(1+2/d)=\sqrt{s+4}$ is an integer. Writing $m=|B|$,
we have
\[
 W*W=(m-1)\delta_0+rW .
\]
Each unnormalized Fourier coefficient of $W$ on $B$ is a root of
$X^2-rX-(m-1)=0$. The trivial coefficient is an even integer, so
the other root is an odd integer. At every nontrivial character the
coefficient is congruent to $-1$ modulo twice the ring of cyclotomic
integers, since $W$ is odd-valued off zero. Hence all nontrivial
coefficients are equal. Fourier inversion makes $W$ constant off
zero, and \eqref{eq:lift-sign-sum} forces this constant to be $1$
and $m=r+2$. It follows that $|A|=r-2$. Since these orders are
coprime, both factors and the involution are uniquely determined.

Conversely suppose $s+4=r^2$ and $W=1$ on $E_-\setminus\{0\}$.
The two factors are orthogonal by coprimality. The Fourier
calculation through the first equality of \eqref{eq:lift-sign-sum}
applies with $A=E_+$, $B=E_-$, since the prescribed values imply
$b(-x)=b(x)$ on $B$. The left side is $-2/d+(r+2-2)/\sqrt s=1$.
Each summand on the right has modulus $1/s$, so equality forces
$b(x-h/2)=b(x+h/2)$ for all $x\in E_+$ and $h\in E_-$. Hence
inversion on the second factor preserves $b$. It preserves the
pairing and $a$ by orthogonality. This proves the criterion and
the uniqueness assertion. The order statement follows by Cauchy's
theorem.
\end{proof}

\begin{corollary}\label{cor:lift-involution-kernel}
When an involution $\sigma$ exists, the kernel of restriction from
$\operatorname{Aut}_{\otimes}(\mathcal N)$ to the orthogonal group
of $E_+$ is exactly $\{1,\sigma\}$.
\end{corollary}

\begin{proof}
Suppose $\varphi$ fixes $A=E_+$ pointwise and sends $y\in B=E_-$
to $z\notin\{y,-y\}$. Put $h=z-y$ and $l=(y+z)/2$.
Multiply $T_h(u)$ by $\langle u,l\rangle$ and sum over $u\in B$.
The result is
\[
 |B|\sum_{x\in A}\overline{b(x+y)}b(x+z)=1
\]
since $\varphi$ preserves $b$. On the other hand
$\langle h,l\rangle=a(y)/a(z)=1$, since $\varphi$ preserves $a$.
The terms at $0,h$ therefore contribute $-2/d$ and the others
contribute $-2/\sqrt{s}$ by character orthogonality, a contradiction.
Hence $\varphi y=\pm y$ for all $y\in B$. The sign is constant off
zero by additivity and odd order, proving the assertion.
\end{proof}

\begin{corollary}\label{cor:lift-involution-examples}
For every odd $r\ge3$, put $s=r^2-4$. Every abelian group of order
$s$ generated by at most two elements admits a unitary near-group
category of multiplicity $s$ with a tensor involution.
\end{corollary}

\begin{proof}
Write the group as $C_{s/A}\times C_A$ with $A^2\mid s$.
Factor $A=A_+ A_-$ with $A_\pm^2\mid r\mp2$. The matrix construction
in Lemma~\ref{lem:lift-smith}, now with the integer $r-2$ in place
of $s$ and $A_+,A_-$ in place of $A,C$, produces
$M\in\operatorname{SL}_2(\Z)$ of trace $r$ and positive lower left
entry. The elementary matrix construction also works for $r=3$.
The first Smith invariants of $M-I,M+I$ are $A_+,A_-$ respectively.

Take $\gamma=M^2$, of trace $s+2$. By the splitting in
Lemma~\ref{lem:grw-period} the group $\operatorname{coker}(\gamma-I)$
is the direct sum of $\operatorname{coker}(M-I)$ and
$\operatorname{coker}(M+I)$, hence has the desired type. Right
multiplication by $M$ is the identity on the first summand and
inversion on the second. It preserves the quadratic form in
\cite[(61)]{GRW}, and the finite quantum dilogarithm attached to
$\gamma$ is invariant under this permutation by
\cite[\S4.3]{GRW}. Thus permuting the indices of $S_x,T_x$ and
their primed generators in \cite[\S5.4]{RW} preserves the defining
relations, conjugates $\alpha_x$ to $\alpha_{xM}$ and commutes with
$\rho$. This gives a tensor involution, nontrivial on the invertibles.
Transport it to a positive conjugate and unitarize.
\end{proof}

\begin{corollary}\label{cor:lift-odd-brpic}
Every complex Haagerup--Izumi category of odd order $t>1$ has
Brauer--Picard group of odd order, for any pointed associator.
In particular its tensor autoequivalence group also has odd order.
\end{corollary}

\begin{proof}
Its near-group category in Theorem~\ref{thm:lift} has $s=t^2$
and the residual metric group is trivial. Since
$t^2<t^2+4<(t+1)^2$, apply Theorem~\ref{prop:lift-fixed} and
\eqref{eq:core-BrPic}. The last assertion follows from
Corollary~\ref{cor:lift-auto}.
\end{proof}

Consequently in Corollary~\ref{cor:Q-orbits} the subgroup duals
for $(K,[\psi])$ and $(K,[\psi]^{-1})$ are tensor inequivalent
whenever $[\psi]$ is nontrivial. The two classes are distinct by
odd order. Any element taking one to the other would interchange
them and hence have even order.

\subsection{Tensor equivalence classes of Haagerup--Izumi duals}
\label{sec:lift-orbits}

The pointed tensor category in a Morita class with a cyclic member
is fixed by the group of invertibles. We now count the distinct
tensor categories having this same pointed category.

\begin{theorem}\label{thm:lift-orbits}
Fix a unitary Haagerup--Izumi category on $C_t$ with $t\ge3$ odd
and pointed associator of order $o$. Put $A=t/o$. Its Morita class
contains exactly $\sigma_0(A)$ tensor equivalence classes of
Haagerup--Izumi categories. For each $j^2\mid A$ exactly
\[
  2^{c(A/j^2)}
\]
of them have invertible group $C_{t/j}\times C_j$. Their outer
tensor autoequivalence groups are all isomorphic to the common
Brauer--Picard group. This group embeds in the odd-order part of
\[
 \{u\in(\Z/t)^\times:u\equiv1\pmod o\}.
\]
In particular, for a pointed class of order $t$ the Brauer--Picard
group is trivial.
\end{theorem}

\begin{proof}
Let $(\mathcal N,J_0)$ be the marked near-group category of the
cyclic member and set $U=\operatorname{Aut}_{\otimes}(\mathcal N)$.
By Theorem~\ref{thm:lift-morita} and
Corollary~\ref{cor:near-reconstruction}, the near-group category
of any of these duals must be tensor equivalent to $\mathcal N$.
Conversely every Lagrangian marking gives a category with the same
center. Thus Theorem~\ref{thm:lift} identifies the tensor classes with
$U$-orbits of Lagrangians in the central metric group $E$.
All the resulting categories are unitarizable.

Fix $p\mid t$, put $\alpha=v_p(A)$ and $h=v_p(j)$. The primary group
has elementary divisors $p^\alpha,p^{2v_p(t)-\alpha}$. In the proof
of Proposition~\ref{prop:lift-two-generators}, reduction by the
$p^h$-torsion leaves two choices when $\alpha>2h$, and a unique
choice when $\alpha=2h$. The two choices are distinct since after
normalizing the first coordinate the two roots differ by a unit.
They both occur by the coordinate reflection.

The key point is that $U$ has odd order by
Theorem~\ref{prop:lift-fixed}, as $s=t^2$. Hence $U$ fixes both
choices at every prime. All the orbits are singletons, giving
$2^{c(A/j^2)}$ classes of the specified type. Summing over $j$
gives $\sigma_0(A)$ since at each prime there are two choices for
every positive remaining valuation and one for valuation zero.

By \eqref{eq:core-BrPic} the Brauer--Picard group is isomorphic to
$U$, and by Corollary~\ref{cor:lift-auto} so are the outer groups.
The action of $U$ on $E$ is faithful by \cite[Corollary~13.5]{Izu}.
An isometry preserving $J_0$ and acting trivially on $E/J_0$ fixes
$J_0$ pointwise by the perfect pairing. It sends a lift $z$ of a
generator to $z+l$ for some $l\in J_0$. Preserving the form requires
$\beta(z,l)=1$, so $l=0$. Thus $U$ acts faithfully on $E/J_0$.
The pointed class must be preserved, so the resulting units satisfy
$u^2\equiv1\bmod o$. Their odd order gives $u\equiv1\bmod o$.
\end{proof}

\begin{corollary}\label{cor:lift-q-count}
For every odd $t\ge3$ there is a Morita class containing exactly
$\sigma_0(t)$ tensor equivalence classes of unitary Haagerup--Izumi
categories, including $2^{c(t)}$ untwisted cyclic categories.
For any near-group category associated with such a cyclic member,
all its Lagrangian markings are fixed by tensor autoequivalences.
\end{corollary}

\begin{proof}
Use $o=1$ in Theorem~\ref{thm:lift-orbits}, with existence from
Theorem~\ref{thm:lift-all}. One can also take the cyclic member of
$Q$-system type by \cite[Theorem~A(1)]{GSY} and Theorem~\ref{thm:two}.
\end{proof}

\begin{corollary}\label{cor:lift-total}
Let $t\ge3$ be odd, $j^2\mid t$, $T=t/j^2$ and $\mu=t^2+4$.
There are at least
\[
 \frac{\sigma_0(\mu)}2\prod_{p^e\parallel T}4e
\]
tensor equivalence classes of unitary Haagerup--Izumi categories
on $C_{t/j}\times C_j$. Over all groups of order $t$, there are
at least $\sigma_0(\mu)\sigma_0(t)^2/2$ tensor classes.
\end{corollary}

\begin{proof}
For cyclic members of pointed order $o\mid T$,
Proposition~\ref{prop:lift-count-local} gives at least
$2^{c(o)-1}\sigma_0(\mu)$ different Morita classes. Different
orders give disjoint sets by Proposition~\ref{prop:lift-detect}.
Each class contributes $2^{c(T/o)}$ tensor classes on the required
group by Theorem~\ref{thm:lift-orbits}. Summing yields the first
bound, since
\[
 \sum_{o\mid T} 2^{c(o)+c(T/o)}
   =\prod_{p^e\parallel T}\bigl(2+4(e-1)+2\bigr).
\]
For the second bound sum the full $\sigma_0(t/o)$ classes over
all $o\mid t$. At each $p^e\parallel t$ the local sum is
$(e+1)+2\sum_{i=1}^e i=(e+1)^2$, giving
\[
 \sum_{o\mid t}2^{c(o)}\sigma_0(t/o)=\sigma_0(t)^2.
\]
\end{proof}

For example the three order-fifteen categories of
\cite[Corollary~5.9]{GSY} lie in distinct Morita classes with
identical center modular data. Each class contributes four tensor
inequivalent untwisted cyclic categories. The resulting twelve
categories have the same modular data and the same indicator
sequences. The other pointed orders $3,5,15$ contribute at least
four tensor classes each, for a total of at least twenty-four.

\begin{corollary}\label{cor:lift-supersolvable}
For any marked pair of Theorem~\ref{thm:lift} with $s>1$ and $E$
generated by at most two elements, the Brauer--Picard group of
$\cC$ is supersolvable and metabelian.
\end{corollary}

\begin{proof}
By \eqref{eq:core-BrPic} and the faithfulness in the proof of
Theorem~\ref{prop:lift-fixed}, the Brauer--Picard group of $\cC$
embeds in $O(L^\perp/L)\times O(E)$.
Both metric groups have at most two generators. At an odd prime
a cyclic component has orthogonal group of order at most two.
Otherwise write the primary form in diagonal coordinates as
$\exp(2\pi i(u x^2/p^e+v y^2/p^f))$, with $e\ge f>0$ and $u,v$
units. Put $b=p^{e-f}v/u$ modulo $p^e$. The first column $(a,c)$
of an isometry satisfies $a^2+bc^2=1$ modulo $p^e$, so
\[
 R(a,c)=\begin{pmatrix}a&-bc\\c&a\end{pmatrix}
\]
is a well-defined isometry with that first column. These matrices
form an abelian subgroup by multiplication. An isometry fixing the
first basis vector preserves its cyclic orthogonal complement, so
the only further generator needed is the second coordinate reflection.
It acts on the abelian subgroup by inversion. Thus the primary
orthogonal group is metabelian and supersolvable, since any series
of the abelian subgroup with prime order factors is normal in the
whole group. Both properties pass to direct products and subgroups.
\end{proof}

\begin{corollary}\label{cor:lift-two-sylow}
For a near-group category $\mathcal N$ of type $(E,s)$ with
$s=|E|>1$ odd and $E$ generated by at most two elements, put
$U=\operatorname{Aut}_{\otimes}(\mathcal N)$. Its Sylow $2$-subgroups
are cyclic. The group $U$ is abelian unless $s+4=r^2$ and the
subgroup of order $r+2$ in $E$ is a product of two cyclic groups
of equal order.
\end{corollary}

\begin{proof}
In the preceding proof the product of the odd parts of the rotation
groups is normal in $O(E)$ with $2$-group quotient. Intersecting
with $U$ gives a normal abelian subgroup of odd order and
$2$-power index. If a Sylow $2$-subgroup $P$ has order at most two,
then it is central by Theorem~\ref{prop:lift-fixed}, proving the
claim in this case.

Otherwise $s+4=r^2$, and for each $p\mid r+2$ the action of $P$
on $E_p$ is faithful. Indeed every nontrivial kernel would contain
the unique involution, which acts as $-I$ there. The primary group
cannot be cyclic. In the notation of the preceding proof $-I$
is a rotation, and each element outside the rotations has order
two. Hence $P$ lies in the rotations. Reduction modulo $p$ is
injective on $P$, since the congruence kernel is a $p$-group.
If $e>f$, the reductions of $R(a,c)$ are triangular with common
diagonal entry $\pm1$, so their group has order dividing $2p$.
Thus $e=f$ at every such prime. The reduced rotations form a cyclic
group of order $p-1$ or $p+1$, as they are norm-one units in the
split quadratic algebra or the quadratic field over $\mathbb F_p$.
This proves both assertions.
\end{proof}

\subsection{Tensor symmetries from powers of a hyperbolic matrix}
\label{sec:lift-powers}

Write $F_i,L_i$ for the Fibonacci and Lucas numbers, with initial
pairs $(0,1)$ and $(2,1)$ and the recurrence $u_{i+2}=u_{i+1}+u_i$.
The two parities of the exponent give different symmetry groups.

\begin{theorem}\label{thm:lift-powers}
For every $i>1$ prime to three, a unitary near-group category of odd
order and multiplicity equal to the order admits a tensor
autoequivalence of order $i$ modulo monoidal isomorphism.
More precisely the following assertions hold.
\begin{enumerate}
\item If $i$ is odd, there is a unitary Haagerup--Izumi category of
$Q$-system type on $C_{L_i}$ whose Brauer--Picard group contains
$C_i$. Its negative group is $C_{F_i}\times C_{5F_i}$.
For $i=5,7$ the invertible groups are $C_{11},C_{29}$ and the
Brauer--Picard groups are exactly $C_5,C_7$, respectively.
\item If $i=2^k$, there is a unitary near-group category on
$C_{F_i}\times C_{5F_i}$ whose tensor autoequivalence group has
Sylow $2$-subgroup isomorphic to $C_{2^k}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let
\[
 X=\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad
 M=X^2,\qquad \gamma=M^i .
\]
The trace of $M^i$ is $L_{2i}$ and is odd since $3\nmid i$.
In the construction for $\gamma$, the permutation of
$E=\operatorname{coker}(\gamma-I)$ given by right multiplication
by $M$ preserves the pairing and the finite quantum dilogarithm by
\cite[Proposition~8]{RW}. As in
Corollary~\ref{cor:lift-involution-examples} this permutation acts on
the generators of the Leavitt algebra and gives a tensor symmetry
which persists in a unitary realization. Its order divides $i$.
If some $0<h<i$ acted trivially on $E$ then
$\Z^2(M^h-I)\subseteq\Z^2(M^i-I)$. This is impossible since the
absolute determinant $\operatorname{tr}(M^h)-2$ is strictly increasing
with $h>0$. Thus its order is exactly $i$.

For the Smith forms use
\[
 X^i=\frac{L_i I+F_i D}{2},\qquad
 D=\begin{pmatrix}1&2\\2&-1\end{pmatrix},\qquad D^2=5I .
\]
For odd $i$ one has $X^i-X^{-i}=L_i I$ and
$X^i+X^{-i}=F_i D$. For even $i$ the two right sides are interchanged.
Multiplying by the unimodular matrix $X^i$ gives the Smith forms of
$\gamma-I$ and $\gamma+I$. Thus for odd $i$ the first group is
$C_{L_i}\times C_{L_i}$ and the negative group is as asserted,
by Lemma~\ref{lem:grw-period}. Apply
Corollary~\ref{cor:izumi-matrix} and \eqref{eq:core-BrPic}.
For $i=5,7$ the odd part of the unit group modulo $L_i$ has
order $i$, proving equality by Theorem~\ref{thm:lift-orbits}.

Now let $i=2^k$. For $k=1$ the group $E=C_5$ has orthogonal group of
order two, as required. Assume $k\ge2$. Then $|E|=5F_i^2=L_i^2-4$.
The involution in Theorem~\ref{prop:lift-fixed} acts by inversion
on the subgroup of order $L_i+2=L_{i/2}^2$. The recurrence
$L_{2a}=L_a^2-2$ for even $a$, starting with $L_2=3$, gives
\[
 L_{2^{k-1}}\equiv 2^k-1\pmod{2^{k+1}} .
\]
Consequently some prime divisor $p$ of $L_{i/2}$ is congruent to
neither $1$ nor $-1$ modulo $2^{k+1}$. The group $E_p$ is a sum
of two cyclic groups of the same order, since $5\nmid L_{i/2}$
by $L_{i/2}^2-5F_{i/2}^2=4$.

Let $P$ be a Sylow $2$-subgroup of the tensor autoequivalence group
containing our symmetry of order $2^k$. By the proof of
Corollary~\ref{cor:lift-two-sylow}, $P$ embeds in the cyclic
rotation group of order $p-1$ or $p+1$ on $E_p/pE_p$.
Our choice of $p$ bounds its order by $2^k$, proving the claim.
\end{proof}

\section{The rank-twelve datum and the third indicator}\label{sec:obstruction}

Grossman and Izumi \cite[Lemma~3.9 and the last sentence of
Remark~3.10]{GI} already exclude the datum considered by Liu and
Ding \cite[\S3, (3)--(7)]{LD}. We give the calculation to make
the choice of quadratic form explicit. In the notation of
Theorem~\ref{thm:metric-pair} the twists on the two blocks are
\[
 q_+(x,y)=\zeta_3^{-x^2-y^2}\quad\text{on }\mathbb F_3^2,\qquad
 q_-(z)=\zeta_{13}^{z^2}\quad\text{on }\Z/13\Z,
\]
where $\zeta_j=\exp(2\pi i/j)$. In particular
$\mathcal G_1(q_+)=(1+2\zeta_3^{-1})^2/3=-1$.
The obstruction of Grossman and Izumi requires $+1$.

Indeed, $b=(11+3\sqrt{13})/2$, $D=117b$ and $\theta_B=1$.
In the indicator formula \cite[Theorem~7.5]{NS} the nonunit
block of $N_B$ is the all-ones matrix with diagonal corrections
$0,+1,-1$ on $B,C_u,D_v$, respectively. The corrections and the
entries involving the unit contribute
$2b+4(b+1)^2-6(b-1)^2=0$ to the numerator. Thus
\[
 \nu_3(B)=\frac1D\left|\sum_{X\ne\one}d_X\theta_X^3\right|^2
 =\frac14\left|\mathcal G_3(q_+)+\mathcal G_3(q_-)\right|^2
 =\frac14\,|3+1|^2=4 .
\]
Here $3\equiv4^2\bmod 13$, so the second sum is the normalized
quadratic Gauss sum at $1$. But $[B^2:B]=1$, and rotation on
$\Hom(\one,B^3)$ has order dividing three. Its trace has modulus
one. This rules out every modular realization.

\paragraph{The independent Horn argument in the first version.}
The twists have order $39$ and the dimensions are positive.
The codegrees are $117b,117/b$, four copies of $9$ and six of
$13$. In particular the dimension $117b$ has odd norm.
Thus Theorem~\ref{thm:odd-norm} would make a realization
unitarizable. The transported braiding is unitary
\cite[Theorem~3.2]{Galindo} and the positive spherical structure
is unique. This also gives a contradiction by
\cite[Theorem~1.1]{LD}. More explicitly, on
$\Hom(C_{[10]},B^{\otimes3})$ the first braid generator has
eigenvalues $\zeta_{78}^j$ with exponents
\[
 (0,26,26,26,52,52,3,51,27,9,75,69),
\]
and the full twist acts by $\zeta_{78}^{52}$
\cite[Proposition~4.1 and (16)]{LD}. Liu and Ding
\cite[Theorem~5.3]{LD} exclude this pair for a unitary braid
representation. The first version's program
\texttt{check\_horn.py} reproduces their finite calculation.
In each of six branches $217$ tuples pass the determinant test,
$17$ survive the rank-one inequalities and none survive the
rank-two inequalities.

\section{The next possible rank of the self-dual sum}\label{sec:cubic}

Return to positive spherical dimensions and odd
twist order. Put $R=\operatorname{rank} L$ for the matrix
\eqref{eq:selfdual-sum}. The next positive value after $2g$ is
$3g$. Although no bound on the rank of the category is assumed,
the nonpointed factor now has rank at most six.
The low-rank data themselves occur in the classification of
Ng, Rowell and Wen \cite{NRW}. We derive the rank bound and
fusion rules directly.

\begin{proposition}\label{prop:rank-gap}
If $0<R<6g$, the pointed subcategory is modular and $g$ divides
$R$.
\end{proposition}
\begin{proof}
Let $K$ be the radical of the monodromy pairing on $G$ and set
$k=|K|$. For each label $j$, write $\lambda_j=\chi_j|_K$.
This character is constant along a $G$-orbit, since for $a\in G$
and $h\in K$ we have $\chi_{aj}(h)=\chi_h(a)\chi_j(h)=\chi_j(h)$.
If $aj=j$, comparing $S_{aj,h}=\chi_h(a)S_{j,h}$ with
$S_{j,h}\ne0$ for $h\in G$ puts $a$ in $K$. Moreover
$\theta|_K$ is a character invariant under inversion and hence
trivial by oddness. Balancing now gives $\lambda_j(a)=1$ for
any stabilizer element. Thus if $\lambda_j$ has order $n$,
the orbit has size at least $ng/k$.

Call a column moved if $\delta$ changes its codegree. By
Theorem~\ref{thm:minimal}, $D$ is irrational and $B\ne\one$.
Each character $\lambda$ of $K$ occurs on some moved column.
Indeed, in the fusion algebra,
\[
 (B^2-\one)\sum_{a\in K}\lambda(a)^{-1} a\ne0 .
\]
The coefficient at $B$ is one, since $a^{-1}B$ is self-dual only
for $a=\one$. A character nonzero on this product must give a
moved column with restriction $\lambda$.
For the trivial restriction we already have $2g$ moved columns,
those of $G$ and $GB$. If $\lambda$ has order three and $j$ is
a moved column above it, then $\widehat\delta(j^*)$ has the same
restriction $\delta(\lambda^{-1})=\lambda$ but a different
codegree $\delta(f_j)$. These two disjoint
$G$-orbits contribute at least $6g/k$ columns. Each restriction
of order at least five contributes at least $5g/k$.

If $k=3$ these bounds give $R\ge 2g+2(6g/3)=6g$.
For $k\ge5$ they give $R\ge 2g+(k-1)5g/k\ge6g$.
Hence $k=1$. The pointed factor splits off, and each moved
codegree of its centralizer contributes $g$ moved columns.
\end{proof}

\begin{theorem}\label{thm:cubic}
Suppose $0<R<4g$. Then $\cM$ is unitarizable.
Either $R=2g$ and Theorem~\ref{thm:minimal} applies, or $R=3g$
and precisely $3g$ formal codegrees are irrational. In the latter
case the centralizer $\mathcal A$ of the pointed factor has one
of the following four fusion rings, specified in the proof.
Write $B=\widehat\delta 0$, $C=\widehat{\delta^2}0$ in
$\mathcal A$ and $b=d_B$, $c=d_C$. The last column gives the
common dimension $z$ of the remaining simple objects.
\[
\begin{array}{c|c|c|c}
 \operatorname{rank}\mathcal A&
 \text{cubic equation}& \text{other dimension}& z\\ \hline
 3&b^3-2b^2-b+1=0&c=b^2-b-1&\text{none}\\
 4&b^3-3b^2+1=0&c=b-1& b^2-2b\\
 5&c^3-3c^2-4c-1=0&b=c-1-1/c&\sqrt{1+c}\\
 6&b^3-3b^2-6b-1=0&c=b+1&(b^2-2b-2)/3
\end{array}
\]
Each root in the table is the largest real root. The same
conclusions hold if the number of irrational formal codegrees
is positive and less than $4g$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:rank-gap} and
Theorem~\ref{thm:minimal}, we need only consider $R=3g$.
Pass to $\mathcal A$ and use $D$ for its dimension. There are
three moved columns. The field $F=\Q(D)$ contains every $d_i$,
since the unit is the unique column of codegree $D$.
By \eqref{eq:orbit-bound} its degree is two or three.
In degree two the moved columns occur in sets of even size,
as conjugate codegrees have the same multiplicity.
Thus $F$ is cyclic cubic with generator $\delta|_F$.
The moved columns are $0,B,C$, and all remaining codegrees
are rational. We call their labels ordinary and write $J$ for
their set, $m=|J|$. Since $\delta(D)=D/b^2$,
the norm of $b$ is $\pm1$ and $b>1$ makes $b$ cubic.

\smallskip
\noindent\textit{No ordinary labels.}
All three simples are self-dual and $B^2=\one+B+C$.
Write $BC=B+kC$ by reciprocity. The determinant of $N_B$
is $-k$, also the norm of $b$. Hence $k=1$ and associativity
gives $C^2=\one+B$. This is the first row.

\smallskip
\noindent\textit{The ordinary block.}
Now suppose $m>0$. For $i,j\in J$, the quotient $d_i/d_j$ is
rational since its square is rational and $F$ is cubic.
Consequently $\chi_i(B)=b\delta(d_i)/d_i$ is a common sign $e$,
and $\chi_i(C)$ is a common sign $h$. Put $M=\sum_{i\in J}d_i^2$.
Iterating $\delta(d_i)=e d_i/b$ and using
$\delta^2(d_i)=h d_i/c$ gives
$\delta(b)=h c/b$ and $\delta(c)=eh/b$.
The three exceptional rows of $S$ are therefore
\[
 \begin{array}{c|ccc|c}
   &0&B&C&i\in J\\ \hline
 0&1&b&c&d_i\\
 B&b& h c&eh&e d_i\\
 C&c&eh&e b&h d_i
 \end{array}
\]
and their orthogonality gives $M=-e b-ehbc-h c$.
If $e=h=1$ the right side is negative. If $e=h=-1$ it is
$1-(b-1)(c-1)<1$. Thus $h=-e$ and
\begin{equation}\label{eq:cubic-M}
 M=bc-e b+e c,\qquad \delta(b)=-e c/b,\quad\delta(c)=-1/b.
\end{equation}

For any ordinary pair $i,j$ the exceptional spectral projections
all have $(i,j)$ entry $d_i d_j/D$, as the signs cancel.
Writing $\Tr$ for the field trace on $F$, we obtain
\begin{equation}\label{eq:cubic-block}
 \begin{aligned}
 (N_B)_{ij}&=e\delta_{ij}+(\Tr b-3e)d_i d_j/D,\\
 (N_C)_{ij}&=-e\delta_{ij}+(\Tr c+3e)d_i d_j/D.
 \end{aligned}
\end{equation}
Similarly $L_{i0}$ is a fixed scalar times $d_i$ on this block.
Only the three exceptional projections contribute to $L$, and
their $(i,0)$ entries are $d_i/D$, $e b d_i/D$ and $-e c d_i/D$.
Since $L_{i0}$ indicates self-duality, either no ordinary label is
self-dual or all are self-dual and their dimensions coincide.

\smallskip
\noindent\textit{Ordinary labels in dual pairs.}
Here $b^2=1+b+c$. Apply $\delta$ and use
\eqref{eq:cubic-M} to obtain $c^2=b^2-e bc-b$.
If $e=1$ then $c(c+b-1)=1$, impossible for $b,c>1$.
Thus $e=-1$, giving $b=c-1-1/c$. Substitution yields
$(c-1)(c^3-3c^2-4c-1)=0$. It follows that
\[
 b=-c^2+4c+3,\quad \Tr b=4,\quad \Tr c=3,\quad
 M=2(1+c),\quad D=7(1+c).
\]
The nonnegative diagonal entries of $N_B$ in
\eqref{eq:cubic-block} give $d_i^2\ge D/7$. Since dual pairs
have equal dimensions and $M=2D/7$, there is precisely one pair
$X,Y=X^*$ of dimension $z=\sqrt{1+c}$.

The ordinary blocks of $N_B$ and $N_C$ are respectively the
transposition and the identity. Their full matrix traces are
$\Tr b+2e=2$ and $\Tr c-2e=5$. Counting diagonal entries gives
$[BC:C]=1$ and $[C^2:C]=2$.
Moreover $\|BX\|^2=(I+N_B+N_C)_{XX}=2$.
The remaining entry of $BX$ is $C$ since neither $\one$ nor
$B$ can occur. Comparison of $B(BX)$ with $B^2X$ yields $CX$.
The resulting table, completed by duality and reciprocity, is
\[
 \begin{aligned}
 B^2&=\one+B+C,& BC&=B+C+X+Y,& C^2&=\one+B+2C+X+Y,\\
 BX&=C+Y,& CX&=B+C+X,& XY&=\one+C,\\
 X^2&=B+Y,& Y^2&=B+X .
 \end{aligned}
\]
For instance $XY$ contains $\one+C$ of the full dimension $z^2$.
Thus $X^2$ contains no $X$, and it contains $B$ and has residual
dimension $z$ since $(1+c-b)^2=1+c$. This gives the rank-five row.

\smallskip
\noindent\textit{Self-dual ordinary labels.}
Put $d_i=z$ on $J$, $U=\sum_{i\in J}i$. We have
$B^2=\one+B+C+U$. At any ordinary column $\chi_j$ this gives
$\chi_j(U)=0$. Orthogonality against the dimension row then
gives $1+e b-e c=0$, so $c=b+e$. Consequently
\begin{equation}\label{eq:cubic-z}
 m z=b^2-2b-1-e,\qquad
 m z^2=b^2+e b+1,\qquad D=3m z^2 .
\end{equation}
The ordinary blocks in \eqref{eq:cubic-block} are uniform off
the diagonal. Their respective constant terms
$(\Tr b-3e)/(3m)$ and $(\Tr c+3e)/(3m)$ are integers, also
for $m=1$ by subtracting the indicated diagonal terms.
Subtracting the former from the latter gives $3e/m$, so
$m=1$ or $3$.

Eliminate $z$ to obtain
\[
  (b^2-2b-1-e)^2-m(b^2+e b+1)=0 .
\]
The monic quartic on the left has a monic cubic factor with
constant term $\pm1$, the minimal polynomial of $b$. For
$(m,e)=(1,1)$ and $(3,-1)$ its constant term is respectively
$3$ and $-3$, but direct substitution excludes the required
rational root $3$ or $-3$. The two remaining polynomials are
\[
 \begin{array}{c|c}
 (m,e)&\text{factorization}\\ \hline
 (1,-1)&(b-1)(b^3-3b^2+1)\\
 (3,1)&(b-1)(b^3-3b^2-6b-1).
 \end{array}
\]
This gives the two remaining rows. All displayed cubic roots
in the theorem are Perron roots of their fusion matrices, and
the other conjugates are eigenvalues of those matrices.

To recover the products, observe that $A=\one+e B-e C$ is zero
on the exceptional columns and three on the ordinary ones.
Expanding $BA=e A$ and $CA=-e A$ gives
\[
 BC=B+(1+e)C+U,\qquad C^2=\one+e B+BC .
\]
The products of $B,C$ with the ordinary labels follow from these
identities and \eqref{eq:cubic-block}. For $m=1$ the sole ordinary
simple $X$ satisfies
\[
   BX=B+C+X,\qquad CX=B+C,\qquad X^2=\one+B+X.
\]
For $m=3$ write the three ordinary labels as $X_i$. Then
\[
  BX_i=B+C+X_i,\qquad CX_i=B+C+U-X_i.
\]
Since $z^2=1+b+z=c+z$, each $X_iX_j$ contains precisely one
ordinary label. We determine it using balancing.
With $u=\theta_B$ and $v=\theta_C$ we have
\[
   z(u-1)\theta_{X_i}=bu+cv .
\]
As $b\ne c$ the right side is nonzero. Thus $u\ne1$ and the three twists
coincide. Balancing on $X_iX_j$ now makes
$Y=(\chi_{X_j}(X_i))_{i,j}$ constant on the diagonal and
constant off it. The row sums are zero and
$Y^2=9I-3\mathbf J$ by orthogonality, with $\mathbf J$ the
all-ones matrix. Hence $Y=\pm(3I-\mathbf J)$.
If $X_i^2=\one+B+X_k$, evaluating at $\chi_{X_i}$ yields
$4=2+Y_{ki}$. This forces the positive sign and $k=i$.
By reciprocity,
\[
    X_i^2=\one+B+X_i,\qquad
    X_iX_j=C+X_k\quad(\{i,j,k\}=\{1,2,3\}).
\]

\smallskip
\noindent\textit{Unitarity.}
In ranks three through five, multiplication by $B$ is
multiplicity-free and $B$ generates. Indeed $B^2$ contains every
label in ranks three and four, and $BC$ supplies the two missing
labels in rank five. In rank six each $X_i$ has multiplicity-free
multiplication, and its square contains $B$, whose square contains
every label. Lemma~\ref{lem:mf-generator} proves unitarizability
in each case. The pointed factor is again unitarizable.
Finally a positive number of irrational codegrees less than $4g$
forces $0<R<4g$ by Theorem~\ref{thm:minimal}.
\end{proof}

\section{Exclusion of four moved columns}\label{sec:four-moved}

Keep the positivity and oddness hypotheses of
Theorem~\ref{thm:cubic}. By Proposition~\ref{prop:rank-gap},
when $R=4g$ we may split off the pointed subcategory. Write $D$
for the dimension of its centralizer $\mathcal A$, which has
four moved columns and no nontrivial invertible objects. The field
$F=\Q(D)$ contains all dimensions, as the column of codegree $D$
is unique. Its degree is two, three or four by \eqref{eq:orbit-bound}.
Degree three is impossible because every moved codegree would
occur in a triple with equal multiplicities.

\begin{proposition}\label{prop:no-four-quadratic}
If $R=4g$, then $[F:\Q]=4$.
\end{proposition}

\begin{proof}
Suppose that $F$ is quadratic. The four moved columns form two
pairs under $\delta$. One pair consists of $0,B$. Its codegrees
are simple by uniqueness of the unit dimension and Galois symmetry.
Write $Y,Z$ for the remaining pair, with $y=d_Y<z=d_Z$. These
codegrees are also simple, so $Y,Z$ are self-dual and their
characters take values in $F$. Write $J$ for the remaining labels.
They have rational codegrees.

Use a prime for conjugation on $F$. Set $b=d_B$, $r=z/y$ and
$\eta=bb'\in\{1,-1\}$, using $D'=D/b^2$. By comparing
$d_i^2=D/f_i$ and its conjugate we obtain
\[
 y'=s z/b,\qquad z'=\eta s y/b,\qquad
 d_j'=e_j d_j/b\quad(j\in J)
\]
for signs $s,e_j$. In particular $r'=\eta/r$. The eigenvalues
of $X=N_B$ at $0,B,Y,Z$ are respectively
$b,\eta/b,sr,\eta s/r$, by symmetry of $S$. Those at $j\in J$
are $e_j$. Thus $b,r$ are algebraic units and
$t=b+\eta/b$, $h=r+\eta/r$ are positive integers.

\smallskip
\noindent\textit{Negative norm.}
If $\eta=-1$, conjugating the formula for $d_j'$ again gives
$J=\varnothing$. In the order $0,B,Y,Z$, Lemma~\ref{lem:odd-square}
gives
\[
 X=\begin{pmatrix}
 0&1&0&0\\ 1&1&1&1\\ 0&1&u&v\\ 0&1&v&w
 \end{pmatrix},
 \qquad uw-v^2=-1 ,
\]
since the determinant is one. The spectrum gives
$\operatorname{tr}X^{-1}=-\operatorname{tr}X$, so
$-1+2v-2(u+w)=-1-u-w$ and $u+w=2v$.
The trace and the sum of the principal minors of order two give
\[
 t+sh=2v+1,\qquad tsh-2=2v-4 .
\]
As $v\ge1$ and $t,h>0$, these equations force $s=1$.
They also give $(t-1)(h-1)=-2$, a contradiction.

\smallskip
\noindent\textit{The two exceptional pairs.}
Now $\eta=1$. Put
\[
 K=D/b,\qquad p=yz/b,\qquad
 \Delta=b-b^{-1},\quad \mu=r-r^{-1},\quad
 A=t^2-4,\quad H=h^2-4.
\]
The numbers $K,p$ are rational algebraic integers by conjugation
and the unit property of $b$. They are odd since $D$ has odd norm
and $D/d_i^2$ is an algebraic integer for every $i$.
The bound $r\le b$ follows from the spectral radius of $X$.
In fact $r<b$. If $r=b$ and $s=-1$, the eigenvalue $b$ is simple,
so $X$ is irreducible since each connected component has the
positive dimension vector as a $b$-eigenvector. The loop at $B$
excludes the eigenvalue $-b$. If $r=b$ and $s=1$, the only
simples centralizing $B$ are $\one,Y$ by the equality
$S_{Bj}=b d_j$ and positivity. Their fusion subcategory gives
$y^2=1+ky$ for an integer $k$, whereas $y'=y$ makes $y>1$ an
integer. This proves the strict inequality.

For $i$ any label set $x_i=\chi_Y(i)$, so $x_i'=\chi_Z(i)$.
The first column of $L=X^2-I$ has the spectral expansion
\begin{equation}\label{eq:four-column}
 K L_{i0}=\Delta(d_i-d_i')+p\mu(x_i-x_i').
\end{equation}
Indeed $f_Y=Kr/p$, $f_Z=K/(pr)$, and each character
contributes $(\chi_j(B)^2-1)\chi_j(i)/f_j$ at $(i,0)$,
with the four contributing characters real. At $i=B$ this gives
\[
 K=A+s pH.
\]
Hence $t$ and $h$ have opposite parity.

Write $U=S_{YY}$ and $V=S_{YZ}$. Symmetry and conjugation give
$S_{ZZ}=U$, since $x_Z=r x_Y'$ and $r'=1/r$.
Subtracting \eqref{eq:four-column} at $Y$ and $Z$ now gives
\[
 p\mu(U-V)(1/y+1/z)=\Delta(z-y)(1+s/b).
\]
Using $p=yz/b$ and $z/y=r$ we find
\begin{equation}\label{eq:four-difference}
 U-V=\kappa(b-s),\qquad \kappa=\frac{t+2s}{h+2}.
\end{equation}
If $t$ is odd, the norm of $b-s$ is odd, while $h+2$ is even.
This contradicts integrality of $U-V$. Thus $t$ is even.
We also have $\kappa>1$. Indeed $r$ and $b/r$ are totally
positive quadratic units greater than one, hence each is at least
$\lambda=(3+\sqrt5)/2$ by its trace. Consequently
\[
 t-h=(b/r-1)(r-1/b)\ \ge\
 (\lambda-1)(\lambda-\lambda^{-2})=4 .
\]
Opposite parity excludes equality.

\smallskip
\noindent\textit{An integral eigenvalue that must vanish.}
For $j\in J$, set $k=\widehat\delta j$. The equality of their
codegrees gives $d_k=d_j$, and $L_{k0}=L_{j0}$ since Galois
permutations commute with duality. Thus \eqref{eq:four-column}
gives $x_k-x_k'=x_j-x_j'$. On the other hand
\[
 x_k=\frac{d_k}y\,\delta(\chi_j(Y))=s e_j r x_j' .
\]
As $r>1$, substituting this expression gives $x_j=s e_j r x_j'$.
It follows that
\[
 c_j=\chi_j(Y)=y x_j/d_j\in\Z,\qquad
 \chi_j(Z)=s e_j c_j .
\]
Indeed $c_j$ is an algebraic integer in $F$ fixed by conjugation.

Compare the squared lengths of the row differences
$S_Y-S_Z$ and $S_0-s S_B$. Both are $2D$. The two contributions
$2(z-y)^2$ cancel, one from $0,B$ in the first difference
and one from $Y,Z$ in the second. The remaining terms give
\[
 4\sum_{\substack{j\in J\\e_j=-s}}(1-c_j^2)d_j^2
   =2(\kappa^2-1)(b-s)^2>0 .
\]
Thus some $j$ with $e_j=-s$ has $c_j=0$. For that label
$x_j=0$ and \eqref{eq:four-column} gives $L_{j0}>0$,
hence $L_{j0}=1$ by Lemma~\ref{lem:odd-square}. We obtain
\[
 d_j=\frac K A(b-s),\qquad
 f_j=\frac{A(t+2s)}{K}.
\]
This integer is even because $t$ is even and $K$ odd,
contradicting the odd norm of $D$.
\end{proof}

\begin{theorem}\label{thm:four-gap}
For positive spherical dimensions and odd twist order one has
$R\ne4g$. In particular Theorem~\ref{thm:cubic} holds with the
strict upper bound $5g$ in both of its assertions.
\end{theorem}

\begin{proof}
Suppose $R=4g$ and retain the notation $\mathcal A,D,F$ from
the beginning of this section. By Proposition~\ref{prop:no-four-quadratic},
$F$ is quartic. The four moved columns are the Galois orbit of
the unit and are all self-dual. The set $J$ of remaining labels
is nonempty. Otherwise $\mathcal A$ is transitive, so its rank
is a product of numbers $(p-1)/2$ for distinct primes $p>3$
by \cite[Theorem~6.5]{NWZ}. Such a product cannot equal four.
Put $b=d_B$. The restriction of $\delta$ to $F$ has order two or four.

\smallskip
\noindent\textit{An involution on the dimension field.}
Suppose first its order is two. Label the second pair of moved
columns $Y,Z$ with $y=d_Y<z=d_Z$. Use the prime for the restriction
of $\delta$ to $F$. Every ordinary codegree is fixed by this
involution, so $d_j'=e_j d_j/b$ on $J$ and $bb'=1$. All identities
from \eqref{eq:four-column} through \eqref{eq:four-difference}
hold unchanged. Indeed the four contributing characters are the
Galois conjugates of the dimension character, and their values
belong to $F$. The quantities $K,p,t,h$ now belong to the fixed
subfield of the involution. In particular
\[
 K=t^2-4+s p(h^2-4),\qquad
 (h+2)(U-V)=(t+2s)(b-s).
\]
At a prime over two, the residue of any algebraic integer fixed
by $\delta$ lies in $\mathbb F_2$, since $\delta^{-1}$ acts
by squaring. Both $K$ and $p$ are units at every such prime
by oddness of the norm of $D$. Thus $t$ and $h$ have opposite
residues. A Galois automorphism carrying $0$ to $Y$ sends
$b$ to $sr$ and hence $t$ to $sh$. We may therefore choose a
prime at which $t$ has residue one and $h$ has residue zero.
The second identity is impossible there since $b-s$ is a unit,
as $(b-s)(b^{-1}-s)=2-st$.

\smallskip
\noindent\textit{A generator of a cyclic quartic field.}
Suppose now that $\delta$ has order four on $F$. Write
$C=\widehat{\delta^2}0$, $H=\widehat{\delta^3}0$,
$c=d_C$ and $h=d_H$. For $j\in J$ the codegree is rational.
Comparing the conjugates of the dimensions squared gives signs
$u,v,w,e_j$ with
\[
 \delta b=u c/b,\qquad \delta c=v h/b,\qquad
 \delta h=w/b,\qquad \delta d_j=e_j d_j/b.
\]
The norm of $b$ is one by the last identity, and is also $uvw$
by the first three. Thus $w=uv$. Symmetry and the Galois action
give the following rows of $S$.
\[
\begin{array}{c|rrrr|c}
 &0&B&C&H&j\in J\\ \hline
 0&1&b&c&h&d_j\\
 B&b&u c&v h&w&e_jd_j\\
 C&c&v h&1&v b&u d_j\\
 H&h&w&v b&u c&w e_jd_j
\end{array}
\]
The rows of $0$ and $C$ are orthogonal, so
\[
 \sum_{j\in J}d_j^2=-2u c-2wbh,\qquad
 D=(1-u c)^2+(b-w h)^2 .
\]
If $w=1$, positivity forces $u=-1$. Orthogonality of $0$ and
$B$ would then give
$\sum_{j\in J}e_jd_j^2=(c-1)(b+h)>2(c-bh)$,
exceeding the sum of the squares. It follows that $w=-1$ and
$v=-u$.

\smallskip
\noindent\textit{The ordinary labels.}
Put $x=b-h$, $y=b+h$, $a=c+u$ and
$z_e=a+u e x$ for $e=\pm1$. For $J_e=\{j\in J:e_j=e\}$
write $m_e=|J_e|$ and $M_e=\sum_{j\in J_e}d_j^2$.
The row norms and the orthogonality of $0$ and $B$ give
\[
  4M_e=D-z_e^2,\qquad D=(c-u)^2+y^2.
\]
Let $U$ be the sum of the self-dual ordinary labels. On every
ordinary character, the identity $B^2=\one+B+C+H+U$
gives $\chi_j(U)=-u$. Thus the sum $S_U$ of the corresponding
rows has ordinary entries $-u d_j$. Write $P_e$ for the sum of
the dimensions of the self-dual labels in $J_e$. Orthogonality
of $S_U$ to $S_0+e S_B$ gives
\[
  z_e P_e=M_e .
\]
In fact the four exceptional entries of $S_U$ are
$P_++P_-$, $P_+-P_-$, $u(P_++P_-)$ and $-P_++P_-$.
Since only exceptional columns contribute to $L$, the ratio
$L_{j0}/d_j$ is constant on $J_e$, as seen from the displayed
rows of $S$. When $J_e$ is nonempty it follows that every member
is self-dual and all have the same dimension, necessarily $z_e$.
When $J_e$ is empty, $z_e^2=D$ and $z_e>0$ since
$|x|<y<\sqrt D$ and $a>0$. We conclude that
\begin{equation}\label{eq:four-ordinary}
  z_\pm>0,\qquad D=(4m_e+1)z_e^2 .
\end{equation}

Put $P=m_+z_++m_-z_->0$ and $Q=m_+z_+-m_-z_-$. From
$m_e z_e=(D/z_e-z_e)/4$ we have
\[
 Q=-u x(1+P/a).
\]
The equation for $B^2$ and its conjugates give
\begin{equation}\label{eq:four-conjugates}
\begin{aligned}
 b^2   &= 1+c+y+P,       & h^2/c &= 1+c-u y+uP,\\
 c^2/b &= b-u h+u c-1+Q, & 1/h &= h-u b+u c-1-Q .
\end{aligned}
\end{equation}
Here $\delta z_e=e z_e/b$, $\delta^2 z_e=u z_e/c$ and
$\delta^3 z_e=-e z_e/h$.

\smallskip
\noindent\textit{The case $u=1$.}
The two lines of \eqref{eq:four-conjugates} yield
\[
 b^2-h^2/c=2y,\qquad c^2/b+1/h=2(c-1).
\]
The second identity gives $(c-1)(2b-a)=y/h$. As
$2b-a=y-z_+<y$, we obtain $c-1>1/h$.
But $c-1-1/h=x+Q=-xP/a$, so $x<0$ and $h>b$.
The first identity now gives
$b^2(c-1)/c>4b$. Consequently
\[
 0<2b-a=\frac{y}{h(c-1)}<\frac2{c-1}<\frac b2 .
\]
Since $z_-=a+h-b$ and $a>3b/2$, this shows
$z_-<y<4z_-/3$. Also $0<c-1<z_-$. Hence
\[
 1<\frac{D}{z_-^2}=\frac{(c-1)^2+y^2}{z_-^2}
   <1+\frac{16}{9}<5 ,
\]
contrary to \eqref{eq:four-ordinary}.

\smallskip
\noindent\textit{The case $u=-1$.}
Here $a=c-1$ and $|x|<a$ implies $b<ch$. Therefore
$2Q=c^2/b-1/h>0$ by \eqref{eq:four-conjugates}.
Since $Q=x(1+P/a)$ we have $x>0$. The last identity of
\eqref{eq:four-conjugates} gives
\[
  2h-(1+c)-1/h=Q-x=xP/a>0 .
\]
Thus $b>h>(1+c)/2$ and $y>z_->z_+$. It follows from
\eqref{eq:four-ordinary} that $m_+>m_-\ge1$.
Adding the first two conjugates yields
\[
  b^2+h^2/c=2(1+c+y)<8b .
\]
In particular $b<8$, $c<15$ and $b/h<1+(c-1)/h<3$.

Finally $N_C+I$ vanishes on all ordinary columns of $S$.
On the other four columns its eigenvalues are
$1+c,1+h/b,1+1/c,1+b/h$. For any $j\in J_e$ each of these
four spectral projections has diagonal entry $d_j^2/D$, by the
displayed rows of $S$. Hence the integer
\[
  (N_C+I)_{jj}
   =\frac{c+1/c+h/b+b/h+4}{4m_e+1}
\]
forces both $4m_++1$ and $4m_-+1$ to divide the same positive
integer less than $24$. Their least common multiple is at least
$25$. Indeed the two numbers are odd, distinct and congruent
to one modulo four. After dividing both by their greatest common
divisor, the larger quotient is at least five, and the smaller
original number is at least five. This contradiction proves the gap.

Proposition~\ref{prop:rank-gap} and Theorem~\ref{thm:minimal}
now reduce both strengthened assertions to Theorem~\ref{thm:cubic}.
\end{proof}

\section{A single orbit of irrational codegrees in odd degree}
\label{sec:odd-orbit}

There is an extension in arbitrarily large odd degree. Here it is
important to count irrational codegrees. When the dimension field
has composite degree, the automorphism $\delta$ may fix irrational
elements.

\begin{theorem}\label{thm:odd-orbit}
Assume positive spherical dimensions and put $n=[\Q(\dim\cM):\Q]$.
Suppose $n\ge5$ is odd and exactly $gn$ formal codegrees are
irrational, counted with multiplicities. No condition on the
order of the twists is needed.
The pointed subcategory splits off, and its centralizer
$\mathcal A$ has a simple generator with multiplicity-free
multiplication. In particular $\cM$ is unitarizable.
There are two possibilities.
\begin{enumerate}
\item $\mathcal A$ is transitive of rank $n$, as classified in
\cite[Theorem~6.5]{NWZ}.
\item The integer $q=2n+1$ is prime and $\mathcal A$ has rank
$n+2$ and twist order $q$. Its simple objects are the self-dual
$X_0=\one,X_1,\ldots,X_{n-1}$ and a dual pair $Y,Z$. Putting
$\alpha=\pi/(2q)$, their dimensions are
\[
 d_{X_\ell}=\frac{\sin((2\ell+1)\alpha)}{\sin\alpha},
 \qquad d_Y=d_Z=\frac{1}{2\sin\alpha}.
\]
The products with $X=X_1$ are
\begin{align*}
 X X_\ell&=X_{\ell-1}+X_\ell+X_{\ell+1}&& (1\le \ell\le n-2),\\
 X X_{n-1}&=X_{n-2}+X_{n-1}+Y+Z,\\
 X Y&=X_{n-1}+Z,\qquad X Z=X_{n-1}+Y.
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
Every Galois image of the unit has a nowhere-zero column,
so its $G$-orbit is free. These orbits account for all $gn$
irrational codegrees, since each conjugate of $\dim\cM$ occurs
on such an orbit. An invertible $a$ centralizing $G$ therefore
has $\chi_j(a)=1$ on every irrational column, by Galois symmetry
and multiplicativity as in Theorem~\ref{thm:minimal}.

Choose an automorphism $\sigma$ of odd order in the cyclotomic
field of the modular data which moves $\dim\cM$. This is possible
since the Galois group is abelian and $n>1$ is odd. Put
$X=\widehat\sigma 0$. On the columns of rational codegree the
value $\chi_j(X)=d_X\sigma(d_j)/d_j$ is a common nonzero
constant $\beta$, since any ratio of two such dimensions has
rational square and is fixed by $\sigma$. If there are no such
columns take $\beta=1$. Thus
\[
  (a-\one)(X-\beta\one)=0
\]
on every character, hence in the complex fusion algebra.
The simple $X$ is noninvertible since its codegree differs from
$\dim\cM$. Comparing invertible coefficients gives $a=\one$.
The pointed subcategory splits off by \cite[Theorem~4.2]{Mug}.
Write $D=\dim\mathcal A$ and $F=\Q(D)$, of degree $n$. Every
simple dimension belongs to $F$ by uniqueness of the column of
codegree $D$. In $\mathcal A$ the $n$ conjugates of $D$ occur
once each, on the orbit of the unit. All other codegrees are rational.

If the unit orbit exhausts the labels, \cite[Theorem~6.5]{NWZ}
gives a product of Galois conjugates of the adjoint
$\mathfrak{sl}_2$ categories at levels $p-2$ for distinct primes
$p>3$. The object of highest weight two in each factor generates
by the truncated Clebsch--Gordan rule and has multiplicity-free
multiplication. Its square contains the unit and itself. Thus the
exterior product of these objects also generates, since its square
contains each individual generator, and its multiplication remains
multiplicity-free.

\smallskip
\noindent\textit{The exceptional block.}
Suppose that the set $J$ of remaining labels is nonempty. Write
$\Gamma=\operatorname{Gal}(F/\Q)$ multiplicatively and index
the unit orbit by $\gamma\in\Gamma$. These labels are self-dual.
For $j,k\in J$, the quotient $d_j/d_k$ is rational since its square
is rational and $n$ is odd. Consequently there is a common sign
$e_\gamma$ such that
\[
 \gamma(d_j)=\frac{e_\gamma d_j}{d_\gamma}\quad(j\in J).
\]
Set $t_\gamma=e_\gamma d_\gamma$, so
$\gamma(t_\beta)=t_{\gamma\beta}/t_\gamma$. By symmetry and
the Galois action,
\[
 S_{\gamma\beta}=e_\gamma e_\beta t_{\gamma\beta},\qquad
 S_{\gamma j}=e_\gamma d_j .
\]
Let $C$ denote charge conjugation. We use the normalized matrix
$C S/\sqrt D$, with the exceptional basis vectors multiplied by
$e_\gamma$, and denote the resulting matrix by $s$. This choice
of the dual row agrees with the balancing convention in
\cite[(2.3), (2.5)--(2.9)]{BNRW}. With $T$ the diagonal twist
matrix we have
\[
 s^2=C,\qquad s T s=\tau T^{-1}sT^{-1},\qquad |\tau|=1.
\]
The exceptional block of $s$ has entries $a_{\gamma\beta}$
with $a_\gamma=t_\gamma/\sqrt D$. Its mixed entries are
$d_j/\sqrt D$.

The exceptional twists cannot all coincide. Indeed they would
all be one, and the subspace of exceptional vectors of coordinate
sum zero is preserved by $s$. On it the twist identity would
force $s$ to be scalar. But the matrix $(a_{\gamma\beta})$
takes each nontrivial character of $\Gamma$ to a nonzero
multiple of its inverse. Such a character differs from its
inverse since $n$ is odd.
For two distinct exceptional twists, subtract their two mixed
entries in the twist identity and divide by $d_j/\sqrt D$.
This gives
\[
 \sum_{\beta\in\Gamma}
 (a_{\gamma\beta}-a_{\gamma'\beta})\theta_\beta
 =\tau(\theta_\gamma^{-1}-\theta_{\gamma'}^{-1})\theta_j^{-1}.
\]
Thus all ordinary twists have a common value $\theta$.

\smallskip
\noindent\textit{The order of the twists.}
Set $T_0=T/\theta$, $x_\gamma=\theta_\gamma/\theta$ and
$\lambda=\tau/\theta^3$. By Galois symmetry of twist ratios
\cite[Theorem~2.9(b)]{BNRW}, for a lift $\sigma$ of $\beta$,
\[
 x_{\beta\gamma}=\sigma^2(x_\gamma).
\]
Here the ordinary labels form a Galois-stable set. In fact all
$x_\gamma$ are distinct. If a subgroup $H\subset\Gamma$ fixes
$x_1$, then $T_0$ preserves the character spaces for translation
by $H$ on the exceptional labels, with trivial action on $J$.
The displayed blocks show that $s$ exchanges the space for
a character of $H$ with the space for its inverse. The identity
$sT_0s=\lambda T_0^{-1}sT_0^{-1}$ therefore forces both spaces
to coincide. Every character of $H$ occurs, so oddness gives
$H=1$.

Write $q$ for the order of $x_1=\theta^{-1}$. The numbers
$x_\gamma$ are the distinct powers of $x_1$ indexed by squares
in $(\Z/q\Z)^\times$, and the order of $T$ is $q$.
Let $M=\sum_{j\in J}d_j^2$ and $v$ be the ordinary unit vector
with entries $d_j/\sqrt M$. The exceptional vectors together
with $v$ span an invariant space of dimension $n+1$. Indeed $s$
sends each exceptional vector into this space with the same
nonzero coefficient $\sqrt{M/D}$ at $v$, and $s^2=C$.
In this basis the last diagonal entry of $s$ is
$-A$, where $A=\sum_\gamma a_\gamma$, by orthogonality.

Suppose $q$ is composite and let $r$ be its least prime divisor.
On this invariant space the eigenspace of $T_0^{q/r}$ with
eigenvalue one is the line spanned by $v$. Each other eigenvalue
has multiplicity greater than one. For $r=2$ all exceptional
eigenvalues are $-1$. For odd $r$ the square subgroup
modulo $q$ maps onto the square subgroup modulo $r$, of order
$(r-1)/2$, with nontrivial kernel. A repeated factor $r$ gives a
factor $r$ in the kernel, and any other prime divisor is at least
five and gives a factor at least two.
By the projective congruence theorem
\cite[Theorem~2.7]{BNRW}, $T_0^{q/r}$ and
$sT_0^r s^{-1}$ commute projectively, since the upper and lower
unipotent matrices with parameters $q/r$ and $-r$ commute
modulo $q$. The unique simple eigenspace is therefore preserved
by $sT_0^r s^{-1}$. This makes $s^{-1}v$ an eigenvector of
$T_0^r$. It has a nonzero coordinate at every exceptional
label, so all $x_\gamma^r$ are equal. The square subgroup modulo
$q/r$ must be trivial. If $r=2$, at most two residues modulo
$q$ reduce to one modulo $q/2$, contrary to $n\ge5$.
For odd $q/r>1$ this forces $q/r=3$ and
then $q=9$, giving $n=3$. Thus $q$ is prime and $q=2n+1$.

\smallskip
\noindent\textit{The two ordinary labels.}
Write $\xi=x_1$, index the exceptional labels by
$u\in\mathbb F_q^\times/\{\pm1\}$ so that $x_u=\xi^{u^2}$,
and put $P=\sum_u x_u$. Since $q\equiv3\pmod4$,
\[
  P+\overline P=-1,\qquad |P|^2=(q+1)/4.
\]
Indeed $1+2P=\sum_{r\in\mathbb F_q}\xi^{r^2}$ is purely
imaginary and has squared modulus $q$, by the change of variables
$(r,s)\mapsto(r-s,r+s)$. The mixed entries of the twist identity
and their sum give
\begin{equation}\label{eq:odd-orbit-mixed}
 \sum_w a_{uw}x_w-A=\lambda x_u^{-1},\qquad
 A(P-n)=\lambda\overline P .
\end{equation}
Hence $A^2=1/q$ by taking absolute values. Moreover
$\lambda$ is purely imaginary since $P(P-n)$ is.
The last row norm gives $nM/D=1-A^2$, or $M/D=2/q$.
A single ordinary label would have codegree $q/2$, impossible.
On the nonzero orthogonal complement of $v$ in the ordinary
space, $T_0$ is the identity and $s$ preserves this complement.
The twist identity gives $s=\lambda I$ there, hence $C=-I$.
As $C$ is a permutation involution and fixes $v$, it must
exchange precisely two ordinary labels and there are no others.
Call them $Y,Z$. Their dimension is $z=\sqrt{D/q}$.

\smallskip
\noindent\textit{The exceptional dimensions.}
There is a sign $\epsilon$ such that
$\lambda=\epsilon(1+2P)/\sqrt q$. We claim
\[
 a_u=\frac{\epsilon}{\sqrt q}(\xi^{2u}+\xi^{-2u}).
\]
These entries sum to $-\epsilon/\sqrt q$. Completing the square
in $\sum_{r\in\mathbb F_q}\xi^{r^2+2ur}$ verifies
\eqref{eq:odd-orbit-mixed}. The second equation fixes $A$.
For uniqueness in the first it suffices to invert $(x_{uw})$.
This matrix sends a character $\psi$ of the indexing group to
its inverse multiplied by
\[
   \sum_w\psi(w)\xi^{w^2}.
\]
The multiplier is nonzero. The values of $\psi$ lie in
$\Q(\zeta_n)$, over which the minimal polynomial of $\xi$ is
$1+X+\cdots+X^{q-1}$ by coprimality. The sum above evaluates
a nonzero polynomial of degree at most $q-1$ with zero constant term.

Write $\xi=\exp(2\pi i k/q)$. As $a_1=1/\sqrt D$ is the
smallest absolute value, $2k\equiv\pm(q+1)/4\pmod q$ by
minimizing $|\cos(2\pi j/q)|$ over nonzero residues. Its cosine
is negative, so $\epsilon=-1$. Taking the representatives
$u=2\ell+1$ for $0\le\ell<n$ now gives the stated dimensions
and $e_{X_\ell}=(-1)^\ell$. In particular
$\sum_\ell(-1)^\ell d_{X_\ell}=z$.

\smallskip
\noindent\textit{Multiplication by the generator.}
The exceptional dimensions are rationally independent, since
up to signs and a common scalar they are the $n$ numbers
$\xi^j+\xi^{-j}$ indexed by nonzero residues modulo sign.
The same cyclotomic polynomial argument gives independence.
On the self-dual part of the rational fusion algebra, the
kernel of the dimension map is therefore spanned by
\[
 Y+Z-2\sum_{\ell=0}^{n-1}(-1)^\ell X_\ell .
\]
The ordinary character $\chi_Y$ has value $-1$ on $Y+Z$
by the $v$-entry $-A=-1/\sqrt q$ of the normalized matrix,
and value $(-1)^\ell$ on $X_\ell$. Thus it detects this
one-dimensional kernel. The asserted products $XX_\ell$
agree on dimensions by the sine addition identity and on
$\chi_Y$ by the alternating signs. This proves them.
By reciprocity $XY$ contains $X_{n-1}$ and has no other
exceptional summand. Its remaining dimension is $z$.
If the remaining label were $Y$, applying $\chi_Y$ would give
$\chi_Y(Y)=-1/2$, impossible for an algebraic integer.
This proves the last products by duality.

In either case the indicated generator has multiplicity-free
multiplication. Lemma~\ref{lem:mf-generator} applies, and the
pointed factor is unitarizable.
\end{proof}

\begin{corollary}\label{cor:odd-equality}
Let $\cM$ be any modular category with positive spherical
dimensions and odd degree $n=[\Q(\dim\cM):\Q]>1$. If exactly
$gn$ formal codegrees are irrational, then $\cM$ is unitarizable
and the centralizer of the pointed subcategory has odd twist order.
\end{corollary}
\begin{proof}
For $n\ge5$ apply Theorem~\ref{thm:odd-orbit}, using the odd
levels of the transitive factors and \cite[(4.14)]{NWZ} for
their twist orders.
For $n=3$ the same proof through the determination of the twist
order applies, with $q=9$ now allowed in the composite case.
Thus the centralizer has odd twist order, and
Theorem~\ref{thm:cubic} applies to it.
\end{proof}

\begin{corollary}\label{cor:below-six}
Assume positive spherical dimensions, odd twist order and
$0<R<6g$. Then $\cM$ is unitarizable, the pointed
subcategory splits off, and $R$ equals the number of irrational
formal codegrees. The only possibilities are $2g,3g,5g$.
In the last case the centralizer of the pointed subcategory
has rank five or seven and twist order eleven. The same
conclusions hold if the number of irrational formal codegrees
is positive and less than $6g$.
\end{corollary}
\begin{proof}
Only $R=5g$ remains by Proposition~\ref{prop:rank-gap} and
Theorem~\ref{thm:four-gap}. In the centralizer the degree
$n$ of the dimension field is between two and five.
Degrees two and three would make the number of moved columns
a multiple of that degree. Degree four would leave a single
moved column outside the unit orbit, impossible for a permutation
of codegrees. Thus $n=5$, and every codegree fixed by $\delta$
is rational. Theorem~\ref{thm:odd-orbit} applies. In the
transitive case the prime rank forces a single factor at
level nine, with twist order eleven by \cite[(4.14)]{NWZ}.
\end{proof}

\begin{corollary}\label{cor:two-coprime-orbits}
Suppose a modular category with positive spherical dimensions
has exactly two Galois orbits of simple objects. If the orbit of
the unit has odd size $n\ge5$ and the other size is coprime to
$n$, the other size is two and $q=2n+1$ is prime.
The modular data are those of the local modules over
$V_0\oplus V_{4n}$ in $\mathcal C(\mathfrak{sl}_2,4n)$, up to
reversing the braiding. Every such prime with $n$ odd occurs.
\end{corollary}
\begin{proof}
The orbit of the unit has size $[F_0:\Q]$, where
$F_0=\Q(d_i:i\text{ simple})$. If an automorphism fixes
$D=\dim\cM$, it takes the unit to a label of dimension one.
This label is self-dual and invertible. Hence the automorphism
acts on each $d_i$ by a sign, since the monodromy with this
label has square one. As $[F_0:\Q]$ is odd, this implies
$F_0=\Q(D)$. Each codegree in the other orbit has degree
dividing both orbit sizes and is therefore rational.
All invertibles must lie in the unit orbit and just one label
there has codegree $D$. Thus $g=1$ and
Theorem~\ref{thm:odd-orbit} gives the size and primality claims.

The proof of that theorem determines all modular data in this
case. The two choices of $k$ are negatives of one another. They
determine $T$ since $\theta=\xi^{-1}$, and determine $s$ on
the exceptional labels, on $v$ and on its ordinary orthogonal
complement. The two choices give complex conjugate data.

The family of examples appears in \cite[Figure~3]{PSYZ}.
For completeness take $q=2n+1$ prime with $n$ odd. The algebra
$V_0\oplus V_{4n}$ at level $4n$ and its modules are described
in \cite[Theorems~4.5, 6.1 and 7.1]{KO}. The local simples are
the free modules on $V_{2\ell}$ for $0\le\ell<n$ and the two
modules over the fixed label $V_{2n}$. Indeed the twist ratio
at labels $j$ and $4n-j$ is $(-1)^j$ by \cite[(6.2)]{KO}.
Dividing the underlying dimensions by two
\cite[Theorem~1.18]{KO} gives precisely the displayed dimensions
in Theorem~\ref{thm:odd-orbit}. Their squares sum to
$q/(4\sin^2\alpha)$, so the codegrees are
\[
 \frac{q}{4\sin^2((2\ell+1)\alpha)}\quad(0\le\ell<n),
 \qquad q,\ q.
\]
The first $n$ values are distinct conjugates, since
$2\cos(\pi/q)$ generates the real $q$th cyclotomic field.
Thus the example satisfies the theorem's hypotheses with $g=1$.
The two remaining labels are exchanged by duality, hence also
by complex conjugation. This proves existence and identifies
the data.
\end{proof}

\section{Two Galois orbits of coprime sizes}\label{sec:coprime-orbits}

Plavnik, Schopieray, Yu and Zhang \cite[Corollary~5.2.5 and
Proposition~5.3.2]{PSYZ} classify the two-orbit case with
nontrivial universal grading and reduce the remaining problem
to simple factors. The coprimality condition
leads to a classification of modular data, including the case
of trivial grading. Both the local-module family and the
level-seven example occur in their Figure~3. We retain the order
of the two orbit sizes, placing the unit orbit first.

\begin{theorem}\label{thm:coprime-orbits}
Let $\mathcal B$ be a modular category over $\mathbb C$.
Its simple objects form exactly two Galois orbits of coprime
sizes if and only if its modular data, up to relabeling, occur
in the following list.
\begin{enumerate}
\item A pointed modular category on a cyclic group of prime
order $p$, with either spherical sign when $p=2$.
The orbit sizes are $(1,p-1)$.
\item Ising modular data, with orbit sizes $(2,1)$.
\item The modular data of the adjoint subcategory of
$\mathcal C(\mathfrak{sl}_2,7)$ or their Galois conjugates.
The orbit sizes are $(3,1)$.
\item For odd $n\ge3$ with $q=2n+1$ prime, the modular data of
the local modules over $V_0\oplus V_{4n}$ at level $4n$ for
$\mathfrak{sl}_2$, or their Galois conjugates.
The orbit sizes are $(n,2)$.
\end{enumerate}
The Ising row allows either sign of $\sqrt2$ and any primitive
sixteenth root as the twist of the object of dimension
$\pm\sqrt2$. For positive dimensions the last two rows allow
the indicated data and their reverses. Every category in the
positive case is unitarizable.
\end{theorem}

\begin{proof}
Let $n$ and $m$ be the two sizes. Write $c_i$ for the spherical
dimensions, $D=\sum_i c_i^2$ and $F=\Q(c_i:i\text{ simple})$.
The unit column has stabilizer the subgroup fixing $F$, so
$[F:\Q]=n$. The codegrees on the other orbit lie in $F$ and
have degree dividing $m$. Thus they are all the same rational
integer $f$. In particular the spherical dimensions there have
a common absolute value $d$.

\smallskip
\noindent\textit{Reduction to positive dimensions.}
For $n=1$ the number $d$ is an integer and $f=m+1/d^2$ forces
$d=1$. Every codegree is then $D$, including the codegree of
the Frobenius--Perron character. The sum of the squares of the
Frobenius--Perron dimensions equals the rank, so every simple is
invertible. On a pointed category the Galois permutations are
the power actions by units modulo the exponent. Indeed the
rational spherical signs are fixed and the monodromy pairing
is nondegenerate. A single orbit on all nonidentity elements
forces a cyclic group of prime order. Conversely such a group
has one nonidentity orbit.

Suppose $n>1$. The Frobenius--Perron character belongs to the
unit orbit. Otherwise each label $\gamma$ of the unit orbit
is invertible. To see this, write $j$ for the Frobenius--Perron
label and $\sigma$ for an automorphism taking the unit to
$\gamma$. Then
\[
 \operatorname{FPdim}(\gamma)=\chi_j(\gamma)
   =c_\gamma \sigma(c_j)/c_j,\qquad
 \operatorname{FPdim}(\gamma)^2
   =\frac{D}{\sigma(D)}\,\frac{\sigma(D/f)}{D/f}=1.
\]
Consequently $c_\gamma=\pm1$, $F=\Q(d)$ and $f=m+n/d^2$
gives $d^2\in\Q$. Thus $n=2$, and the other label $a$ in the
unit orbit is a self-dual invertible. Tensoring by $a$ permutes
the remaining $m$ labels and has a fixed point since $m$ is
odd. Hence $c_a=1$. Now $\chi_j(a)=1$ forces the automorphism
taking the unit to $a$ to fix $c_j$ and thus $F$, a contradiction.

We may therefore apply a field automorphism taking the
dimension character to the Frobenius--Perron character and
work with positive dimensions. Such a conjugation preserves the
Galois permutations and the fusion rules. The absolute values
on the second orbit are now a common positive dimension $d$.
The field $F$ is real and cyclotomic in the sense of being a
subfield of the cyclotomic field of the twist order.

\smallskip
\noindent\textit{The case of odd $n$.}
In this case $F=\Q(D)$ by the sign argument of
Corollary~\ref{cor:two-coprime-orbits}. There are exactly $n$
irrational codegrees and no nontrivial invertible. The result
for $n\ge5$ follows from that corollary. For $n=3$,
Corollary~\ref{cor:odd-equality} and Theorem~\ref{thm:cubic}
give ranks four, five or six since the unit orbit is proper.
Rank six is excluded by coprimality. The proof of
Theorem~\ref{thm:odd-orbit} gives twist order seven or nine.

At order seven the prime-order computation in that proof applies
unchanged, giving rank five and the stated local-module data
as in Corollary~\ref{cor:two-coprime-orbits}. At order nine
the mixed identity \eqref{eq:odd-orbit-mixed} gives $A=0$
because the sum of the three primitive powers indexed by squares
is zero. Hence $M/D=1/3$ and $f=3m$. If $m=2$, the even integer
$f=6$ contradicts oddness of the norm of $D$. Thus $m=1$.

In rank four the fusion rules in Theorem~\ref{thm:cubic}
determine $S$, since the four formal codegrees are distinct
and identify the four characters. In the notation of that
theorem let $X$ be the ordinary object and
$\xi=\theta_X^{-1}$. Its order is nine and the twist ratios
give $\theta_C=\xi^3$, $\theta_B=\xi^6$. Indeed $\delta^4$
and $\delta^2$ act on ninth roots by powers four and seven,
respectively. Since $C^2=\one+X$ and $S_{CC}=-b$, balancing gives
\[
 -b\,\theta_C^2=1+d_X\theta_X .
\]
Each of the two choices for the primitive cube root $\theta_C$
thus determines the data. The level-seven adjoint category has
positive dimensions, twist order nine, rank four and dimension
$9/(4\sin^2(\pi/9))$ of degree three by
\cite[(4.14)]{NWZ}. Its unit orbit has length three since the
dimensions lie in the real ninth cyclotomic field. This example
and its reverse realize the two choices.

\smallskip
\noindent\textit{The exceptional block in even degree.}
Now let $n$ be even, so $m$ is odd. Write
$\Gamma=\operatorname{Gal}(F/\Q)$, and call the unit orbit
exceptional. Call the second orbit ordinary. The block computation
at the beginning of Theorem~\ref{thm:odd-orbit} applies here
because all ordinary dimensions are equal. In particular, writing
$d_\gamma$ for an exceptional dimension,
\[
 t_\gamma=e_\gamma d_\gamma=d/\gamma(d),\qquad
 \gamma(t_\beta)=t_{\gamma\beta}/t_\gamma ,
 \qquad e_\gamma\in\{1,-1\}.
\]
After applying the exceptional signs, the normalized matrix $s$
has exceptional entries $a_{\gamma\beta}=t_{\gamma\beta}/\sqrt D$
and mixed entries $d/\sqrt D$. We retain the twist relation
$sTs=\tau T^{-1}sT^{-1}$ from that proof.

First suppose all exceptional twists are one. On the space
of exceptional vectors of coordinate sum zero, $s$ must be
the scalar $\tau$. The exceptional block thus has constant
off-diagonal entries. If $n>2$, the $t_\gamma$ with $\gamma\ne1$
all have one value $t$. Choose $\gamma\ne1$ and
$\beta\notin\{1,\gamma^{-1}\}$. Then
$\gamma(t)=t_{\gamma\beta}/t_\gamma=1$. This makes the
exceptional block constant, contradicting invertibility on the
sum-zero space. Hence $n=2$.

Let $B$ denote the other exceptional label and $b=d_B$.
In the original unnormalized matrix the exceptional block is
$\left(\begin{smallmatrix}1&b\\ b&1\end{smallmatrix}\right)$.
Orthogonality gives $e_B=-1$ and $md^2=2b$, so $D=(1+b)^2$.
The spectrum of $N_B$ is $b,b^{-1}$ on the exceptional columns
and $-1$ elsewhere. On any ordinary diagonal entry this gives
\[
 (N_B)_{jj}=-1+(b+b^{-1}+2)d^2/D=-1+2/m .
\]
Hence $m=1$ by oddness. For the ordinary label $Y$ we obtain
$S_{YY}=b-1$ by orthogonality and $Y^2=\one+B+kY$ by
reciprocity, with $kd=b-1$. Balancing yields
\[
 (b-1)(\theta_Y^2-\theta_Y)=1+b .
\]
This excludes $b=1$. For $b>1$ the only root of unity whose
square minus itself is positive real is $-1$. It would give
$b=3$, impossible since the other conjugate would be $1/3$.

\smallskip
\noindent\textit{Repeated twists.}
The exceptional twists now take at least two values. Subtracting
mixed entries as in Theorem~\ref{thm:odd-orbit} gives a common
ordinary twist $\theta$. Put $T_0=T/\theta$,
$\lambda=\tau/\theta^3$, $\xi=\theta^{-1}$ and let $q$ be the
order of $\xi$, also the twist order. The exceptional diagonal
entries of $T_0$ are the powers of $\xi$ indexed by the square
subgroup modulo $q$, each repeated $|H|$ times, where
$H\subset\Gamma$ is the stabilizer of $\xi$ under the action by
squares. The character-space argument of that theorem shows that
every character of $H$ equals its inverse. Thus $H$ has exponent
at most two. Let $v$ be the normalized constant vector on the
ordinary labels. On the exceptional space plus $\mathbb Cv$ the
last diagonal entry of $s$ is $-A$, $A=\sum_\gamma a_\gamma$.

If $q$ is prime, there are $(q-1)/2$ distinct powers, whereas
$F\subset\Q(\zeta_q)^+$ gives $n\le(q-1)/2$. Thus $H=1$ and
$q=2n+1\equiv1\pmod4$. In this case the sum $P$ of those powers
satisfies $2P+1=\pm\sqrt q$ by the same quadratic Gauss sum,
now real. The identity $A(P-n)=\lambda\overline P$ gives
$A^2=1/q$. The row norm at $v$ then gives $md^2/D=2/q$,
contradicting integrality of $f=mq/2$.

If $q$ is composite, take its least prime divisor $r$. The
projective commutation argument of Theorem~\ref{thm:odd-orbit}
still applies. The nonidentity eigenvalues of $T_0^{q/r}$ on
the exceptional space are now repeated at least as often as
in that argument. The square subgroup modulo $q/r$ is trivial.
For odd $r$ this gives $q=9$, where $n$ divides the odd degree
of $\Q(\zeta_9)^+$. Thus $r=2$. Since all units modulo $q/2$
have square one, $q/2$ divides $24$ by the Chinese remainder
theorem. Having at least two distinct square powers modulo $q$
leaves $q=16,48$. In either case the two exceptional entries
of $T_0$ up to repetition are $\xi$ and $-\xi$.
There are now just three twists. Schopieray's classification
\cite[Lemma~5.2.0.2]{SchFew} already implies that the category
is Ising in this range. We give a direct verification from the
two orbit spaces.

If $H\ne1$, take a nontrivial character of $H$. Its space has
dimension two and is preserved by $s,T_0$. In the real basis
given by the character on each coset, $s$ is real and
$T_0=\xi\operatorname{diag}(1,-1)$. The twist relation forces
$\lambda/\xi^3$ to be real, hence $\lambda=\pm\xi^3$.
On the two constant coset vectors together with $v$, we have
$s^2=I$ and $\det T_0=-\xi^2$. Taking determinants in the
twist relation gives $\lambda^3=\pm\xi^6$, incompatible with
$\lambda=\pm\xi^3$ at either order. Thus $H=1$ and $n=2$.

\smallskip
\noindent\textit{The Ising case.}
The sum of the two exceptional entries of $T_0$ is zero, so
the summed mixed identity gives $A=0$. Thus the signed
exceptional dimensions are $1,-1$ and $md^2=2$ by
orthogonality. Oddness of $m$ gives $m=1$ and the Ising rules
$B^2=\one$, $BY=Y$, $Y^2=\one+B$. In particular
$\theta_B=-1$. The second indicator formula
\cite[Theorem~7.5]{NS} gives
\[
 \pm1=\nu_2(Y)=
 \frac{\theta_Y^2+\theta_Y^{-2}}{\sqrt2}.
\]
Hence $\theta_Y$ is a primitive sixteenth root. All such twists
occur. The level-two $\mathfrak{sl}_2$ category gives one
primitive sixteenth root. Galois conjugation supplies every
other primitive root. If the dimension sign is negative, choose
instead the conjugate with the opposite twist and the same
dimension sign, then change the pivotal sign on the odd component.
The two exponents differ by eight and so act identically on
$\sqrt2$. This also produces the negative sign choices.
The dimension field of every Ising example has degree two,
giving the required two orbits.

Galois conjugation preserves the two orbit sizes and realizes
all the conjugate data in the list. For positive dimensions
the pointed categories are unitarizable. For Ising use
Lemma~\ref{lem:mf-generator} with $Y$. The remaining cases
were covered by Corollary~\ref{cor:odd-equality}.
\end{proof}

\section{Ribbon recognition from the square of a generator}
\label{sec:coprime-ribbon}

The last two families in Theorem~\ref{thm:coprime-orbits} can be
recognized from a single fusion product. Here the distinction
between generating objects and generating morphisms matters.
In type $D$, the diagrams of a trivalent vertex miss the two
projections that split a fixed point. We will first recover the
category of diagrams and then determine exactly which extra
morphisms occur. Etingof and Ostrik \cite[Appendix~A]{EOsemi}
use the quotient of the diagram category by negligible maps
to recognize prescribed fusion rings of type $\mathrm{SO}(3)$.
There the dimensions of the morphism spaces agree on the two
sides. Here we recover the ring as well, and must account for
strict inclusions of morphism spaces.

\begin{theorem}\label{thm:trivalent-recognition}
Let $\mathcal B$ be a modular category over $\C$ generated, up
to summands, by a simple object $U$ such that
\begin{equation}\label{eq:trivalent-square}
 U^2=\one+U+W
\end{equation}
with $\one,U,W$ pairwise distinct and simple. Then
$(\mathcal B,U)$ is ribbon equivalent to a Galois conjugate
of a pair in the following list, and every such pair occurs.
\begin{enumerate}
\item The even subcategory of $\mathcal C(\mathfrak{sl}_2,k)$
for odd $k\ge5$, with $U=V_2$.
\item The local modules over $V_0\oplus V_{4n}$ in
$\mathcal C(\mathfrak{sl}_2,4n)$ for $n\ge3$, with $U$ the
free module on $V_2$.
\end{enumerate}
The two scalars $\dim U$ and $\theta_U$ determine the ribbon
equivalence class of the pair, including the choice of conjugate.
\end{theorem}

We first give a way to detect the trace radical without a
positivity assumption. This applies to arbitrary generators.

\begin{lemma}\label{lem:diagram-radical}
Let $\mathcal B$ be modular and let the powers of $U$ contain
all simples as summands. Let $\mathcal P$ be a ribbon category
of morphisms on these powers inside $\mathcal B$, containing
the braiding and ribbon structure of $\mathcal B$. Allow finite
direct sums and splittings of idempotents in $\mathcal P$.
On each endomorphism algebra of $\mathcal P$ the trace radical
is the Jacobson radical.
\end{lemma}
\begin{proof}
Write $\mathcal N$ for the ideal of maps $f$ for which
$\Tr(gf)=0$ for all reverse maps $g$ in $\mathcal P$. This
is a tensor ideal by partial trace. Suppose that an idempotent
in $\mathcal N$ splits off $M$. Then $\mathrm{id}_M\in\mathcal N$.
For $s\ge0$ write $M\otimes U^s=\sum_i m_i i$ in $\mathcal B$.
Taking the trace of the double braiding with $U^r$ gives
\[
 0=S_{M\otimes U^s,U^r}=\sum_i m_i c_i\chi_i(U)^r
 \qquad(r\ge0),
\]
where $c_i=\dim i$ and $\chi_i$ is the character of column $i$.
Vandermonde inversion separates the distinct values of
$\chi_i(U)$. The Frobenius--Perron value occurs just once,
at a label $j$, since multiplication by $U$ is irreducible.
Indeed for any simples $a,b$ some power of $U$ contains a
constituent of $b\otimes a^*$. Thus $m_jc_j=0$, so $m_j=0$
for every $s$. If $M\ne0$, the same argument with a constituent
of $M$ in place of $a$ and $j$ in place of $b$ gives a
contradiction.

In a finite-dimensional algebra an ideal containing no nonzero
idempotent lies in the Jacobson radical. Indeed a nonnilpotent
element yields a nonzero spectral idempotent by a polynomial
with zero constant term. Conversely, if $f$ is in the Jacobson
radical then each $gf$ is nilpotent and has trace zero in the
semisimple ambient category.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trivalent-recognition}]
\textit{The four-point space.}
The unit in \eqref{eq:trivalent-square} gives $U^*\cong U$.
A nonzero trivalent vertex in $\Hom(\one,U^3)$ is invariant
under rotation. Indeed this line has a rotation of order
dividing three, with real trace by \cite[Theorem~7.5]{NS}
on interchanging the two summation indices. The self-duality
is symmetric by the argument of \cite[Lemma~2.2]{MPS}, applied
in $\mathcal B$ to the unique copy of $U$ in $U^2$.

Use this self-duality in the planar calculus and retain just
the morphisms generated by the vertex, cups and caps. Their
four-point space is all of $\End(U^2)$. It contains the
identity and the projections $P_0,P_1$ onto $\one,U$,
respectively, since each of these summands has multiplicity
one. In particular it contains the crossing and its inverse.
By the hexagon and balancing identities we obtain a ribbon
category $\mathcal P$ as in Lemma~\ref{lem:diagram-radical}.
Write $\mathcal N$ for its trace radical.

On the powers of $U$ the quotient by $\mathcal N$ is a
trivalent category in the sense of \cite[Definition~2.1]{MPS}.
Its spaces with at most four boundary points are unchanged,
since there the morphisms already fill the ambient spaces.
Put $d=\dim U$. After normalizing the bigon, the triangle
parameter $t$ satisfies $d+t-dt-2=0$ by \cite[Theorem~A]{MPS}.
In particular $d\ne1$. The pivotal category of diagrams
is determined by $d$ by \cite[Proposition~4.2]{MPS}.

\smallskip
\noindent\textit{The crossing.}
We make the two orientations in \cite[Corollary~8.8]{MPS}
explicit, including the exceptional parameters. Let $a,b,c$
be the scalars of the crossing on $\one,U,W$ respectively.
Symmetric self-duality and balancing give
$a=\theta_U^{-1}=b^2$. Equivalently, $a=b^2$ follows by rotating
the vertex as in \cite[Lemma~8.2]{MPS}. Quarter-turn rotation
exchanges $I$ and $dP_0$ and sends
\[
 P_1\longmapsto P_1+\frac{dP_0-I}{d-1}
\]
by \cite[Lemma~4.11]{MPS}. It takes the crossing
$cI+(a-c)P_0+(b-c)P_1$ to its inverse. Equating the
coefficients of $P_1$ and $I$ yields
\[
 b-c=b^{-1}-c^{-1},\qquad
 c^{-1}=\frac{b^2-c}{d}-\frac{b-c}{d-1}.
\]
If $b=c$, then $d=b^2(b-1)$. Since $d$ is real and $b$
has modulus one, $b^5=-1$ (the value $b=1$ would give $d=0$).
At $b=-1$ the double crossing is the identity, which would make
the generator transparent. Otherwise $b^2$ is a primitive fifth
root and $d=-(b^2+b^{-2})$ gives $\dim W=d^2-d-1=0$.

Consequently $c=-b^{-1}$, and the second equation becomes
\[
 (d-1)b+d(d-2)=b^{-2}.
\]
Again $b^2=1$ would make $U$ transparent. Subtracting the complex
conjugate and dividing by $b-b^{-1}$ gives
\[
 z=-b^{-1},\qquad d=1+z+z^{-1},\qquad \theta_U=z^2.
\]
Thus $z$ is a root of unity, uniquely determined by $d,\theta_U$
since $d-1=(1+\theta_U)/z$. Its order $h$ is at least six.
Orders one and two give $b^2=1$, and orders three, four and
five give $d=0$, $d=1$ and $\dim W=0$, respectively.

\smallskip
\noindent\textit{The even subcategory.}
Apply a field automorphism taking $z$ to $\exp(2\pi i/h)$.
Put $k=h-2$, $\mathcal V=\mathcal C(\mathfrak{sl}_2,k)$ with
its positive ribbon structure, and let $\mathcal E$ be the full
subcategory of even highest weights. The object $V_2$ has the
same dimension and twist as $U$ by \cite[\S6, especially (6.2)]{KO}. Its square
has the three summands $V_0,V_2,V_4$. The preceding crossing
calculation applies in $\mathcal V$ as well, since the double
crossing on the $V_2$ channel is $\theta_{V_2}^{-1}\ne1$.
Thus the pivotal identification of the two diagram categories
modulo their trace radicals preserves the crossing, hence also
the braidings and twists on powers and summands.

We check that the diagrams on the $\mathcal V$ side already
span all morphisms between powers of $V_2$. Put $V=V_1$.
First, cups and caps span the morphisms between powers of $V$
under tensor product and composition. Induct on the larger
exponent $r$. Opposite parities give zero. If the smaller
exponent is at most $r-2$, bending one strand from the longer
side lowers the larger exponent. In $\End(V^r)$, compositions
through $V^{r-2}$ span all matrix blocks of labels already
occurring there. By the path rule $VV_i=V_{i-1}+V_{i+1}$,
omitting unavailable endpoints, only $V_r$ can be new, and
it occurs once if $r\le k$. The identity supplies its projection.

Group the strands into pairs $V^2=\one+V_2$. Each cup
insertion between even powers inserts an entire pair or acts
within one pair by $V^2\to V^4$. On decomposing the pairs,
the latter components have source $\one$ or $V_2$ and target
$\one$, $V_2$ or $V_2^2$. All these maps are generated by
the vertex, identities, cups and caps. The same holds for
removals. Restricting to the $V_2$ summands proves fullness.
This side therefore has zero trace radical and its additive
idempotent completion is $\mathcal E$.

\smallskip
\noindent\textit{Lifting the even labels.}
Each $V_{2i}$ in $\mathcal E$, $0\le i\le\lfloor k/2\rfloor$,
lifts to a summand $T_i$ in $\mathcal P$. Indeed the corresponding
projector lifts modulo the nilpotent Jacobson radical by
Lemma~\ref{lem:diagram-radical}. Explicitly, iterating
$e\mapsto3e^2-2e^3$ squares the ideal containing $e^2-e$.
Isomorphisms also lift, since any lifts of inverse maps compose
in either order to the identity modulo the radical and both
composites are invertible. In particular every object of
$\mathcal P$ is a sum of $T_i$, the $T_i$ are self-dual and
their products decompose in $\mathcal P$ by the fusion rules
of $\mathcal E$. We may take $T_0=\one$, $T_1=U$, $T_2=W$.

Consider the $T_i$ as objects of $\mathcal B$. The twist on
$T_i$ is the scalar
\[
 \lambda_i=\exp(2\pi\sqrt{-1}\,i(i+1)/h)
\]
of $V_{2i}$, since it has this value modulo a nilpotent ideal
and has finite order.
If $T_i$ contains the unit, then $\lambda_i=1$ and $UT_i$
contains $U$. Its summands in $\mathcal P$ have indices among
$i-1,i,i+1$. Since $\lambda_1\ne1$, one of the adjacent indices
must have twist $\lambda_1$. The adjacent ratios are
\[
 \lambda_{i+1}/\lambda_i=\lambda_1^{i+1},\qquad
 \lambda_{i-1}/\lambda_i=\lambda_1^{-i}.
\]
As $\lambda_1$ has order $h/\gcd(h,2)$, this leaves just
$i=0$ and, for even $h$, $i=k/2$.

If $h$ is even, put $m=k/2$. The object $T_m$ is invertible,
and its double braiding with $U$ is trivial by $UT_m=T_{m-1}$
and $\lambda_{m-1}=\lambda_1\lambda_m$. It is therefore
transparent, so $T_m\cong\one$ in $\mathcal B$. The twist
$\lambda_m=(-1)^m$ forces $m=2n$. By rigidity and the lifted
products we have
\[
 \dim\Hom_{\mathcal B}(T_i,T_j)=
 \begin{cases}
 \delta_{ij}, & h\ \text{odd},\\
 \delta_{ij}+\delta_{i,m-j}, & h\ \text{even}.
 \end{cases}
\]
For even $h$ the middle object $T_n$ thus splits into two
distinct simples, and every other $T_i$ is simple. Hence $n=1,2$
are excluded since $U,W$ are simple. All simples of $\mathcal B$
occur in this description by generation.

In fact $\mathcal N=0$. On each $T_i$ its endomorphisms
in $\mathcal N$ are nilpotent, and $\End_{\mathcal B}(T_i)$
is either $\C$ or $\C\oplus\C$. Between distinct labels the
only possible nonzero maps are between two copies of the same
simple of $\mathcal B$. If such a map belonged to $\mathcal N$,
its rigid dual, using the self-dualities in $\mathcal P$, would
give a nonzero reverse map. Their composite would be a nonzero
scalar in the radical. This proves the claim.

\smallskip
\noindent\textit{The target of the ribbon functor.}
We have obtained a dominant ribbon functor
$\mathcal E\to\mathcal B$ sending $V_{2i}$ to $T_i$.
For odd $h$ it is fully faithful by the displayed Hom dimensions,
giving the first family. For even $h$, by \cite[Lemma~3.5 and
Proposition~3.22]{DMNO}, the functor identifies with the
free-module functor for a connected \'etale algebra $A$ in
the symmetric center of $\mathcal E$. The right adjoint at
the unit is $A$, so the unit multiplicities just found give
$A=V_0\oplus V_{4n}$. The product on the invertible summand
is nonzero, since otherwise that summand would be a proper
right submodule of the simple regular module. Rescaling it
identifies the algebra with the standard one. The induced
equivalence preserves braidings and twists since it does so
on free modules and every module is a summand of a free one.
All these modules are local, and every local module in
$\mathcal V$ has even underlying labels by the twist ratio
$(-1)^j$ at $j$ and $4n-j$. This gives the second family.

Conversely, for odd $k\ge5$ the even subcategory is modular
by \cite[(4.14)--(4.15)]{NWZ}, and $V_2$ generates it and
satisfies \eqref{eq:trivalent-square} by the truncated
Clebsch--Gordan rule. For $k=4n\ge12$, the even free modules
generate the local modules up to summands by
\cite[Theorems~4.5 and 7.1]{KO}. The free modules on
$V_0,V_2,V_4$ are distinct and simple, giving the same square.
Finally two pairs with matching dimension and twist of $U$
have the same $z$, so a single field automorphism takes both
to the same standard pair. Transporting the equivalence back
proves uniqueness.
\end{proof}

\begin{corollary}\label{prop:local-recognition}
Let $n\ge3$. A ribbon fusion category with the multiplication
by $X_1$ in Theorem~\ref{thm:odd-orbit}, on precisely the labels
$X_0=\one,X_1,\ldots,X_{n-1},Y,Z$, is ribbon equivalent to a
Galois conjugate of the local modules at level $4n$. Here $n$
can be even and $2n+1$ can be composite. There are exactly
$\varphi(2n+1)$ ribbon equivalence classes, two with positive
dimensions.
\end{corollary}
\begin{proof}
The displayed products give a generator $U=X_1$ and
\eqref{eq:trivalent-square} with $W=X_2$. Every nontrivial
fusion subcategory contains $U$. Indeed $X_jX_j^*$ contains
$U$ for $j>0$, while $YY^*$ and $ZZ^*$ contain $W$ by
$W=U^2-U-\one$. The category is therefore modular unless it is
symmetric. The latter would require integral Frobenius--Perron
dimensions by \cite[\S2.12]{DGNO}. In fact
$\FPdim U=1+2\cos(\pi/(2n+1))$ by the positive eigenvector
in Theorem~\ref{thm:odd-orbit}, which works for every $n\ge3$.
This is irrational. In Theorem~\ref{thm:trivalent-recognition}
the Frobenius--Perron dimension $1+2\cos(2\pi/h)$ now forces
$h=4n+2$. Conversely this graph is obtained by squaring the
matrix in \cite[Theorem~7.1]{KO} and subtracting the identity
on the even part.

Put $q=2n+1$. The possible $z$ are all primitive $2q$th roots.
The twists $z^2$ of $U$ distinguish them. This also distinguishes
unmarked categories. Indeed the positive dimension vector is
strictly increasing on the $X_j$, and $Y,Z$ have the same
Frobenius--Perron dimension as $U$ only if
$\sin(3\pi/(2q))=1/2$, i.e.\ $q=9$. In that case both have
twist $\lambda_4=\lambda_1$ and this equality survives every
conjugation. Finally, positivity requires $z=\exp(\pm\pi i/q)$,
and both choices occur.
\end{proof}

\begin{corollary}\label{cor:cubic-ribbon}
In the cubic case of Theorem~\ref{thm:cubic}, the centralizers
of ranks three and four are the even subcategories at levels
five and seven, respectively. Those of ranks five and six are
the local-module categories at levels twelve and sixteen,
respectively. Each identification is up to reversing the braiding.
\end{corollary}
\begin{proof}
In the notation of that theorem take $U=B$ in ranks three and
five, $U=X$ in rank four and $U=X_i$ in rank six. The displayed
products give \eqref{eq:trivalent-square} and generation in
each case. At rank $r$ the first family in
Theorem~\ref{thm:trivalent-recognition} has $h=2r+1$ and the
second has $h=4r-6$ with $r\ge5$. The first family at ranks
five and six would give $\dim U$ of degree five and six,
respectively, outside the cubic dimension field. The remaining
levels are as stated. Positivity gives
$\dim U=1+2\cos(2\pi/h)$, leaving the two inverse choices of
$z$ in the proof of Theorem~\ref{thm:trivalent-recognition}.
\end{proof}

\begin{theorem}\label{thm:coprime-ribbon}
The list of Theorem~\ref{thm:coprime-orbits} classifies the
categories up to ribbon equivalence. Each modular datum in
the list determines a unique ribbon equivalence class.
\end{theorem}
\begin{proof}
In the pointed case the self-braiding scalar of a simple $a$
is $c_a\theta_a$, by closing the crossing and using $c_a^2=1$.
Thus the data determine the quadratic form, hence the braided
category by \cite[Theorem~8.4.12]{EGNO}, and also determine
the twist. For Ising use \cite[\S B.5, Proposition~B.20 and
Corollary~B.21]{DGNO}. In its notation the noninvertible
simple has twist $\varepsilon\zeta^{-1}$ and dimension
$\varepsilon(\zeta^2+\zeta^{-2})$. These recover both parameters,
as $\theta^2+\theta^{-2}\ne0$.

In the last two families choose the label of $V_2$ or its free
module. The fusion rules recovered by Verlinde give generation
and \eqref{eq:trivalent-square}. The dimension and twist at
that label then determine the ribbon category by
Theorem~\ref{thm:trivalent-recognition}.
\end{proof}

\section{Fusion categories with the type D multiplication matrix}
\label{sec:type-d-fusion}

We now drop the ribbon structure from
Corollary~\ref{prop:local-recognition}. Even the existence of
a pivotal structure will follow from one multiplication matrix.
The issue is that on passing to a sphericalization the loops
of this matrix can acquire independent signs. The dimension
field gives a lower bound on the order of the trivalent
parameter, while the growth of the tensor powers gives an upper
bound. The two bounds leave a single alternative to the standard
order. The two endpoints of the graph exclude it.

\begin{theorem}\label{thm:type-d-fusion}
Let $n\ge3$, $q=2n+1$ and let $\mathcal B$ be a complex fusion
category with simples $\one=X_0,X_1,\ldots,X_{n-1},Y,Z$.
Suppose that left multiplication by $U=X_1$ satisfies
\begin{align*}
 UX_j&=X_{j-1}+X_j+X_{j+1} \qquad (1\le j<n-1),\\
 UX_{n-1}&=X_{n-2}+X_{n-1}+Y+Z,\\
 UY&=X_{n-1}+Z,\qquad UZ=X_{n-1}+Y .
\end{align*}
Then $\mathcal B$ is tensor equivalent to a Galois conjugate of
the local modules over $V_0\oplus V_{4n}$ in
$\mathcal C(\mathfrak{sl}_2,4n)$. There are exactly
$\varphi(q)/2$ tensor equivalence classes. Each admits a unique
pivotal structure, which is spherical, and exactly two braidings,
inverse to one another in the sense of reversing the braiding.
\end{theorem}

\begin{proof}
\textit{The dimension field of the sphericalization.}
The given matrix is irreducible. Its positive eigenvector with
unit coordinate one is
\[
 v_j=\frac{\sin((2j+1)\alpha)}{\sin\alpha},\qquad
 v_Y=v_Z=\frac{1}{2\sin\alpha},\qquad
 \alpha=\frac{\pi}{2q}.
\]
The recurrence and the sum of squares give
\[
 \FPdim U=1+2\cos(\pi/q),\qquad
 \FPdim\mathcal B=\frac{q}{4\sin^2\alpha}.
\]
In particular the latter generates $K=\Q(\zeta_q)^+$, the
maximal real subfield of the $q$th cyclotomic field.

Use the sphericalization $\widetilde{\mathcal B}$ of
\cite[Remark~3.1 and Proposition~5.14]{ENO}, as described in
\cite[\S5.1]{OstrikRank}. Each simple has two lifts, exchanged
by tensoring with the sign object $\epsilon$ over $\one$,
of dimension $-1$. Let $F$ be the field generated by the
spherical dimensions of all lifts. By
\cite[Corollary~2.15]{OstrikRank} this field contains every
formal codegree of $\widetilde{\mathcal B}$, in particular
$2\FPdim\mathcal B$. Thus $K\subset F$ and $[F:\Q]\ge3$.

Both lifts of $U$ are self-dual since $U$ is self-dual and
the two lifts have opposite nonzero dimensions. Choose the lift
$L$ so that $L^2$ contains $L$ and put $d=\dim L$. Starting
with the unit and $L$, choose lifts of successive vertices so
that the forward edges of the chain and the two edges to $Y,Z$
preserve the chosen signs. The reverse edges do also, by
self-duality of $L$.

On the subspace where $\epsilon$ acts by $-1$, multiplication
by $L$ has the given matrix with some diagonal entries and the
edge joining $Y,Z$ possibly negated. Indeed a basis consists
of each chosen lift minus its opposite. This real symmetric
matrix has all eigenvalues simple except possibly one of
$1,-1$, of multiplicity at most two. To see this, the difference
of the endpoint vectors spans a line of eigenvalue $-s$, where
$s=\pm1$ is their edge sign. Its orthogonal complement is a
symmetric tridiagonal matrix with every off-diagonal neighbor
entry nonzero, so an eigenvector is determined by its first
coordinate.

The $[F:\Q]$ embeddings of the dimension character give linearly
independent left eigenvectors on this signed space. Indeed they
are distinct algebra homomorphisms on the fusion algebra, all
zero on the $+1$ space of $\epsilon$. It follows that $d\ne\pm1$
and $F=\Q(d)$, since the embeddings fixing $d$ lie in a single
eigenline. In particular $d\ne2$. The dimensions $y,w$ of the
chosen lifts of $Y,Z$ satisfy $(d+s)(y-w)=0$, hence $y=w\ne0$.

\smallskip
\noindent\textit{The order of the parameter.}
On powers of $L$ take the morphisms generated by the trivalent
vertex and the duality maps, then quotient by their trace
radical, as in \cite[Appendix~A]{EOsemi}. The spaces through
four boundary points are full before and after taking the
quotient because $L^2$ has three distinct simple summands
including $\one,L$. The self-duality is symmetric by
\cite[Lemma~2.2]{MPS}. A nontrivial rotational eigenvalue of
the vertex is excluded by \cite[Proposition~7.1]{MPS} since
$d\ne2$. Thus \cite[Theorem~A]{MPS} applies. Write
\[
                     d=1+z+z^{-1}.
\]
The exceptional value $d=-1$ is already excluded.

The parameter $z$ is a root of unity. Otherwise the idempotent
completion of the quotient has the untruncated even
$\mathfrak{sl}_2$ rules by the Temperley--Lieb realization in
\cite[Proposition~4.3]{MPS}, as in the proof of
\cite[Theorem~A.1]{EOsemi}. Its multiplicities of the unit in
powers of the generator have exponential growth rate at least
three. Indeed the initial finite sections of the multiplication
matrix are paths with a loop at every vertex except the first.
Their Perron roots tend to three by the Rayleigh quotient on
constant vectors, and the return counts in the full path
dominate those in each section. But the quotient multiplicities
are bounded above by
$\dim\Hom_{\mathcal B}(\one,U^r)\le(\FPdim U)^r$ in degree $r$,
and $\FPdim U<3$.

Let $h$ be the order of $z$. The degree of $F=\Q(d)$ gives
$h\ge7$. The completed quotient is now a Galois conjugate of
the even subcategory at level $h-2$. Indeed the standard
generator has dimension $1+2\cos(2\pi/h)$, so this follows
from \cite[Proposition~4.2]{MPS} and fullness on the even
weights proved in Theorem~\ref{thm:trivalent-recognition}.
The same return-count comparison, now using the finite
multiplication matrix, gives
\[
                  1+2\cos(2\pi/h)\le 1+2\cos(\pi/q).
\]
Hence $h\le2q$. Conversely $K\subset\Q(\zeta_h)$ forces $q\mid h$.
For if $a=\gcd(q,h)<q$, there is a unit modulo $q$ congruent
to $1$ modulo $a$ and different from $\pm1$ modulo $q$.
For $a>1$ this follows from $\varphi(a)<\varphi(q)$ and the
oddness of $a$, and for $a=1$ from $q\ge7$. Combining this unit
with $1$ modulo $h$ would give an automorphism fixing $\zeta_h$
but moving $\zeta_q+\zeta_q^{-1}$.

\smallskip
\noindent\textit{The two endpoints.}
Suppose $h=q$. In the quotient let $E_j$ denote the even
label $V_{2j}$ at level $2n-1$, $0\le j<n$. We claim that each
$E_j$ lifts to the chosen simple over $X_j$ in the diagram
category with idempotents split. This step does not assume the
trace radical nilpotent.

Start with $E_0,E_1$. Given lifts of $E_{j-1},E_j$ for
$1\le j<n-1$, the product of $L$ with the lift of $E_j$ has
quotient $E_{j-1}+E_j+E_{j+1}$. Lift the inclusion and
projection maps of the first two summands. The retraction
identities hold before quotienting because the summands already
lifted are distinct ambient simples of nonzero dimension.
The complementary idempotent must therefore pick out the
chosen lift of $X_{j+1}$, the only remaining constituent.
This proves the claim. At the last vertex, however,
\[
                    E_1E_{n-1}=E_{n-2}+E_{n-1}.
\]
The same two retractions now leave the chosen lifts of $Y,Z$
as complement, with projector zero in the quotient. Its trace
is $y+w=2y\ne0$, a contradiction.

We have proved $h=2q$. Apply a field automorphism making
$d=\FPdim U$. Let $v'$ be the vector of dimensions of the
chosen lifts and $M$ the original unsigned matrix. Then
$M|v'|\ge d|v'|$ coordinatewise. Pairing with its positive
Perron vector gives equality throughout and $|v'|=v$.
Equality in each triangle inequality forces signs to agree
along the chosen positive edges, starting at the unit.
Consequently every dimension is positive and all edge signs,
including those of the loops, are positive. The chosen lifts
are precisely the simples in the subcategory generated by
$L$, which maps tensor equivalently to $\mathcal B$ under the
forgetful functor. This gives a positive spherical structure
on the conjugated $\mathcal B$.

\smallskip
\noindent\textit{Descent of the braiding.}
We still have to produce a braiding. Let $\mathcal E$ be the
even subcategory at level $4n$ with the standard positive
structure. On powers of $U$ the trivalent diagram category
again has completed trace quotient $\mathcal E$. This time
on each endomorphism algebra the trace radical is the Jacobson
radical, since positivity excludes a nonzero idempotent of
trace zero. The lifting argument of
Theorem~\ref{thm:trivalent-recognition} thus applies. The lifts
$T_i$ of $V_{2i}$ have images in $\mathcal B$ given by
\[
 T_i\cong
 \begin{cases}
 X_i,&0\le i<n,\\
 Y\oplus Z,&i=n,\\
 X_{2n-i},& n<i\le2n .
 \end{cases}
\]
Indeed this follows successively from $T_0=\one$, $T_1=U$
and $UT_i=T_{i-1}+T_i+T_{i+1}$ for $0<i<2n$.
As in that proof, nilpotence on the $T_i$ and rigid duality
between them force the trace radical to vanish. We obtain a
dominant pivotal tensor functor $G:\mathcal E\to\mathcal B$.

Write $J=V_{4n}$ and choose an isomorphism $u:G(J)\to\one$.
For each object $V$ of $\mathcal E$ the morphism
\[
 (\mathrm{id}_{G(V)}\otimes u)\,G(c_{J,V})\,
 (u^{-1}\otimes\mathrm{id}_{G(V)})
\]
defines a monoidal natural automorphism of $G$ by the hexagon.
Its component on $V_2$ is scalar as $U$ is simple. The
inclusion of $V_2$ in $V_2^2$ makes this scalar equal to
its square. Thus the automorphism is the identity by generation.
Since $J$ is transparent in $\mathcal E$, the crossing in the
other direction is compatible with $u$ as well.

Every morphism between images under $G$ is generated by images
of morphisms and by $u,u^{-1}$ under tensor product, composition
and linear combination. Indeed the displayed decomposition of
the $T_i$ reduces this to the isomorphisms $T_i\to T_{2n-i}$
and the second endomorphism at $i=n$. For the former, apply $G$
to $V_{2i}\cong J\otimes V_{4n-2i}$ and contract by $u$.
At $i=n$ the same construction gives an invertible endomorphism
of $Y\oplus Z$ with trace zero. Its trace is $u$ composed with
the image of the partial trace of
$V_{2n}\to J\otimes V_{2n}$, which belongs to $\Hom(\one,J)=0$.
Thus it is independent of the identity and completes the
two-dimensional endomorphism space.

It follows that the images of the crossings are natural for
every such morphism. They give a braiding on $\mathcal B$ by
restriction to summands. The twists descend as well, since
$\theta_J=1$ and $J$ is transparent. The ribbon identities hold
on images and hence on summands. Applying
Corollary~\ref{prop:local-recognition} and undoing the field
automorphism proves the tensor classification.

\smallskip
\noindent\textit{Counting tensor structures and braidings.}
A monoidal automorphism of the identity acts trivially on
$U$ since $U$ occurs in its square, so it is trivial.
This proves uniqueness of the pivotal structure. Every braiding
together with this spherical structure gives a ribbon structure
by \cite[\S2.8]{DGNO}. The scalar $z$ of
Theorem~\ref{thm:trivalent-recognition} is a primitive $2q$th
root and is determined up to inversion by $\dim U$. For each
choice the crossing on $U^2$ was determined on all three
channels, and it determines the braiding on the category by
generation. Reversal realizes the second choice, distinguished
by the twist of $U$.

Finally $\dim U$ is invariant under unmarked tensor equivalence.
The only other possible labels of the same Frobenius--Perron
dimension are $Y,Z$ at $q=9$, and in this case their spherical
dimensions also coincide with that of $U$ in every conjugate.
Thus the classes are indexed by primitive $2q$th roots up to
inversion, giving $\varphi(q)/2$.
\end{proof}

\needspace{10\baselineskip}
\section*{Acknowledgment}
I began with the question of whether every pseudo-unitary fusion
category is unitarizable. I suggested looking
at Jiuhe Liu's work, which led to the obstruction of Liu and Xuzhihan
Ding \cite{LD}. I subsequently questioned how much of the first
version followed immediately from existing results. I asked that
the same paper be rebuilt around a more general theorem. This led
to the passage from the Haagerup--Izumi rules to two simple
dimensions, then to arbitrary rank and dimension spectrum at odd
norm. The structure of the adjoint subcategory led to the
reconstruction problem for near-group centers.

I thank Liu and Ding for their paper.
Astra, an AI assistant from OpenAI, carried out the literature searches,
developed the proofs, wrote the verification code and drafted the text.
I used separate runs of Astra to check arguments and compare them with
the cited sources. The categorical proofs have not been formally
verified.

\needspace{7\baselineskip}

\end{document}